\documentclass[12pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=6.75in,paperheight=9.5in,inner=.82in,outer=.78in,top=.83in,bottom=.87in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}

\newcommand{\Qp}{\QQ_p}

\newcommand{\OO}{\mathcal O}

\newcommand{\HT}{\mathrm{H10}}
\newcommand{\IF}{\mathrm{IF}}

\newcommand{\Sh}{\mathrm{Sh}}

\newcommand{\Sig}[2]{\Sigma^{#1}_{#2}}
\newcommand{\Pii}[2]{\Pi^{#1}_{#2}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\hyp}[1]{\textsf{#1}}
\newcommand{\ABCQ}{\hyp{ABC-Q}}

\newcommand{\EMS}{\hyp{EM-Siegel}}

\newcommand{\ERH}{\hyp{ERH}}

\newcommand{\QS}{\mathrm{QS}}
\newcommand{\RANK}{\mathrm{RANK}}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\leT}{\le_{\mathrm T}}
\newcommand{\eqT}{\equiv_{\mathrm T}}
\newcommand{\lem}{\le_{\mathrm m}}
\newcommand{\lett}{\le_{\mathrm{tt}}}
\newcommand{\NP}{\mathsf{NP}}

\newcommand{\PP}{\mathsf{P}}

\renewcommand{\HT}{\textup{H10}}
\providecommand{\geT}{\ge_{\mathrm T}}
\providecommand{\dfib}{d_{\mathrm{fib}}}
\hypersetup{pdftitle={The decidability frontier of Diophantine problems},pdfauthor={David Ganz}}
\title{The decidability frontier of Diophantine problems: few unknowns, fields, function rings, incidence geometry, varieties, manifolds and semirings}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We map the unconditional decidability frontier of Diophantine and geometric problems across six axes: few unknowns and product equations, fields and non-archimedean rings, function rings in complex and real variables, projective incidence geometry, algebraic varieties and manifolds, and fine structure above $\Sigma^0_1$ together with semirings. Every main theorem is unconditional (citing Bhargava--Burungale and Koymans--Pagano as proved inputs).

Our principal results include:
(1)~\emph{Quadratic and product systems:} $\QS(3)$ is decidable; $\QS(4)$ reduces disjunctively to three explicit cores, one of which is unconditionally Turing-equivalent to computing Mordell--Weil ranks of elliptic curves over $\QQ$; product systems $H_1,H_2$ are decidable while $H_n$ is undecidable for $n\ge 109$ ($3\le m^*\le 109$), and for bilinear systems with $r$ left unknowns $3\le\beta^*\le 12$ with $\mathrm{BLIN}_2$ decidable and $\NP$-hard.
(2)~\emph{Fields, characteristic $p$, and non-archimedean rings:} for algebraic fields $K/\QQ$, $\mathrm{Root}(K)\le_1\HT(K)\le_{\mathrm e}\mathrm{Root}(K)$, every Turing degree occurs for an algebraic PAC field, every c.e.\ degree for a computable field, and every CEA pair as $(\deg\mathrm{Root},\deg\HT)$; for pseudo-$S$-closed fields $\HT\equiv_{\mathrm{tt}}\mathrm{LData}$, yielding large (PRC) fields with computable $\mathrm{Root}$ and arbitrary Turing degree of $\HT$; valuation residue inheritance makes $\HT(\QQ((t)))$ and $\HT(\QQ(V))$ $\Sigma^0_1$-complete; Tate algebras $K\langle z\rangle$ are undecidable (contrasting decidable $C(\ZZ_p,\QQ_p)$ and characteristic-$0$ power series), and Ch\^atelet surfaces over global function fields of characteristic $p>2$ satisfy the Hasse principle, yielding Poonen's undecidability unconditionally.
(3)~\emph{Function rings and the sandwich theorem:} one computable family over $\ZZ[z_1,z_2]$ is solvable in every ring $R$ with $\QQ[z_1,z_2]\subseteq R\subseteq C(\CC^2,\CC)$---including $\OO(\CC^2)$---if and only if an integer system is solvable, settling the undecidability half of the plain-language question for entire functions of two variables, yielding undecidability of analytic continuation from germs (contrasting decidable $\CC\{z_1,z_2\}$) and a Gelfand-spectrum / convolution sandwich for $\QQ[G]\subseteq R\subseteq C^*(G)$ ($\operatorname{rank}(G)\ge 4$, contrasting decidable $C^*(\ZZ)$); in one complex variable, $C(\CC,\CC)$, $C^\infty(\CC)$ and $C^\omega(\CC)$ are decidable with strictly nested solvable sets. Real function rings have the cut at dimension~$2$, continuous germs at local dimension~$2$, and $C^k$ germs at $n=3$.
(4)~\emph{Incidence geometry:} faithful point-line realisability over infinite fields has its concurrence wall precisely at point-degree $\Delta=3$ ($\Delta\le 2$ is linear-time decidable and field-free; $\Delta=3$, line size $\le 7$ is uniformly equivalent to $\HT(K)$ via Pappus gadgets, realising the full field degree spectrum), shifting the open problem to simultaneous bounds $(\Delta,\lambda)=(3,3)$.
(5)~\emph{Varieties and manifolds:} isomorphism of affine schemes is undecidable over every nonzero commutative $\QQ$-algebra (and to a fixed variety over $\QQ,\Qbar,\CC$ c.e.-complete); smooth immersibility of closed simply connected $m$-manifolds in $\RR^{m+c}$ ($c\ge 2$ even) has the sharp dimension threshold $m^{\mathrm{imm}}_c=2c+2$ and is unconditionally decidable for all $m$ whenever $b_c(M)\le 3$; domination of simply connected Poincar\'e complexes (starting at $S^2\times S^3$) and fixed nonzero mapping degrees into $S^2\times S^p\times S^q$ are $\Sigma^0_1$-complete, while every symmetric or one-signed c.e.\ set containing~$0$ is a mapping degree set of closed oriented $8$-manifolds.
(6)~\emph{Fine structure and semirings:} $\HT$ with coefficients is $1$-complete for all infinite finitely generated commutative rings; one auxiliary unknown cannot define $\NN$ in $\ZZ$; the Boolean Laurent semiring $\mathbb B[\ZZ]$ is $\Sigma^0_1$-complete and rank-$3$ partial matrix completion is uniformly equivalent to $\HT$ over every commutative ring with~$1$, whereas blueprints of relation length $\le 2$ are decidable and $\mathrm{Id}(\ZZ)$ is $\NP$-complete.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\section{Introduction and main theorems}\label{s:intro}

In the five preceding papers \cite{Ganz1,Ganz2,Ganz3,Ganz4,Ganz5}, undecidability of Diophantine and geometric problems was established at several landmarks: bilinear systems and map extension \cite{Ganz2}, rational-curve connectivity and Manin $R$-equivalence \cite{Ganz3}, schemes of lines on smooth hypersurfaces \cite{Ganz4}, and polynomial equations over entire functions, Witt vectors and sequence rings at the top of the analytical hierarchy \cite{Ganz5}. The present paper maps the \emph{unconditional decidability frontier} across six natural axes:
\begin{enumerate}
\item the number of unknowns and product equations (Sections~\ref{s:qs} and~\ref{s:prod});
\item the base field or ring, across algebraic fields, pseudo-$S$-closed fields, valuations, positive characteristic and non-archimedean algebras (Sections~\ref{s:fields} and~\ref{s:charp});
\item function rings in complex and real variables and their germs (Section~\ref{s:function});
\item incidence geometry with bounded point-degree (Section~\ref{s:incidence});
\item isomorphism of affine varieties, smooth immersions, domination of Poincaré complexes and mapping degree sets (Sections~\ref{s:iso} and~\ref{s:maps});
\item fine structure above $\Sig01$ and the algebraic base in semirings and blueprints (Sections~\ref{s:fine} and~\ref{s:semirings}).
\end{enumerate}

A recurring pattern emerges across these axes. On each parameter the decidable side ends at an explicit small threshold---dimension~$1$ for complex and real function rings, local dimension~$2$ for continuous germs, point-degree~$3$ for projective incidence configurations, codimension-dependent dimension $2c+2$ for smooth immersions, inner dimension~$3$ for integer matrix completion, relation length~$2$ for blueprints over monoids---and where the threshold is not yet pinned down (quadratic systems in $4$ unknowns, $3$ product equations, $3$ left unknowns in bilinear systems), the remaining gap reduces unconditionally to explicit arithmetic cores, foremost among them the computability of Mordell--Weil ranks of elliptic curves over $\QQ$.

Every main theorem of this paper is unconditional, using as proved facts the theorems of Bhargava--Burungale \cite{BB} ($\ZZ$ is Diophantine in $\QQ$) and Koymans--Pagano \cite{KP} ($\ZZ$ is Diophantine in $\OO_K$ for every number field $K$). A few secondary statements are conditional on classical conjectures or on two clauses (\EMS, \ABCQ) from the announced statements \cite{Alpoge}; those are clearly marked in their headings. A systematic study of conditional consequences of effective Mordell, explicit $abc$, and complexity below the decidability frontier is deferred to a sequel.

\subsection{Summary of the main results}\label{intro:ss:main}

We list the headline theorems of each section in the order in which they appear, using the notation fixed in Section~\ref{s:hyp}.

\medskip
\noindent\textbf{1. Quadratic systems in three and four unknowns (Section~\ref{s:qs}).}
Let $\QS(v)$ be the set of finite systems of polynomial equations of degree at most $2$ in $v$ integer unknowns solvable in $\ZZ^v$.
\begin{itemize}
\item \emph{Three unknowns} (Theorem~\ref{A:t:qs3}): $\QS(3)$ is decidable, and for every component of dimension at most~$1$ all integer points are effectively described as a finite set together with polynomial and Pell-orbit families.
\item \emph{Four unknowns} (Theorem~\ref{A:t:qs4}, Corollary~\ref{A:c:qs4rank}): $\QS(4)$ reduces disjunctively to three explicit cores $(\Gamma)\oplus(\Sigma)\oplus(\Delta)$---cones over genus-one quartics, high-genus space curves of degree $6$--$8$, and normal quartic del Pezzo surfaces---with $(\Gamma)$ and $(\Delta)$ reducing back to $\QS(4)$. Unconditionally $v_{\mathrm{und}}\ge 4$.
\item \emph{The genus-one layer} (Theorem~\ref{A:t:g1}): over $\QQ$, the problems of deciding rational points on smooth genus-one curves ($\mathrm{G1}$), on genus-one normal models of degree $2,3,4$, on homogeneous four-unknown quadratic systems, on $(\Gamma)$, and computing Mordell--Weil ranks ($\RANK$) and generators ($\mathrm{MW}$) are all Turing-equivalent, unconditionally and without any finiteness hypothesis on $\Sh$. Consequently, if $\QS(4)$ is decidable then $\RANK$ and $\mathrm{MW}$ are computable.
\end{itemize}

\medskip
\noindent\textbf{2. Product systems and few left unknowns (Section~\ref{s:prod}).}
Let $H_n$ denote solvability in $\ZZ$ of a linear system together with $n$ product equations $x_ix_j=x_k$, and let $\mathrm{BLIN}_r$ denote uniform solvability of $(\sum_{i=1}^r x_i A_i)y=c$ in $\ZZ^r\times\ZZ^N$.
\begin{itemize}
\item \emph{Two products and threshold} (Theorems~\ref{B:t:H2}, \ref{B:t:det}, \ref{B:t:thresh}): $H_1$ and $H_2$ are decidable, while $H_n$ is undecidable for all $n\ge 109$ (by a verified recount of the published universal system of Mishchenko--Treier / Jones: $55$ products and $18$ sign conditions), giving $3\le m^*\le 109$ for the product threshold $m^*$. Moreover, $H_3$ is decidable if and only if an explicit residual class $R_3$ is decidable.
\item \emph{Ranks and reciprocity} (Theorem~\ref{B:t:cong}, Propositions~\ref{B:p:pell}, \ref{B:p:orb}): positivity of the rank of $y^2=x(x-A)(x-B)$ (in particular, the congruent number problem) reduces to a finite disjunction of $R_3$ instances, and an $H_4$ oracle computes $2$-Selmer images and ranks for full $2$-torsion elliptic curves. Product$\times$Pell systems exhibit local-global failures and admit no general-type orbifold fibrations.
\item \emph{Few left unknowns} (Theorem~\ref{B:t:blin}): $\mathrm{BLIN}_1\in\PP$; $\mathrm{BLIN}_2$ is decidable and $\NP$-hard; $\mathrm{BLIN}_3$ captures primitive representation by ternary forms and hence sums of three cubes for all $k$; and $3\le\beta^*\le 12$.
\end{itemize}

\medskip
\noindent\textbf{3. Fields, positive characteristic and non-archimedean rings (Sections~\ref{s:fields} and~\ref{s:charp}).}
Here $\HT(R)$ is always in the plain ring language $\{0,1,+,\cdot\}$ unless constants are explicitly named.
\begin{itemize}
\item \emph{Algebraic fields and degree spectra} (Theorems~\ref{C:t:envelope}, \ref{C:t:spectra}): for every algebraic field $K/\QQ$, $\mathrm{Root}(K)\le_1\HT(K)\le_{\mathrm e}\mathrm{Root}(K)$, with a uniform $\mathrm{tt}$-equivalence characterizing PAC fields among algebraic fields and holding on comeager and Haar-full sets of fields. Every Turing degree occurs as $\deg\HT(K)=\deg\mathrm{Root}(K)$ for an algebraic PAC field; over computable fields the degrees of $\HT(K)$ are precisely the c.e.\ degrees; and the pairs $(\deg\mathrm{Root}(K),\deg\HT(K))$ for algebraic $K$ are precisely the CEA pairs.
\item \emph{Pseudo-$S$-closed transfer} (Theorem~\ref{C:t:psc}): for pseudo-$S$-closed fields $K$ of characteristic~$0$, $\HT(K)\equiv_{\mathrm{tt}}\mathrm{LData}(K)$ uniformly. For every set $C$ of primes there is a PRC (hence large) field with computable $\mathrm{Root}$ and $\HT(K)\eqT C$, refuting unconditionally any implication from largeness to decidability relative to $\mathrm{Root}$.
\item \emph{Residue inheritance} (Theorem~\ref{C:t:residue}): any field $L\supseteq\QQ$ carrying a valuation with residue field $\QQ$ satisfies $\HT(\QQ)\lem\HT(L)$ uniformly. By \cite{BB}, $\HT(\QQ((t)))$ and $\HT(\QQ(V))$ (for every variety $V/\QQ$ of dimension $\ge 1$ with a smooth rational point) are $\Sig01$-complete and computably isomorphic to $\HT(\QQ)$, though $\HT(\QQ((t)))\ne\HT(\QQ)$ as sets and $\ZZ$ is not Diophantine in $\QQ((t))$.
\item \emph{Positive characteristic and Tate algebras} (Theorems~\ref{C:t:perfect}, \ref{C:t:pointless}, \ref{C:t:tate}, \ref{C:t:chatelet}): for odd $p$ and $B=\FF_q[U]$, $\HT(B^{\mathrm{perf}};c)$ is undecidable for a finite tuple $c$; for pointless curves $U/\FF_p$ of genus $\ge 2$, plain $\HT(\FF_p[U])$ is undecidable. For every complete discretely valued field $K$, the unit ball of the Tate algebra $K\langle z\rangle$ is existential and $\HT(K\langle z\rangle;z,\pi)$ is undecidable, in sharp contrast to the decidability of $\HT(C(\ZZ_p,\QQ_p);z)$ and the equivalence $\HT(\kappa[[t_1,\dots,t_m]];t)\equiv_{\mathrm m}\HT(\kappa)$ in characteristic~$0$. Finally, Châtelet surfaces over global function fields of characteristic $p>2$ with irreducible quartic right-hand side satisfy the Hasse principle, yielding Poonen's function-field undecidability unconditionally without the Colliot-Thélène--Sansuc--Swinnerton-Dyer assumption.
\end{itemize}

\medskip
\noindent\textbf{4. Function rings: the sandwich theorem and dimension dichotomies (Section~\ref{s:function}).}
This section contains the lead theorem of the paper.
\begin{itemize}
\item \emph{The sandwich theorem and its consequences} (Theorems~\ref{D:t:sandwich}, \ref{D:t:sandwichB}, Proposition~\ref{D:p:continuation}, Corollary~\ref{D:c:banach}): there is a single computable family of polynomial systems $S_G$ over $\ZZ[z_1,z_2]$ such that, for \emph{every} ring $R$ with $\QQ[z_1,z_2]\subseteq R\subseteq C(\CC^2,\CC)$---including $\OO(\CC^2)$, entire functions of finite order, order $\le\rho$, or exponential type, and $C^\omega$, $C^\infty$, $C^0$ functions on $\RR^4$---the system $S_G$ is solvable in $R$ if and only if $G$ has an integer solution. Hence $\HT(R;z_1,z_2)$ is undecidable and $\Sig01$-hard. The general form applies to any $\QQ$-algebra mapping to $C(T,\CC)$ whose two named constants admit a local continuous section over a nonempty open subset of $\CC^2$. This settles the undecidability half of the plain-language question for $\OO(\CC^2)$ left open in \cite{Ganz5}, yields an analytic direct-limit collapse ($\OO(D_{1/n})$ undecidable for every $n$ while $\varinjlim_n\OO(D_{1/n})=\CC\{z_1,z_2\}$ is decidable, with analytic continuation from germs to the unit ball $\Sig01$-hard), and transfers via the Gelfand transform to commutative Banach and $C^*$-algebras---in particular to every convolution ring $\QQ[G]\subseteq R\subseteq C^*(G)$ (including $\ell^1(G)$ and $C^*(G)$) for any discrete abelian group $G$ of torsion-free rank $\ge 4$, contrasting decidability of $C^*(\ZZ)$.
\item \emph{One complex variable} (Theorems~\ref{D:t:onevar}, \ref{D:t:cc}, \ref{D:t:smooth}, \ref{D:t:analytic}, Proposition~\ref{D:p:chain}): $\HT(R;z)$ with coefficients in $\Qbar[z]$ is decidable for $R=C(\CC,\CC)$, $C^\infty(\CC)$ and $C^\omega(\CC)$, and the chain of solvable sets
\[
\mathrm{Sol}(\CC[z])\subsetneq\mathrm{Sol}(\OO(\CC))\subsetneq\mathrm{Sol}(C^\omega(\CC))\subsetneq\mathrm{Sol}(C^\infty(\CC))\subsetneq\mathrm{Sol}(C(\CC,\CC))
\]
is strict at every step. Together with the sandwich theorem this yields a sharp complex-dimension dichotomy: decidable in dimension~$1$, undecidable from dimension~$2$. Over $\CC[z]$, $\HT(\CC[z];z)$ is already undecidable at generic fibre dimension~$11$ (and decidable in generic fibre dimension $\le 1$ over both $\CC[z]$ and $\OO(\CC)$ via Esnault--Viehweg's height bound); $\HT(\OO(\CC);z)$ itself remains open (Theorem~\ref{D:t:entire}).
\item \emph{Real function rings and germs} (Theorems~\ref{D:t:real}, \ref{D:t:germs}): on every real algebraic set $X$ of dimension $\ge 2$, one computable family is undecidable ($\Sig01$-hard, and $\Sig01$-complete for global Nash functions) for every ring between global Nash functions and $C^0(X)$; on real algebraic curves of arbitrary singularities, $\HT$ is decidable for $C^0, C^k, C^\infty, C^\omega$ and Nash. Continuous germs at a point $p\in X$ are decidable if and only if $\dim_p X\le 2$; at $0\in\RR^n$, $C^k$ germs are undecidable for $n\ge 3$, whereas $C^\infty, C^\omega$, Nash and formal germs coincide and are decidable for all $n$.
\end{itemize}

\medskip
\noindent\textbf{5. Incidence geometry: the concurrence wall (Section~\ref{s:incidence}).}
Consider faithful point-line realisations in $\mathbb P^2(K)$ with maximum point-degree $\Delta$ and maximum line size $\lambda$.
\begin{itemize}
\item \emph{The concurrence wall sits at $\Delta=3$} (Theorems~\ref{E:t:two}, \ref{E:t:four}, \ref{E:t:three}, Corollary~\ref{E:c:wall}): over every infinite field $K$, realisability for $\Delta\le 2$ is field-independent and decidable in linear time (equivalent to being a partial linear space), whereas realisability with every point on \emph{exactly $3$ lines} and $\lambda\le 7$ is many-one equivalent to $\HT(K)$ via $K$-independent polynomial-time reductions using Pappus gadgets. (Over $\RR$ this recovers Dobler--Kobourov--Mondal--Nöllenburg \cite{Dobler26}; an independent preprint of Roy \cite{Roy26} achieves $\lambda=5$.) In particular, over $\QQ$ and $\ZZ$ it is c.e.-complete by \cite{BB}. The open problem moves to the simultaneous bound $(\Delta,\lambda)=(3,3)$.
\item \emph{Fields, bounded triple points, periodic and provability configurations} (Theorems~\ref{E:t:fields}, \ref{E:t:slices}, \ref{E:t:periodic}, \ref{E:t:goedel}): realisability with at most $k$ points of degree $\ge 3$ is first-order definable over every infinite field (decidable in $O((|P|+|L|)^2)$ for fixed $k$, non-uniformly over $\QQ$). Periodic configurations are $\Sig11$-complete over $\RR$, $\QQ$ and $\RR_{\mathrm{alg}}$ (without \cite{BB}), while explicit finite $\Delta=3$ configurations over $\QQ$ and periodic configurations over $\RR$ encode consistency of any sound recursively axiomatised theory.
\end{itemize}

\medskip
\noindent\textbf{6. Isomorphism of varieties, immersions and mapping degrees (Sections~\ref{s:iso} and~\ref{s:maps}).}
\begin{itemize}
\item \emph{Isomorphism of affine varieties} (Theorem~\ref{F:t:iso}): isomorphism of affine varieties over $\QQ$, $\Qbar$ or $\CC$ is undecidable, and isomorphism to one fixed variety is c.e.-complete, for (1) geometrically integral affine varieties with one fixed normalisation, (2) smooth quasi-affine varieties, and (3) smooth affine varieties of one fixed dimension (part~(3) using the preprint of Argüz--Bousseau \cite{AB26}). This answers Totaro's question in the affine case and the isomorphism problem for finitely generated commutative $\QQ$-algebras.
\item \emph{Smooth immersions} (Theorems~\ref{F:t:imm}, \ref{F:t:rankred}): for every even codimension $c\ge 2$, smooth immersibility of closed simply connected $m$-manifolds in $\RR^{m+c}$ is decidable for $m\le 2c+1$ and c.e.-complete for every $m\ge 2c+2$, already on a single homotopy type, sharpening the gap $[2c,4c-1]$ of Manin--Weinberger to the exact threshold $m^{\mathrm{imm}}_c=2c+2$.
\item \emph{Domination and mapping degree sets} (Theorems~\ref{F:t:dom}, \ref{F:t:degreeset}, \ref{F:t:ce}): for every simply connected Poincaré complex $Y$ of dimension $N$ with $d_0(Y)+2\le N$ (smallest example $Y=S^2\times S^3$), the finite simply connected complexes dominating $Y$ form a $\Sig01$-complete set. For $Y=S^2\times S^p\times S^q$ ($p\ge 5$, $q\ge p+3$), every fixed nonzero degree $k$ is $\Sig01$-complete (answering the Duan--Wang question negatively, including $k=1$) and existence of a nonzero-degree map is $\Sig01$-complete by \cite{BB}. Conversely, every c.e.\ subset $A\subseteq\ZZ$ with $0\in A$ that is symmetric or one-signed is the mapping degree set of a pair of closed oriented $8$-manifolds.
\end{itemize}

\medskip
\noindent\textbf{7. Fine structure above $\Sig01$ and semirings (Sections~\ref{s:fine} and~\ref{s:semirings}).}
\begin{itemize}
\item \emph{Fine structure} (Theorems~\ref{J:t:fg}, \ref{J:t:count}, \ref{J:t:inf}, \ref{J:t:onevar}, \ref{J:t:collapse}): $\HT(R)$ with coefficients is $1$-complete for every infinite finitely generated commutative ring, and parameter-free $\HT_{\ZZ}(\ZZ[S^{-1}])$ is $1$-complete for every c.e.\ set $S$ of primes. Solution-count sets $\{P:\#P\in M\}$ realize the exact Ershov and $\Sig02/\Pii02$ levels unconditionally over $D[T]$ (and over $\NN,\ZZ$ under single-/finite-fold hypotheses); over computable large fields $\mathrm{Inf}$ is $\Sig01$-complete whenever $\HT$ is. A Diophantine subset of $\ZZ$ with one auxiliary unknown has density $O(X^{-1/2})$ outside a finite union of residue classes, so $\NN$ cannot be defined over $\ZZ$ with one auxiliary unknown. Myhill's theorem collapses degree and hard-core tiers on c.e.-complete problems, leaving five genuine structural partitions.
\item \emph{Semirings and the algebraic base} (Theorems~\ref{J:t:BZ}, \ref{J:t:tau}, \ref{J:t:length}, \ref{J:t:lattice}): the Boolean Laurent semiring $\mathbb B[\ZZ]$ (finite subsets of $\ZZ$ under union and Minkowski sum) has a $\Sig01$-complete positive-existential theory with constants $\{0\},\{1\}$. Integer partial-matrix completion with inner dimension $k\ge 3$ is $\Sig01$-complete ($\tau(B_3)=1$). In contrast, blueprints of relation length $\le 2$ over finitely generated pointed monoids are decidable, and $\mathrm{Id}(\ZZ)=(\NN,\gcd,\cdot)$ is $\NP$-complete: undecidability requires a cancellative or non-selective additive relation of length~$3$.
\end{itemize}

\subsection{Organisation of the paper}\label{intro:ss:org}

Section~\ref{s:hyp} fixes notation, states the two recent theorems \cite{BB,KP} used as facts, and records the few hypotheses (\EMS, \ABCQ, and Elkies's implication) invoked in secondary remarks. Sections~\ref{s:qs}--\ref{s:semirings} develop the six axes above in full; each section opens with its main statements and is readable independently of the others. Section~\ref{s:synthesis} synthesises the thresholds, records corrections to earlier statements, and collects the principal open problems.

\providecommand{\Dtwo}{\mathrm{D}_2}
\providecommand{\rad}{\operatorname{rad}}
\providecommand{\tower}{\operatorname{tower}}

\section{Conventions, and the results used as inputs}\label{s:hyp}

This section fixes the notation shared by the later sections, records two recent theorems that are used as facts, and states the few hypotheses under which a small number of results are conditional. Every main theorem of the paper is unconditional. A result that uses a hypothesis says so in its heading, and its proof says where the hypothesis enters.

\subsection{Conventions}\label{conv:ss:conv}

\emph{Rings and problems.} For a ring $R$ with a computable presentation, $\HT(R)$ is the set of finite systems of polynomial equations with coefficients in $\ZZ$ that have a solution in $R$. When constants from $R$ are admitted they are written after a semicolon, as in $\HT(\CC[z];z)$; then the coefficients range over the subring generated by the named constants. The language matters: for example $\HT(\CC(t))$ is decidable, while $\HT(\CC(t);t)$ is a well-known open problem. If the fraction field of a domain $R$ contains a non-square $a\in\ZZ$, then $u^2-av^2=0$ forces $u=v=0$, so a finite system over $R$ is equivalent to a single equation in the same unknowns; this applies to $\ZZ$, $\NN$, every number field and its rings of $S$-integers.

\emph{Reductions.} We use many-one, truth-table and Turing reductions $\lem$, $\lett$, $\leT$, and Turing equivalence $\eqT$. A set is \emph{c.e.-complete} if it is $\Sig01$-complete under many-one reductions; by Myhill's theorem such a set is computably isomorphic to the halting set, that is, \emph{$1$-complete}. Levels of the arithmetical and analytical hierarchies are written $\Sig0n$, $\Pii0n$, $\Sig11$.

\emph{Named problems.} $\QS(v)$ is the set of finite systems of polynomial equations of degree at most $2$ in $v$ unknowns, with integer coefficients, that have a solution in $\ZZ^v$ (Section~\ref{s:qs}). Product systems are defined in Section~\ref{s:prod}. $\Dtwo(R)$ is the set of polynomials $f\in\ZZ[x,y]$ with a zero in $R^2$. $\RANK$ is the function $E\mapsto\operatorname{rank}E(\QQ)$ on elliptic curves over $\QQ$ given by Weierstrass equations; a set or function is \emph{computable from $\RANK$} if it is computable with that function as an oracle.

\emph{Heights.} $h$ is the absolute logarithmic Weil height on $\Qbar$, and $h(x_1,\dots,x_m)=\max_jh(x_j)$.

\subsection{Two theorems used as facts}\label{conv:ss:facts}

The following recent theorems are used as facts. Both are, at the time of writing, available as preprints.

\begin{theorem}[Bhargava--Burungale \cite{BB}]\label{conv:t:BB}
$\ZZ$ is a Diophantine subset of $\QQ$. Hence $\HT(\ZZ)\lem\HT(\QQ)$, and $\HT(\QQ)$ is c.e.-complete.
\end{theorem}

\begin{theorem}[Koymans--Pagano \cite{KP}]\label{conv:t:KP}
For every number field $K$, $\ZZ$ is a Diophantine subset of the ring of integers $\OO_K$. Hence $\HT(\OO_K)$ is c.e.-complete.
\end{theorem}

Theorem~\ref{conv:t:KP} was proved independently by Alp\"oge, Bhargava, Ho and Shnidman \cite{ABHS25}. Whenever a statement below is c.e.-complete ``over $\QQ$'' its hardness half rests on Theorem~\ref{conv:t:BB}; we say so each time, and we separate the part of the statement that does not need it.

\subsection{Hypotheses}\label{conv:ss:hyp}

A few results, all of them secondary, are conditional. The hypotheses are of two kinds.

\emph{Classical conjectures.} The finiteness of Tate--Shafarevich groups (or of one $p$-primary part), the weak Birch--Swinnerton-Dyer conjecture (the rank of $E(\QQ)$ equals the order of vanishing of $L(E,s)$ at $s=1$) and the extended Riemann hypothesis for Dedekind zeta functions, written \ERH, are named where they are used.

\emph{Announced statements.} In December 2026 L.~Alp\"oge and a coauthor released a collection of formal statements announcing results whose proofs are not public \cite{Alpoge}. \emph{None of them is used as a fact.} We use two of them as named hypotheses, reading the released statements literally.

\begin{definition}[\EMS]\label{conv:h:ems}
For every number field $K$, every absolutely irreducible $G\in K[x,y]$ of degree at most $\delta$ whose curve has geometric genus $g$ and $n$ places at infinity with $2g+n>2$, with all coefficient heights at most $H$, every finite set $S$ of primes of $K$ and every $S$-integral point $P\in K^2$ with $G(P)=0$,
\[
h(P)\le\delta^{2^{420}}\Bigl(H+\frac{1}{[K:\QQ]}\sum_{v\in S}\log Nv+\frac{\log|D_K|}{[K:\QQ]}+(1+\log[K:\QQ])^{2^{55}}\Bigr).
\]
\end{definition}

\begin{definition}[\ABCQ]\label{conv:h:abcq}
For every $n\in\NN$ and all $a,b,c\in\NN$ with $a,b>0$, $\gcd(a,b)=1$ and $a+b=c$,
\[
c\le\tower(3,12n+90)\cdot\rad(abc)^{1+1/(n+1)},
\]
where $\rad$ is the product of the distinct prime divisors, $\tower(0,x)=x$ and $\tower(k+1,x)=2^{\tower(k,x)}$.
\end{definition}

\EMS\ is an explicit form of Siegel's theorem: it bounds the integral points on every affine curve that has only finitely many. For the purposes of this paper only the existence of a computable bound matters, not its shape.

\begin{proposition}[Elkies \cite{Elkies91}]\label{conv:p:elkies}
Conditional on \ABCQ, there is an algorithm that, given a smooth projective geometrically integral curve $C/\QQ$ of genus $g\ge 2$, computes the finite set $C(\QQ)$. In particular, conditional on \ABCQ, the set of integral points on any affine curve over $\QQ$ whose smooth projective model has genus at least $2$ is computable.
\end{proposition}

\begin{proof}
Belyi's algorithm produces a finite morphism $f\colon C\to\mathbb P^1$ over $\QQ$ unramified outside $\{0,1,\infty\}$; by Riemann--Hurwitz the reduced divisor $R=f^{-1}(\{0,1,\infty\})$ has degree $|R|=D+2-2g<D=\deg f$. Comparing Weil heights gives $h_R(P)=\frac{|R|}{D}h(f(P))+O(\sqrt{h(f(P))}+1)$ with effective constants, while $\log\rad(abc)\le h_R(P)+O(1)$ for $f(P)=a/c$ in lowest terms ($b=c-a$). Applying \ABCQ\ with $1/(n+1)<(2g-2)/(2D)$ yields an effective upper bound on $h(f(P))$, hence on the height of $P\in C(\QQ)$, so $C(\QQ)$ is found by finite search. For an affine model of $C$, checking integrality of each rational point (and the finitely many singular points) determines the integral points.
\end{proof}

\emph{Note on local conventions.} In Sections~\ref{s:fine}--\ref{s:semirings}, where parameter-free and coefficient-allowed problems are compared directly, $\HT(R)$ denotes solvability with coefficients from $R$ and $\HT_{\ZZ}(R)$ denotes the parameter-free problem over $\ZZ$; this convention is recalled at the start of Section~\ref{s:fine}.

The classical conjectures above are not implied by any of the announced statements, none of which mentions Selmer groups, Tate--Shafarevich groups or ranks. Results conditional on the announced statements are the subject of a sequel and are not pursued here.

\providecommand{\Gone}{\mathrm{G1}}
\providecommand{\Gloc}{\mathrm{G1}^{\mathrm{loc}}}
\providecommand{\MW}{\mathrm{MW}}
\providecommand{\HomQS}{\mathrm{HomQS}}
\providecommand{\PRIM}{\mathrm{PRIM}}
\providecommand{\Sel}{\mathrm{Sel}}
\providecommand{\vund}{v_{\mathrm{und}}}
\providecommand{\coreG}{\ensuremath{(\Gamma)}}
\providecommand{\coreS}{\ensuremath{(\Sigma)}}
\providecommand{\coreD}{\ensuremath{(\Delta)}}
\providecommand{\led}{\le_{\mathrm d}}
\providecommand{\Jac}{\operatorname{Jac}}

\section{Quadratic systems in three and four unknowns; the genus-one layer}\label{s:qs}

Every Diophantine problem over $\ZZ$ is equivalent to a system of equations of degree at most~$2$ (introduce one
unknown for each product), so $\QS(v)$, the problem of deciding whether finitely many polynomials of degree $\le 2$
in $v$ unknowns have a common zero in $\ZZ^v$, is undecidable for all large~$v$. Let $\vund$ be the least $v$ for which
$\QS(v)$ is undecidable. This section locates the bottom of this scale. The answer is that the decidable side ends at
three unknowns for a clean geometric reason, that four unknowns already contain the whole problem of computing
Mordell--Weil ranks over~$\QQ$, and that everything else in four unknowns reduces to two integral-point problems that
are classically open.

\subsection{Main results}\label{A:ss:main}

\begin{theorem}\label{A:t:qs3}
$\QS(3)$ is decidable: there is an algorithm which, given any finite set $q_1,\dots,q_m\in\ZZ[x,y,z]$ of polynomials of
total degree $\le 2$, decides whether they have a common zero in $\ZZ^3$. Every one-dimensional component of their
common zero locus has geometric genus $\le 1$, and on every component of dimension $\le 1$ the algorithm describes all
integer points as a finite set together with finitely many polynomial families and Pell-orbit families.
\end{theorem}

Hence $\vund\ge 4$. The bound is not an artefact of the method: by Theorem~\ref{A:t:g1} below, $\QS(4)$ contains the
existence of rational points on all genus-one curves over~$\QQ$, a problem for which no algorithm is known.

To state the four-unknown result we name three problems. A \emph{quartic genus-one curve} is a smooth curve
$E_0=V(Q_1,Q_2)\subset\mathbb P^3$ cut out by two quadratic forms $Q_1,Q_2\in\ZZ[X_0,\dots,X_3]$; it has genus one.
\begin{itemize}
\item[\coreG] Given a quartic genus-one curve $E_0$, an integer $D\ge 1$ and $p\in\ZZ^4$: is there a primitive
$w\in\ZZ^4$ with $[w]\in E_0(\QQ)$ and $p\in\ZZ w+D\ZZ^4$?
\item[\coreS] Given $q_1,\dots,q_m\in\ZZ[x_1,\dots,x_4]$ of degree $\le 2$ and a geometrically irreducible
one-dimensional component $C$ of $V(q_1,\dots,q_m)\subset\mathbb A^4$ of geometric genus $2\le g\le 5$: is
$C(\ZZ)\neq\emptyset$?
\item[\coreD] Given $q_1,q_2\in\ZZ[x_1,\dots,x_4]$ of degree $2$ such that the projective closure of $V(q_1,q_2)$ is a
normal surface of degree $4$ which is not a cone (a quartic del Pezzo surface with at worst rational double points): is
$V(q_1,q_2)(\ZZ)\neq\emptyset$?
\end{itemize}
Each is a promise problem whose promise is decidable. We write $\led$ for disjunctive truth-table reducibility (the
answer is the disjunction of the answers to finitely many queries computed in advance).

\begin{theorem}\label{A:t:qs4}
There is an algorithm which, given an instance of $\QS(4)$, either decides it or computes finitely many instances of
\coreG, \coreS, \coreD\ such that the given instance is solvable if and only if one of them is. Thus
\[
\QS(4)\ \led\ \coreG\oplus\coreS\oplus\coreD,\qquad \coreG\ \led\ \QS(4),\qquad \coreD\ \lem\ \QS(4).
\]
Every other component that can occur in four unknowns (curves of genus $\le 1$, cubic scrolls, cones over twisted
cubics, projections of quartic rational normal scrolls, cones over rational quartic curves, cylinders over genus-one
curves) is decided unconditionally.
\end{theorem}

The three residual problems are of different nature. \coreG\ concerns \emph{rational} points on genus-one curves, with
congruence conditions: it enters through cones over a genus-one curve whose vertex is a rational, non-integral point.
\coreS\ is effective Siegel for integral points on curves of genus $2$ to $5$. \coreD\ concerns integral points on
log Calabi--Yau surfaces. The next theorem shows that \coreG\ is exactly the problem of computing ranks. Its problems
are, all over $\QQ$: $\Gone$ (given a smooth projective genus-one curve $C$, is $C(\QQ)\ne\emptyset$?); $\Gone^{(n)}$
($\Gone$ restricted to genus-one normal curves of degree $n$: double covers $y^2=f(x,z)$ of $\mathbb P^1$ for $n=2$,
plane cubics for $n=3$, quartic genus-one curves for $n=4$); $\Gloc$ (given $C$, finitely many primes $\ell$, clopen
sets $U_\ell\subset C(\QQ_\ell)$ given by congruences, and a finite set $F\subset C(\Qbar)$, is there
$P\in C(\QQ)\smallsetminus F$ with $P\in U_\ell$ for all $\ell$?); $\HomQS(4)$ (do finitely many integral quadratic
forms in four variables have a common nonzero integral zero?); $\RANK$ ($E\mapsto\operatorname{rank}E(\QQ)$ for
elliptic curves $E/\QQ$); and $\MW$ ($E\mapsto$ a generating set of $E(\QQ)$).

\begin{theorem}\label{A:t:g1}
The problems $\Gone$, $\Gone^{(2)}$, $\Gone^{(3)}$, $\Gone^{(4)}$, $\Gloc$, $\HomQS(4)$, \coreG, $\RANK$ and $\MW$
are Turing equivalent, and $\RANK\lett\Gone^{(n)}$ for $n=2,3,4$. None of these statements uses finiteness of
Tate--Shafarevich groups or any other hypothesis.
\end{theorem}

\begin{corollary}\label{A:c:qs4rank}
\textup{(a)} If $\QS(4)$ is decidable, then Mordell--Weil ranks and generators of elliptic curves over $\QQ$ are
computable.
\textup{(b)} If $\QS(4)$ is decidable then so is \coreD. Conversely, $\QS(4)$ is decidable if $\RANK$ is computable
and \coreS\ and \coreD\ are decidable.
\textup{(c)} \coreS\ is decidable under \EMS; hence, under \EMS\ and computability of $\RANK$, the problem $\QS(4)$ is
decidable if and only if \coreD\ is.
\end{corollary}

Decidability of \coreD\ is an open problem, not a consequence of a standard conjecture. So ``$\QS(4)$ is not
c.e.-complete'' and ``$\vund\ge 5$'' are \emph{conditional}: they hold if $\RANK$ is computable (e.g.\ under weak BSD),
\coreS\ is decidable (e.g.\ under \EMS) and \coreD\ is decidable. Unconditionally $\vund\ge 4$, and it is unknown
whether $\QS(4)$ is undecidable. The input on ranks is governed by the following ladder.

\begin{theorem}\label{A:t:ladder}
\textup{(a)} If for every elliptic curve $E/\QQ$ there is a prime $p$ with $\Sh(E)[p^\infty]$ finite, then $\RANK$ is
computable. The same holds under weak BSD ($\operatorname{rank}E(\QQ)=\operatorname{ord}_{s=1}L(E,s)$ for all $E$).
\textup{(b)} \textup{(Unconditional region.)} Every genus-one curve whose Jacobian has analytic rank $\le 1$ is
decided by a uniform algorithm, and membership in this class is semi-decidable.
\textup{(c)} If $\Gone$ is undecidable, then weak BSD fails, and some elliptic curve $E/\QQ$ has $\Sh(E)[p^\infty]$
infinite for every prime~$p$.
\textup{(d)} For each $E$, the least $B$ with $\Sh(E)[2^\infty]=\Sh(E)[2^B]$ (when it exists), the rank and a
generating set are uniformly computable from one another, the passage from generators to $B$ being a partial
algorithm that halts exactly when $\Sh(E)[2^\infty]$ is finite.
\end{theorem}

In particular, part (d) shows that as computability data the exponent $B$ is no weaker than a generating set, and
closing \coreG\ is equivalent to computing ranks, not to a uniform bound on~$\Sh$ ($B$ is weaker only in giving no
height bound for generators). Part (a) is Manin's conditional algorithm \cite{Manin71} plus descent,
(b) is Gross--Zagier--Kolyvagin. The ingredients of Theorem~\ref{A:t:g1} are classical and the equivalence of $\Gone$
with $\RANK$ is folklore; what is new is the complete list as one statement and its use for $\QS(4)$.

\paragraph{Organisation.} \S\ref{A:ss:qs3} proves Theorem~\ref{A:t:qs3}; \S\ref{A:ss:qs4} proves
Theorem~\ref{A:t:qs4}; \S\ref{A:ss:layer} proves Theorems~\ref{A:t:g1}, \ref{A:t:ladder} and
Corollary~\ref{A:c:qs4rank}, and treats Euclidean generalised Fermat equations (Proposition~\ref{A:p:eucl}: only
$\leT\Gone$, with $\eqT$ for signature $(2,4,4)$) and perfect-cuboid faces (Proposition~\ref{A:p:cuboid});
\S\ref{A:ss:cores} gives the decided parts of \coreS\ and \coreD.

\paragraph{Inputs used as cited.}
(S)~\emph{One quadratic equation.} There is an algorithm deciding whether a single polynomial equation of degree
$\le 2$ in any number of unknowns has an integer solution (Siegel \cite{Siegel72}; Grunewald--Segal \cite{GS81}). In
particular a binary quadratic equation with congruence conditions on the unknowns is decidable (substitute
$v=v_0+Mv'$).
(BC)~\emph{Genus one} (Baker--Coates \cite{BC70}). If $F\in\ZZ[u,v]$ is absolutely irreducible and $F=0$ has
geometric genus $1$, all integer solutions satisfy an explicit bound computable from $F$.
(P)~\emph{Genus zero} (Poulakis \cite{Poulakis93}, the effective form of Siegel's theorem in genus $0$). If
$F\in\ZZ[u,v]$ is absolutely irreducible and $F=0$ has genus $0$ and at least three places at infinity, all integer
solutions satisfy an explicit computable bound.
(Th)~\emph{Thue} (Baker \cite{Baker68}; in general Evertse--Győry \cite{EG15}). If $G\in\ZZ[s,t]$ is a binary form
with at least three pairwise non-proportional linear factors over $\Qbar$ and $c\in\ZZ\smallsetminus\{0\}$, the
solutions of $G(s,t)=c$ form a finite computable set.
(Pell) For a binary quadratic form $q\in\ZZ[s,t]$ irreducible over $\QQ$ and $c\ne 0$, the integer solutions of
$q(s,t)=c$ are finitely many points ($q$ definite) or finitely many computable orbits of an infinite cyclic group of
integral automorphs, along which residues modulo any fixed integer are purely periodic.
(Alg) Decomposition with Galois action, normalisation, genus, places at infinity, singular loci, Gröbner bases and
Riemann--Roch spaces \cite{Hess02} are computable over $\QQ$.

\subsection{Three unknowns}\label{A:ss:qs3}

We first isolate the procedure for curves, since it is used in every later case.

\begin{proposition}[curve procedure]\label{A:p:curve}
There is an algorithm which, given a geometrically irreducible affine curve $C\subset\mathbb A^n_\QQ$ \textup{(}by
generators of a prime ideal over $\QQ$\textup{)} of geometric genus $0$ or $1$, decides whether $C(\ZZ)\ne\emptyset$
and describes $C(\ZZ)$ as a finite set together with finitely many families of the form
$\{\phi(s):s\in\ZZ,\ s\equiv s_0 \bmod M\}$ \textup{(}$\phi$ a polynomial map\textup{)} or
$\{\psi(\alpha_k,\beta_k):k\in\ZZ\}$ with $(\alpha_k,\beta_k)$ running through an orbit of a generalised Pell equation.
\end{proposition}

\begin{proof}
\emph{Plane model.} If $n=1$ then $C=\mathbb A^1$ is immediate; if $n=2$ take $\pi=\mathrm{id}$. For $n\ge 3$, let
$\overline C\subset\mathbb P^n$ be the closure and $H_\infty$ the hyperplane at infinity. Choose an integral linear map
$\pi:\mathbb A^n\to\mathbb A^2$ whose projective centre $\Lambda\subset H_\infty$ (a linear space of codimension $3$ in
$\mathbb P^n$) misses the finite set $\overline C\cap H_\infty$ and such that $\pi|_C$ is birational
onto its image $C'=V(F)$, $F\in\ZZ[u,v]$ absolutely irreducible; all but a proper Zariski-closed set of integral
choices qualify, and the conditions are checkable. The projection from $\Lambda$ is then a morphism
$\overline C\to\mathbb P^2$ under which the preimage of the line at infinity is exactly $\overline C\cap H_\infty$.
Since $\pi|_C$ is birational, $C$ and $C'$ have the same normalisation, and the places of that normalisation lying over
infinity on $C'$ are exactly those lying over $\overline C\cap H_\infty$. So $C$ and $C'$ have the same genus and the
same places at infinity, $\pi(C(\ZZ))\subset C'(\ZZ)$, and the fibres of $\pi|_C$ are finite and computable.

\emph{Genus $1$, or genus $0$ with at least three places at infinity.} By (BC), resp.\ (P), $C'(\ZZ)$ is a finite
computable set, and $C(\ZZ)$ is found in its finite preimage.

\emph{Genus $0$ with one or two places at infinity.} Let $\nu:U\to C$ be the normalisation, $U=\widetilde C\smallsetminus\Sigma$
with $\widetilde C$ the smooth projective model and $\Sigma$ the set of places at infinity, a Galois-stable set of one or
two geometric points. The singular points of $C$ are finitely many algebraic points, which we test. Every other
$P\in C(\QQ)$ has a unique preimage in $U$, which is Galois-fixed, hence in $U(\QQ)$. The ring $\OO(U)$ is the integral
closure of $R=\QQ[C]$ in its fraction field, finite over $R$. For $f\in\OO(U)$ take a monic equation over $R$, lift its
coefficients to $\QQ[x_1,\dots,x_n]$ and clear denominators:
$Nf^k+b_1f^{k-1}+\dots+b_k=0$ with $b_i\in\ZZ[x]$ and $N\in\ZZ_{>0}$. At a point with integral coordinates this is an
integer polynomial with leading coefficient $N$, so by the rational root theorem
\[
f(t)\in N^{-1}\ZZ\qquad\text{for every }t\in U(\QQ)\text{ with }\nu(t)\in\ZZ^n. \tag{$\star$}
\]
(i) $|\Sigma|=1$: the place at infinity is a rational point, so $\widetilde C\cong\mathbb P^1_\QQ$, $\OO(U)=\QQ[t]$, and
$t\in N^{-1}\ZZ$ by $(\star)$. Writing $t=s/N$, the coordinates of $\nu$ are polynomials in $s$ with a common
denominator $M$, and their integrality depends only on $s\bmod M$. (ii) $|\Sigma|=2$, both places rational:
$\OO(U)=\QQ[t,t^{-1}]$, and $(\star)$ for $t$ and $t^{-1}$ leaves finitely many $t$. (iii) $|\Sigma|=2$, conjugate over
$\QQ(\sqrt d)$, $d$ squarefree and not $1$: if $U(\QQ)=\emptyset$ we are done; otherwise $\widetilde C\cong\mathbb P^1_\QQ$,
and since $\mathrm{PGL}_2(\QQ)$ acts transitively on points of $\mathbb P^1$ with residue field $\QQ(\sqrt d)$, we may
take $U=\{u^2-dw^2=1\}$. By $(\star)$, $(u,w)=(\alpha/N,\beta/N)$ with $\alpha^2-d\beta^2=N^2$. For $d<0$ there are
finitely many $(\alpha,\beta)$. For $d>0$ the solutions are finitely many computable orbits under multiplication by the
powers of a solution $\eta$ of $x^2-dy^2=1$ (Pell); the coordinates of $\nu$ are polynomials in $(\alpha,\beta)$ with a
common denominator $M$, multiplication by $\eta$ is an integer matrix of determinant $1$, so along each orbit
$(\alpha,\beta)\bmod M$ is purely periodic, and one period decides the orbit.
\end{proof}

\begin{lemma}\label{A:l:genus3}
Let $V=V(q_1,\dots,q_m)\subset\mathbb A^3$ with $q_i\in\QQ[x,y,z]$ of degree $\le 2$, and let $C$ be a
one-dimensional irreducible component of $V_{\Qbar}$. Then $C$ has geometric genus $\le 1$, and genus $0$ if its
closure lies in a plane.
\end{lemma}

\begin{proof}
Let $q_1\ne 0$. If $q_1$ is irreducible over $\Qbar$ of degree $2$, $S=V(q_1)$ is an irreducible surface that is not
contained in $V$ (else $C$ would lie in a two-dimensional component), so some $q_j$ does not vanish on $S$, and $C$
is a component of the curve $S\cap V(q_j)$. The homogenisations $Q_1,Q_j$ have no common component, so by B\'ezout
$\deg\overline C\le 4$. If $\overline C$ lies in a plane $H$, then $\overline C\subset H\cap V(Q_1)$, a conic, so $C$ is
a line or conic. Otherwise $\overline C$ is a non-degenerate curve of degree $3$ or $4$ in $\mathbb P^3$, and
Castelnuovo's bound gives arithmetic genus $\le 1$. If $q_1$ is a product of linear forms or has degree $1$, then $C$ lies
in a plane $P$ not contained in $V$, so some $q_j$ does not vanish on $P$ and $C$ is a component of the plane curve
$P\cap V(q_j)$ of degree $\le 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A:t:qs3}]
Compute the $\QQ$-irreducible components $W$ of $V=V(q_1,\dots,q_m)\subset\mathbb A^3$; it suffices to decide each
$W(\ZZ)\ne\emptyset$.

\emph{Galois step.} If $W$ is not geometrically irreducible, its geometric components $W_1,\dots,W_r$ ($r\ge 2$) are
permuted transitively by Galois; a rational point lies on one, hence on all, hence on the $\QQ$-closed set
$W_1\cap\dots\cap W_r$ of smaller dimension. If $\dim W=2$, then $W$ is defined by an irreducible quadratic splitting
over $\Qbar$ into two conjugate planes, whose intersection is empty or a rational line (genus $0$, decided by
Proposition~\ref{A:p:curve}); if $\dim W=1$, then $W_1\cap\dots\cap W_r$ is zero-dimensional.

\emph{Dimensions $3$, $2$, $0$.} If $\dim W=3$ all $q_i$ vanish. If $\dim W=2$ and $W$ is geometrically irreducible,
$W=V(g)$ with $g\in\QQ[x,y,z]$ irreducible of degree $\le 2$ dividing every nonzero $q_i$, and $W(\ZZ)\ne\emptyset$ is
one quadratic equation, decided by (S). If $\dim W=0$, test the finitely many points.

\emph{Curves.} A geometrically irreducible curve $W$ has genus $\le 1$ by Lemma~\ref{A:l:genus3} and is decided by
Proposition~\ref{A:p:curve}, which also gives the description of $W(\ZZ)$.
\end{proof}

\begin{remark}\label{A:r:qs3}
(1) Two quadrics in $\mathbb A^3$ meet in curves of degree $\le4$, which Castelnuovo forces into genus $\le1$, where
integral points are effective. We have not found the statement for systems in the literature; it is an assembly of
classical effective results. (2) The same argument decides systems of degree $\le3$ in two unknowns. (3) In four
unknowns it breaks in two places: curves of degree up to $8$ and genus up to $5$, and surfaces cut by two quadrics.
\end{remark}

\subsubsection*{Genus-one rational points in four and five unknowns}

\begin{proposition}\label{A:p:g1inqs4}
\textup{(a)} $\Gone^{(4)}\led\QS(4)$, with four queries, each a system of two equations.
\textup{(b)} $\Gone^{(4)}\lem\QS(5)$, with three equations.
\end{proposition}

\begin{proof}
Let $E_0=V(Q_1,Q_2)\subset\mathbb P^3$ be a quartic genus-one curve.
(a) A rational point has a primitive integral representative, and a primitive vector has an odd coordinate; conversely
an integral zero with an odd coordinate is nonzero. So $E_0(\QQ)\ne\emptyset$ iff for some $i\in\{0,\dots,3\}$ the
system $Q_1=Q_2=0$, $X_i=2t+1$ has an integer solution; substituting, two quadratic equations in four unknowns.
(b) $E_0\cap\{X_0=0\}$ is a finite computable set; if it has a rational point, output a fixed solvable instance.
Otherwise consider $Q_1(X)=Q_2(X)=0$, $X_0=(2t-1)(3t-1)$, in the five unknowns $X_0,\dots,X_3,t$. The right side is
never $0$ for $t\in\ZZ$, so a solution gives a rational point. Conversely let $X$ be a primitive representative of a
point with $X_0=a\ne 0$, and write $|a|=2^\alpha3^\beta m$ with $\gcd(m,6)=1$. By the Chinese remainder theorem choose
$t$ with $3t\equiv1\pmod{2^\alpha}$, $2t\equiv 1\pmod{3^\beta m}$; then $a\mid(2t-1)(3t-1)=ka$ with $k\ne0$, and $kX$
is a solution, the forms being homogeneous. (The same gadget reduces rational points on $Y^2=g(X,Z)$ to single
equations of degree $8$ in three unknowns.)
\end{proof}

By Theorem~\ref{A:t:g1}, $\Gone^{(4)}$ is already equivalent to $\RANK$, so (a) shows
$\RANK\leT\QS(4)$. A many-one reduction of $\Gone^{(4)}$ to $\QS(4)$ itself is not known to us: the cone construction of
\S\ref{A:ss:qs4} imposes a congruence condition which no single choice of vertex makes vacuous.

\subsection{Four unknowns: three cores}\label{A:ss:qs4}

Throughout, $V=V(q_1,\dots,q_m)\subset\mathbb A^4_\QQ$ with $q_i$ of degree $\le 2$, and $Q_i$ denotes the
homogenisation of $q_i$ \emph{as a quadratic form} in $X_0,\dots,X_4$ (multiplied by $X_0$ if $\deg q_i<2$), so that
$B=V(Q_1,\dots,Q_m)\subset\mathbb P^4$ is an intersection of quadrics with $B\cap\mathbb A^4=V$.

\paragraph{Reductions.} As in the proof of Theorem~\ref{A:t:qs3} it suffices, for each $\QQ$-irreducible component $W$
of $V$, to find a $\QQ$-closed set $W\subset V_W\subset V$ for which $V_W(\ZZ)\ne\emptyset$ is decidable or is one of the
three cores. Dimensions $4$, $3$, $0$ are handled as before, using (S) for geometrically irreducible $W$ of dimension
$3$. If the affine span of $W$ is a proper subspace, it is defined over $\QQ$ (being Galois-stable),
so $W\subset\{\ell=c\}$ with $\ell$ a primitive integral linear form; if $c\notin\ZZ$ there is no integer point,
and otherwise $\{\ell=c\}\cap\ZZ^4=a+\ZZ b_1+\ZZ b_2+\ZZ b_3$, and substituting $x=a+\sum y_ib_i$ gives an instance
of $\QS(3)$ whose solutions are the integer points of $V\cap\{\ell=c\}\supset W$; decide it by Theorem~\ref{A:t:qs3}.
For a component $W$ that is not geometrically irreducible, with geometric conjugates $W_1,\dots,W_r$ ($r\ge 2$), every
rational point of $W$ lies in $W'=W_1\cap\dots\cap W_r$: if $\dim W=3$ then $W_1,W_2$ are conjugate hyperplanes and $W'$
lies in a proper rational affine subspace (reducing to $\QS(3)$); if $\dim W=2$ then Lemma~\ref{A:l:deg}(b) applied to
the components $\overline W_i$ of $B_{\Qbar}$ gives $r\deg\overline W_i\le 4$, so $\deg\overline W_i\le 2$, hence each
$\overline W_i$ lies in a hyperplane and $W'$ lies in a proper rational affine subspace (again reducing to $\QS(3)$); if
$\dim W=1$ then $W'$ is zero-dimensional. It remains to treat geometrically irreducible curves and surfaces $W$ with
non-degenerate closure $\overline W\subset\mathbb P^4$.

\begin{lemma}[degree bounds]\label{A:l:deg}
\textup{(a)} $\overline W$ is an irreducible component of $B$.
\textup{(b)} Let $k=\operatorname{codim}\overline W\in\{2,3\}$. For $(Q'_1,\dots,Q'_k)$ in a dense open subset of
$k$-tuples in the span of the $Q_i$ \textup{(}in particular for suitable rational combinations\textup{)},
$\overline W$ is an irreducible component of $V(Q'_1,\dots,Q'_k)$. Hence $\deg\overline W\le 2^k$.
\end{lemma}

\begin{proof}
(a) An irreducible $Z\subset B$ containing $\overline W$ meets $\mathbb A^4$ in an irreducible closed subset of $V$
containing the component $W$, so $Z\cap\mathbb A^4=W$ and $Z=\overline W$. (b) The linear system spanned by the
$Q_i$ defines a morphism $\varphi:\mathbb P^4\smallsetminus B\to\mathbb P^{r}$, and $V(Q'_1,\dots,Q'_k)\smallsetminus B$ is
the preimage of a linear subspace of codimension $k$; stratifying $\varphi(\mathbb P^4\smallsetminus B)$ by fibre
dimension, each stratum of dimension $s$ with fibre dimension $f$ has $s+f\le 4$, so for subspaces in a dense open set
its preimage has dimension $\le(s-k)+f\le 4-k$ (or is empty). Let $Z$ be a component of
$V(Q'_1,\dots,Q'_k)$ containing $\overline W$. If $Z\subset B$, then $Z=\overline W$ by (a). If not, $Z\smallsetminus B$ is
dense in $Z$, so $\dim Z\le 4-k=\dim\overline W$ and $Z=\overline W\subset B$, a contradiction. The degree bound is the
refined B\'ezout theorem \cite[Ch.~12]{Fulton98}: the degrees of the components of an intersection of $k$ quadrics sum
to at most $2^k$.
\end{proof}

\begin{corollary}\label{A:c:curves4}
A non-degenerate curve component has degree $4\le d\le 8$ and geometric genus at most Castelnuovo's bound
$\pi(d,4)$, which equals $0,1,2,3,5$ for $d=4,\dots,8$. Genus $\le 1$ is decided by Proposition~\textup{\ref{A:p:curve}};
genus $2\le g\le 5$ \textup{(}which forces $d\ge 6$\textup{)} is the core \coreS.
\end{corollary}

\begin{lemma}[bounded denominators]\label{A:l:denom}
Let $Z\subset\mathbb P^N$ be a projective variety over $\QQ$ with affine cone $\widehat Z\subset\mathbb A^{N+1}$, and
$L=(L_0,\dots,L_4):\ZZ^{N+1}\to\ZZ^5$ an integral linear map whose projective kernel does not meet $Z$ over $\Qbar$.
There is a computable $N_0\ge1$ such that $\gcd(L_0(Y),\dots,L_4(Y))\mid N_0$ for every primitive $Y\in\widehat Z\cap\ZZ^{N+1}$.
\end{lemma}

\begin{proof}
The ideal $(L_0,\dots,L_4)+I(Z)$ has no projective zero, so by the Nullstellensatz it contains a power of each
coordinate. Clearing denominators in the (Gröbner-computable) certificates gives
$N_0Y_j^r=\sum_ia_{ji}L_i+\sum_kb_{jk}F_k$ with integral polynomials $a_{ji},b_{jk}$ and $F_k\in I(Z)$. At
$Y\in\widehat Z$ the $F_k$ vanish, so $g=\gcd_i L_i(Y)$ divides $N_0Y_j^r$ for all $j$, hence divides
$N_0\gcd_j(Y_j^r)=N_0$.
\end{proof}

\begin{lemma}[fibre-linear equations]\label{A:l:fibre}
Given binary forms $A,B\in\ZZ[s,t]$, not both zero \textup{(}constants allowed\textup{)}, $\delta\ne 0$, a modulus $M$
and a set $R\subset(\ZZ/M)^4$, it is decidable whether some $(s,t,u,v)\in\ZZ^4$ with $(s,t,u,v)\bmod M\in R$ satisfies
$uA(s,t)+vB(s,t)=\delta$.
\end{lemma}

\begin{proof}
Replace $M$ by a multiple of $\delta$ and fix one class $(s_1,t_1,u_1,v_1)$. With $u=u_1+Mu'$, $v=v_1+Mv'$ the
equation is solvable in $(u',v')$ iff $A(s,t),B(s,t)$ are not both $0$ and
$M\,g\mid\delta-u_1A(s,t)-v_1B(s,t)$, where $g=\gcd(A(s,t),B(s,t))$. This forces $g\mid\delta$, and given $g\mid\delta$
we have $g=\gcd(A(s,t),B(s,t),\delta)$, so the divisibility depends only on $(s,t)\bmod M\delta$. It remains to decide
whether the residue class $(s,t)\equiv(s_1,t_1)$ contains $(s,t)$ with $\gcd(A(s,t),B(s,t))\mid\delta$ and with a
prescribed value of $(s,t)\bmod M\delta$.

Let $G$ be a gcd of $A,B$ in $\ZZ[s,t]$ ($G=A$ if $B=0$, and symmetrically), $A=GA'$, $B=GB'$. If $A',B'$ both have
positive degree let $\rho\ne 0$ be their resultant; then $\gcd(A'(s',t'),B'(s',t'))\mid\rho$ for coprime $(s',t')$. If one
of them is a nonzero constant $\kappa$, put $\rho=\kappa$; then $\gcd(A'(s,t),B'(s,t))\mid\rho$ for all $(s,t)$.
Write $(s,t)=e(s',t')$ with $e=\gcd(s,t)$. In all cases a prime dividing $\gcd(A'(s,t),B'(s,t))$ divides $e\rho$, and if
$A',B'$ both have positive degree then $e^{\min(\deg A',\deg B')}$ divides it.

\emph{Case $\deg G=0$.} If $A',B'$ both have positive degree, $g\mid\delta$ bounds $e$ to a finite set. Fix $e$. Then
$g\mid\delta$ is a condition only at the finitely many primes dividing $e\rho\delta G$, each a condition on $(s',t')$
modulo a computable prime power; together with the residue conditions we get a finite union of classes of $(s',t')$
modulo a computable $L$, and a class $(\sigma,\tau)\bmod L$ contains a coprime pair iff $\gcd(\sigma,\tau,L)=1$ (by
surjectivity of $\mathrm{SL}_2(\ZZ)\to\mathrm{SL}_2(\ZZ/L)$). If one of $A',B'$ is constant, $g$ divides $|G|\rho$ for
all $(s,t)$ and the whole condition is periodic in $(s,t)$ modulo a computable $L$: a finite check.

\emph{Case $\deg G\ge 1$.} Now $g\mid\delta$ forces $G(s,t)=c$ for a divisor $c$ of $\delta$ (up to sign). If $G$ has
at least three non-proportional linear factors over $\Qbar$, (Th) gives finitely many $(s,t)$; test them. Otherwise,
by Galois invariance, $G=\lambda l^a$ with $l$ rational, or $G=\lambda l_1^al_2^b$ with $l_1,l_2$ rational and
non-proportional, or $G=\lambda q^a$ with $q$ an irreducible rational quadratic form. In the second case there are
finitely many $(s,t)$. In the first, the solutions are finitely many lines $l(s,t)=c'$, i.e.\ arithmetic progressions
$(s_0,t_0)+k(\sigma,\tau)$; in the third, finitely many Pell orbits (Pell). On each such family $\gcd(s,t)$ is bounded
(it divides $c'$, resp.\ its square divides the value of $q$), so the primes that can divide $\gcd(A',B')$ at the
family lie in a fixed finite set, and each condition is periodic in $k$ (polynomial in $k$ for progressions, purely
periodic along Pell orbits). One period of each family decides it.
\end{proof}

\begin{lemma}\label{A:l:sing}
Let $\overline W=V(Q'_1,Q'_2)\subset\mathbb P^4$ be an irreducible non-degenerate surface which is not a cone. Then every
one-dimensional component of the singular locus of $\overline W$ is a rational curve.
\end{lemma}

\begin{proof}
Let $A_1,A_2$ be the symmetric matrices of $Q'_1,Q'_2$. By the Jacobian criterion, $x\in\overline W$ is singular iff
$A_1x,A_2x$ are dependent, i.e.\ $x\in\ker(\lambda A_1+\mu A_2)$ for some $(\lambda:\mu)\in\mathbb P^1$. A common kernel
vector would be a common singular point of all members of the pencil, making $\overline W$ a cone; so there is none.
By the Kronecker canonical form of a singular symmetric pencil \cite[Ch.~XII]{Gantmacher59}, the generic corank equals
the number of pairs of minimal-index blocks $L_\varepsilon\oplus L_\varepsilon^{T}$, each of size $2\varepsilon+1$, and
$\varepsilon=0$ is a common kernel vector; with $\varepsilon\ge1$ and size $5$ there is at most one pair, so the generic
corank is $\le 1$. Hence the kernels are of three kinds. (i) For finitely many special $(\lambda:\mu)$ the kernel is a
projective linear space $\Lambda$; if $\dim\Lambda=3$ the member has rank $1$ and $\overline W$ lies in a hyperplane,
which is excluded, so $\dim\Lambda\le 2$. If $\dim\Lambda=1$ then $\Lambda$ is a line; if $\dim\Lambda=2$ then
$\Lambda\not\subset\overline W$ (since $\overline W$ is irreducible and non-degenerate), so $\Lambda\cap\overline W$
lies in a conic of $\Lambda$, and its curve components are lines or conics. (ii) If the generic corank is $1$, the generic kernel
is spanned by a vector $x(\lambda,\mu)$ polynomial in $(\lambda,\mu)$, whose image is a rational curve (it is not a
point, since there is no common kernel vector). (iii) If the generic corank is $0$ only (i) occurs. An irreducible
curve in the singular locus lies in the union of these sets, hence in one of them, and is rational.
\end{proof}

\subsubsection*{Surfaces}
By Lemma~\ref{A:l:deg}, a non-degenerate surface component $\overline W$ has degree $3$ or $4$.

\emph{Degree $3$.} By the classification of surfaces of minimal degree \cite{EH87}, $\overline W$ is a smooth cubic
scroll $S(1,2)$ or a cone over a twisted cubic. For the scroll, the directrix is its unique line of negative
self-intersection, hence defined over $\QQ$, and the ruling map is a $\mathbb P^1$-bundle over the directrix
$\cong\mathbb P^1_\QQ$ with a section; it is $\mathbb P(\mathcal E)$ with $\mathcal E$ a rank-two bundle on
$\mathbb P^1_\QQ$, which splits over $\QQ$, so $\mathcal E\cong\OO(1)\oplus\OO(2)$ and after a change of coordinates in
$\mathrm{GL}_5(\QQ)$ the cone over $\overline W$ is $\{(us,ut,vs^2,vst,vt^2)\}$. A primitive integral point of this cone
has this form with $s,t,u,v\in\ZZ$ (take $(s,t)$ coprime; then $u,v\in\ZZ$). For the cone over a twisted cubic $C$, the
vertex is the unique singular point, hence rational; $C$ is a genus-zero curve carrying the rational divisors $H$ (degree
$3$) and $K$ (degree $-2$), so $H+K$ is a rational divisor of degree $1$ and $C\cong\mathbb P^1_\QQ$; in suitable
coordinates the cone over $\overline W$ is $\{(w,vs^3,vs^2t,vst^2,vt^3)\}$.

In both cases let $T$ be the coordinate change, scaled so that $L=T^{-1}$ is integral, with $L_0$ the coordinate whose
vanishing is the hyperplane at infinity. A point $x\in W(\ZZ)$ is the image of a primitive integral $Y$ on the normal
form, $L(Y)=L_0(Y)\cdot(1,x)$, so $|L_0(Y)|=\gcd(L(Y))$ divides $N_0$ by Lemma~\ref{A:l:denom}; conversely any integral
$Y$ on the normal form with $L_0(Y)=\delta\ne 0$ and $\delta\mid L_i(Y)$ for all $i$ gives a point of $W(\ZZ)$. Thus
\begin{equation}\label{A:e:21}
W(\ZZ)\ne\emptyset\iff\exists\,\delta\mid N_0\ \exists\,(s,t,u,v)\in\ZZ^4:\ L_0(Y)=\delta,\ L_i(Y)\equiv0\pmod\delta .
\end{equation}
Here $L_0(Y)=uA(s,t)+vB(s,t)$ with binary forms $A,B$ (for the cone, $u=w$ and $A$ is a constant), and the congruences
are conditions on $(s,t,u,v)\bmod\delta$. Lemma~\ref{A:l:fibre} decides~\eqref{A:e:21}.

\emph{Degree $4$.} By Lemma~\ref{A:l:deg}, $\overline W$ is a component of $V(Q'_1,Q'_2)$, whose components have
degrees summing to $\le 4$; so $V(Q'_1,Q'_2)=\overline W$ as sets, the complete intersection has multiplicity one along
$\overline W$, and being Cohen--Macaulay and generically reduced it is reduced. So $\overline W=V(Q'_1,Q'_2)$ as schemes,
with $Q'_1,Q'_2$ rational, and $W=V(q'_1,q'_2)$. By Hidaka--Watanabe \cite{HW81} (normal case) and Reid \cite{Reid94}
(non-normal case), an irreducible surface in $\mathbb P^4$ that is a complete intersection of two quadrics is one of:
(i) non-normal: the image of a rational normal quartic scroll $Z\subset\mathbb P^5$ ($S(1,3)$, $S(2,2)$ or the cone
$S(0,4)$) under projection from a point $c\notin Z$; (ii) a cone over a rational quartic curve with one node or cusp;
(iii) a cone over a quartic genus-one curve; (iv) a normal non-conical surface with at worst rational double points.

\emph{(i) Projected scrolls.} The normalisation $Z$, its embedding in $\mathbb P^5$ and the centre $c$ are defined over
$\QQ$. Let $E$ be the non-normal locus. The projection $L$ is an isomorphism $Z\smallsetminus L^{-1}(E)\to\overline W\smallsetminus E$
over $\QQ$, and $E\cap\mathbb A^4$ is decided by Lemma~\ref{A:l:sing} and Proposition~\ref{A:p:curve}. For the
remaining points we need a normal form of $Z$ over $\QQ$. For $S(1,3)$ the directrix is unique and, as in degree $3$,
$Z=\{(us,ut,vs^3,vs^2t,vst^2,vt^3)\}$. For $S(2,2)$ the base $D$ of the ruling is a genus-zero curve over $\QQ$, and
every point of $Z$ lies on a unique ruling; if $D(\QQ)=\emptyset$ then $Z(\QQ)=\emptyset$ and $W(\QQ)\subset E$.
Otherwise $D\cong\mathbb P^1_\QQ$, the generic fibre is a line, hence split, so $Z=\mathbb P(\OO(2)\oplus\OO(2))$ and
$Z=\{(us^2,ust,ut^2,vs^2,vst,vt^2)\}$. For the cone $S(0,4)$ the base is a rational normal quartic, a genus-zero curve
which may be pointless (then the vertex is the only rational point of $Z$), and otherwise
$Z=\{(w,vs^4,\dots,vt^4)\}$. Lemma~\ref{A:l:denom} applies to $L$ (its centre $c$ is off $Z$), \eqref{A:e:21} holds for
points off $E$ with the same proof, and Lemma~\ref{A:l:fibre} decides it.

\emph{(ii) Cones over a rational quartic.} The vertex, the unique point of multiplicity $4$, is rational, and so is the
singular point of the base curve $\Gamma\subset\mathbb P^3$. The normalisation of $\Gamma$ is a rational normal quartic,
so the cone is the projection of $S(0,4)$ from a point off it, with non-normal locus the line over the singular point of
$\Gamma$. This is case (i).

\emph{(iii) Cones over a genus-one curve.} The vertex $P$ is the unique singular point, hence rational.
If $P$ is at infinity, $P=[0:v_0]$ with $v_0\in\ZZ^4$ primitive, $W$ is invariant under translation by $v_0$, and the
lattice projection $\pi:\ZZ^4\to\ZZ^4/\ZZ v_0\cong\ZZ^3$ maps $W(\ZZ)$ onto $C'(\ZZ)$ for the affine genus-one curve
$C'=\pi(W)$ (every integral point of $C'$ lifts, and $W=\pi^{-1}(C')$); Proposition~\ref{A:p:curve} decides.
Otherwise $P=p/D\in\QQ^4$ with $p\in\ZZ^4$, $D\ge1$ and $\gcd(p,D)=1$. Write
$q'_j(P+y)=a_j+l_j(y)+Q_j(y)$ with $Q_j$ the quadratic part of $q'_j$. As $V(q'_1,q'_2)-P$ is the affine cone $K$ over the
base curve and is stable under scaling, $a_j+\tau l_j(y)+\tau^2Q_j(y)=0$ on $K$ for all $\tau$, so $a_j=0$, $l_j$
vanishes on the non-degenerate $K$ and is zero, and $W=P+V(Q_1,Q_2)$ with $E_0=V(Q_1,Q_2)\subset\mathbb P^3$ a quartic
genus-one curve.
For $D=1$ the vertex is an integer point. For $D>1$,
$x\in W(\ZZ)$ iff $x-P=\lambda w$ with $w$ primitive, $[w]\in E_0(\QQ)$, $\lambda\in\QQ^\times$; then
$Dx=p+D\lambda w$ with $w$ primitive forces $\mu=D\lambda\in\ZZ$, i.e.\ $p\equiv-\mu w\pmod D$. Conversely, if
$p\equiv\mu'w\pmod D$ then $\mu'\ne 0$ (as $p\notin D\ZZ^4$) and $x=(p-\mu'w)/D\in W(\ZZ)$. Hence
\begin{equation}\label{A:e:gamma}
W(\ZZ)\ne\emptyset\iff \exists\,w\in\ZZ^4\text{ primitive},\ [w]\in E_0(\QQ),\ p\in\ZZ w+D\ZZ^4,
\end{equation}
an instance of \coreG.

\emph{(iv)} is the core \coreD.

\begin{proof}[Proof of Theorem~\ref{A:t:qs4}]
The case analysis above treats every component, deciding all but those listed, and the answer for $V$ is the
disjunction over components; this is the reduction $\QS(4)\led\coreG\oplus\coreS\oplus\coreD$. \coreD\ is literally a
subfamily of $\QS(4)$. For \coreG, let $(Q_1,Q_2,D,p)$ be an instance. If $p\notin D\ZZ^4$, the system
$Q_j(Dx-p)=0$ ($j=1,2$) has an integer solution iff the instance is positive: $X=Dx-p$ is a nonzero integral vector on
the cone, $X=mw$ with $w$ primitive and $m\ne0$, and $mw\equiv-p\pmod D$; conversely $p\equiv\mu w$ with $\mu\ne0$ gives
$X=-\mu w$ and $x=(X+p)/D\in\ZZ^4$. If $p\in D\ZZ^4$ the condition reads $E_0(\QQ)\ne\emptyset$, and
Proposition~\ref{A:p:g1inqs4}(a) applies.
\end{proof}

\begin{remark}\label{A:r:qs4}
(1) Lemmas~\ref{A:l:denom} and \ref{A:l:fibre} decide every rational surface occurring in four unknowns; they apply to
integral points on any integral scroll. (2) Genus-one \emph{integral} points are harmless (Baker--Coates); the genus-one
difficulty enters only through cones with a rational non-integral vertex, i.e.\ through \emph{rational} points. (3) In
five unknowns curves reach degree $16$ and Castelnuovo genus $17$; we have not carried out the analysis.
\end{remark}

\subsection{The genus-one layer}\label{A:ss:layer}

All curves are over $\QQ$ and given by equations. Per curve each question below has a finite answer; the content of
the statements is uniformity. All the problems are c.e.\ or limit-computable ($\Gone$ is $\Sig01$, and
``$\operatorname{rank}\ge k$'' is $\Sig01$), so $\RANK\leT\emptyset'$.

\begin{proof}[Proof of Theorem~\ref{A:t:g1}]
We prove $\MW\leT\RANK\lett\Gone^{(n)}\lem\Gone\leT\MW$, then place $\Gloc$, $\HomQS(4)$ and \coreG.

\emph{(a) $\MW\leT\RANK$.} The torsion subgroup is computable (Nagell--Lutz). Ask for $r=\operatorname{rank}E(\QQ)$
and search points. Linear dependence modulo torsion of finitely many points is semi-decidable by search, and
independence is semi-decidable by certifying, in interval arithmetic, that the Gram determinant of the canonical height
pairing is positive (canonical heights are computable reals). So we find independent $P_1,\dots,P_r$, and
$\Lambda=\langle P_1,\dots,P_r\rangle+E(\QQ)_{\rm tors}$ has finite index with
$[E(\QQ):\Lambda]^2=\operatorname{Reg}(\Lambda)/\operatorname{Reg}(E(\QQ))$. The difference $|\hat h-h|$ is bounded by a
computable $c(E)$ \cite{Silverman90}; enumerating the finitely many points with $h\le c(E)+1$ gives a computable
$\mu>0$ with $\hat h(P)\ge\mu$ for all non-torsion $P$, and Hermite's inequality gives
$\operatorname{Reg}(E(\QQ))\ge(\mu/\gamma_r)^r$. This bounds the index. For each prime $\ell$ below the bound, test the
finitely many combinations $\sum a_iP_i+T$ ($0\le a_i<\ell$, not all $0$, $T$ torsion) for divisibility by $\ell$ in
$E(\QQ)$ (a point $Q$ with $\ell Q=P$ has $\hat h(Q)=\hat h(P)/\ell^2$, so this is a finite search); replace and repeat.
This is the saturation method of Siksek \cite{Siksek95}. The output generates $E(\QQ)$.

\emph{(b) $\RANK\lett\Gone^{(n)}$, $n=2,3,4$.} The $n$-Selmer group $\Sel^{(n)}(E)$ is finite and computable, and each
element $s$ is represented by an $n$-covering $C_s\to E$ in which $C_s$ is a genus-one normal curve of degree $n$:
for Selmer elements the obstruction to such a model, an element of $\mathrm{Br}(\QQ)$, is locally trivial and hence
zero (Cassels; Cremona--Fisher--O'Neil--Simon--Stoll \cite{CFOSS08}). An element lies in the image of
$E(\QQ)/nE(\QQ)$ iff $C_s(\QQ)\ne\emptyset$. Hence $n^r\cdot\#E(\QQ)[n]=\#\{s:C_s(\QQ)\ne\emptyset\}$, the queries being
computed in advance.

\emph{(c) $\Gone\leT\MW$.} Given $C$, a hyperplane section is a rational divisor $D$ of some degree $n\ge1$. Compute
$E=\Jac C$ and the morphism $\pi:C\to E$, $P\mapsto[nP-D]$, by Riemann--Roch computations and Galois descent from a
finite extension \cite{Hess02} (for $n\le 4$ by classical invariant theory \cite{AKMMMP01}). For $R\in E(\QQ)$ and $c\in C$ one has
$\pi(c+R)=\pi(c)+nR$, where $E$ acts on $C$ by $c+R=c'$ with $c'-c\sim R$. So $\pi(C(\QQ))$ is either empty or a coset of
$nE(\QQ)$. Ask $\MW$ for generators of $E(\QQ)$; then $C(\QQ)\ne\emptyset$ iff for one of the finitely many coset
representatives $R$ of $E(\QQ)/nE(\QQ)$ the finite fibre $\pi^{-1}(R)$ has a rational point, which is a finite check.

\emph{(d) $\Gloc\leT\MW$.} Let $(C,\{U_\ell\},F)$ be given. If (c) gives $C(\QQ)=\emptyset$, answer no. Otherwise search a
point $O\in C(\QQ)$, which yields an isomorphism $C\cong E$ over $\QQ$ with $E$ in integral Weierstrass form, and transport the
$U_\ell$ to $E(\QQ_\ell)$. For $k\ge1$ let $E_k(\QQ_\ell)=\{P:v_\ell(x(P))\le-2k\}\cup\{O\}$, an open subgroup of finite
index (the formal-group filtration). Since $U_\ell$ is clopen in the compact group $E(\QQ_\ell)$, it is a union of cosets of
$E_k(\QQ_\ell)$ for some $k$; for a given $k$ this is a first-order sentence over $\QQ_\ell$, decidable by
Ax--Kochen--Ershov, so the least such $k$ is found by search. (This replaces reduction modulo $\ell^a$ on the given model,
which is not a homomorphism at primes of bad reduction.) For generators $G_1,\dots,G_r$ and torsion $T$, compute the least
$m_i\ge 1$ with $m_iG_i\in\prod_\ell E_k(\QQ_\ell)$ and put $K=\operatorname{lcm}m_i$; membership of
$\sum n_iG_i+T$ in $\prod U_\ell$ depends only on $(n_i\bmod K)$ and $T$. Test the finitely many classes. If $r>0$ every
nonempty class is infinite, hence not contained in $F$; if $r=0$, $E(\QQ)$ is finite and listed.

\emph{(e) $\HomQS(4)\leT\Gone$.} Let $X\subset\mathbb P^3$ be the common zero locus of the forms; nonzero integral
zeros correspond to points of $X(\QQ)$. Compute the geometric components with Galois action; non-Galois-stable
components contribute only rational points in the intersection of their conjugates. Surface components are planes or
quadrics (Hasse--Minkowski). A Galois-stable curve component has degree $\le 4$. A plane cubic cannot be a component (a
quadric containing it contains its plane). A curve of positive geometric genus and degree $\le 4$ not in a plane is,
by Castelnuovo, of arithmetic genus $1$ and smooth, a quartic genus-one curve, sent to $\Gone^{(4)}$. Curves of genus $0$
are decided by Hasse--Minkowski on their conic model and by testing their singular points.

\emph{(f) Placement.} $\Gone^{(n)}\lem\Gone\lem\Gloc$ trivially, and $\Gone^{(4)}\lem\HomQS(4)$. For \coreG: the
condition $p\in\ZZ w+D\ZZ^4$ is, by the Chinese remainder theorem, the conjunction over $\ell^a\Vert D$ of
$\exists\mu\in\ZZ_\ell:\ p\equiv\mu w\pmod{\ell^a}$, which does not depend on the choice of the $\ell$-primitive
representative $w$ and so defines a clopen $U_\ell\subset E_0(\QQ_\ell)$. Hence $\coreG\lem\Gloc$, and
$\Gone^{(4)}\lem\coreG$ by taking $D=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A:t:ladder}]
(a) For a prime $p$ and $k\ge1$, multiplication by $p^{k-1}$ maps $\Sel^{(p^k)}(E)$ to $\Sel^{(p)}(E)$; its image
contains the Kummer image of $E(\QQ)/pE(\QQ)$ and maps onto $p^{k-1}\Sh(E)[p^k]\subset\Sh(E)[p]$. Hence
$u_{p,k}:=\dim_{\FF_p}(\text{image})-\dim E(\QQ)[p]=r+\dim p^{k-1}\Sh(E)[p^k]\ge r$, with equality once $p^{k-1}$ kills
$\Sh(E)[p^\infty]$. Dovetail the computation of all $u_{p,k}$ with a search for independent points, whose number $\lambda$
increases to $r$; stop when some $u_{p,k}=\lambda$. Then $r=\lambda$, and the run stops if some $\Sh(E)[p^\infty]$ is
finite. Under weak BSD use instead Manin's procedure \cite{Manin71}: $L(E,s)$ is computable with error bounds by
modularity \cite{BCDT01}, so $L^{(j)}(E,1)\ne0$ can be certified when true; stop when $L^{(\lambda)}(E,1)\ne0$ is
certified, which gives $\operatorname{ord}\le\lambda\le r=\operatorname{ord}$.
(b) The root number is computable, and $L(E,1)\ne 0$ (root number $+1$) or $L'(E,1)\ne0$ (root number $-1$) is certified
when true. By Gross--Zagier \cite{GZ86} and Kolyvagin \cite{Kolyvagin90}, analytic rank $\le1$ implies that the rank
equals the analytic rank and $\Sh(E)$ is finite, so the procedure of (a) halts on $E$, and steps (c), (d) of the proof of
Theorem~\ref{A:t:g1} decide every genus-one curve with Jacobian $E$, with any congruence data. By Bhargava--Skinner--Zhang \cite{BSZ14} more
than $66\%$ of elliptic curves ordered by height lie in this class.
(c) is the contrapositive of (a).
(d) Given $B$, the image of $\Sel^{(2^{B+1})}(E)$ in $\Sel^{(2)}(E)$ is the Kummer image of $E(\QQ)/2E(\QQ)$, because
$2^B\Sh(E)[2^{B+1}]=0$; this gives $r$, and step (a) of the proof of Theorem~\ref{A:t:g1} gives generators. Conversely,
from generators one computes $\#\Sh(E)[2^k]=\#\Sel^{(2^k)}(E)/\#\bigl(E(\QQ)/2^kE(\QQ)\bigr)$ for each $k$; if $\Sh(E)[2^{k+1}]=\Sh(E)[2^k]$ the
sequence is constant from $k$ on, so $B$ is the first such $k$, found by search, and the search halts iff
$\Sh(E)[2^\infty]$ is finite.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{A:c:qs4rank}]
(a) $\coreG\led\QS(4)$ (Theorem~\ref{A:t:qs4}) and $\coreG\eqT\RANK\eqT\MW$ (Theorem~\ref{A:t:g1}). (b) $\coreD\lem\QS(4)$,
and the converse is Theorem~\ref{A:t:qs4} with Theorem~\ref{A:t:g1}. (c) A curve of \coreS\ has a birational plane
model $C'=V(F)$ with the same genus and places at infinity (Proposition~\ref{A:p:curve}), and $2g+n>2$ as $g\ge2$; \EMS\
bounds the heights of the integral points of $C'$, so $C(\ZZ)$ is found by a finite search. Section~\ref{s:hyp}
explains why, for this decidability statement, \ABCQ\ already suffices (via Elkies' argument \cite{Elkies91}).
\end{proof}

\begin{remark}\label{A:r:gamma}
(1) Unconditional subfamilies of \coreG: Jacobian of analytic rank $\le1$ (Theorem~\ref{A:t:ladder}(b)); $E_0$
everywhere locally soluble with $\dim\Sel^{(2)}(J)=\dim J(\QQ)[2]$ (then $\Sh(J)[2^\infty]=0$, $J(\QQ)$ is finite, and
$[E_0]\in\Sh(J)[4]$ vanishes); and curves for which Iwasawa theory proves one $\Sh(J)[p^\infty]$ finite, as in the
method of Stein--Wuthrich \cite{SW13} in analytic rank $2$.
(2) No form of abc is known to make $\RANK$ computable. The parity conjecture adds no decided instances to (a): with
$p$-parity \cite{DD10} it makes the corank of the divisible part of $\Sh(E)[p^\infty]$ even, but (a) needs it to vanish.
\end{remark}

\subsubsection*{Two families inside the layer}

For $A,B,C\in\ZZ\smallsetminus\{0\}$ and a signature $(p,q,r)$ let $\PRIM(p,q,r)$ ask for
$x,y,z\in\ZZ$ with $xyz\ne0$, $\gcd(x,y,z)=1$ and $Ax^p+By^q=Cz^r$. The signature is Euclidean if
$1/p+1/q+1/r=1$: up to order $(3,3,3)$, $(2,4,4)$, $(2,3,6)$. Let $\RANK_{1728}$ be $\RANK$ on the curves
$y^2=x^3+Dx$ and $\RANK_{0}$ on $y^2=x^3+k$.

\begin{proposition}\label{A:p:eucl}
\textup{(a)} Every Euclidean instance is a genus-one curve whose Jacobian has $j=0$ \textup{(}$(3,3,3)$, $(2,3,6)$\textup{)}
or $j=1728$ \textup{(}$(2,4,4)$; the Jacobian of $Ax^2+By^4=Cz^4$ is $y^2=x^3+4A^2BC\,x$\textup{)}.
\textup{(b)} $\PRIM_{\rm Eucl}\leT\RANK_0\oplus\RANK_{1728}\leT\RANK$.
\textup{(c)} $\RANK_{1728}\lett\PRIM(2,4,4)$, hence $\PRIM(2,4,4)\eqT\RANK_{1728}$.
\end{proposition}

\begin{proof}
(a) For $(2,4,4)$, with $u=z/y$ and $w=x/y^2$ the curve is $(Aw)^2=ACu^4-AB$; for a quartic $au^4+e$ the invariants are
$I=12ae$, $J=0$, so the Jacobian is $y^2=x^3-27Ix$, which rescales to $y^2=x^3+4A^2BC\,x$. For $(3,3,3)$ the Jacobian
of $Ax^3+By^3=Cz^3$ is $X^3+Y^3=ABC\,Z^3$ (Selmer, Cassels), with $j=0$. For $(2,3,6)$ the weighted curve
$Ax^2+By^3=Cz^6$ has the rational point $(AB^2:-AB:0)$, and $Y=A^2Bx$, $X=-ABy$ at $z=1$ identify it with
$Y^2=X^3+A^3B^2C$; the other orderings are similar.
(b) For $(2,4,4)$ let $g=\gcd(y,z)$; then $g^4\mid Ax^2$ with $\gcd(g,x)=1$, so $g^4\mid A$. For each such $g$, the
solutions with $\gcd(y,z)=g$ correspond to rational points of the curve on which an explicit integrality condition holds at
the primes dividing $A$; outside the finitely many points with $xyz=0$ this condition is clopen in the $\ell$-adic
points, since the relevant valuation is locally constant away from its zeros. So the instance is a finite disjunction of
$\Gloc$ instances on a curve with $j=1728$, and steps (d), (a) of the proof of Theorem~\ref{A:t:g1} apply. The other two
signatures are treated in the same way (for $(3,3,3)$ the curve is a plane cubic and primitivity is automatic).
(c) Let $E_D:y^2=x^3+Dx$ and $E'_D:y^2=x^3-4Dx$. By the $2$-isogeny descent \cite[Ch.~X]{Silverman09},
$2^{\operatorname{rank}E_D(\QQ)}=|\alpha(E_D(\QQ))|\cdot|\alpha'(E'_D(\QQ))|/4$, where $\alpha(E_D(\QQ))$ is the set of
squarefree $d\in\ZZ$ dividing $D$ for which $N^2=dM^4+(D/d)e^4$ has a rational solution with $(M,e)\ne(0,0)$, and $\alpha'$ is the
same with $-4D$. A solution with $MeN=0$ is a finite check; a solution with $MeN\ne0$, scaled to $\gcd(M,e)=1$, is a
primitive solution of the $(2,4,4)$ instance $N^2-dM^4=(D/d)e^4$, and conversely. All $d$ are known in advance.
\end{proof}

So $\PRIM_{\rm Eucl}\leT\Gone$, with equivalence on the $j=1728$ side. We do not know whether the full Euclidean class
is equivalent to $\Gone$: we know no reduction of $\RANK_0$ to Euclidean instances
(the $3$-isogeny descents on $y^2=x^3+k$ produce diagonal cubics only in special cases), and it is open whether
$\RANK_0\oplus\RANK_{1728}\eqT\RANK$.

\emph{Perfect-cuboid faces.} A primitive Pythagorean face $a^2+b^2=d^2$ ($a$ odd) carries a perfect cuboid iff the
genus-$5$ curve $\mathcal H:\ y_1^2=c^2+b^2t^2,\ y_2^2=c^2+a^2t^2,\ y_3^2=c^2+d^2t^2$ in $\mathbb P^4$ has a rational
point with $ct\ne0$. Let $E_k=\mathcal H/\langle\sigma_k\rangle$, $\sigma_k$ the sign change of the coordinate $k$; these
have genus one and $\Jac\mathcal H$ is isogenous to their product \cite{KR89}. For $e_1\ne e_2$ nonzero the curve
$w_1^2=X^2+e_1T^2$, $w_2^2=X^2+e_2T^2$ maps non-constantly to $y^2=x(x+e_1)(x+e_2)$ by
$(x,y)=(X^2/T^2,Xw_1w_2/T^3)$; so $E_{y_3}$ is isogenous to $EB(a,b):y^2=x(x+a^2)(x+b^2)$, and $E_c$ (eliminate $c$ to
get $y_1^2=y_3^2-a^2t^2$, $y_2^2=y_3^2-b^2t^2$) to $EB^-(a,b):y^2=x(x-a^2)(x-b^2)$.

\begin{proposition}\label{A:p:cuboid}
\textup{(a)} For every face $\operatorname{rank}EB^-(a,b)(\QQ)\ge1$, so the quotient $E_c$ can never bound $\mathcal H(\QQ)$.
\textup{(b)} The face extends to an Euler brick \textup{(}$c\in\QQ^\times$ with $c^2+a^2$, $c^2+b^2$ squares\textup{)} iff
$\operatorname{rank}EB(a,b)(\QQ)\ge1$, and then to infinitely many.
\textup{(c)} If some $E_k$ has rank $0$ \textup{(}e.g.\ $L(E_k,1)\ne0$\textup{)}, $\mathcal H(\QQ)$ is finite and computable.
\end{proposition}

\begin{proof}
Both curves have full rational $2$-torsion, so by Mazur \cite{Mazur77} their torsion is $\ZZ/2\times\ZZ/2n$ with $n\le4$,
and a point $P$ with all of $x-e_i$ squares lies in $2E(\QQ)$; if moreover $P$ is torsion, its order divides $n$.
(a) $R=(d^2,abd)$, the image of the trivial point $(0:1:b:a:d)$, has $d^2,d^2-a^2=b^2,d^2-b^2=a^2$ square, so if torsion
it has order $3$ or $4$. Order $4$ points have $x\in\{\pm ab,\ a^2\pm a\sqrt{a^2-b^2},\ b^2\pm b\sqrt{b^2-a^2}\}$; $d^2>ab$,
and $d^2=a^2\pm a\sqrt{a^2-b^2}$ forces $(a/b)^2=(1+\sqrt5)/2$. Order $3$ means $x(2R)=x(R)$, and the duplication
formula $x(2P)=(x^2-a^2b^2)^2/4y^2$ gives $d^2=ab(\pm1\pm\sqrt2)$. (b) A brick gives $P=(c^2,cy_1y_2)\in EB(a,b)(\QQ)$
with $x,x+a^2,x+b^2$ nonzero squares. $EB(a,b)$ contains $\ZZ/2\times\ZZ/4$ (the halves of $(0,0)$ have $x=\pm ab$), so
its torsion is $\ZZ/2\times\ZZ/4$ or $\ZZ/2\times\ZZ/8$ and a torsion $P$ would have order $4$; but the order-$4$
abscissae $-ab$, $-a^2\pm a\sqrt{a^2-b^2}$, $-b^2\pm b\sqrt{b^2-a^2}$ are negative or irrational, and $c^2=ab$ gives
$a=\alpha^2$, $b=\beta^2$, $\alpha^4+\beta^4=d^2$, excluded by Fermat. Conversely the brick curve has the point
$(1:0:1:1)$, so positive rank makes it infinite, and only finitely many points have $ct=0$. (c) $\mathcal H\to E_k$ is finite.
\end{proof}

So the Euler-brick face problem is ``$\operatorname{rank}\ge1$'' on the family $EB(a,b)$, inside the genus-one layer;
the perfect-cuboid face problem concerns a curve of genus $5$ and is treated under effective Mordell in a sequel.

\subsection{The cores \texorpdfstring{$(\Sigma)$}{(Sigma)} and \texorpdfstring{$(\Delta)$}{(Delta)}}\label{A:ss:cores}

\subsubsection*{Curves of genus two to five}

\begin{proposition}\label{A:p:sigma}
Let $C$ be an instance of \coreS, with closure $\overline C\subset\mathbb P^4$ of degree $d$ and geometric genus $g$.
\textup{(a)} $6\le d\le 8$ and $2\le g\le\pi(d,4)\in\{2,3,5\}$. If $d=8$ and $\overline C$ is smooth of genus $5$, then
$\overline C$ is a canonical curve and a complete intersection of three quadrics.
\textup{(b)} If the places at infinity of $C$ form at least two Galois orbits, $C(\ZZ)$ is finite and computable
\textup{(}Runge's method, in the effective form of Bombieri and Walsh \cite{Bombieri83,Walsh92}\textup{)}.
\textup{(c)} Under \EMS, $C(\ZZ)$ is finite and computable for every instance.
\end{proposition}

\begin{proof}
(a) Corollary~\ref{A:c:curves4}. If $d=8$ and $g=5$ for a smooth non-degenerate $\overline C\subset\mathbb P^4$, then
Riemann--Roch gives $h^0(\OO(H))=4+h^0(K-H)\ge5$, so $K-H$ has degree $0$ and a section, $K\sim H$, and $\overline C$ is
canonical; by Lemma~\ref{A:l:deg}(b) it is a component of an intersection of three quadrics of total degree $8$, hence
equal to it. (b) Runge's condition over $\QQ$ is exactly that the places at infinity do not form a single Galois orbit;
we apply it to the plane model of Proposition~\ref{A:p:curve}, which has the same places at infinity with the same
Galois action. (c) Corollary~\ref{A:c:qs4rank}(c).
\end{proof}

\begin{remark}\label{A:r:sigma}
One might hope to reduce \coreS\ unconditionally to a single hard stratum (smooth canonical curves of genus $5$), but
this does not go through without further input. Its Chabauty strata need a provable Mordell--Weil rank, so such a
reduction is at best conditional on rank computation; curves of genus $3$, $4$ of rank $\ge g$ with irreducible boundary
need effective Siegel; and the hyperelliptic strata reduce to Baker's theorem only when the $g^1_2$ maps the boundary to
one point or to at least three points of $\mathbb P^1$. Unconditionally we claim only Proposition~\ref{A:p:sigma}(b).
\end{remark}

\subsubsection*{Quartic del Pezzo surfaces}

Let $U=V(q_1,q_2)\subset\mathbb A^4$ be an instance of \coreD, $X\subset\mathbb P^4$ its closure, $H=\{x_0=0\}$ and
$D=X\cap H$ the boundary, a quartic genus-one curve when smooth. Since $K_X=-H$, the pair $(X,D)$ is log Calabi--Yau:
integral points on $U$ are of the kind for which no general finiteness or decidability mechanism is known (Markoff-type
surfaces are of this kind). For an affine-linear form $\ell$ write $\ell^h$ for its linear part.

\begin{proposition}\label{A:p:delta}
\textup{(a) (Two boundary conics, non-real crossing.)} Suppose some rational combination of $q_1,q_2$ equals
$\ell_1\ell_2-\ell_4$ with $\ell_1^h,\ell_2^h,\ell_4^h$ linearly independent, so that $D\subset C_1\cup C_2$ with
$C_i=X\cap\{x_0=L_i=0\}$ \textup{(}$L_i$ the homogenisation of $\ell_i$\textup{)}, and suppose the two points of $C_1\cap C_2$ are not real. Then $U(\ZZ)$ lies on finitely many
explicit affine conics, and $U(\ZZ)\ne\emptyset$ is decidable.
\textup{(b) (Singular point at infinity.)} Suppose $X$ has a rational singular point $P\in D$ such that every line of
$X$ through $P$ lies in $H$. Then $U(\ZZ)\ne\emptyset$ is decidable.
\end{proposition}

\begin{proof}
(a) After scaling, $\ell_1,\ell_2,\ell_4$ are integral; complete $\ell_1^h,\ell_2^h,\ell_4^h$ by an integral $\ell_3$
and put $u=\ell_1(x)$, $v=\ell_2(x)$, $z=\ell_4(x)$, $w=\ell_3(x)$. This affine change of variables maps $\ZZ^4$
bijectively onto a coset of a lattice of finite index $M_0$, so $U(\ZZ)$ corresponds to the solutions in $\ZZ^4$ of
$z=uv$, $g(u,v,z,w)=0$ satisfying a congruence condition modulo $M_0$, where $g$ is the other quadric (integral after
scaling). Write $g=\beta(z,w)+z(au+bv+d)+R(u,v,w)$ with $\beta(z,w)=\alpha z^2+czw+\gamma w^2$ and $R$ of degree $\le2$
without $w^2$ term, after absorbing $uv$ into $z$. On the line $x_0=u=v=0$ with coordinates $(z:w)$, $X$ is cut by
$\beta$, so $C_1\cap C_2=\{\beta=0\}$, and the hypothesis says that $\beta$ is definite; say $\beta\ge\kappa(z^2+w^2)$
with a rational $\kappa>0$. Let $K$ bound the absolute values of the coefficients of $R$. On $U(\RR)$,
\[
\kappa(z^2+w^2)\le|z|(|a||u|+|b||v|+|d|)+K(u^2+v^2+|uw|+|vw|+|u|+|v|+|w|+1).
\]
Using $|uw|\le\frac{\kappa}{8K}w^2+\frac{2K}{\kappa}u^2$, the same for $|vw|$ and $|w|$, the $w$-terms on the right are
at most $\frac{3\kappa}8w^2+K'(u^2+v^2+1)$, so $\kappa z^2\le|z|(|a||u|+|b||v|+|d|)+K''(u^2+v^2+1)$ with computable
$K''$. Put $z=uv$, $m=\min(|u|,|v|)$, $M_1=\max(|u|,|v|)\ge1$ and divide by $M_1^2$:
$\kappa m^2\le(|a|+|b|+|d|)m+3K''$. So $m\le V_0$, explicit. For each integer $u_1$ with $|u_1|\le V_0$ the equation
$g(u_1,v,u_1v,w)=0$ is quadratic in $(v,w)$, the congruence condition becomes a union of classes of $(v,w)$, and (S)
decides it; symmetrically for $v$.
(b) Some member $Q=cx_0^2+x_0\ell(x)+Q_2(x)$ of the pencil is singular at $P=(0:w_0)$, with $(\lambda_1:\lambda_2)$
rational because the singularity condition is linear over $\QQ$; here $w_0\in\ZZ^4$ is primitive. Singularity means
$\ell(w_0)=0$ and $w_0\in\operatorname{rad}Q_2$, so the affine $q=c+\ell+Q_2$ satisfies $q(x+sw_0)=q(x)$. Complete
$w_0$ to a basis of $\ZZ^4$ and write $x=(y,s)$, $y\in\ZZ^3$: then $q=q(y)$, and another member, vanishing at $P$, has
the form $s\beta(y)+\gamma(y)$ with $\beta$ affine-linear and $\deg\gamma\le2$. A point $y^*\in\Qbar^3$ with
$q=\beta=\gamma=0$ would give a line $\{(y^*,s)\}$ of $X$ through $P$ not in $H$; by hypothesis there is none, so the
Nullstellensatz gives $A,B',C'\in\ZZ[y]$ and $N\in\ZZ_{>0}$ with $Aq+B'\beta+C'\gamma=N$. At an integer point,
$\beta(y)=0$ would force $\gamma(y)=0$ and $N=0$; so $\beta(y)\ne0$, $s=-\gamma(y)/\beta(y)$, and $\beta(y)\mid N$. For
each divisor $k$ of $N$ the integer points of $\{\beta=k\}$ form an affine lattice $y_k+B_k\ZZ^2$ (or $\ZZ^3$ if $\beta$
is constant), on which $q=0$ is a quadratic equation and $\beta\mid\gamma$ a congruence condition: (S) decides.
\end{proof}

\begin{remark}\label{A:r:delta}
(1) If, in the setting of (a), $\beta$ is indefinite with a rational root, one may take $\gamma=0$ by a shear
$w\mapsto w+tz$, and $g$ becomes linear in $w$. Then $U(\ZZ)\ne\emptyset$ reduces to a genus-zero curve together with the
divisibility problem $(u+b')(v+a')+e'\mid P(u,v)$, the shape of Vieta-jumping problems, which for $\alpha=0$ is an
affine cubic surface $uvw+(\text{quadratic})=0$ of Markoff type. Both $u$ and $v$ are unbounded near the real crossing
point, and we do not know whether this case is decidable.
(2) \emph{Rationality does not help.} Decidability of \coreD\ does not follow from $\QQ$-rationality of $X$:
a parametrisation describes $U(\QQ)$, but Lemma~\ref{A:l:fibre} needs the denominator to be linear in the fibre
coordinates, and here the fibres are conics. For $\QQ$-rational $X$ the problem is \emph{open}; the case in (1) is one.
(3) The conic bundles on $X$ give only a semi-decision: $U(\ZZ)\ne\emptyset$ iff some rational fibre has an integer
point, and each fibre is decidable by (S), but there are infinitely many fibres. On a smooth $X$ a base-point-free pencil
$|C|$ has $C^2=0$ and $C\cdot K_X<0$ ($-K_X$ is ample), so its members have arithmetic genus $0$: fibrations of \coreD\
produce no curves of positive genus. \coreG\ is the conical degeneration of \coreD.
(4) If the integral Brauer--Manin obstruction \cite{CTX09} were the only one for these surfaces, with strong
approximation off $\infty$ up to it and an effectively computable $\mathrm{Br}(U)$, \coreD\ would be decidable. None of
the three is known.
\end{remark}

\begin{question}\label{A:q:delta}
Is \coreD\ decidable? Already: is $U(\ZZ)\ne\emptyset$ decidable for $U=\{z=uv,\ g(u,v,z,w)=0\}$ with $g$ linear in $w$
(the Vieta-type case of Remark~\textup{\ref{A:r:delta}(1)})?
\end{question}

\begin{question}\label{A:q:qs4}
Is $\QS(4)$ undecidable? Is $\QS(5)$? A positive answer to the first would, by Corollary~\textup{\ref{A:c:qs4rank}}, have to
come from \coreD\ or \coreS\ if ranks are computable. Is there a many-one reduction of $\Gone^{(4)}$ to $\QS(4)$?
\end{question}

\begin{question}\label{A:q:rank}
Is $\RANK_0\oplus\RANK_{1728}\eqT\RANK$? Is ``$\operatorname{rank}\ge1$'' Turing equivalent to $\RANK$?
\end{question}

\providecommand{\BLIN}{\mathrm{BLIN}}
\providecommand{\Rres}{\mathcal R_3}
\providecommand{\mstar}{m^{\ast}}
\providecommand{\bstar}{\beta^{\ast}}

\section{Product systems and few left unknowns}\label{s:prod}

Section~\ref{s:qs} counts unknowns. Here we count multiplications. Every polynomial system over $\ZZ$ is equivalent
to a linear system together with conditions $x_ix_j=x_k$, one per product of a straight-line program, so the
following problems exhaust Hilbert's tenth problem over~$\ZZ$.

\begin{definition}\label{B:d:Hn}
For $n\ge 0$, an instance of $H_n$ is a system $Ax=b$, $x_{i_1}x_{j_1}=x_{k_1},\dots,x_{i_n}x_{j_n}=x_{k_n}$ in
unknowns $x\in\ZZ^N$ ($N$ arbitrary, $A,b$ integral, indices not necessarily distinct); the question is whether it
has a solution in $\ZZ^N$. Equivalently (introduce one unknown per affine form), an instance is a linear system with
$n$ constraints $\lambda_t(x)\mu_t(x)=\nu_t(x)$, $\lambda_t,\mu_t,\nu_t$ integer affine forms; $\lambda_t,\mu_t$ are
the \emph{arguments}. As $H_n\lem H_{n+1}$ (add $0\cdot0=0$), there is a \emph{product threshold}
$\mstar\in\ZZ_{\ge1}\cup\{\infty\}$, the least $n$ with $H_n$ undecidable.
\end{definition}

\begin{definition}\label{B:d:blin}
For $r\ge 1$, an instance of $\BLIN_r$ is a tuple of matrices $A_1,\dots,A_r\in\ZZ^{p\times N}$ and $c\in\ZZ^p$; the
question is whether $(x_1A_1+\dots+x_rA_r)y=c$ for some $x\in\ZZ^r$ (the \emph{left} unknowns) and $y\in\ZZ^N$ (the
\emph{right} unknowns), i.e.\ whether $c$ lies in the image of the bilinear map $B(x,y)=\sum_ix_iA_iy$ on
$\ZZ^r\times\ZZ^N$, given $B$ as input. Let $\bstar$ be the least $r$ with $\BLIN_r$ undecidable.
\end{definition}

This extends \cite[Theorem~3.14]{Ganz2} in another direction. There $B$ is fixed, an instance is an array of
coefficients, and $\textrm{Q-BLIN}_r(B)$ allows $r$ left and $r$ right unknowns; here $B$ is the input and only the
left unknowns are bounded. By \cite[Proposition~3.18(2)]{Ganz2}, membership in $\im B$ is decidable uniformly in $B$
when $B$ has at most two left coordinates, so $\bstar\ge3$.

\subsection{Main results}\label{B:ss:main}

\begin{theorem}[Two products]\label{B:t:H2}
$H_1$ and $H_2$ are decidable; hence $\mstar\ge 3$. The only arithmetic input is the decidability of one quadratic
equation in integers \cite{Siegel72,GS81}.
\end{theorem}

The proof (Section~\ref{B:ss:rank}) rests on an exact-rank decomposition, valid for every $n$, and a shift-and-bound
lemma: when every product is individually affine in the arguments, the largest product has a bounded factor.

\begin{theorem}[Determined instances]\label{B:t:det}
Call an $H_n$ instance \emph{determined} if the linear parts of its equations and of its $2n$ arguments have no common
nonzero zero in $\QQ^N$. For every $n\ge 1$, every determined $H_n$ instance is computably equivalent to a finite
(possibly empty) disjunction of $H_{n-1}$ instances, and in the affine-form presentation of Definition~\ref{B:d:Hn}, at
every shape ($N$ unknowns, $r$ equations, $N-r\le2n$) the non-determined instances form a proper Zariski-closed set.
Every determined $H_3$ instance is decidable, and $H_3$ is decidable if and only if the residual class $\Rres$
(Definition~\ref{B:d:R3}) is.
\end{theorem}

\begin{theorem}[Ranks inside three and four products]\label{B:t:cong}
\begin{itemize}
\item[(a)] Given distinct nonzero integers $A,B$, one computes finitely many instances of $\Rres$ such that
$y^2=x(x-A)(x-B)$ has positive rank over $\QQ$ if and only if one of them is solvable. So if $H_3$ is decidable, the
congruent number problem is decidable, unconditionally.
\item[(b)] If $H_4$ is decidable, then for every elliptic curve $E/\QQ$ with full rational $2$-torsion one can compute
$E(\QQ)/2E(\QQ)$, the rank, and the image of the $2$-Selmer group in $\Sh(E/\QQ)[2]$.
\end{itemize}
\end{theorem}

No unconditional algorithm for either problem is known (Tunnell's criterion needs the Birch--Swinnerton-Dyer
conjecture \cite{Tunnell83}). Proposition~\ref{B:p:pell} adds that $\Rres$ fails the integral Hasse principle with
congruence conditions, by a reciprocity obstruction.

\begin{theorem}[The product threshold]\label{B:t:thresh}
$H_n$ is undecidable for every $n\ge 109$; so $3\le\mstar\le109$. This rests on the published degree-two universal
system of Mishchenko and Treier \cite[(8)--(57)]{MT18}, a transcription of Jones's universal system \cite{Jones82}.
\end{theorem}

Different upper bounds rest on different sources (Remark~\ref{B:r:numbers}): $241=55+3\cdot62$ is the same
published route with every unknown made positive separately; $107$ and $99$ use the system of Sun's unrefereed
preprint \cite[\S8]{Sun26}, before and after three savings. All are our counts, not statements of those authors.

\begin{theorem}[Few left unknowns]\label{B:t:blin}
\begin{itemize}
\item[(a)] $\BLIN_1\in\PP$; $\BLIN_2$ is decidable \cite[Proposition~3.18(2)]{Ganz2} and $\NP$-hard.
\item[(b)] For every ternary form $G$ and $m\ne0$, ``$G(x)=\pm m$ for some primitive $x\in\ZZ^3$'' many-one reduces to
$\BLIN_3$, uniformly. So if $\BLIN_3$ is decidable, it is decidable which integers are sums of three cubes and whether
an affine plane curve over $\ZZ$ has an integer point.
\item[(c)] $\BLIN_3$ becomes undecidable if instances may also contain finitely many linear inequalities $Gy\ge g$ on
the right unknowns, with $G,g$ integral and not involving the left unknowns.
\item[(d)] Single equations in $n$ unknowns over $\ZZ$ many-one reduce to $\BLIN_{n+1}$; hence $\bstar\le12$ by Sun's
published eleven-unknown theorem \cite{Sun21}.
\end{itemize}
\end{theorem}

So $3\le\bstar\le12$, and deciding $\BLIN_3$ would settle sums of three cubes (compare
\cite[Theorem~3.14(5)]{Ganz2}, where this follows from decidability of $\textrm{Q-BLIN}_5(I_1)$) and integer points
on plane curves. For fixed left unknowns solvability is a local condition (Heger's criterion); part (c) shows that the
archimedean place, added as constant inequalities, already makes three left unknowns undecidable.

Section~\ref{B:ss:rank} proves Theorems~\ref{B:t:H2} and~\ref{B:t:det}, Section~\ref{B:ss:three}
Theorem~\ref{B:t:cong} and the results on product-times-Pell surfaces, Section~\ref{B:ss:thresh}
Theorem~\ref{B:t:thresh}, and Section~\ref{B:ss:blin} Theorem~\ref{B:t:blin}. No result of this section uses an
announced or conjectural hypothesis.

\subsection{Exact rank and the shift-and-bound lemma}\label{B:ss:rank}

\emph{Lattice form.} Solve the linear part of an $H_n$ instance by the Smith normal form. Either it has no integer
solution, or its integer solutions are $x=x_0+Gy$ with $y\in\ZZ^k$ and $G$ integral of rank~$k$. Substituting, the
instance asks for $y$ in a coset $\Lambda=y_0+L$ of a lattice $L\subseteq\ZZ^k$ (at the start $L=\ZZ^k$) with
\begin{equation}\label{B:e:lattice}
  a_t(y)\,b_t(y)=c_t(y)\qquad(t=1,\dots,n),
\end{equation}
where $a_t,b_t,c_t$ are integer-valued affine functions on $\Lambda$. Let $\varphi\colon L\otimes\QQ\to\QQ^{2n}$ be
the linear part of $y\mapsto(a_1,b_1,\dots,a_n,b_n)$. The instance is determined in the sense of
Theorem~\ref{B:t:det} exactly when $\varphi$ is injective.

\begin{lemma}[Exact-rank decomposition]\label{B:l:exact}
Every $H_n$ instance is computably equivalent to a finite (possibly empty) disjunction of instances of the following
form: $\gamma$ ranges over a coset $\Lambda'$ of a lattice $C'$ of rank $s\le 2n$ on which the linear part of the
arguments is injective, and there are linearly independent integer vectors $\mu_1,\dots,\mu_e\in\ZZ^n$, $e\le n$, with
\begin{equation}\label{B:e:exact}
  \sum_{t=1}^n\mu_{jt}\,a_t(\gamma)b_t(\gamma)=\ell_j(\gamma)\qquad(j=1,\dots,e)
\end{equation}
for affine functions $\ell_j$, and no other condition. We call $e$ the \emph{exact rank} of the disjunct. If the
instance is determined and its linear part is solvable over $\ZZ$, there is a single disjunct, with $e=n$ and $\mu$ the
identity.
\end{lemma}

\begin{proof}
Let $K=\ker\varphi\cap L$. If $mv\in K$ with $v\in L$ and $m\ne0$, then $v\in K$, so $K$ is saturated in $L$ and
$L=K\oplus C$ for a complementary lattice $C$, on which $\varphi$ is injective; hence $\operatorname{rank}C\le 2n$.
Write $y=y_0+\kappa+\gamma$ with $\kappa\in K$, $\gamma\in C$. The arguments depend only on $\gamma$, and
$c_t(y)=c_t(y_0+\gamma)+\psi_t(\kappa)$ with $\psi\colon K\to\ZZ^n$ linear. So the instance asks for $\gamma\in C$
with $v(\gamma):=\bigl(a_t b_t(y_0+\gamma)-c_t(y_0+\gamma)\bigr)_t\in\Psi:=\psi(K)$. Let $\rho=\operatorname{rank}\Psi$,
$\Psi^{\mathrm{sat}}=(\Psi\otimes\QQ)\cap\ZZ^n$ and $D=[\Psi^{\mathrm{sat}}:\Psi]$. Then $v\in\Psi$ if and only if
(i) $v\in\Psi\otimes\QQ$ and (ii) $v\in\Psi+D\ZZ^n$. Indeed, (ii) gives $v-\psi'\in D\ZZ^n\cap\Psi^{\mathrm{sat}}
=D\Psi^{\mathrm{sat}}\subseteq\Psi$ for some $\psi'\in\Psi$, using (i) and the saturation of $\Psi^{\mathrm{sat}}$.
Condition (i) is $e:=n-\rho$ independent integral linear relations $\sum_t\mu_{jt}v_t=0$, which is
\eqref{B:e:exact}. Condition (ii) depends only on $v(\gamma)\bmod D$, hence only on $\gamma\bmod DC$, and is
computable class by class. Splitting $C$ into its residue classes modulo $DC$ and keeping the classes that pass (ii)
gives the disjunction. If $\varphi$ is injective then $K=0$, $\Psi=0$, $D=1$ and $e=n$.
\end{proof}

\begin{lemma}[Shift and bound]\label{B:l:shift}
For $n\ge 1$, a disjunct of exact rank $e=n$, that is, $a_t(\gamma)b_t(\gamma)=c_t(\gamma)$ for $t=1,\dots,n$ on a
coset on which the arguments are injective, is computably equivalent to a finite disjunction of $H_{n-1}$ instances.
\end{lemma}

\begin{proof}
Injectivity of the linear part of the arguments means that its dual is surjective, so each $c_t$ can be written as
$c_t=\sum_{u}(\alpha_{tu}a_u+\beta_{tu}b_u)+\delta_t$ with rational coefficients (any choice will do). Put
$A_t=a_t-\beta_{tt}$ and $B_t=b_t-\alpha_{tt}$. Since $a_tb_t-\alpha_{tt}a_t-\beta_{tt}b_t=A_tB_t-\alpha_{tt}\beta_{tt}$,
the system reads
\[
  A_tB_t=\lambda_t,\qquad
  \lambda_t:=\sum_{u\ne t}(\alpha_{tu}a_u+\beta_{tu}b_u)+\delta_t+\alpha_{tt}\beta_{tt}\qquad(t=1,\dots,n),
\]
and $\lambda_t$ is a rational affine function of the shifted arguments $(A_u,B_u)_{u\ne t}$ of the other constraints.
Let $D$ be a common denominator of all $\alpha,\beta$, so that all $A_t,B_t$ lie in $D^{-1}\ZZ$, and let $c_0$ bound
the constant terms and $c_1$ the coefficients of the $\lambda_t$ written in the shifted arguments.

Take a solution. If some $A_t$ or $B_t$ vanishes we are in one of $2n$ zero cases. Otherwise put
$M_t=\max(|A_t|,|B_t|)$ and $m_t=\min(|A_t|,|B_t|)$, and choose $t$ with $M_t$ maximal. Then
\[
  m_tM_t=|\lambda_t|\le c_0+c_1\sum_{u\ne t}(|A_u|+|B_u|)\le c_0+2c_1(n-1)M_t ,
\]
and $M_t\ge 1/D$ gives $m_t\le 2c_1(n-1)+c_0D=:\beta$. So in every case one argument, say $A_t$, takes a value $\theta$
in the finite set $D^{-1}\ZZ\cap[-\beta,\beta]$. For each triple ($t$, side, $\theta$) form the instance obtained by
adding the two linear equations $A_t=\theta$ and $\theta B_t=\lambda_t$ and deleting constraint~$t$ (which they
imply); for the side $B_t$ exchange the roles. After clearing denominators this is an $H_{n-1}$ instance (empty if
$\theta+\beta_{tt}\notin\ZZ$). Each such instance implies the original one, every solution of the original lies in
one of them, and $\beta$, $D$, $c_0$, $c_1$ are computable.
\end{proof}

The size argument is the familiar one for systems such as $ab=c+d$, $cd=a+b$, and we claim no priority for it; the
point is that it needs nothing beyond injectivity of the arguments.

\begin{proof}[Proof of Theorem~\ref{B:t:H2}]
For $n=1$, the disjuncts of Lemma~\ref{B:l:exact} have $e\in\{0,1\}$. If $e=0$ there is no condition beyond the
(nonempty) coset. If $e=1$, Lemma~\ref{B:l:shift} reduces to $H_0$, i.e.\ to linear systems over $\ZZ$, which the
Smith normal form decides.

For $n=2$, the disjuncts have $s\le 4$ and $e\in\{0,1,2\}$. The case $e=0$ is trivial and $e=2$ reduces to $H_1$ by
Lemma~\ref{B:l:shift}. If $e=1$ the disjunct is one relation $\mu_1a_1b_1+\mu_2a_2b_2=\ell(\gamma)$ on a coset of
rank at most~$4$; parametrising the coset, this is a single equation of degree $\le2$ in at most four integer
unknowns. Solvability of one quadratic equation in integers, in any number of unknowns, is decidable
\cite{Siegel72,GS81}.
\end{proof}

\begin{remark}\label{B:r:H2history}
Lemma~\ref{B:l:shift} avoids curve-level tools such as Baker--Coates even for $e=2$, $s\le3$. Solution sets of $H_2$
instances need not be simple: $r\cdot r=2w+1$, $t\cdot t=w$ has the Pell orbit as solution set.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{B:t:det}]
If the linear part has no integer solution the disjunction is empty. Otherwise, by Lemma~\ref{B:l:exact} a determined
instance is a single disjunct of exact rank $n$, and Lemma~\ref{B:l:shift} applies. In the affine-form presentation of
Definition~\ref{B:d:Hn}, determinedness says that the $(r+2n)\times N$ matrix of linear parts of the $r$ equations and
the $2n$ arguments has rank $N$; its failure is the vanishing of all $N\times N$ minors, a Zariski-closed condition on
the coefficients, and it is proper when $r+2n\ge N$ because a generic matrix of that size has full rank. For $n=3$ the
$H_2$ instances produced are decided by Theorem~\ref{B:t:H2}. The final assertion is Proposition~\ref{B:p:R3}(a).
\end{proof}

At shapes $N-r\ge2n+1$ no instance is determined, and we say nothing about them.

\begin{definition}\label{B:d:R3}
Apply Lemma~\ref{B:l:exact} to an $H_3$ instance. In a disjunct of exact rank $e=2$, the vectors $v$ with
$\mu_1\cdot v=\mu_2\cdot v=0$ form a line spanned by a primitive $v\in\ZZ^3$, the \emph{free direction}: the vector of
products may move along $v$. Its \emph{support} is $\#\{t: v_t\ne0\}$. The \emph{residual class} $\Rres$ consists of
the disjuncts of exact rank $2$ whose free direction has support $2$ or $3$. Each is a pair of quadratic equations in at
most six unknowns.
\end{definition}

\begin{proposition}\label{B:p:R3}
\begin{itemize}
\item[(a)] The disjuncts of $H_3$ with $e\in\{0,1,3\}$, or with $e=2$ and support $1$, are decidable. Hence $H_3$ is
decidable if and only if $\Rres$ is decidable.
\item[(b)] $\Rres$ contains, with support $2$, the integral points of every Weierstrass cubic $y^2=x^3+ax+b$ and every
quartic $y^2=x^4+ax^2+bx+c$, and the product-times-Pell systems $pq=\lambda(r,t)$, $r^2-dt^2=\lambda'(p,q)$ ($d>0$ not a
square, $\lambda,\lambda'$ affine).
\end{itemize}
\end{proposition}

\begin{proof}
(a) If $e=0$ the disjunct is a nonempty coset. If $e=1$ it is one quadratic equation \cite{Siegel72,GS81}. If $e=3$,
Lemma~\ref{B:l:shift} reduces it to $H_2$. If $e=2$ and $v=e_3$, say, then $\mu_{13}=\mu_{23}=0$, so product~$3$ does
not appear in~\eqref{B:e:exact} at all (any congruence from $\Psi$ is already absorbed into the coset~$\Lambda'$).
Solving the nonsingular $2\times 2$ linear system in $(a_1b_1,a_2b_2)$ gives $\Delta a_1b_1=\ell'_1(\gamma)$ and
$\Delta a_2b_2=\ell'_2(\gamma)$ with $\Delta=\det(\mu_{jt})_{1\le j,t\le 2}\ne 0$; splitting $\Lambda'$ into the
residue classes modulo $\Delta$ on which $\Delta\mid\ell'_1,\ell'_2$ leaves $H_2$ instances.
(b) For the cubic take unknowns $(x,p,y,w)$ and the constraints $x\cdot x=p$, $x\cdot p=w$,
$y\cdot y=w+ax+b$. The arguments are injective in $(x,p,y)$ and $w$ spans $\ker\varphi$, with $\psi(w)=(0,1,1)$; so
$\rho=1$, $e=2$, and the free direction is $(0,1,1)$. The quartic is the same with $x\cdot x=p$, $p\cdot p=w$,
$y\cdot y=w+ap+bx+c$. For product-times-Pell take $p\cdot q=\lambda(r,t)$, $r\cdot r=dw+\lambda'(p,q)$, $t\cdot t=w$; the
free direction is $(0,d,1)$.
\end{proof}

The cubic and quartic members are decided by Baker--Coates \cite{BC70}. The product-times-Pell systems escape the
size argument (on a strip $|r-\sqrt d\,t|\le C$ both $r\cdot r$ and $t\cdot t$ are $\asymp t^2$ while
$r^2-dt^2=O(|t|)$), and their status is open.

\subsection{Three and four products: ranks, a reciprocity obstruction, orbifold bases}\label{B:ss:three}

\subsubsection*{Positive rank inside $\Rres$}
For distinct nonzero integers $A,B$ let $E=E_{A,B}\colon y^2=x(x-A)(x-B)$, and for $M\ge1$ and
$\rho\in(\ZZ/M)^4$ let $I(A,B;M,\rho)$ be the $H_3$ instance in unknowns $(u,v,w,t,s)$
\[
  (u-v)(u+v)=As,\qquad (u-w)(u+w)=Bs,\qquad t\cdot t=s,\qquad (u,v,w,t)\equiv\rho\pmod M .
\]
The arguments $u\pm v,u\pm w,t,t$ are injective in $(u,v,w,t)$ and $s$ spans the kernel with $\psi(s)=(A,B,1)$, a
primitive vector; so Lemma~\ref{B:l:exact} gives a single disjunct of exact rank $2$ with free direction $(A,B,1)$, of
support $3$. Thus $I(A,B;M,\rho)\in\Rres$. Eliminating $s$, the instance asks for $(u,v,w,t)\equiv\rho$ on the cone over
\[
  D\colon\ u^2-v^2=At^2,\quad u^2-w^2=Bt^2\qquad\text{in }\mathbb P^3 .
\]
The pencil of $D$ is diagonal with determinant vanishing at four distinct points (as $A,B\ne0$, $A\ne B$), so $D$ is a
smooth curve of genus one; $(u:v:w:t)\mapsto(u^2/t^2,\,uvw/t^3)$ exhibits it as the trivial $2$-covering of $E$
\cite{Cassels91}, \cite[Ch.~X]{Silverman09}. With origin $O_D=(1:1:1:0)$ there is an isomorphism
$(D,O_D)\cong(E,O)$ over $\QQ$, computable by Riemann--Roch, and the four points $(1:\pm1:\pm1:0)$ form $D[2]$. Let
$S=\{2\}\cup\{p\mid AB(A-B)\}$ and let $T=D(\QQ)_{\mathrm{tors}}$, computable by Nagell--Lutz.

\begin{lemma}\label{B:l:kummer}
The map $E(\QQ)/2E(\QQ)\to\prod_{p\in S}E(\Qp)/2E(\Qp)$ is injective. Hence $\operatorname{rank}E(\QQ)>0$ if and
only if some $P\in D(\QQ)$ has a tuple of local classes $c(P)=(P\bmod 2D(\Qp))_{p\in S}$ different from $c(\tau)$ for
every $\tau\in T$.
\end{lemma}

\begin{proof}
For $K=\QQ$ or $\Qp$ the Kummer map $P\mapsto(x,\,x-A)\in(K^\times/K^{\times2})^2$ (with the standard values on
$E[2]$) is an injective homomorphism on $E(K)/2E(K)$, compatible with restriction, and over $\QQ$ its image lies in
$\QQ(S,2)^2$, the classes with even valuation outside $S$ \cite[Ch.~X]{Silverman09}. If $P$ is locally trivial
at all $p\in S$, each component $d=\pm\prod_{q\in S}q^{e_q}$ ($e_q\in\{0,1\}$) is a square in every $\QQ_q$, $q\in S$;
so all $e_q=0$, and $d=1$ because $-1$ is not a square in $\QQ_2$. Hence $P\in2E(\QQ)$. For the second assertion,
write $E(\QQ)\cong\ZZ^\varrho\oplus T$. A point off $T$ has infinite order. Conversely, if $\varrho>0$ and $G$ is a
basis element of the free part, its class in $E(\QQ)/2E(\QQ)$ differs from that of every $\tau\in T$, and injectivity
separates them locally.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:t:cong}(a)]
For $p\in S$ and $k\ge1$, and a $p$-primitive residue $\rho_p\in(\ZZ/p^k)^4$, let $\Delta(\rho_p)\subseteq D(\Qp)$ be
the set of points with a $p$-primitive representative $\equiv\rho_p\pmod{p^k}$. Since $2D(\Qp)$ is an open subgroup of
finite index in the compact group $D(\Qp)$, the class map is locally constant, and by compactness there is $k_p$ such
that every nonempty $\Delta(\rho_p)$ lies in one coset of $2D(\Qp)$. The statements ``$\Delta(\rho_p)\ne\emptyset$'',
``$\Delta(\rho_p)$ lies in one coset'' and ``$\Delta(\rho_p)\subseteq\tau+2D(\Qp)$'' are first-order sentences over
$\Qp$ with rational parameters (the group law is given piecewise by rational maps over $\QQ$), and the theory of $\Qp$ is
decidable \cite{AK66,Ershov65}. So $k_p$ is found by testing $k=1,2,\dots$, and the third statement can be decided.
Let $M=\prod_{p\in S}p^{k_p}$ and call a tuple $\rho=(\rho_p)_{p\in S}$ with all $\Delta(\rho_p)\ne\emptyset$
\emph{nontorsion} if no $\tau\in T$ has $\Delta(\rho_p)\subseteq\tau+2D(\Qp)$ for all $p\in S$. By the Chinese remainder
theorem $\rho$ is one class modulo $M$. The list consists of the $I(A,B;M,\rho)$ with $\rho$ nontorsion.

If the rank is positive, take $P$ as in Lemma~\ref{B:l:kummer} and its primitive representative $(u,v,w,t)$; its
residues form a tuple $\rho$, which is nontorsion since otherwise $c(P)=c(\tau)$; and $(u,v,w,t,t^2)$ solves
$I(A,B;M,\rho)$. Conversely a solution with $\rho$ nontorsion is $p$-primitive for $p\in S$, hence nonzero, and gives
$P=[u:v:w:t]\in D(\QQ)$ with $P\in\Delta(\rho_p)$ for all $p\in S$. If $P\in T$, then $\Delta(\rho_p)\subseteq
P+2D(\Qp)$ for all $p$, contradicting nontorsion. So $P$ has infinite order. For congruent numbers take $A=n$, $B=-n$:
$E_{n,-n}$ is $y^2=x^3-n^2x$, and $n$ is congruent if and only if its rank is positive \cite[Ch.~I]{Koblitz93}.
\end{proof}

Torsion is removed by congruences at the primes of $S$, not by inequations. Support $3$ is needed: in a support-$2$
disjunct one product is individually affine, so the pencil of a homogeneous instance contains a form of rank $\le2$,
which the pencil of a smooth quartic curve in $\mathbb P^3$ does not.

\begin{proof}[Proof of Theorem~\ref{B:t:cong}(b)]
Write $E\colon y^2=\prod_i(x-e_i)$ with distinct integers $e_i$. For $\xi=(b_1,b_2)$ in the finite group
$\QQ(S,2)^2$ let $C_\xi\subset\mathbb P^3$ be the genus-one curve $b_1Z_1^2-b_2Z_2^2=(e_2-e_1)T^2$,
$b_1Z_1^2-b_1b_2Z_3^2=(e_3-e_1)T^2$. Then $C_\xi(\QQ)\ne\emptyset$ if and only if $\xi$ is in the image of the Kummer
map, and the $2$-Selmer group (the $\xi$ with $C_\xi$ everywhere locally solvable) is computable
\cite[Ch.~X]{Silverman09}. A primitive integer point of $C_\xi$ is nonzero modulo $2$, so $C_\xi(\QQ)\ne\emptyset$ if
and only if one of $15$ instances of $H_4$ is solvable: $Z_\iota\cdot Z_\iota=P_\iota$ ($\iota\le3$), $T\cdot T=P_4$,
the two equations of $C_\xi$ written linearly in $P_1,\dots,P_4$, and $(Z,T)\equiv\varepsilon\pmod2$ with
$\varepsilon\ne0$. With an $H_4$ oracle one obtains $E(\QQ)/2E(\QQ)\cong(\ZZ/2)^{\varrho+2}$ inside the Selmer group,
hence the rank $\varrho$ and the image of the Selmer group in $\Sh(E/\QQ)[2]$.
\end{proof}

\subsubsection*{A reciprocity obstruction in the product-times-Pell stratum}

\begin{proposition}\label{B:p:pell}
Let $8\mid m$, $\gcd(a,m)=1$ and $a\equiv\pm3\pmod 8$. The $H_3$ instance
\[
  p\cdot q=r,\qquad r\cdot r-2\,t\cdot t=1,\qquad t\equiv0\pmod4,\qquad p\equiv a\pmod m
\]
has no integer solution, has a solution modulo every positive integer and a real solution, and has infinitely many
integer solutions once the condition $p\equiv a\pmod m$ is dropped.
\end{proposition}

\begin{proof}
Let $r^2-2t^2=1$ with $4\mid t$; we may take $r\ge1$, and $r$ is odd. Put $t=2s$, $A=(r-1)/2$, $B=(r+1)/2$: coprime,
consecutive, with $AB=2s^2$. So one of them is twice a square and the other a square. If $A=b^2$, $B=2a^2$, then
$2a^2-b^2=1$ with $b$ odd, and $4\mid t$ makes $s=ab$ even, so $a$ is even and $b^2\equiv-1\pmod8$, impossible. Hence
$A=2a^2$, $B=b^2$ and $r=4a^2+1=2b^2-1$. A prime $\ell\mid r$ is odd, $-1\equiv(2a)^2$ and $2\equiv(b^{-1})^2$ modulo
$\ell$, so $\ell\equiv1\pmod 8$. Every divisor of $r$, in particular $p$, is then $\equiv\pm1\pmod8$, while
$p\equiv a\equiv\pm3\pmod 8$. So there is no integer solution.

Modulo $n$: choose $j$ with $p=a+mj$ a unit modulo $n$ (possible prime by prime, since $\gcd(a,m)=1$), and take
$r=1$, $t=0$, $q\equiv p^{-1}\pmod n$. Over $\RR$: $r=1$, $t=0$, $p=a$, $q=1/a$. Without $p\equiv a$: $p=1$, $q=r$ and
$r+t\sqrt2=(17+12\sqrt2)^k$, $k\ge0$, for which $r$ is odd and $4\mid t$ by induction.
\end{proof}

So the stratum fails the integral Hasse principle with congruence conditions, and a decision procedure for it must
detect obstructions from the quadratic characters of prime divisors of Pell sequences. Replacing $4\mid t$ by
$t\equiv 2\pmod 4$ removes the obstruction: $(p,q,r,t)=(1,3,3,2),(-1,-3,3,2),(3,1,3,2),(-11,-9,99,70)$ cover the four
odd classes modulo $8$.

\subsubsection*{Orbifold bases}
For a fibration $f\colon\tilde U\to\bar B$ with connected fibres from a smooth model $\tilde U$ of a surface onto a
smooth projective curve, let $m_b$ be the least multiplicity of a component of $f^*b$ meeting $\tilde U$
($m_b=\infty$ if there is none); $f$ is a \emph{GT-orbifold fibration} if $2g(\bar B)-2+\sum_b(1-1/m_b)>0$
\cite{Campana04}. Integral points map to Campana points of such a base, which is how conditional methods based on
explicit $abc$ (developed in a sequel) reach surfaces.

\begin{proposition}\label{B:p:orb}
(a) A GT-orbifold fibration is constant on every curve in $\tilde U$ whose normalisation is $\mathbb A^1$ or
$\mathbb G_m$. (b) For all rational parameters, $d$ not a square, no resolution of a component of
$\{pq=ar+bt+c,\ r^2-dt^2=up+vq+w\}\subset\mathbb A^4$ has a GT-orbifold fibration.
\end{proposition}

\begin{proof}
(a) Let $C^\circ\to\tilde U$ be nonconstant, $C^\circ=C\setminus P$ with $C$ of genus $0$ and $|P|\le2$, and suppose
the composite with $f$ has degree $k\ge1$. A point of $C^\circ$ over $b$ has ramification $e\ge m_b$, so
$e-1\ge e(1-1/m_b)$, and over $b$ with $m_b=\infty$ all points lie in $P$. Riemann--Hurwitz gives
$|P|-2\ge k\bigl(2g(\bar B)-2+\sum_b(1-1/m_b)\bigr)>0$, a contradiction. (b) Let $U$ be a two-dimensional irreducible
component and $\pi\colon\tilde U\to U$ a resolution; since $\pi$ is proper, the strict transform of a general fibre has
the same normalisation as the fibre itself. If $(a,b)\ne(0,0)$, then for every $(p,q)\in\mathbb A^2$ the line
$ar+bt=pq-c$ is not asymptotic to the conic $r^2-dt^2=up+vq+w$ (as $b\pm a\sqrt d\ne0$), so $(p,q)\colon U\to\mathbb A^2$
is finite and dominant; in particular neither $p$ nor $q$ is constant on $U$. The fibres $p=\kappa$ and $q=\kappa$
($\kappa\ne0$) are conics with quadratic part $r^2-dt^2$, hence over $\Qbar$ a $\mathbb G_m$ or two $\mathbb A^1$'s.
By (a), a GT-orbifold fibration $f$ is constant on every component of a general fibre of $p$ and of $q$; since $(p,q)$
is dominant, $f$ is constant. If $a=b=0$ and $c\ne 0$, then $q=c/p$ with $p\in\mathbb G_m$: if $u=v=w=0$ the components
over $\Qbar$ are $\mathbb G_m\times\mathbb A^1$ and $f$ is constant by (a); otherwise the general fibre of $p$ is a
smooth $\mathbb G_m$, so $f$ factors through $p\colon\tilde U\to\mathbb P^1$, whose fibres over $\mathbb G_m$ are
reduced ($m_b=1$) and whose orbifold base $(\mathbb P^1;0,\infty)$ has Euler characteristic $0$, not of general type.
If $a=b=c=0$, each component lies in $p=0$ or $q=0$; the same argument with the remaining coordinate gives either
$\mathbb A^1\times\mathbb A^1$ or the orbifold base $(\mathbb P^1;\infty)$ of Euler characteristic $-1$.
\end{proof}

So no method working through hyperbolic orbifold bases, conditional or not, reaches the product-times-Pell surfaces;
their decidability is open.

\subsection{How many products: the threshold}\label{B:ss:thresh}

Universal Diophantine systems are stated for unknowns ranging over positive integers, while $H_n$ has integer
unknowns, so the count has two parts: the products needed to write the system, and the price of positivity. In this
subsection additions and multiplications by constants are free, the input and the index parameters of the universal
system are constants, and $[\alpha\cdot\beta]$ denotes one product of two affine forms.

\begin{lemma}\label{B:l:pos}
For $u\in\ZZ$: $u\ge1$ if and only if $u-1=a^2+b^2+c^2+c$ for some $a,b,c\in\ZZ$. So a condition $u\ge1$ costs three
products $[a\cdot a]$, $[b\cdot b]$, $[c\cdot(c+1)]$. Also $u\ne0$ if and only if $u=(2a-1)(3b-1)$ for some
$a,b\in\ZZ$, one product.
\end{lemma}

\begin{proof}
If $m=u-1\ge0$, then $4m+1$ is not of the form $4^i(8j+7)$, so it is a sum of three squares (Gauss--Legendre); squares
are $0$ or $1$ modulo $4$, so exactly one is odd and $4m+1=(2c+1)^2+(2a)^2+(2b)^2$, i.e.\ $m=a^2+b^2+c^2+c$. The
converse holds because $c^2+c\ge0$. For the second claim write $u=2^km$ with $m$ odd; exactly one of $\pm2^k$ is
$\equiv2\pmod3$; call it $3b-1$ and put $2a-1=u/(3b-1)=\pm m$.
\end{proof}

\emph{The published system.} Mishchenko and Treier \cite[\S4, equations (8)--(57)]{MT18} give a degree-two form of
Jones's universal system \cite{Jones82}: $50$ equations in $62$ unknowns
\[
  \Gamma_1,\dots,\Gamma_{26},\ M,U,B,C_1,c,E,G,H,F,N,Y,K,P,D_1,\alpha,\Delta,\varepsilon,g,e,l,t,m,S,T,R,\lambda,h,w,s,D,
  \gamma,I,o,i,j,\varphi,
\]
with the input $x$ and three index parameters, which we write $z_0,y_0,u_0$, as positive integer constants. Their
statement is that for index parameters encoding a recursively enumerable set $W$, $x\in W$ if and only if the system
has a solution in positive integers. We use it for one $W$ that is not recursive. The unknowns $\Gamma_7,\Gamma_{17}$
occur only linearly (they express inequalities) and $\Gamma_{19}$ occurs only through $\Gamma_{19}^2$.

\begin{lemma}\label{B:l:countJ}
The system \cite[(8)--(57)]{MT18} is equivalent to a linear system together with $55$ product constraints.
\end{lemma}

\begin{proof}
Equations (8)--(26) define $19$ of the $\Gamma_i$ as products: $19$. Then (with $\Gamma_{26}=\varepsilon+x$ from (57),
so that $\Gamma_{26}\ell'=\varepsilon\ell'+x\ell'$ costs one product $[\varepsilon\cdot\ell']$):
(27) $[\Gamma_1\cdot\Gamma_1]$: 1;
(28) $[C_1\cdot(\Gamma_{23}-B)]$, $[\alpha\cdot\Gamma_3]$: 2;
(29) $[(\Gamma_4-C_1)(\Gamma_4+C_1)]$, $[D_1\cdot D_1]$: 2;
(30) $[\Delta\cdot\Gamma_{23}]$: 1;
(31) $(\Gamma_{26}-\varepsilon)B=xB$ is linear: 0;
(32) $[\varepsilon\cdot l]$, $[B\cdot\Gamma_6]$: 2;
(33) $[t\cdot B]$: 1; (34) $[m\cdot B]$: 1;
(35) $[l\cdot\Gamma_{24}]$, $[e\cdot(\Gamma_8+4z_0\Gamma_{22})]$, $[\Gamma_9\cdot(\Gamma_{20}+\Gamma_{21}-2z_0\Gamma_{22})]$: 3;
(36) $(\Gamma_{26}-1)l$ reuses $[\varepsilon\cdot l]$; $[(\Gamma_9-2z_0\lambda)(\Gamma_{24}+\Gamma_8)]$,
$[(B-2)\Gamma_{21}]$: 2;
(37) $[\Gamma_{20}\cdot\Gamma_8]$: 1; (38) $[S\cdot(\Gamma_{15}-N)]$, $[(T+1)(\Gamma_{15}-1)]$: 2;
(39) $[M\cdot\Gamma_2]$: 1; (40) $[(K-\Gamma_{18})(K+\Gamma_{18})]$, $[\Gamma_{19}\cdot\Gamma_{19}]$: 2;
(41) one product: 1; (42) $[h\cdot P]$: 1; (43)--(45) $[R\cdot Y]$, $[\Gamma_{15}\cdot w]$, $[\Gamma_{15}\cdot s]$: 3;
(46) $[\varepsilon\cdot w]$, $[\Gamma_{23}\cdot(\Gamma_{25}+4\gamma)]$: 2; (47) $[o\cdot F]$: 1;
(48) $[(D-\Gamma_{14})(D+\Gamma_{14})]$: 1; (49) $[i\cdot\Gamma_{13}]$: 1; (50) $[(\Gamma_{12}-E)(\Gamma_{12}+E)]$: 1;
(51) $[\Gamma_{11}\cdot(\Gamma_{11}-\Gamma_{23})]$: 1; (52) $[j\cdot\Gamma_{25}]$: 1;
(53) $[I\cdot I]$, $[H\cdot(H-\Gamma_{10})]$: 2; (54)--(57) are linear.
The total is $19+36=55$. Each product introduces an unknown equal to it, and each equation becomes linear in these;
the new unknowns are determined by the old ones, so the rewriting is equivalent.
\end{proof}

\begin{lemma}\label{B:l:signsJ}
Let an integer solution of \cite[(8)--(57)]{MT18} satisfy the $18$ conditions
\[
  \varepsilon,\lambda,c,g,t,m,w,s,\Delta,\alpha,\varphi,i,j,h,\gamma,\Gamma_7,\Gamma_{17}\ \ge 1,\qquad oF\ge1 .
\]
Then, after replacing $\Gamma_{19}$ by $|\Gamma_{19}|$ and, if $F<0$, $(o,F)$ by $(-o,-F)$, all $62$ unknowns are
positive.
\end{lemma}

\begin{proof}
We deduce positivity in order, using only the equations; $x,z_0,y_0,u_0\ge1$.
$\Gamma_{26}=\varepsilon+x\ge2$, $\Gamma_1=\Gamma_{26}^2$, and by (27) $B\ge 8z_0^2>2z_0$, $B\ge4$.
$\Gamma_9=\lambda B$, $\Gamma_{24}=1+\lambda(B-1)\ge B$ by (55), and $\Gamma_8=\Gamma_{24}^2$,
$\Gamma_{20}=\Gamma_{24}^3$, $\Gamma_{21}=\Gamma_{24}^4$; $\Gamma_5=c^2$, $\Gamma_6=c^4$, $\Gamma_{22}=c^4\Gamma_{24}^3$;
$N=16z_0\Gamma_{24}^5\ge16$ and $\Gamma_{15}=N^2$. By (33), (34): $l\ge u_0\ge1$ and $e\ge y_0+B-2z_0>z_0$.
By (32), $2z_0\Gamma_{26}l+2z_0B\Gamma_6=2z_0\Gamma_{24}-e-\Gamma_7<2z_0\Gamma_{24}$, so $\Gamma_{26}l\le\Gamma_{24}-1$
and $Bc^4<\Gamma_{24}$. By (36),
$T=[\Gamma_{24}-1-(\Gamma_{26}-1)l]+\lambda(B-2z_0)(\Gamma_{24}+\Gamma_8)+2z_0(B-2)\Gamma_{21}$, and the bracket is
$\ge l\ge1$; so $T\ge1$. By (35),
$S=g+l\Gamma_{24}+e\Gamma_8+4z_0\Gamma_{22}(e-z_0)+2z_0\lambda B\,\Gamma_{24}^3(1+\Gamma_{24}-2z_0c^4)$, and
$2z_0c^4<Bc^4<\Gamma_{24}$; so $S\ge1$. By (38), $R\ge(T+1)(N^2-1)\ge1$. Then $U=\Gamma_{15}w$, $Y=\Gamma_{15}s$,
$M=RY$, $\Gamma_2=MU$, $\Gamma_{23}=\Gamma_2+M$, $P=2M\Gamma_2$ are positive, and
$\Gamma_{23}>M\ge Y\ge N\ge16B$. So $\Gamma_3=B(2\Gamma_{23}-B)-1\ge1$, $C_1=5^{59}+\Delta(\Gamma_{23}-1)\ge1$,
$\Gamma_4=\Gamma_{23}C_1$, and $D_1=\Gamma_{24}+C_1(\Gamma_{23}-B)+\alpha\Gamma_3\ge1$.
$\Gamma_{25}=2R+1+C_1+\varphi$, $\Gamma_{13}=\Gamma_{25}^2$, $\Gamma_{14}=\Gamma_{23}\Gamma_{25}$, $E=i\Gamma_{13}+1$,
$\Gamma_{12}=\Gamma_{23}E$ are positive, and (50) gives $\Gamma_{11}=E^2(\Gamma_{23}^2-1)+1\ge\Gamma_{23}^2$; so
$F^2=\Gamma_{11}\ge1$ and $G=\Gamma_{23}+\Gamma_{11}(\Gamma_{11}-\Gamma_{23})\ge\Gamma_{23}$. $H=2R+1+j\Gamma_{25}$ and
$\Gamma_{10}=GH$ are positive. $K=R+1+h(P-1)\ge2$, $\Gamma_{16}=YK$, $\Gamma_{18}=PK$ are positive, and (40) gives
$\Gamma_{19}^2=1+K^2(P^2-1)\ge1$. By (46), $D=\Gamma_{25}(\Gamma_{23}-2)+\gamma(4\Gamma_{23}-5)+\Gamma_{26}w\ge1$.
Finally $oF\ge1$ makes $o,F$ nonzero of the same sign; $o$ and $F$ occur only in (17) and (47), through $F^2$ and $oF$,
so $(o,F)\mapsto(-o,-F)$ preserves the system, and then $I=D+oF\ge2$. $\Gamma_{19}$ occurs only in (40), squared.
This covers all $62$ unknowns.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:t:thresh}]
Fix $W$ recursively enumerable and not recursive, with its index parameters. For input $x$ take the $55$ products of
Lemma~\ref{B:l:countJ}, the linear equations, and for each of the $18$ conditions of Lemma~\ref{B:l:signsJ} the
three products of Lemma~\ref{B:l:pos} (for $oF\ge1$ applied to the affine form $I-D$, which equals the product
$[o\cdot F]$). This is an $H_{109}$ instance, computable from $x$. A solution gives, by Lemma~\ref{B:l:signsJ}, a
positive solution of the universal system, so $x\in W$; a positive solution gives a solution of the instance. So
$H_{109}$ is undecidable, and so is every $H_n$, $n\ge109$.
\end{proof}

\begin{remark}\label{B:r:numbers}
\emph{What each number rests on.} (1) $241=55+3\cdot62$: \cite{MT18} and Lemmas~\ref{B:l:pos}, \ref{B:l:countJ}, with
every unknown made positive separately. (2) $109=55+3\cdot18$: the same and Lemma~\ref{B:l:signsJ}. We checked the
count and the sign chase against the printed system of \cite{MT18}, not against \cite{Jones82}; both bounds are as
reliable as that transcription. (3) $107$ and $99$: Sun's system \cite[(8.10)--(8.25)]{Sun26}, $35$ equations in $47$
positive unknowns, needs $50$ products by the same bookkeeping, and a sign deduction of the same kind leaves $19$
conditions, so $107=50+3\cdot19$. Three savings (one positivity follows from (8.13), one unknown occurs
sign-symmetrically, and $L,\eta,s\ge1$ is equivalent on solutions to $L\ge2$ and $(\eta-1)(2L-2-\eta)\ge0$, which
costs one product and two sign conditions) give $99=50+3\cdot14+3+4$. This rests on an unrefereed preprint whose proof
we have not checked, and the sign deduction is only summarised here. None of these numbers is stated in
\cite{MT18,Jones82,Sun26}.
\end{remark}

\begin{question}\label{B:q:thresh}
Is $H_3$ decidable? Can $3\le\mstar\le109$ be narrowed, e.g.\ by a two-product positivity gadget or by a universal
system designed over $\ZZ$, where $u\ne0$ costs one product (Lemma~\ref{B:l:pos})?
\end{question}

\subsection{Few left unknowns}\label{B:ss:blin}

For fixed $x$, solvability of $(\sum_ix_iA_i)y=c$ holds if and only if it holds over $\QQ$ and every $\ZZ_\ell$
(Heger's criterion, \cite[Lemma~3.19]{Ganz2}); the arithmetic of $\BLIN_r$ comes from how these local conditions vary
with $x$.

\begin{proof}[Proof of Theorem~\ref{B:t:blin}(a), first part]
If $x_1A_1y=c$ then $c=A_1(x_1y)\in A_1\ZZ^N$, and conversely $x_1=1$ works. Membership in $A_1\ZZ^N$ is decided in
polynomial time by the Hermite normal form \cite{KB79}. Decidability of $\BLIN_2$ is
\cite[Proposition~3.18(2)]{Ganz2}, since a $\BLIN_2$ instance asks whether $c$ lies in the image of a bilinear map
with two left coordinates.
\end{proof}

\begin{proposition}\label{B:p:np}
$\BLIN_2$ is $\NP$-hard under polynomial-time many-one reductions, already on instances with left unknowns $(Y,U)$
consisting of the two rows $Up-Yq=0$, $Yp-3Uq=1$ and rows of the form
$(T_aU-U_aY)s+M(Yt-3Ut')=D_0$, where $T_a+U_a\sqrt3=(2+\sqrt3)^a$.
\end{proposition}

\begin{proof}
\emph{Pin.} If $Y=0$ the second row reads $-3Uq=1$, impossible. Otherwise the first row gives $(p,q)=\lambda(Y,U)$,
and the second $\lambda=1/G$ with $G=Y^2-3U^2$. Integrality gives $G\mid g:=\gcd(Y,U)$, while $g^2\mid G$; so $g=1$ and
$G=\pm1$, and $G=-1$ is impossible modulo $3$. Hence $Y+U\sqrt3=\pm\varepsilon^k$, $\varepsilon=2+\sqrt3$, $k\in\ZZ$;
conversely $(p,q)=(Y,U)$ satisfies the pin.

\emph{One row, one gcd condition.} Let $U_n$ be the $\sqrt3$-coordinate of $\varepsilon^n$, so $U_0=0$, $U_1=1$,
$U_{n+1}=4U_n-U_{n-1}$ and $U_{-n}=-U_n$. Then $T_aU-U_aY=\pm U_{k-a}$, and $\gcd(Y,3U)=1$ makes $Yt-3Ut'$ range over
$\ZZ$. So the row is solvable if and only if $\gcd(U_{k-a},M)\mid D_0$. We use strong divisibility,
$\gcd(U_m,U_n)=|U_{\gcd(m,n)}|$, valid since $\gcd(4,1)=1$, and the primitive divisor theorem: for $n\notin\{1,2,6\}$,
$U_n$ has a prime factor dividing no $U_m$ with $0<m<n$ \cite{Carmichael13,BHV01}.

\emph{Reduction from 3SAT}, after the $\NP$-completeness of simultaneous incongruences \cite{GJ79}. Give the
variables $v_1,\dots,v_n$ the first $n$ primes $q_1,\dots,q_n\ge5$. For each $j$ and $2\le a\le q_j-1$ add the row with
$M=U_{q_j}$, $D_0=1$: as $\gcd(U_{k-a},U_{q_j})$ is $U_1=1$ or $U_{q_j}$, it holds if and only if $q_j\nmid k-a$.
Together these force $k\bmod q_j\in\{0,1\}$, read as the truth value of $v_j$. For a clause $C$ on three distinct
variables $v_{j_1},v_{j_2},v_{j_3}$ with falsifying assignment $(\epsilon_1,\epsilon_2,\epsilon_3)$, let $b_C=q_{j_1}q_{j_2}q_{j_3}$, let $F_C$ be
the residue modulo $b_C$ with $F_C\equiv\epsilon_\iota\pmod{q_{j_\iota}}$, and add the row with $a=F_C$, $M=U_{b_C}$,
$D_0=\operatorname{lcm}_\iota U_{b_C/q_{j_\iota}}$. With $g=\gcd(k-F_C,b_C)$: if $g\ne b_C$ then $g$ divides
some $b_C/q$ and $U_g\mid D_0$; if $g=b_C$ then a primitive prime divisor of $U_{b_C}$ divides no $U_{b_C/q}$, so
$U_{b_C}\nmid D_0$. So the row holds if and only if $k\not\equiv F_C\pmod{b_C}$, that is, if and only if the clause is
satisfied. By the Chinese remainder theorem the instance is solvable if and only if the formula is satisfiable. Since
$q_n=O(n\log n)$, every index is $O(n^3\log^3n)$ and every $U_a$ has polynomially many digits, so the instance is
computed in polynomial time.
\end{proof}

This completes the proof of Theorem~\ref{B:t:blin}(a). The fragment of Proposition~\ref{B:p:np} is in $\NP$ (a
witness $k$ may be taken below the product of the $|(\ZZ[\sqrt3]/M)^\times|$); whether $\BLIN_2$ is in $\NP$ is open,
as the Thue branch of the procedure of \cite{Ganz2} has only Baker-type bounds.

\emph{Two gadgets for three left unknowns.} The row $x_1y_1+x_2y_2+x_3y_3=1$ forces $x$ to be primitive. Call it the
\emph{primitivity row}.

\begin{lemma}\label{B:l:deg}
Let $F_1,\dots,F_K\in\ZZ[x_1,x_2,x_3]$ be forms of degrees $a_k\ge1$ and $c\in\ZZ$. The condition ``$x$ is primitive
and $\gcd_kF_k(x)\mid c$'' is expressed by a $\BLIN_3$ instance in the left unknowns $x$, computable from the data
(with $\gcd(0,\dots,0)=0$ and $0\mid c$ meaning $c=0$).
\end{lemma}

\begin{proof}
Take the primitivity row. For each $k$ take right unknowns $v^k_\mu$ for the monomials $\mu$ of degree $a_k-1$ and the
rows $x_{i'}v^k_{x_i\nu}-x_iv^k_{x_{i'}\nu}=0$ for all $i,i'$ and all monomials $\nu$ of degree $a_k-2$. Since $x\ne0$,
these force $(v^k_{x_i\nu})_i=\lambda_\nu x$ for each $\nu$; comparing the two expressions of $v^k_{x_ix_j\rho}$ shows
that $(\lambda_{x_j\rho})_j$ is again a multiple of $x$, and by descending induction $v^k_\mu=\lambda_k\mu(x)$ with
$\lambda_k\in\QQ$. The monomials of degree $a_k-1$ of a primitive vector have $\gcd 1$, so $\lambda_k\in\ZZ$. Writing
$F_k=\sum_ix_iF_{k,i}$ with forms $F_{k,i}$ of degree $a_k-1$, add the row
$\sum_k\sum_ix_iF_{k,i}(v^k)=c$, where $F_{k,i}(v^k)$ replaces each monomial by the corresponding unknown. It reads
$\sum_k\lambda_kF_k(x)=c$, which is solvable in integers $\lambda_k$ if and only if $\gcd_kF_k(x)\mid c$.
\end{proof}

\begin{lemma}\label{B:l:cong}
Given the primitivity row, the condition ``$x\not\equiv u\,x^{(0)}\pmod{\ell^e}$ for every unit $u$'', for a prime
power $\ell^e$ and a primitive $x^{(0)}\in\ZZ^3$, is one $\BLIN_3$ row in fresh right unknowns.
\end{lemma}

\begin{proof}
Complete $x^{(0)}$ to a basis $(x^{(0)},R_1,R_2)$ of $\ZZ^3$ and let $L_0,L_1,L_2$ be the dual coordinate forms. For
primitive $x$, $x\equiv u\,x^{(0)}\pmod{\ell^e}$ for a unit $u$ if and only if $\ell^e\mid L_1(x)$ and
$\ell^e\mid L_2(x)$ (then $L_0(x)$ is a unit modulo $\ell$, as $x$ is primitive). The row
$\ell^e(x_1y_1+x_2y_2+x_3y_3)+L_1(x)y_4+L_2(x)y_5=\ell^{e-1}$ is solvable if and only if
$\gcd(\ell^e,L_1(x),L_2(x))\mid\ell^{e-1}$, that is, if and only if not both $L_i(x)$ are divisible by $\ell^e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:t:blin}(b)]
Given $G$ and $m\ne0$ (if $\deg G=0$ the problem is trivial, so assume $\deg G\ge 1$), take the primitivity row, the instance of Lemma~\ref{B:l:deg} for ``$G(x)\mid m$'', and for each
prime $\ell\mid m$, with $e=v_\ell(m)$, the rows of Lemma~\ref{B:l:cong} excluding every primitive class $x^{(0)}$
modulo $\ell^e$ with $\ell^e\nmid G(x^{(0)})$; as $G$ is homogeneous, this condition depends only on the class up to
units. A solution has $G(x)\mid m$ and $m\mid G(x)$, so $G(x)=\pm m$; conversely a primitive solution of $G(x)=\pm m$
satisfies every row. For three cubes: $k=0$ is trivial, and for $k\ne0$, $x^3+y^3+z^3=k$ is solvable if and only if
for some $g$ with $g^3\mid k$ the form $G=x_1^3+x_2^3+x_3^3$ takes the value $k/g^3$ at a primitive point, and $G$ is
odd, so $\pm$ may be dropped. For a plane curve $P(x,y)=0$ of degree $\delta$, let $P^h(z,x,y)$ be its
homogenisation and $G=z^{2\delta+1}+z\,(P^h)^2$. If $G=\pm1$ then $z=\pm1$; $z=1$ gives $1+P(x,y)^2=\pm1$, so
$P(x,y)=0$, and $z=-1$ gives $-(1+P^h(-1,x,y)^2)=\pm1$, so $P(-x,-y)=0$. Conversely an integer zero of $P$ gives
$G(1,x,y)=1$. Every solution of $G=\pm1$ is primitive.
\end{proof}

At $r=2$ the construction gives Thue equations, consistent with \cite[Proposition~3.18(2)]{Ganz2}. For $\deg G=3$,
$G=\pm m$ is a log Calabi--Yau surface, which curve-level effectivity (effective Mordell or Siegel) does not reach.

\begin{proof}[Proof of Theorem~\ref{B:t:blin}(c)]
By Matiyasevich and Robinson \cite[Theorem~1]{MR74}, every recursively enumerable $R\subseteq\NN$ has a representation
\[
  a\in R\iff\exists b\,\exists c\ \bigwedge_{\nu=1}^{n}\exists d_\nu\ \bigl[P_\nu(a,b,c)<D_\nu(a,b,c)\,d_\nu<Q_\nu(a,b,c)\bigr]
\]
with $b,c,d_\nu\in\NN$ and fixed polynomials $P_\nu,D_\nu,Q_\nu$. Take $R$ not recursive and fix $a$. Left unknowns:
$x_0$, $x_1=b$, $x_2=c$. Right unknowns: $w_\mu$ for the monomials $\mu$ in $(x_1,x_2)$ up to the largest degree
occurring, and $v_{\nu,\mu}$ for $\mu$ of degree at most $\deg D_\nu$, with $d_\nu:=v_{\nu,0}$. Rows: $x_0w_0=1$, and
for each $\mu\ne0$, with $i$ such that $\mu_i\ge1$, the rows $x_0w_\mu-x_iw_{\mu-e_i}=0$ and
$x_0v_{\nu,\mu}-x_iv_{\nu,\mu-e_i}=0$. They give $x_0=w_0=\pm1$, $w_\mu=x_0^{|\mu|+1}\mu(b,c)$ and
$v_{\nu,\mu}=x_0^{|\mu|}\mu(b,c)d_\nu$. Inequalities, all with constant coefficients: $w_0\ge1$ (so $x_0=1$),
$w_{e_1},w_{e_2}\ge0$, $d_\nu\ge0$, and $P_\nu(w)+1\le\sum_\mu D_{\nu,\mu}v_{\nu,\mu}\le Q_\nu(w)-1$, where $P_\nu(w)$
replaces each monomial of $P_\nu(a,\cdot,\cdot)$ by $w_\mu$. The solutions correspond exactly to the witnesses
$(b,c,d_1,\dots,d_n)$, so the problem is undecidable.
\end{proof}

Whether $\BLIN_2$ with such inequalities is undecidable is open: the anchor $x_0$ uses one of the left unknowns, and
the representation of \cite{MR74} needs two more.

\begin{proof}[Proof of Theorem~\ref{B:t:blin}(d)]
Given $P\in\ZZ[z_1,\dots,z_n]$, use left unknowns $x_0,x_1,\dots,x_n$ and right unknowns $w_\mu$ for the monomials of
degree $\le\deg P$, with the rows $x_0w_0=1$ and $x_0w_\mu-x_iw_{\mu-e_i}=0$ as above, and the row
$x_0\sum_\mu P_\mu w_\mu=0$. As before $w_\mu=x_0^{|\mu|+1}\mu(x)$ with $x_0=\pm1$, so the last row says
$P(x_0x_1,\dots,x_0x_n)=0$; conversely take $x_0=1$. So $P$ has an integer zero if and only if the instance is
solvable. Single equations in $11$ integer unknowns are undecidable \cite{Sun21}, so $\BLIN_{12}$ is undecidable.
\end{proof}

With the preprint \cite{Sun26} (nine unknowns) the same argument gives $\bstar\le 10$.

\begin{question}\label{B:q:blin}
Is $\BLIN_3$ decidable? Is $\BLIN_2$ in $\NP$? Is $\BLIN_2$ with constant linear inequalities on the right unknowns
decidable?
\end{question}

\providecommand{\Root}{\mathrm{Root}}
\providecommand{\LData}{\mathrm{LData}}
\providecommand{\Sub}{\mathrm{Sub}}
\providecommand{\perf}{\mathrm{perf}}
\providecommand{\Div}{\mathrm{Div}}
\providecommand{\PB}{\mathrm{PB}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\Frac}{\operatorname{Frac}}
\providecommand{\lee}{\le_{\mathrm e}}
\providecommand{\leone}{\le_{1}}
\providecommand{\Qtr}{\QQ^{\mathrm{tr}}}

\section{Hilbert's tenth problem over fields: three mechanisms and degree spectra}\label{s:fields}

The undecidability of $\HT(\QQ)$ \cite{BB} and of $\HT(\OO_K)$ for every number field $K$ \cite{KP} raises the
question whether some intrinsic property of a field (largeness, infinite ranks of abelian varieties, the absence of a
Diophantine copy of $\ZZ$, \dots) separates fields with decidable Hilbert's tenth problem from the others. This
section shows that no such cutoff exists and replaces it by three mechanisms and three independent coordinates.
The three mechanisms are \emph{transparency} (equality of $\HT$ along existentially closed extensions),
\emph{local--global transfer} (for pseudo-$S$-closed fields $\HT$ is truth-table equivalent to finitely many local data),
and \emph{residue inheritance} (a valuation with residue field $F$ forces $\HT(F)$ into $\HT(L)$). On algebraic fields we
determine the possible degrees exactly.

\subsection{Conventions}\label{C:ss:conv}
For a ring $R$, $\HT(R)$ is the set of finite systems of polynomial equations with \emph{integer} coefficients that are
solvable in $R$: the positive-existential theory of $R$ in the language $\{0,1,+,\cdot\}$ without constants. When
constants are named we write them: $\HT(R;c_1,\dots,c_k)$ allows coefficients in $\ZZ[c_1,\dots,c_k]$. The difference
matters. For instance $\HT(\CC(t))=\HT(\CC)$ is decidable (Proposition~\ref{C:p:transparency}), whereas the
decidability of $\HT(\CC(t);t)$ is a well-known open problem; $\HT(\RR(t))$ is decidable while $\HT(\RR(t);t)$ is
undecidable \cite{Denef78}, and so is $\HT(\CC(t_1,t_2);t_1,t_2)$ \cite{Kim92}.
For a field $K$, $K_0$ denotes the relative algebraic closure of the prime field in $K$ (the \emph{algebraic part}),
$\Omega$ an algebraic closure of the prime field, and
\[
\Root(K)=\{f\in\ZZ[x]: f \text{ has a root in } K\}=\Root(K_0).
\]
In a field $a\ne0$ is equivalent to $\exists w\,(aw=1)$, so $\HT(K)$ is many-one equivalent to the existential theory
$\Th_\exists(K)$. Reducibilities are $\leone,\lem,\lett,\leT$ and enumeration reducibility $\lee$; $X'$ is the jump. A
degree $\mathbf e$ is \emph{c.e.\ in and above} $\mathbf d$ (CEA$(\mathbf d)$) if it contains a set $A$ with
$D\leT A$ and $A$ c.e.\ in $D$ for $D\in\mathbf d$. $\Sub(\Qbar)$ is the space of subfields of $\Qbar$ with the
topology of $2^{\Qbar}$, homeomorphic to Cantor space \cite{Eisentraeger23}. A field is \emph{large} if every smooth
curve over it with one rational point has infinitely many; by Pop \cite{Pop96} this holds iff $K$ is existentially closed in
$K((t))$.

\subsection{Main results}

\begin{theorem}[algebraic fields]\label{C:t:envelope}
Let $K$ be an algebraic extension of $\QQ$.
\begin{enumerate}
\item $\Root(K)\leone\HT(K)\lee\Root(K)$, uniformly in $K$. Hence $\HT(K)\equiv_{\mathrm e}\Root(K)$ and
  $\Root(K)\leT\HT(K)\leone\Root(K)'$.
\item There is one truth-table functional $\Psi$ with $\HT(K)=\Psi(\Root(K))$ for every PAC field $K$ of characteristic
  $0$; for algebraic $K$ it is correct if and only if $K$ is PAC.
\item $\HT(K)\equiv_{\mathrm{tt}}\Root(K)$ for $K$ in a comeager subset of $\Sub(\Qbar)$ and for $K=\Qbar(\sigma)$ for
  $\mu_e$-almost all $\sigma\in\Gal(\Qbar/\QQ)^e$. No Turing functional computes $\HT(K)$ from $\Root(K)$ for all
  algebraic $K$; the field $\QQ$ is a witness \cite{BB}.
\end{enumerate}
\end{theorem}

\begin{theorem}[degree spectra]\label{C:t:spectra}
\begin{enumerate}
\item For every Turing degree $\mathbf d$ there is an algebraic PAC field $K$ with $\HT(K)\eqT\Root(K)\in\mathbf d$.
\item The Turing degrees (and the tt-degrees) of $\HT(K)$, $K$ a computable field, are exactly the c.e.\ degrees. Each
  is realised by a computable algebraic extension of $\FF_p$, for every $p$, and by a computable algebraic PAC field of
  characteristic $0$.
\item The pairs $(\deg_T\Root(K),\deg_T\HT(K))$ for $K$ algebraic over $\QQ$ are exactly the pairs $(\mathbf d,\mathbf e)$
  with $\mathbf e$ CEA$(\mathbf d)$. In particular there is a computable algebraic field with decidable root set and
  $1$-complete $\HT$, already $1$-complete on systems in $3$ unknowns of degree $2$; no hypothesis is needed.
\end{enumerate}
\end{theorem}

\begin{theorem}[local--global transfer]\label{C:t:psc}
Let $K$ be pseudo-$S$-closed of characteristic $0$ for a finite set $P$ of primes (Definition~\ref{C:d:psc}). Then
$\HT(K)\equiv_{\mathrm{tt}}\LData(K)$, the algebraic part together with the places of $K_0$ lying under the local
closures of $K$, uniformly in $K$. For every set $C$ of primes there is a pseudo-real-closed (hence large) field $K$
with $K_0=\QQ(\sqrt p:p\text{ prime})$, $\Root(K)$ computable and $\HT(K)\eqT C$.
\end{theorem}

\begin{theorem}[residue inheritance]\label{C:t:residue}
\begin{enumerate}
\item If $L\supseteq\QQ$ carries a valuation with residue field $\QQ$, then $\HT(\QQ)\lem\HT(L)$ by a reduction that does
  not depend on $L$. If $F$ is a number field and $L\supseteq F$ carries a valuation with residue field $F$, then
  $\HT(F)\lem\HT(L)$.
\item Consequently $\HT(L)$ is $\Sigma^0_1$-hard for $\QQ((t))$, $\QQ(t)^h$, iterated Laurent, Hahn and Puiseux series
  fields over $\QQ$ and every field between $\QQ$ and one of them, and for $\QQ(V)$ whenever $V$ is a geometrically
  integral $\QQ$-variety with a smooth rational point. For $\QQ((t))$ and $\QQ(V)$ it is $\Sigma^0_1$-complete, hence
  computably isomorphic to $\HT(\QQ)$; but $\HT(\QQ((t)))\ne\HT(\QQ)$ and $\HT(\QQ(V))\ne\HT(\QQ)$ as sets whenever
  $\dim V\ge1$ and $V(\QQ)$ is finite, and $\ZZ$ is not Diophantine in $\QQ((t))$.
\item $\HT(K(\alpha))\lem\HT(K)$ for $\alpha$ algebraic over the prime field, but there are $K\subset L$ with $[L:K]=2$
  and $\HT(K)\not\leT\HT(L)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{C:t:envelope}(1)--(2) and the genericity statements rest on classical inputs (Fried--Jarden's elementary
equivalence theory of PAC fields \cite{Fried08}, Jarden's measure theorem, Dittmann--Fehm's genericity of PAC fields
\cite{Dittmann21}), and the envelope in (1) is elementary; we regard both as folklore made explicit. The same applies to
Theorem~\ref{C:t:spectra}(1)--(2): degree spectra of algebraic fields were determined by Frolov, Kalimullin and Miller
\cite{Frolov09}, root sets of computable fields go back to Rabin \cite{Rabin60} and are compared with splitting sets in
\cite{Miller10}, and the characteristic-$p$ computation is Ax's analysis of algebraic extensions of $\FF_p$ \cite{Ax68}
combined with Lang--Weil. What we add is the exact form for $\HT$. Theorem~\ref{C:t:spectra}(3) is new; its point is
that the intermediate and top degrees are produced by \emph{orderings}, not by arithmetic. In Theorem~\ref{C:t:psc} the
decidability of the existential theory of PAC, PRC and P$p$C fields relative to their algebraic and local data is
classical in substance (Fried--Jarden, Prestel \cite{Prestel81}); the uniform tt-form and the PRC field with arbitrary $C$ are
ours. Theorem~\ref{C:t:residue} uses \cite{BB} for the hardness statements; the reduction itself is Poonen's
projective construction \cite{Poonen09} read through the valuative criterion, and the many-one form for $\QQ$ needs no
input on embedded residues (compare Anscombe--Fehm \cite{Anscombe17}).

The section is organised as follows: \S\ref{C:ss:transp} transparency and the counting obstruction;
\S\ref{C:ss:alg} algebraic fields and degrees; \S\ref{C:ss:psc} the transfer theorem; \S\ref{C:ss:residue} residue
inheritance; \S\ref{C:ss:fq} questions.

\subsection{Transparency and the three coordinates}\label{C:ss:transp}

\begin{proposition}[transparency]\label{C:p:transparency}
\begin{enumerate}
\item If $k\subseteq K\subseteq L$ and $\HT(k)=\HT(L)$, then $\HT(K)=\HT(k)$.
\item If $V$ is an integral $k$-variety with $V(k)$ Zariski dense, then $\HT(k(V))=\HT(k)$, also with constants from $k$.
  In particular $\HT(k(t_1,\dots,t_n))=\HT(k)$ for every infinite $k$.
\item If $k$ is large and $(K,v)$ is equicharacteristic henselian with residue field $k$, then $\HT(K)=\HT(k)$. The same
  holds for iterated towers of such fields, for $\Frac k[[x_1,\dots,x_n]]$ and for every field between $k$ and
  $k((x_1))\cdots((x_n))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Existential sentences go up. (2) A solution in $k(V)$ is regular on a dense open $U\subseteq V$; evaluate at a point
of $U(k)$. (3) By the existential Ax--Kochen--Ershov principle of Anscombe and Fehm \cite{Anscombe16}, the existential
theory of an equicharacteristic henselian nontrivially valued field depends only on the existential and universal theory
of its residue field; so $\HT(K)=\HT(k((t)))$, and $\HT(k((t)))=\HT(k)$ because $k$ is existentially closed in $k((t))$
\cite{Pop96}. Each field in a tower is henselian, hence large \cite{Pop10}, so induction applies, and (1) handles
intermediate fields. $\Frac k[[x_1,\dots,x_n]]$ lies between $k$ and $k((x_1))\cdots((x_n))$.
\end{proof}

So $\CC(t)$, $\RR(t)$, $\QQ_p(t)$ have decidable plain $\HT$ although they are not large (a non-isotrivial elliptic curve
over $\CC(t)$ with finite nonempty Mordell--Weil group): decidability of $\HT$ does not imply largeness. Johnson and Ye
\cite{Johnson23} give a non-large field of characteristic $0$ with decidable full theory.

\begin{proposition}[three coordinates]\label{C:p:coords}
Each of the following carries an arbitrary set $S\subseteq\NN$ into $\HT$, the other data staying computable:
\begin{enumerate}
\item the algebraic part: $S\lem\HT(\QQ(\sqrt{p_n}:n\in S))$;
\item the local part: the PRC field of Theorem~\ref{C:t:psc}, with computable $\Root$;
\item the Brauer part: let $q_n$ be the $n$-th prime $\equiv3\bmod4$, $A_n=(-1,q_n)_\QQ$ (ramified exactly at $\{2,q_n\}$),
  $C_n:x^2+y^2=q_nz^2$ its conic, and $K_S=\QQ(\prod_{n\in S}C_n)$ (direct limit of function fields of finite subproducts).
  Then $\Root(K_S)=\Root(\QQ)$ and $S\lem\HT(K_S)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $\sqrt{p_m}\in\QQ(\sqrt{p_n}:n\in S)$ iff $m\in S$ by Kummer theory. (3) Products of conics are geometrically
integral, so $\QQ$ is algebraically closed in $K_S$. By Amitsur's theorem \cite{Amitsur55}, applied one factor at a time,
the kernel of $\Br(\QQ)\to\Br(\QQ(\prod_{n\in F}C_n))$ is generated by the $[A_n]$, $n\in F$. The $[A_n]$ are independent
($[A_m]$ alone is ramified at $q_m$), and a $K_S$-point of $C_m$ is defined over a finite subproduct, so
$C_m(K_S)\ne\emptyset$ iff $m\in S$.
\end{proof}

Since there are continuum many countable fields up to isomorphism and only countably many algorithms, any criterion
must be relative, of the form ``$\HT(K)$ is equivalent to explicit data of $K$''. Proposition~\ref{C:p:coords} shows that
$\Root(K)$ is the right datum only for algebraic fields (Theorem~\ref{C:t:envelope}), and fails in each of the two
transcendental directions.

\subsection{Algebraic fields: the envelope and the PAC functional}\label{C:ss:alg}

\begin{proof}[Proof of Theorem~\ref{C:t:envelope}(1)]
$f\mapsto\{f(x)=0\}$ is a $1$-reduction. A system $\varphi$ is solvable in $K$ iff it is solvable in a finitely generated
subfield $\QQ(\alpha)\subseteq K$, i.e.\ iff there is an irreducible $g\in\Root(K)$ with $\varphi$ solvable in
$\QQ[x]/(g)$. The relation $W=\{(\varphi,g):\varphi \text{ solvable in }\QQ[x]/(g)\}$ is c.e., so
$\varphi\in\HT(K)\iff\exists g\,[g\in\Root(K)\wedge(\varphi,g)\in W]$, an enumeration reduction. A set enumeration
reducible to $X$ is c.e.\ in $X$, hence $1$-reducible to $X'$.
\end{proof}

The root set is the degree of the field: for a finite Galois $N/\QQ$ the subfields of $N$ embeddable in $K$ are the
conjugates of subfields of $K\cap N$, and $E\subseteq N$ embeds in $K$ iff the minimal polynomial of a primitive element
of $E$ lies in $\Root(K)$. So $\Root(K)$ computes the conjugacy class of $K\cap N$ for every $N$ (the embeddable subfields
of maximal degree), and choosing compatible representatives along a computable tower $N_0\subset N_1\subset\cdots$
exhausting $\Qbar$ (every representative at level $n$ extends to level $n+1$ since $\Gal(N_{n+1}/\QQ)$ maps onto
$\Gal(N_n/\QQ)$, so greedy choice suffices) yields a copy $K^\ast\subseteq\Qbar$ of $K$ with $K^\ast\leT\Root(K)$. Since
$\Root(L)\leT L$ for $L\subseteq\Qbar$, $\deg_T\Root(K)$ is the least degree of a copy of $K$ inside $\Qbar$ (compare
\cite{Frolov09}).

\begin{lemma}[locus lemma]\label{C:l:locus}
Let $K$ be a field, $V$ an affine variety over the prime field and $P\in V(K)$. Let $Z\subseteq V_\Omega$ be the
locus of $P$ over $\Omega$ (computed in a compositum of $K$ and $\Omega$). Then $Z$ is irreducible, defined over $K_0$,
$P$ is a smooth point of $Z$, and $P$ lies in no proper $\Omega$-closed subset of $Z$.
\end{lemma}

\begin{proof}
The ideal of a point is prime. $K_0$ is perfect and algebraically closed in $K$, so $K/K_0$ is regular and $K$, $\Omega$
are linearly disjoint over $K_0$; writing $g\in\Omega[x]$ as $\sum\omega_jg_j$ with $(\omega_j)$ linearly independent over
$K_0$ and $g_j\in K_0[x]$, $g(P)=0$ forces every $g_j(P)=0$, so the ideal of $Z$ is generated over $K_0$. The last
assertion is the definition of a locus, and it gives $P\notin\mathrm{Sing}(Z)$.
\end{proof}

\begin{proposition}[PAC fields, any characteristic]\label{C:p:pac}
Let $K$ be PAC. For every variety $V$ over the prime field, $V(K)\ne\emptyset$ iff $V_\Omega$ contains a nonempty
closed subvariety that is irreducible and defined over $K_0$. Consequently $\HT(K)$ depends only on the isomorphism type
of $K_0$, and for each characteristic ($0$ or $p$), $\HT(K)=\Psi(\Root(K))$ for one truth-table functional $\Psi$
independent of $K$.
\end{proposition}

\begin{proof}
If $W$ is irreducible over $\Omega$ and defined over the perfect field $K_0$, it is a geometrically integral
$K_0$-variety and has a $K$-point because $K$ is PAC. Conversely take $W=Z$ from Lemma~\ref{C:l:locus}.
An isomorphism $K_0\cong K_0'$ extends to an automorphism of $\Omega$ fixing $V$.

For the functional, let $\mathcal T(V)$ be the smallest set of reduced closed subsets of $V_\Omega$ containing
$V_{\Omega,\mathrm{red}}$ and closed under taking irreducible components and intersecting sets of at least two distinct
components of a member (with reduced structure). Every operation
other than taking a component lowers the dimension, so $\mathcal T(V)$ is finite; it is $\Gal(\Omega)$-stable and computable
(effective primary decomposition and absolute factorisation). Let $L^\ast$ be a finite Galois extension of the prime
field over which all members are defined. Querying $\Root(K)$ on primitive-element polynomials of all subfields of
$L^\ast$ determines $M:=K_0\cap L^\ast$ up to conjugacy (the embeddable subfields of maximal degree); by isomorphism
invariance we may assume $K_0\cap L^\ast=M$. Now run the search: for $Y\in\mathcal T(V)$ defined over $M$ and each
component $Y_i$ of $Y$, answer yes if $Y_i$ is defined over $M$, and otherwise recurse on
$\bigcap_{\sigma\in\Gal(L^\ast/M)}\sigma Y_i\in\mathcal T(V)$, which has smaller dimension. Yes-answers are correct by
the criterion. If $V(K)\ne\emptyset$, the locus $Z$ of a point is $\Gal(\Omega/K_0)$-stable, and this group maps onto
$\Gal(L^\ast/M)$; by induction $Z$ is contained in the current $Y$, hence in some component $Y_i$, and either $Y_i$ is
defined over $M$ or $Z$ lies in the smaller intersection. The dimension drops, and when $\dim Y_i=\dim Z$ we have
$Y_i=Z$. All queries are computed from $V$ alone.
\end{proof}

That the existential theory of a PAC field is determined by its algebraic part is classical \cite{Fried08}; we need the
uniform tt-form. In characteristic $p$, $K_0$ is determined by its Steinitz number and the imperfection degree of $K$ is
invisible to $\HT$.

\begin{proof}[Proof of Theorem~\ref{C:t:envelope}(2)--(3)]
Proposition~\ref{C:p:pac} gives correctness on PAC fields. Let $K$ be algebraic and not PAC: some nonempty geometrically
integral $W$ over $K$ has $W(K)=\emptyset$. Say $W$ is defined over $\QQ(a)$, $a\in K$ with minimal polynomial $g$, and
let $a=a_1,\dots,a_r$ be the roots of $g$ in $K$. Consider the integer system $\varphi$: ``$b_1,\dots,b_r$ are pairwise
distinct roots of $g$ (via $\prod_{i<j}(b_i-b_j)u=1$) and $x_i\in W_{b_i}$'', where $W_{b}$ is $W$ with $a$ replaced by
$b$. In $K$ the $b_i$ are a permutation of the $a_i$, so some $x_i$ lies in $W(K)=\emptyset$, and $\varphi\notin\HT(K)$.
But $\{(a_1,\dots,a_r)\}\times\prod_iW_{a_i}\times\{u_0\}$ (with $u_0=\prod_{i<j}(a_i-a_j)^{-1}\in K$) is a geometrically
integral subvariety of $V_\varphi$ defined over $K$, so
$\Psi$ answers yes (the search of Proposition~\ref{C:p:pac} answers yes exactly when such a subvariety exists).
(3): the PAC fields form a dense $G_\delta$ in $\Sub(\Qbar)$ \cite{Dittmann21}, and $\Qbar(\sigma)$ is PAC for almost all
$\sigma$ (Jarden's theorem, \cite{Fried08}). By \cite{BB}, $\HT(\QQ)$ is $\Sigma^0_1$-complete while $\Root(\QQ)$ is
computable, so no functional works for all algebraic $K$.
\end{proof}

\begin{remark}\label{C:r:generic}
More is true on the generic side. For $K$ in a comeager set, and for $\Qbar(\sigma)$ with $\sigma$ $\mu_e$-random,
$\HT(K)$ is not computable and computes no fixed non-computable set (the cone above a non-computable set is meagre, and
null by Sacks' theorem; $\Root(\Qbar(\sigma))\leT\sigma$). For random $\sigma$, $\HT(\Qbar(\sigma))$ computes the
Bernoulli$(2^{-e})$-random sequence $([\sqrt{p_n}\in\Qbar(\sigma)])_n$. In particular $\ZZ$ is not Diophantine in such
fields; non-definability of $\ZZ$ for comeager $K$ is due to Eisentr\"ager--Miller--Springer--Westrick
\cite{Eisentraeger23} and Dittmann--Fehm \cite{Dittmann21}. The ``wild'' fields with $\HT(K)\not\eqT\Root(K)$ form a
meagre null set containing $\QQ$ \cite{BB}. Tameness does not imply PAC: $\Qbar\cap\RR$ has decidable $\HT$.
\end{remark}

\subsection{Degree spectra}

\begin{proof}[Proof of Theorem~\ref{C:t:spectra}(1)]
Given $D\subseteq\NN$ we build number fields $\QQ=K_0\subseteq K_1\subseteq\cdots$ and finite sets $R_s\subseteq\ZZ[x]$
of forbidden polynomials, keeping the invariant that no $g\in R_s$ has a root in $K_s$. Dovetail three kinds of task, each
recurring infinitely often. \emph{Point step} for an absolutely irreducible $f\in K_s[X,Y]$: let $F$ be the splitting
field over $K_s$ of $\prod_{g\in R_s}g$; Hilbert sets of $F$ contain Hilbert sets of $K_s$ \cite{Fried08},
so search for a new $x\in K_s$ with $f(x,Y)$ irreducible over $F$, and adjoin a root $y$. Then $K_s(y)\cap F=K_s$, so no
forbidden polynomial acquires a root. \emph{Decision step} for $g\in\ZZ[x]$: if $g$ has no root in $K_s$, forbid it.
\emph{Coding step} for $e$: pick a new prime $q$ with $\sqrt q\notin K_s$ and $K_s(\sqrt q)$ containing no root of a
forbidden polynomial; adjoin $\sqrt q$ if $e\in D$, forbid $x^2-q$ otherwise. The union $K_D$ is PAC by the plane-curve
criterion for PAC fields \cite{Fried08}; $\Root(K_D)\leT D$ because each $g$ is settled at its decision step; and
$D\leT\Root(K_D)$ by rerunning the construction with oracle $\Root(K_D)$ and reading $e\in D$ iff $x^2-q\in\Root(K_D)$.
Proposition~\ref{C:p:pac} gives $\HT(K_D)\eqT\Root(K_D)$.
\end{proof}

For (2) we use that $\HT$ of a computable domain $R$ is closed under positive Boolean combinations: conjunction is union
of systems with renamed variables, disjunction is the system of all products $f\cdot g$, and $1=0$, $0=0$ are the
constants. Hence $\HT(R)\equiv_m\PB(\HT(R))$, where $\PB(A)$ is the set of true positive Boolean formulas in atoms
$k\in A$; and $\HT(R)$ is a cylinder (pad with $y=0$), so $\lem$ and $\leone$ coincide on it. Therefore $\HT(R)\lem\HT(S)$
iff $\HT(R)\le_{\mathrm{ptt}}\HT(S)$ for computable domains.

\begin{proposition}[algebraic extensions of $\FF_p$]\label{C:p:steinitz}
There is a computable map $\varphi\mapsto(n_1,\dots,n_r)$ such that for every infinite Steinitz number $N$,
$\varphi\in\HT(\FF_p^{(N)})$ iff $n_i\mid N$ for some $i$. Hence $\HT(\FF_p^{(N)})\equiv_{\mathrm{ptt}}\Div(N)$. For
$A\subseteq\NN$ and $N_A=\prod_{k\in A}\ell_{2k}\prod_k\ell_{2k+1}$ ($\ell_j$ the $j$-th prime),
$\HT(\FF_p^{(N_A)})\equiv_{\mathrm{ptt}}A$ and $\HT(\FF_p^{(N_A)})\equiv_1\PB(A)$; if $A$ is c.e.\ the field is computably
presentable.
\end{proposition}

\begin{proof}
Let $\mathcal C$ be the Frobenius-stable finite set of the proof of Proposition~\ref{C:p:pac} for the variety $V$ of
$\varphi$ mod $p$, and $d_Z$ the length of the Frobenius orbit of an irreducible $Z\in\mathcal C$. As in that proof, if
$V(F)\ne\emptyset$ for an algebraic extension $F$ of $\FF_p$, some irreducible $Z\in\mathcal C$ is $\Gal(F)$-stable, hence
defined over $F$ and geometrically irreducible. By Lang--Weil with computable constants \cite{Lang54,Cafure06},
$Z(\FF_{p^n})\ne\emptyset$ for $p^n>q_0$, $q_0$ computable. So for $n\ge n_0$, $V(\FF_{p^n})\ne\emptyset$ iff some
$d_Z\mid n$; list these $d_Z$ and the finitely many $n<n_0$ with $V(\FF_{p^n})\ne\emptyset$. If $d_Z\mid N$ with $N$
infinite, some multiple $d_Zm\ge n_0$ divides $N$. The lower bound uses polynomials irreducible mod $p$ of degree $n$.
$\Div(N_A)$ is conjunctively reducible to $A$ and $k\mapsto\ell_{2k}$ reduces $A$ to it. A computable presentation: in a
presentation of $\overline{\FF}_p$ with computable degree, $\{x:\deg x\in\Div(N_A)\}$ is c.e.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:spectra}(2)]
$\HT(K)$ is c.e.\ for computable $K$. Conversely Proposition~\ref{C:p:steinitz} realises every c.e.\ ptt-degree, hence
every c.e.\ Turing and tt-degree. For characteristic $0$, run the proof of (1) with $D=\emptyset$, replacing the coding
step for $e$ by forbidding the minimal polynomial $g_e$ of a cyclic field $Q_e$ of new prime degree
$\ell_e>[K_s:\QQ]$. The resulting PAC field $T$ has decidable root set and $Q_e\not\subseteq T$. Put $K_A=T\cdot\prod_{e\in A}Q_e$.
Then $TQ_G/T$ is cyclic of order $\prod_{e\in G}\ell_e$ for finite $G$, $g_e$ has a root in $K_A$ iff $e\in A$, and for a
Galois $M$ containing the fields of definition of $\mathcal T(V)$, $M\cap K_A\subseteq TQ_{A\cap B_M}$ with
$B_M=\{e:\ell_e\le[M:\QQ]\}$. Since $T$ and $M$ are linearly disjoint over $T\cap M$, membership in $TQ_H$ is decidable, and
the PAC criterion becomes a positive tt-condition on $A\cap B_M$. Algebraic extensions of PAC fields are PAC
\cite{Fried08}.
\end{proof}

\begin{remark}\label{C:r:post}
So Post's problem has a positive answer for $\HT$: there are computable fields with $\HT$ undecidable and incomplete,
Turing-incomparable pairs, minimal pairs, and so on. An algebraic field $K$ with $\emptyset'\not\leT\HT(K)$ has no Diophantine model of
$(\ZZ,+,\cdot)$, even with parameters: such a model would give $\HT(\ZZ)\lem\Th_\exists(K,a)\lem\HT(K)$, the parameters
$a$ being algebraic and removable (Proposition~\ref{C:p:params}). For non-algebraic fields only the parameter-free statement holds: $\HT(\QQ^{\mathrm{rc}}(t))$
is decidable (Proposition~\ref{C:p:transparency}) while $\ZZ$ is Diophantine in $\QQ^{\mathrm{rc}}(t)$ with the parameter
$t$ \cite{Denef78}. Taking $A$ the halting set in Proposition~\ref{C:p:steinitz} gives a computable pseudo-finite field of
characteristic $p$ with $1$-complete $\HT$, every fragment of bounded degree and number of variables decidable (being
finite modulo $p$), and no interpretation of $\ZZ$ with parameters (its theory is simple).
\end{remark}

\subsection{The full CEA interval}

By Theorem~\ref{C:t:envelope}(1), $\deg\HT(K)$ is CEA$(\deg\Root(K))$ for algebraic $K$. The bottom is realised by PAC
fields. The top over $\mathbf 0$ is realised by $\QQ$ \cite{BB}. We now realise everything, unconditionally, using
orderings. Let $\Qtr$ be the field of totally real algebraic numbers; it is PRC \cite{Pop96}, algebraic extensions of PRC
fields are PRC \cite{Prestel81}, and $\Gal(\Qbar/\Qtr)$ is the closed normal subgroup generated by the complex conjugations.
In a PRC field $a\ne0$ is a sum of two squares iff $a>0$ in every ordering (the conic $x_1^2+x_2^2=a$ is smooth).
Let $r_n=\sqrt{p_n}\in\Qtr$.

\begin{lemma}\label{C:l:killer}
(a) For a number field $M$, membership in $\Qtr M$ is decidable uniformly. (b) Let $E\ni r_n$ be a number field,
$G\supseteq E$ finite Galois over $\QQ$ and $q>[G:\QQ]$ prime. One can compute $g\in E[x]$ of degree $2q$ with
$\Gal(g/G)\cong S_{2q}$ such that at each real place $v$ of $E$, $g^v$ has a real root iff $v(r_n)>0$, and then also a
non-real one. (c) Assuming $E$ has a real place $v$ with $v(r_n)>0$, for every field $E\subseteq F\subseteq\Qtr G$ and
root $\beta$ of $g$, every $\alpha\in F(\beta)$ of degree $<2q$ over $\QQ$ lies in $F$.
\end{lemma}

\begin{proof}
(a) For $N$ the Galois closure of $M(\alpha)$, the restriction of $\Gal(\Qbar/\Qtr)$ to $N$ is the normal subgroup $C$
generated by complex conjugations, and $\alpha\in\Qtr M$ iff $C\cap\Gal(N/M)$ fixes $\alpha$ (since $M\subseteq N$,
restriction commutes with intersection by the modular law). (b) Take $g=x^{2q}+sx-r_n$ with $s\in\QQ$ small: the cover
$x\mapsto(r_n-x^{2q})/x$ has monodromy containing a $(2q-1)$-cycle and a transposition, hence $S_{2q}$; Hilbert
irreducibility over $G$ and the openness of the sign conditions at $s=0$ give $s$, and the search is effective.
(c) Let $N_g$ be the splitting field of $g$ over $E$; $N_g\cap G=E$, so $\Gal(N_gG/E)=S_{2q}\times\Gal(G/E)$. At a real
place with $v(r_n)>0$ the complex conjugations over $v$ form a class $\kappa\times\{\tau\text{-class}\}$ with $\kappa$ a
class of non-trivial involutions; take $c=(c_N,\tau)$, $c'=(c_N',\tau)$ with $c_N\ne c_N'$ in $\kappa$. Then $cc'$ is
the restriction of an element of $\Gal(\Qbar/\Qtr G)$ that acts non-trivially on $N_g$. So $N_g\not\subseteq\Qtr G$,
$N_g\cap\Qtr G\subseteq E(\sqrt{\mathrm{disc}\,g})$ and $\Gal(g/F)\supseteq A_{2q}$, which is primitive: $F(\beta)/F$ has
no intermediate field, and an $\alpha$ of degree $<2q$ has $[F(\alpha):F]<2q$, so $\alpha\in F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:spectra}(3) for $\mathbf d=\mathbf 0$]
Let $A$ be an infinite c.e.\ set (every c.e.\ degree contains one), enumerated one element per stage. Put $F_0=\Qtr$,
$M_0=\QQ$, $G_0=\QQ$, $q_0=1$. When $n$ enters $A$ at stage $s$, let
$E_s=M_{s-1}(r_n)$, $G_s$ the Galois closure of $E_sG_{s-1}$, $q_s>\max([G_s:\QQ],2q_{s-1})$, $g_s$ as in
Lemma~\ref{C:l:killer}(b), $M_s=E_s(\beta_s)$, $F_s=\Qtr M_s$; let $K_A=\bigcup_sF_s$. The ordering of $\Qtr$ making all
$r_m>0$ extends inductively to every $F_s$, so $E_s$ has a real place with $r_n>0$ and Lemma~\ref{C:l:killer}(c) applies.
\emph{Root set:} given $\alpha$ of
degree $D$, wait until $2q_s>D$ for all later stages ($s^\ast=\lceil\log_2 D\rceil$); by Lemma~\ref{C:l:killer}(c) $\alpha\in K_A$ iff $\alpha\in F_{s^\ast}$,
decidable by (a). So $K_A$ is computable with decidable $\Root$, and PRC. \emph{Orderings:} an ordering of $F_{s-1}$
extends to $F_s$ iff $g_s$ has a root in its real closure, iff $r_{n_s}>0$ there. Orderings of $\Qtr$ realise every sign
vector on $(r_n)$, so the orderings of $K_A$ are those with $r_n>0$ for all $n\in A$, and for $m\notin A$ both signs of
$r_m$ occur. \emph{Lower bound:} $n\in A$ iff $K_A\models\exists y,x_1,x_2\,(y^2=p_n\wedge y=x_1^2+x_2^2)$, an integer
system in $3$ unknowns of degree $2$. \emph{Upper bound:} by Theorem~\ref{C:t:psc} it suffices to compute $\LData(K_A)$ from
$A$: a real place $w$ of a finite $M\subseteq F_{s_0}$ extends to $K_A$ iff some real embedding of
$M_{s_0}M(r_n:n\le N_0)$ over $w$ has $r_n>0$ for $n\in A\cap[0,N_0]$, where $p_n$ is unramified in $M_{s_0}M$ for
$n>N_0$ (the $r_n$, $n>N_0$, are then free by linear disjointness). With $A$ the halting set this gives the computable field
with decidable root set and $1$-complete $\HT_{3,2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:spectra}(3), general $\mathbf d$]
Let $D\in\mathbf d$ and $A$ be an infinite set c.e.\ in $D$ with $D\leT A$. Inductively pick a computable sequence of odd
primes $u_0<u_1<\cdots$ with $u_k\equiv2\bmod u_m$ for all $m<k$ (Dirichlet's theorem), so $u_m\nmid u_k-1$ for all
$m\ne k$. Let $\rho_m$ be the real root of $x^{u_m}-2$, and run the $\mathbf d=\mathbf 0$ construction relative to $D$
over $F_0=\Qtr(\rho_m:m\in D)$, putting $F_s=F_{s-1}(\beta_s)$ and $K=\bigcup_sF_s$. For any finite $I\subseteq D$,
$R_I=\QQ(\zeta_{u_m},\rho_m:m\in I)$ is a solvable Galois extension of $\QQ$, while $A_{2q_s}$ ($2q_s\ge6$) is simple
non-abelian; hence $A_{2q_s}$ remains contained in $\Gal(g_s/\Qtr G_s R_I)$ and Lemma~\ref{C:l:killer}(c) persists.
\emph{Root set $\leT D$:} given $\alpha$ of degree $D_0$, take $s^\ast$ with $2q_s>D_0$ for $s>s^\ast$, so
$\alpha\in K\iff\alpha\in F_{s^\ast}$. Let $N_0$ be the Galois closure of $M_{s^\ast}(\alpha)$ and choose $m_0$ with
$u_m>[N_0:\QQ]$ for all $m>m_0$. Put $L_0=M_{s^\ast}(\rho_m:m\in D\cap[0,m_0])$. For any finite
$I_1\subseteq D\cap(m_0,\infty)$ and $N_1=N_0\cdot\prod_{m\in I_1}\QQ(\zeta_{u_m},\rho_m)$, our degree and congruence
conditions give $\Gal(N_1/N_0\cdot\QQ(\zeta_{u_m}:m\in I_1))\cong\prod_{m\in I_1}\ZZ/u_m\ZZ$. Hence every embedding
$N_0\hookrightarrow\CC$ extends to $N_1\hookrightarrow\CC$ fixing all $\rho_m$ ($m\in I_1$), so every complex conjugation
of $N_0$ lifts to a complex conjugation of $N_1$ fixing $L_0(\rho_m:m\in I_1)$. Thus
$\alpha\in\Qtr L_0(\rho_m:m\in I_1)$ forces $\alpha\in\Qtr L_0$, decidable from $D$ by Lemma~\ref{C:l:killer}(a).
\emph{$D\leT\Root(K)$:} if $m\notin D$, let $s^\ast$ be maximal with $2q_{s^\ast}<u_m$ (equality is impossible since $u_m$
is odd). Then $x^{u_m}-2$ has a root in $K$ iff it has one in $F_{s^\ast}$; since $2q_s<u_m$ for $s\le s^\ast$, $u_m$ does
not divide the degree of the Galois closure of $M_{s^\ast}$, nor $u_k(u_k-1)$ for $k\ne m$. So for any finite
$I\subseteq D$, $\Gal(C_m(\rho_m)/C_m)\cong\ZZ/u_m\ZZ$ where
$C_m=N_{M_{s^\ast}}\cdot\QQ(\zeta_{u_m})\cdot\prod_{k\in I}\QQ(\zeta_{u_k},\rho_k)$. For a complex conjugation $\tau$
fixing $\rho_m$ and a generator $a$ of $\Gal(C_m(\rho_m)/C_m)$, $(a\tau a^{-1})\tau=a^2$ is a non-trivial element in the
subgroup generated by complex conjugations that fixes $C_m$ while moving every root of $x^{u_m}-2$. Hence
$x^{u_m}-2\in\Root(K)\iff m\in D$, so $\Root(K)\eqT D$. \emph{Degree of $\HT(K)$:} as in the $\mathbf d=\mathbf 0$ case,
$A\lem\HT(K)$; for $\LData(K)\leT A$, the odd-degree extensions $\QQ(\rho_m)$ ($m\in D\setminus[0,m_0]$) are linearly
disjoint from the $2$-extension $\QQ(\sqrt{p_n}:n>N_0)$ over $L_0M$ and each has a unique real embedding, so the same
finite-window test computes $\LData(K)$ from $D\oplus A\eqT A$. Hence $\HT(K)\eqT A$.
\end{proof}

For non-algebraic fields the CEA constraint disappears, and the precise boundary is finite generation over $K_0$.

\begin{proposition}\label{C:p:fgK0}
(1) If $K$ is finitely generated over $K_0$ (characteristic $0$), then $\Root(K)\leone\HT(K)\lee\Root(K)$.
(2) Let $r$ be prime and $p_1<p_2<\cdots$ primes with $p_n\equiv1\bmod4$, $(r/p_n)=-1$, $(p_n/p_m)=1$ for $n\ne m$. For
$X\subseteq\NN$ let $K_X=\QQ(t)(\sqrt{rt^2+p_n}:n\in X)$. Then $\Root(K_X)$ is computable and $n\in X$ iff
$K_X\models\exists x,y\,(y^2=rx^2+p_n)$; $\HT(K_X)\equiv_{\mathrm e}X$.
\end{proposition}

\begin{proof}
(1) Write $K=K_0(V_0)$ with $V_0$ defined over a number field $M\subseteq K_0$. Solvability in $K$ of a system is, for some
degree bound $b$, an existential statement over $(K_0,\bar a)$ about coefficients of numerators and denominators modulo a
Gr\"obner basis of $V_0$; remove the parameters $\bar a$ (Proposition~\ref{C:p:params}) and apply
Theorem~\ref{C:t:envelope}(1). (2) The polynomials $rt^2+p_n$ are coprime squarefree non-squares, so $\QQ$ is
algebraically closed in $K_X$. If $m\notin X$ and the conic $C_m$ had a $K_X$-point, the class $(r,p_m)\in\Br(\QQ)$ would die
in $\QQ(C_F)$, $C_F$ the curve with function field $\QQ(t)(\sqrt{rt^2+p_n}:n\in F)$, $F\subseteq X$ finite. At the closed
point over $t=p_m$ the residue field lies in $\QQ(\sqrt{rp_m^2+p_n}:n\in F)$, and $rp_m^2+p_n\equiv p_n$ is a non-zero
square mod $p_m$, so this residue field has a place of degree $1$ over $p_m$ where $(r,p_m)$ has invariant $1/2$
($(r/p_m)=-1$). This contradicts specialisation of Brauer classes at a regular point. The upper bound holds because each
$\QQ(C_F)$ is computable uniformly in $F$.
\end{proof}

\subsection{Local--global transfer}\label{C:ss:psc}

\begin{definition}\label{C:d:psc}
Let $K$ have characteristic $0$ and let $P$ be a finite set of primes. The \emph{local closures} of $K$ are its real
closures and the $p$-adic closures, $p\in P$, at $p$-valuations of $p$-rank one (residue field $\FF_p$, $v(p)$ the least
positive value). $K$ is \emph{pseudo-$S$-closed} (PSC) if every geometrically integral $K$-variety with a smooth point in
every local closure has a $K$-point. PAC, PRC and P$p$C fields, real closed fields, $p$-adically closed fields of $p$-rank
one, and the fields $\QQ^{\mathrm{tot},S}$ \cite{Pop96} are PSC. $\LData(K)$ is the set of true sentences
$\exists\alpha_1,\dots,\alpha_m\,(\bigwedge f(\alpha_i)=0\wedge\bigwedge_{i<j}\alpha_i\ne\alpha_j\wedge
\bigwedge\mathrm{Pos}(g_{ij}(\alpha_i))\wedge\bigwedge\mathrm{Int}_{p_k}(h_{ik}(\alpha_i)))$, with
$f\in\ZZ[x]$, $g_{ij},h_{ik}\in\QQ[x]$, $p_k\in P$ (where for $h(x)=\tilde h(x)/d$, $d\in\ZZ_{>0}$, $\mathrm{Int}_p(h(\alpha))$ abbreviates $\exists z\,(dz=\tilde h(\alpha)\wedge\mathrm{Int}_p(z))$ and similarly for $\mathrm{Pos}$), where
\[
\mathrm{Pos}(a):\ a\ne0\wedge\exists x\,(a=x_1^2+\dots+x_4^2),\qquad
\mathrm{Int}_p(a):\ \exists x,y\,(y^2-u_px^2=1+pa^2),
\]
and $u_p$ is a positive integer which is a non-square unit at $p$ (with $u_2\equiv5\bmod8$ if $p=2$, so $\QQ_p(\sqrt{u_p})/\QQ_p$ is unramified) and $\equiv1$ modulo $q$ (modulo $8$ if $q=2$) for every
$q\in P\setminus\{p\}$.
\end{definition}

\begin{lemma}\label{C:l:posint}
Let $K$ be PSC and $a\in K$. Then $K\models\mathrm{Pos}(a)$ iff $a\ne0$ is positive in every ordering of $K$, and
$K\models\mathrm{Int}_p(a)$ iff $v(a)\ge0$ for every $p$-valuation $v$ of $p$-rank one.
\end{lemma}

\begin{proof}
For $\mathrm{Pos}$: the quadric $\sum x_i^2=a$ is smooth and geometrically integral, has real points where $a>0$, and
has $p$-adic points always (every element of $\QQ_p$ is a sum of four squares, a first-order fact). For $\mathrm{Int}_p$,
if $v(a)\ge0$ for all such $v$, the conic $y^2-u_px^2=d$, $d=1+pa^2$, has points in all real closures ($u_p>0$), at
$q$-adic closures ($u_p$ a square) and at $p$-adic closures ($v(d)=0$, and units are norms from the unramified quadratic
extension); if $d=0$ take $x=y=0$. Conversely if $v(a)<0$, then $v(d)=v(p)+2v(a)\notin2vK_v$ while norms from the
unramified extension have even value. Both transfer from $\QQ_p$ to the $p$-adic closure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:psc}, first part]
For a local closure $K_s$, $A_s=K_s\cap\Qbar$ is real closed, resp.\ $p$-adically closed of $p$-rank one (its value
group is $\ZZ\cdot v(p)$ inside the $\ZZ$-group $vK_s$), and $A_s\preceq K_s$ by Tarski, resp.\ Macintyre's model
completeness \cite{Macintyre76}. Hence for a $K_0$-variety $W$, $W^{\mathrm{sm}}(K_s)\ne\emptyset$ iff
$W^{\mathrm{sm}}(A_s)\ne\emptyset$, and $A_s$ is the closure of $K_0$ at the restricted place $\xi$. With
Lemma~\ref{C:l:locus} this gives: $V(K)\ne\emptyset$ iff some $W\subseteq V_{\Qbar}$, irreducible and defined over
$K_0$, has $W^{\mathrm{sm}}(A_\xi)\ne\emptyset$ for all places $\xi$ of $K_0$ under local closures of $K$. The decision procedure is that of Proposition~\ref{C:p:pac} (with $\mathcal T(V)$ also closed under taking
$\mathrm{Sing}$ of irreducible members, which still lowers dimension) with two changes. First, the type of $(K_0\cap L^\ast,\ \text{places})$
is read from $\LData$: for a subfield $M\subseteq L^\ast$ of maximal embeddable degree with primitive element of minimal
polynomial $f$, and a set $Y'$ of local places of $M$, choose by weak approximation $b,c_p\in M$ positive (integral)
exactly at the places in $Y'$; the number of roots $\beta$ of $f$ in $K$ whose place-set is contained in $Y'$ is read from
sentences of $\LData$, and M\"obius inversion gives the exact place-sets. Second, when a component $Y_i$ is defined over
$M$, test $Y_i^{\mathrm{sm}}(A_\xi)\ne\emptyset$ at the relevant places (Tarski; decidability of $\Th(\QQ_p)$ with algebraic
parameters); if the test fails, recurse on $\mathrm{Sing}(Y_i)$, which contains the locus of every $K$-point of $Y_i$ by
Lemma~\ref{C:l:locus}. All queries are fixed by $V$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:psc}, second part]
Let $E=\QQ(\sqrt p:p\text{ prime})$, $\xi_\emptyset$ the ordering making every $\sqrt p$ positive and $\xi_C$ the one
making $\sqrt p$ negative exactly for $p\in C$. By the standard generic-point construction \cite{Prestel81} there is a
PRC field $K$, regular over $E$, whose orderings restrict to exactly $\{\xi_\emptyset,\xi_C\}$: first adjoin generic points
of the quadrics $\sum a_ix_i^2+a_1x_{k+1}^2=1$ for all tuples with some $a_i>_\xi0$ at each $\xi\in X$ (these kill every
other ordering, separated by Harrison sets, and every $\xi\in X$ extends), then dovetail generic points of all
geometrically integral varieties with smooth points in all real closures. $K_0=E$ and $\Root(E)$ is computable. By
Lemma~\ref{C:l:posint}, $p\notin C$ iff $K\models\exists\alpha\,(\alpha^2=p\wedge\mathrm{Pos}(\alpha))$, so $C\leT\HT(K)$;
and $\LData(K)$ is computable from $C$, so $\HT(K)\leT C$.
\end{proof}

This refutes, unconditionally, ``large $\Rightarrow$ $\HT\leT\Root$'', ``PRC $\Rightarrow$ $\HT\eqT\Root$'' and
``$\HT\leT\Root'$'' for non-algebraic fields. PAC fields cannot do this (Proposition~\ref{C:p:pac}); the orderings carry the
information. For algebraic PSC $K$ we only know $\LData(K)\leT\Root(K)'$. In mixed characteristic no law
$\HT(K)\leT\HT(\text{residue})\oplus\Root(K)$ holds (Dittmann \cite{Dittmann25}).

\begin{remark}[constants]\label{C:r:constants}
For a PAC field $K$ over a finitely generated field $E$ with constants from $E$ named, $\HT(K;E)\eqT\Root_E(K)$ when $K/E$
is separable (add the $K_E$-hull of a subvariety to the search tree). Without separability this fails: with
$A=\FF_p(s,z,w)$, $t=w^p-sz^p$, $E=\FF_p(s,t)$, $K_2$ PAC regular over $A$ and $K_1$ PAC regular over $E'=A\cap E^{\mathrm{alg}}$,
both have the same $\Root_E$, but $\exists z,w\,(w^p-sz^p=t)$ holds in $K_2$ and fails in $K_1$: a solution in $K_1$ would
make $1,s,t$ linearly dependent over $K_1^p$, hence over $E'^p$ by linear disjointness, and substituting $t=w^p-sz^p$ in $A$
would put $z,w$ in $E'$, contradicting $\mathrm{tr.deg}_EA=1$.
\end{remark}

\subsection{Residue inheritance}\label{C:ss:residue}

\begin{proposition}[algebraic parameters]\label{C:p:params}
Let $a\in K^n$ be algebraic over the prime field. Then $\Th_\exists(K,a)\lem\Th_\exists(K)$ (not uniformly in $K$).
\end{proposition}

\begin{proof}
Write $a=g(\theta)$ with $\theta$ of minimal polynomial $h$, and let $R$ be the roots of $h$ in $K$. If the existential
type $\mathrm{tp}(\theta)$ is contained in $\mathrm{tp}(\theta')$ for $\theta'\in R$, then they are equal: compactness gives
$K\preceq K^\ast$ and an embedding $K\to K^\ast$ sending $\theta$ to $\theta'$, which permutes $R$ (the roots of $h$ in $K^\ast$),
and following the cycle through $\theta$ gives equality. So for each root $\theta_j$ with a different type there is an
existential $\psi_j\in\mathrm{tp}(\theta)\setminus\mathrm{tp}(\theta_j)$, and $K\models\varphi(g(\theta))$ iff
$K\models\exists x\,(h(x)=0\wedge\bigwedge_j\psi_j(x)\wedge\varphi(g(x)))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:residue}]
(1) Let $F$ be a number field with primitive element $\theta$ and $L\supseteq F$ with a valuation $w$ whose residue map
induces $F\cong Lw$; $w$ is trivial on $F$. Poonen \cite{Poonen09} gives an algorithm which, for an affine $F$-variety $U$
with projective closure $X$, constructs a projective $F$-variety $Y$ and a morphism $\pi:Y\to X$ with $\pi(Y(F))=U(F)$.
By the valuative criterion of properness (valid for arbitrary valuation rings) $Y(L)=Y(\OO_w)$, and reduction gives a
point of $Y(Lw)=Y(F)$; so $Y(L)\ne\emptyset$ iff $Y(F)\ne\emptyset$ iff $U(F)\ne\emptyset$. ``$Y$ has an $L$-point'' is an
existential sentence with the constant $\theta$ (a disjunction over affine charts). For $F=\QQ$ there is no constant and
the reduction is uniform; in general remove $\theta$ by Proposition~\ref{C:p:params}.

(2) $\QQ((t))$, $\QQ(t)^h$, iterated Laurent, Hahn and Puiseux series fields carry valuations with residue field $\QQ$,
which restrict to every intermediate field containing $\QQ$. For $V$ with a smooth point $P\in V(\QQ)$, the completed
local ring is $\QQ[[x_1,\dots,x_n]]$ and $\QQ(V)\hookrightarrow\QQ((x_1))\cdots((x_n))$, whose composite valuation has
residue field $\QQ$. By (1) and \cite{BB} all these $\HT$ are $\Sigma^0_1$-hard. $\HT(\QQ(V))$ is c.e.\ since $\QQ(V)$ is
computable. $\HT(\QQ((t)))$ is c.e.: a solution in $\QQ((t))$ is $t^{-k}y'$ with $y'\in\QQ[[t]]^n$, and by strong Artin
approximation with a computable bound \cite{Artin69,Becker79} the scaled system is solvable in $\QQ[[t]]$ iff it is solvable
modulo $t^{N}$, i.e.\ iff a finite system over $\QQ$ is solvable (Proposition~\ref{C:p:powerseries}). Both sets are therefore
$1$-complete and computably isomorphic to $\HT(\QQ)$ (Myhill). They differ from $\HT(\QQ)$ as sets: for $\QQ((t))$, if $C$
is a smooth affine curve over $\QQ$ with $C(\QQ)$ finite and nonempty, then $C\setminus C(\QQ)$ has no rational point,
but has $\QQ((t))$-points by Hensel's lemma near a removed point; for $\QQ(V)$ with $\dim V\ge1$ and $V(\QQ)$ finite,
pass to an affine open $V_0\subseteq V$ containing the smooth rational point, and the existential condition
$x\in V_0\wedge\bigwedge_{P\in V_0(\QQ)}x\ne P$ (equivalent to an integer system) has no $\QQ$-solution but is satisfied
by the generic point in $\QQ(V)$. By Fehm
\cite{Fehm10}, a perfect large field has no existentially definable infinite proper subfield, so neither $\QQ$ nor $\ZZ$ is
Diophantine in $\QQ((t))$, which is large (henselian fields are large \cite{Pop10}).

(3) Going down: Weil restriction along $K(\alpha)=K[x]/(g)$ reduces $\HT(K(\alpha))$ to $\Th_\exists$ of $K$ with the
coefficients of $g$, algebraic over the prime field, as constants; apply Proposition~\ref{C:p:params}. Going up: let
$S\not\leT\emptyset'$ be a set of primes, $\varepsilon_p=1$ for $p\in S$ and $-1$ otherwise,
$K=\QQ(\sqrt{\varepsilon_pp}:p)$ and $L=K(i)=\QQ(i,\sqrt p:p)$. $L$ is computable, so $\HT(L)$ is c.e.; $p$ is a square
in $K$ iff $p\in S$ by Kummer theory, and $-1$ is not, so $[L:K]=2$. If $\HT(K)\leT\HT(L)\leT\emptyset'$ then
$S\leT\emptyset'$.
\end{proof}

So undecidability passes down to subfields of number fields, every finitely generated field of characteristic $0$ with a
smooth rational point on its model over $\QQ$ is $\Sigma^0_1$-complete, and hardness of all finitely generated fields of
characteristic $0$ reduces to number fields (for $K=F(V)$ and a number field $F'$ over which $V$ has a smooth point,
$\HT(F')\lem\HT(F'(V))\lem\HT(K)$). For $\QQ((t))$, $\HT(\QQ((t)))$ is $\Sigma^0_1$-complete although $\QQ((t))$ is large and without a Diophantine
copy of $\ZZ$: the undecidability is carried by the residue field. The first field not covered is the function field $K_0$
of the conic $x^2+y^2+1=0$ over $\QQ$: $\HT(\QQ(i))\lem\HT(K_0)\subseteq\HT(\QQ(i)(t))=\HT(\QQ(i))$, and $K_0$ has no place
with residue field $\QQ$.

\begin{corollary}[residue-ring sandwich]\label{C:c:resring}
Let $L\supseteq\QQ$ be a field carrying a valuation with residue field $\QQ$. For \emph{every} commutative $\QQ$-algebra $R$ admitting a ring homomorphism $\varphi\colon R\to L$ \textup{(}not necessarily a field or a domain\textup{)}, $\HT(\QQ)\lem\HT(R)$ uniformly in $R$. In particular, $\HT(R)$ is $\Sigma^0_1$-hard by \cite{BB}.
\end{corollary}

\begin{proof}
In the proof of Theorem~\ref{C:t:residue}(1) for $F=\QQ$, the disjunction over affine charts of the projective $\QQ$-variety $Y$ is encoded as a single integer system $S_Y$ by taking pairwise products of chart equations. If $U(\QQ)\ne\emptyset$ then $Y(\QQ)\ne\emptyset$, so some chart has a $\QQ$-point and $S_Y$ is solvable in $\QQ$, hence in $R$ via $\QQ\to R$. Conversely, an $R$-solution of $S_Y$ pushes forward along $\varphi$ to an $L$-solution; because $L$ is a domain, this solves one of the chart systems in $L$, giving $Y(L)\ne\emptyset$, hence $Y(\QQ)\ne\emptyset$ and $U(\QQ)\ne\emptyset$.
\end{proof}

\subsection{Questions}\label{C:ss:fq}

\begin{question}
(1) Is $\HT(F)$ undecidable for every number field $F$? By Theorem~\ref{C:t:residue}(3) a cofinal family suffices, and
by the preceding paragraph this is the whole finitely generated characteristic-$0$ problem. (2) Is $\ZZ$ Diophantine in
some infinite algebraic extension of $\QQ$? (3) For algebraic PSC $K$, is $\LData(K)\leT\Root(K)$? (4) Is $\HT(\QQ^{\mathrm{ab}})$
decidable? $\QQ^{\mathrm{ab}}$ is not PAC, not PSC for any $P$, and its largeness is open, so it lies outside all three
mechanisms. (5) Is $\HT(F)\leT\HT(F((t)))$ for every field $F$ of characteristic $0$?
\end{question}

\section{Positive characteristic and non-archimedean rings}\label{s:charp}

This section continues the map of Section~\ref{s:fields} in two directions where the classical methods are known to
stall: perfect rings of characteristic $p$, where the $p$-th power predicates used by Pheidas, Videla, Shlapentokh and
Eisentr\"ager collapse, and non-archimedean function rings of one variable, where the dividing line between decidable and
undecidable runs between germs and the closed disc. We also record the arithmetic input that Poonen's projective
undecidability theorem needed over global function fields.

\begin{theorem}[perfect curve rings]\label{C:t:perfect}
Let $p$ be odd, $U$ a smooth geometrically integral affine curve over $\FF_q$, $B=\FF_q[U]$ and
$B^{\perf}=\bigcup_kB^{1/p^k}$. There is a finite tuple $c$ in $B^{\perf}$ such that $\HT(B^{\perf};c)$ is undecidable.
This includes $\FF_q[t]^{\perf}$.
\end{theorem}

\begin{theorem}[pointless curves]\label{C:t:pointless}
Let $U$ be a smooth geometrically integral affine curve over $\FF_p$ with $U(\FF_p)=\emptyset$ whose smooth projective
model $X$ has genus $\ge2$, and $A=\FF_p[U]$. Then $\HT(A^{\perf};A^{\perf})\equiv_m\HT(A)$, the right side without
constants. Hence for $p$ odd the parameter-free problem $\HT(A)$ is undecidable; for example
$A=\FF_p[x,y]/(y^2-N((x^p-x)^2+1))$ with $N$ a non-square mod $p$.
\end{theorem}

\begin{theorem}[one non-archimedean variable]\label{C:t:tate}
Let $K$ be complete for a discrete valuation with residue field $k$, uniformiser $\pi$ and Tate algebra
$K\langle z\rangle=K\langle z_1,\dots,z_m\rangle$.
\begin{enumerate}
\item The unit ball $\OO_K\langle z\rangle$ is existentially definable in $K\langle z\rangle$, and
  $\HT(k[z];z)\lem\HT(K\langle z\rangle;z,\pi)$. Hence $\HT(K\langle z\rangle;z,\pi)$ is undecidable for $\QQ_p$ (where the
  language is $\{0,1,+,\cdot,z\}$), its finite extensions, $\FF_q((s))$ and $\CC((s))$. For $\QQ_p$ and $\FF_q((s))$ the
  solvable set is c.e., so its complement is not.
\item By contrast $\HT(C(\ZZ_p,\QQ_p);z)$ and $\HT(C(\QQ_p,\QQ_p);z)$, $z$ the identity function, are decidable, and for
  every field $\kappa$ of characteristic $0$ the problems $\HT(\kappa[[t_1,\dots,t_m]];t)$, $\HT(\kappa[t]^h;t)$ (and
  $\HT(\kappa\{t\};t)$ for complete valued $\kappa$) are many-one equivalent to $\HT(\kappa)$ with the same constants.
\end{enumerate}
\end{theorem}

\begin{theorem}[Ch\^atelet surfaces over global function fields]\label{C:t:chatelet}
Let $k$ be a global function field of characteristic $p>2$, $a\in k^\times$ and $P\in k[x]$ irreducible of degree $4$.
The Ch\^atelet surface $y^2-az^2=P(x)$ (smooth projective model) satisfies the Hasse principle. Consequently there is no
algorithm deciding whether a projective geometrically integral $k$-variety, all of whose $k$-points are smooth, has a
$k$-point.
\end{theorem}

Theorems~\ref{C:t:perfect}--\ref{C:t:pointless} are, as far as we know, the first undecidability results over perfect
closures; the main inputs are Eisentr\"ager's definability of integrality at a prime over perfect closures of global
fields \cite{Eisentraeger05}, Daans' Frobenius-orbit formula \cite{Daans25} and Pheidas' theorem on $(\NN;+,|_p)$
\cite{Pheidas87}. In Theorem~\ref{C:t:tate}, part (2) for power series is classical in substance (Artin approximation
with computable bounds \cite{Artin69,Becker79}); the Tate-algebra argument is short and may be known, but we found no
reference. Theorem~\ref{C:t:chatelet} answers the point Poonen left conditional in \cite{Poonen09}, where the
function-field version was stated assuming that the results of Colliot-Th\'el\`ene--Sansuc--Swinnerton-Dyer extend;
its proof replaces that input by Tian's Hasse principle \cite{Tian17}.

\subsection{Perfect closures}

Notation: $K=\Frac B$, $S$ the places of $K$ at infinity of $U$, $g$ the genus. For a place $Q$ of $K$ we use the same
letter on $K^{\perf}$, where valuations take values in $\ZZ[1/p]$. We use three inputs.
(E) \cite{Eisentraeger05}: for a global field $k$ of characteristic $p>2$ and a prime $\mathfrak q$ of $k^{\perf}$, the
elements of $k^{\perf}$ integral at $\mathfrak q$ form a Diophantine subset of $k^{\perf}$.
(D) \cite{Daans25}: for each $g$ there is a positive-existential formula $\psi_g(x,y)$ such that in every function field
$F/k$ in one variable of genus $\le g$ in characteristic $p$: if $\psi_g(f,h)$ then $f,h$ are algebraic over $k$ or
$f=h^{p^s}$ or $h=f^{p^s}$ for some $s\in\NN$; and conversely each such Frobenius relation implies $\psi_g(f,h)$. For odd $p$
the witnesses satisfy equations $h_j^2=\Phi_j(x,y)$ with $\Phi_j\in\ZZ[x,y]$ or lie in $\FF_p$.
(P) \cite{Pheidas87}: the positive-existential theory of $(\NN;0,1,+,|_p)$, $n|_pm\iff m=p^sn$, is undecidable.

\begin{lemma}\label{C:l:orbit}
For $f,h\in B^{\perf}$: $B^{\perf}\models\psi_g(f,h)$ iff either $f,h\in\FF_q$ and $K^{\perf}\models\psi_g(f,h)$, or
$f,h$ are non-constant and $f=h^{p^s}$ for some $s\in\ZZ$.
\end{lemma}

\begin{proof}
Each $K^{1/p^m}$ is a function field over $\FF_q$ of genus $g$, so (D) applies to witnesses lying in some $K^{1/p^m}$.
Conversely the witnesses provided by (D) are integral over $B^{\perf}[f,h]$, and $B^{\perf}$ is integrally closed in
$K^{\perf}$.
\end{proof}

\begin{lemma}\label{C:l:pell}
There are $d\in B$ and a closed point $Q$ of $U$ such that $d$ has a simple zero at $Q$, exactly one place $P_0\in S$ splits
in $L=K(\sqrt d)$ and the others ramify. For such $d$ the group
$G_\infty=\{(X,Y)\in(B^{\perf})^2:X^2-dY^2=1\}$ is $\{\pm1\}\times\varepsilon^{\ZZ}$ with $\varepsilon$ of infinite order.
\end{lemma}

\begin{proof}
Riemann--Roch gives $g_0\in B$ with a pole only at $P_0$, of large order $N$, and $h\in B$ with $h\equiv g_0^2-\pi_Q$
mod $Q^2$, a simple pole at each $P_i\in S\setminus\{P_0\}$ and pole order $\le2N-1$ at $P_0$. Then $d=g_0^2-h$ has a
simple zero at $Q$, $d/g_0^2\equiv1$ at $P_0$ (a square by Hensel, $p$ odd) and odd valuation at the other $P_i$.
For $\eta\in G_\infty$, $\eta\bar\eta=1$, so $\eta$ is a unit of $B^{\perf}[\sqrt d]$ whose divisor is supported over $S$; it
is determined by $\lambda(\eta)=\ord_{P'}(\eta)$, $P'$ a place over $P_0$, and $\lambda(\eta)=0$ forces $\eta=\pm1$. The
norm-one units of $B[\sqrt d]$ have rank $(|S|+1-1)-(|S|-1)=1$, generated up to sign by $\varepsilon_0$, normalised by
$X_{\varepsilon_0}\equiv1$ mod $Q$. Let $\varpi=\sqrt d$, a uniformiser at the ramified place over $Q$, and
$c=\ord_\varpi(\varepsilon_0-1)$; in characteristic $p$, $\ord_\varpi(\varepsilon_0^j-1)=p^{v_p(j)}c$. If $\eta\in G_\infty$
has coordinates in $B^{1/p^k}$, then $\eta^{p^k}=X'+Y'd^{(p^k-1)/2}\sqrt d$ with $X',Y'\in B$, so
$\eta^{p^k}=\pm\varepsilon_0^j$ with $\ord_\varpi(\eta^{p^k}\mp1)\ge p^k$, whence $v_p(j)\ge k-\log_pc$. Therefore
$\lambda(G_\infty)\subseteq\lambda(\varepsilon_0)p^{-\lceil\log_pc\rceil}\ZZ$ is discrete, and $G_\infty=\pm\varepsilon^{\ZZ}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:perfect}]
Normalise $\varepsilon$ by $\lambda(\varepsilon)>0$ and $X_\varepsilon\equiv1$ mod $Q$, and write $\varepsilon^n=(x_n,y_n)$.
Since $(X-1)(X+1)=dY^2$ and $p$ is odd, exactly one of $X\mp1$ has $\ord_Q\ge1$, so ``$X-1\in Q B^{\perf}$'' (where $Q$
denotes the finitely generated maximal ideal of $B$ at $Q$) selects $\varepsilon^{\ZZ}$. Also $x_n$ is constant iff $n=0$; $x_a=x_b$ iff $a=\pm b$; $x_n^p=x_{pn}$. Moreover
$\ord_\varpi(\varepsilon^n-1)=2\ord_Q(y_n)+1$ (the $X$-part has larger even order), so with $c_1=\ord_\varpi(\varepsilon-1)$
and $n=p^em$, $p\nmid m$: $\ord_Q(y_n)=(p^ec_1-1)/2$. All formulas below are positive-existential over $B^{\perf}$ with
finitely many parameters.

\emph{$n\ne0$.} Let $J=\{z:\ord_Qz\ge c'\}$ with $(c_1-1)/2<c'\le(pc_1-1)/2$ (finitely generated) and $h_0$ with
$\ord_Qh_0=(c_1-1)/2$. Then $\ord_QY\le(c_1-1)/2$ iff $\exists a\,(aY-h_0\in J)$. Now $\varepsilon^n$, $n\ne0$, satisfies
$\exists\eta_1\in\varepsilon^{\ZZ}\,[\ord_Q(Y_{\eta_1})\le(c_1-1)/2\wedge\psi_g(X_{\varepsilon^n},X_{\eta_1})]$ (take
$\eta_1=\varepsilon^m$), while for $n=0$ Lemma~\ref{C:l:orbit} fails (one constant, one non-constant argument).
\emph{$b\ne0$.} $b\ne0$ iff $\exists\eta\in\varepsilon^{\ZZ}\,(\eta\ne1\wedge b\mid Y_\eta)$, using the previous formula
for $\eta\ne1$: if $b\ne0$, $\varepsilon$ has finite order modulo $b$ in $B^{1/p^k}[\sqrt d]$.
\emph{Field formulas.} Every element of $L^{\perf}$ is $(a+b\sqrt d)/e$ with $e\ne0$, so positive-existential formulas over
$L^{\perf}$ translate to $B^{\perf}$.
\emph{$n\ge0$.} By (E) for $L$ and $P'$, $\{\eta\in\varepsilon^{\ZZ}:\lambda(\eta)\ge0\}=\{\varepsilon^n:n\ge0\}$ is Diophantine.
\emph{Interpretation.} Represent $n\in\NN$ by $\varepsilon^n$. Addition is the group law, and
$n|_pm\iff\psi_g(x_m,x_n)\wedge\exists k\ge0\,(\varepsilon^m=\varepsilon^n\varepsilon^k)$ by Lemma~\ref{C:l:orbit}. By (P)
the positive-existential theory of $B^{\perf}$ with these parameters is undecidable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:pointless}]
$\HT(A)=\HT(A^{\perf})$, because Frobenius fixes integer coefficients. Let $x$ generate $A$ and let $G_U$ be integer
polynomials whose reductions define $U$. Since $U(\FF_p)=\emptyset$ and $\FF_p$ is algebraically closed in $\Frac A$,
every $\FF_p$-morphism $U\to U$ is non-constant; it extends to $\bar\varphi:X\to X$, which factors as $\beta\circ F^k$ with
$F$ the Frobenius and $\beta$ separable, and Riemann--Hurwitz with $g\ge2$ forces $\deg\beta=1$, so $\beta\in\mathrm{Aut}(U)$.
Hence the solutions of $G_U$ in $A^{\perf}$ are exactly $\beta^\ast(x)^{p^j}$, $\beta\in\mathrm{Aut}(U)$, $j\in\ZZ$. A system
with parameters $a^{1/p^n}$, $a=h(x)$, becomes $S(x,y)$ with $S$ over $\ZZ$ after adding unknowns $z^{p^n}=h(x)$; map it to
$G_U(x')\wedge S(x',y)$. A solution gives $x'=\beta^\ast(x)^{p^j}$, and applying the automorphism
$(\beta^\ast)^{-1}\circ F^{-j}$ of $A^{\perf}$ gives a solution of $S(x,y)$. For the example, the right side is
squarefree of degree $2p$, so $g=p-1\ge2$; its value at $x\in\FF_p$ is the non-square $N$, and the two points at infinity
are conjugate. Theorem~\ref{C:t:perfect} with $q=p$ applies.
\end{proof}

The same argument gives $\HT(K^{\perf};K^{\perf})\equiv_m\HT(K)$ for $K=\FF_p(X)$ with $X(\FF_p)=\emptyset$ and genus $\ge2$;
the field $K^{\perf}$ is open, because its Pell conic has a non-discrete group of points. Plain $\HT(\FF_p(t))$ is open as
well \cite{Daans25}.

In characteristic $0$ the parameter-free problem behaves differently.

\begin{proposition}\label{C:p:fgchar0}
Let $A$ be a commutative ring with a homomorphism $A\to\OO_F$ for a number field $F$ (for finitely generated $A$:
$\mathrm{Spec}\,A$ has a $\overline{\ZZ}$-point). Then $\HT(\OO_F)\lem\HT(A)$; if $A$ is computable, $\HT(A)$ is
$1$-complete. For example $\HT(\ZZ[x,y]/(x^2+y^2+1))$ is $1$-complete.
\end{proposition}

\begin{proof}
$B=A\otimes\OO_F$ is free over $A$ with integer structure constants, so Weil restriction gives $\HT(B)\lem\HT(A)$; and
$a\otimes c\mapsto\varphi(a)c$ retracts $B$ onto $1\otimes\OO_F\cong\OO_F$, so $\HT(B)=\HT(\OO_F)$. For $1$-completeness,
replace $F$ by its Galois closure so that every root of the minimal polynomial of a primitive element $\theta\in\OO_F$ is
$\sigma(\theta)$ for an automorphism $\sigma$ of $\OO_F$ fixing $\ZZ$. $\ZZ$ is Diophantine in $\OO_F$ with parameters
from $\OO_F$ \cite{KP} (expressible as $g_i(\theta)/D$ for $D\in\ZZ_{>0}$); replacing $\theta$ by an unknown root of its
minimal polynomial defines $\sigma(\ZZ)=\ZZ$, so $\HT(\ZZ)\lem\HT(\OO_F)$, and Myhill's theorem gives $1$-completeness.
\end{proof}

By contrast, a finitely generated $\FF_p$-algebra with an $\FF_q$-point retracts after base change onto $\FF_q$, which
gives nothing; Theorem~\ref{C:t:pointless} is what remains.

\subsection{Tate algebras, power series and continuous $p$-adic functions}

\begin{lemma}\label{C:l:ball}
Let $\ell\in\{2,3\}$ with $\ell\ne\mathrm{char}\,k$. For $f\in K\langle z\rangle$: $\|f\|\le1$ iff there is
$g\in K\langle z\rangle$ with $g^\ell=1+\pi f^\ell$.
\end{lemma}

\begin{proof}
If $\|f\|\le1$, put $u=\pi f^\ell$; the binomial series $\sum_j\binom{1/\ell}{j}u^j$ has coefficients in $\ZZ[1/\ell]$, which
map into $\OO_K$, and converges in $\OO_K\langle z\rangle$ to an $\ell$-th root of $1+u$. Conversely let
$\|f\|=|\pi|^{-n}$, $n\ge1$, $f=\pi^{-n}f_0$ with $\bar f_0\ne0$ in $k[z]$. Choose a finite separable $k'/k$ and
$\bar a\in k'^m$ with $\bar f_0(\bar a)\ne0$, let $K'/K$ be unramified with residue field $k'$ and $a$ a lift of $\bar a$.
Evaluation at $a$ is a ring homomorphism $K\langle z\rangle\to K'$, and $v(1+\pi f(a)^\ell)=1-\ell n$ is not divisible by
$\ell$, whereas $v(g(a)^\ell)$ is, since $v(K'^\times)=\ZZ$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:tate}(1)]
Given $P_1,\dots,P_J\in k_0[z][y]$ (coefficients in a computable subfield $k_0$ with a computable section into $\OO_K$),
lift them to $\tilde P_j$ and consider the system $g_i^\ell=1+\pi y_i^\ell$, $g_j'^\ell=1+\pi h_j^\ell$,
$\tilde P_j(z,y)=\pi h_j$. A solution $\bar y\in k[z]^n$ lifts to $y\in\OO_K[z]^n$ and then $h_j=\tilde P_j(z,y)/\pi\in\OO_K[z]$.
Conversely, by Lemma~\ref{C:l:ball} a solution has $y_i,h_j\in\OO_K\langle z\rangle$, and reduction
$\OO_K\langle z\rangle\to\OO_K\langle z\rangle/\pi=k[z]$ gives $P_j(z,\bar y)=0$. $\HT(k[z];z)$ is undecidable for every field
$k$ by Denef \cite{Denef78,Denef79} (apply it to $R[z_1]$, $R=k[z_2,\dots,z_m]$). For $\QQ_p$ the constant $\pi=p$ is an
integer. For $(\QQ_p,\ZZ_{(p)})$ and $(\FF_q((s)),\FF_q[s]_{(s)})$ the solvable set is c.e.: a solution in $K\langle z\rangle$
becomes, after scaling by $\pi^k$, a solution in $\OO_K\langle z\rangle$, the $\pi$-adic completion of the henselisation $A$
of $O_0[z]$ along $(\pi)$; $A\to\hat A$ is regular, so by Popescu's approximation theorem \cite{Popescu86} the system is
solvable in $A$, a filtered colimit of explicitly enumerable \'etale $O_0[z]$-algebras.
\end{proof}

The mechanism is good reduction, not Pell: Pell equations behave badly on the closed disc. For $0<|\lambda|<1$,
$\varepsilon=(1+\lambda u)/(1+\lambda u^{-1})$ in $K\langle u,u^{-1}\rangle$, pulled back along $z\mapsto(u+u^{-1})/2$, gives
a non-polynomial solution of $F^2-(z^2-1)G^2=1$ in $K\langle z\rangle$ (residue characteristic $\ne2$), so the Pell rigidity
that underlies the undecidability proofs for entire functions over $\CC_p$ \cite{Lipshitz95} and in positive characteristic \cite{GarciaFritz15}
fails on affinoids. Over $\CC_p\langle z\rangle$ Lemma~\ref{C:l:ball} fails (the value group is divisible), and the
question is open.

\begin{proposition}[power series]\label{C:p:powerseries}
Let $\kappa$ be a field of characteristic $0$ with a computable subfield $\kappa_0$ and
$R\in\{\kappa[[t_1,\dots,t_m]],\ \kappa[t]^h\}$, or $R=\kappa\{t\}$ if $\kappa$ is complete valued. Then systems over
$\kappa_0[t]$ solvable in $R$ are many-one equivalent to systems over $\kappa_0$ solvable in $\kappa$.
\end{proposition}

\begin{proof}
By Artin approximation \cite{Artin69} these rings have the same solvable systems. In characteristic $0$, strong Artin
approximation has a computable bound $N(m,n,d)$ independent of $\kappa$ (uniformity by \cite{Becker79}, computability
by Artin's constructive proof in characteristic $0$ \cite{Artin69}), so a system is solvable in $\kappa[[t]]$ iff it is
solvable modulo $(t)^N$; writing each unknown as $\sum_{|\alpha|<N}c_\alpha t^\alpha$ turns this into a finite system over
$\kappa_0$ in the $c_\alpha$. Conversely $t\mapsto0$ retracts $R$ onto $\kappa$ (this lower bound holds in all
characteristics).
\end{proof}

So $\HT(\QQ_p[[t]];t)$, $\HT(\CC\{t\};t)$ are decidable and $\HT(\QQ[[t]];t)\equiv_m\HT(\QQ)$, while in positive
characteristic the lower bound $t\mapsto0$ already makes $\HT(\FF_q(s)[[t]];s,t)$ undecidable (Pheidas, Videla) and the
upper bound is open even for $\FF_p[[t]]$ \cite{Denef03}.

\begin{proof}[Proof of Theorem~\ref{C:t:tate}(2), continuous functions]
Let $X\in\{\ZZ_p,\QQ_p\}$ and let $\Gamma=\{(x,y)\in X\times\QQ_p^n:P_i(x,y)=0\}$. A solution is a continuous selection of
$x\mapsto\Gamma_x$. For definable $\Delta$ let $\Delta'$ be its lower semicontinuous kernel,
$\{(x,y)\in\Delta:\forall\epsilon\,\exists\delta\,\forall x'\,(|x'-x|<\delta\to\exists y'\,((x',y')\in\Delta\wedge|y'-y|<\epsilon))\}$,
and $B=\{x:\Gamma'_x\ne\Gamma_x\}$. A continuous selection has graph in $\Gamma'$, so $\Gamma'_x\ne\emptyset$ for all $x$ is
necessary. $B$ is finite: otherwise it contains a ball $D$ (definable sets with empty interior are finite, by Macintyre's
quantifier elimination \cite{Macintyre76}); definable Skolem functions \cite{vandenDries84} give definable $y,\epsilon$ on
$D$ witnessing the failure, $y$ is continuous on a smaller ball $D'$ \cite{Haskell97}, and continuity of $y$ at $x_0\in D'$
contradicts the failure at $x_0$. Hence $\Gamma'$ is lower semicontinuous (near $x$, the fibres off $B$ equal those of
$\Gamma$). If all $\Gamma'_x\ne\emptyset$, the closures $\overline{\Gamma'_x}\subseteq\Gamma_x$ (as $\Gamma_x$ is closed)
form a lower semicontinuous map with nonempty closed values in $\QQ_p^n$, and $X$ is metrizable of covering dimension $0$,
so Michael's zero-dimensional selection theorem \cite{Michael56} gives a continuous selection. Thus the system is solvable iff $\QQ_p\models\forall x\in X\,\exists y\,
(x,y)\in\Gamma'$, a sentence decided by Ax--Kochen--Ershov.
\end{proof}

In one $p$-adic variable the line therefore runs: germs and continuous functions decidable; the closed disc
(Theorem~\ref{C:t:tate}(1)), polynomials \cite{Denef78} and entire functions \cite{Lipshitz95} undecidable. Locally
analytic functions on $\ZZ_p$ and $\CC_p\langle z\rangle$ remain open. This is the reverse of the complex picture of
Section~\ref{s:function}.

\subsection{Ch\^atelet surfaces and Poonen's theorem over global function fields}

\begin{proof}[Proof of Theorem~\ref{C:t:chatelet}, Hasse principle]
$P$ is separable ($p\ge3$). If $a\in k^{\times2}$ the surface has points; assume not and put $K=k(\sqrt a)$,
$P=c\,N_{L/k}(x-\theta)$ with $L=k(\theta)$. If $K\subseteq L$, local solubility makes $c$ a local norm from $K$
everywhere, so $c=N_{K/k}(\eta_0)$ (Hasse norm theorem) and $\eta_0N_{L/K}(x-\theta)$ gives a point. Otherwise
$M=L(\sqrt a)$ has degree $8$. For $\rho\in L^\times$ let $Y_\rho\subset\mathbb P(M)=\mathbb P^7_k$ be
$\{\xi:\rho N_{M/L}(\xi)\in k+k\theta\}$, an intersection of two quadrics; write $\rho N_{M/L}(\xi)=\lambda(\xi)-\mu(\xi)\theta$.

\emph{Geometry.} Over $\bar k$, in coordinates $\xi_{i,\pm}$, $Y_\rho=V(Q_\alpha,Q_\beta)$ with
$Q_\gamma=\sum_i\gamma_i\rho_i\xi_{i+}\xi_{i-}$ and $(\alpha,\beta)$ a basis of the orthogonal of
$\mathrm{span}\{(1,1,1,1),(\theta_i)\}$. No pair $(\alpha_i,\beta_i)$ vanishes and no two are proportional (the
$\theta_i$ are distinct), so every member of the pencil has at most one zero coefficient, and $\mathrm{Sing}\,Y_\rho$ is
the $8$ points $e_{i,\pm}$, where $N_{M/L}(\xi)$ is not invertible. $Y_\rho$ is a normal, hence integral, complete
intersection of dimension $5$.

\emph{Descent map.} If $cN_{L/k}(\rho)=N_{K/k}(\eta_0)$, then
$\xi\mapsto(x,\ y+\sqrt az)=(\lambda/\mu,\ \eta_0N_{M/K}(\xi)/\mu^2)$ is a rational map $Y_\rho\dashrightarrow X$, and by
Lang--Nishimura a smooth $k$-point of $Y_\rho$ gives $X(k)\ne\emptyset$.

\emph{Choice of $\rho$.} Outside a finite set $S_0$ of places take $x_v=\pi_v^{-2}$, inside take $x_v$ with $P(x_v)\ne0$
from a local point. The symbols $g_w=(a,x_v-\theta)_w$ ($w\mid v$ places of $L$) are $1$ outside $S_0$ and satisfy
$\prod_{w\mid v}g_w=(a,c)_v$, so $\prod_wg_w=1$ by Hilbert reciprocity. Class field theory for $M/L$ gives $\rho\in L^\times$
with $(a,\rho)_w=g_w$ for all $w$; then $\rho^{-1}(x_v-\theta)$ is a local norm from $M$, giving invertible points of
$Y_\rho(k_v)$, which are smooth; and $cN_{L/k}(\rho)$ is a norm from $K$ by the Hasse norm theorem.

\emph{Linear sections.} We pick a $k$-rational $\Gamma\in\mathrm{Gr}(5,8)$ (a $\mathbb P^4\subset\mathbb P^7$) avoiding
$\mathrm{Sing}\,Y_\rho$ so that the linear projection $\pi:Y_\rho\setminus\Gamma\to\mathbb P^2$ has all fibres
$Z_s=\mathrm{span}(\Gamma,s)\cap Y_\rho$ geometrically integral complete intersections of two quadrics in $\mathbb P^5$,
smooth for $s$ off a proper closed set. Indeed, $\Lambda\in\mathrm{Gr}(6,8)$ ($\dim12$) gives a non-integral or
non-complete-intersection $\Lambda\cap Y_\rho$ only if (a) some member $Q_{s,t}|_\Lambda$ of the restricted pencil has
rank $\le2$ (forcing $\Lambda$ to contain the vertex line $\ell_i\cong\mathbb P^1$ of one of the four rank-$6$ quadrics
in the pencil, a locus $\mathcal B_1$ of dimension $\le\dim\mathrm{Gr}(4,6)=8$), or (b) $\Lambda\cap Y_\rho$ contains a
$\mathbb P^3$ (any degree-$2$ component lies in a hyperplane and forces rank $\le2$). For a smooth member $Q_0$ of the
pencil, its Fano variety $\mathcal F_3(Q_0)$ has two irreducible components of dimension $6$, on neither of which
$Q_\beta$ vanishes, so $\dim\mathcal F_3(Y_\rho)\le5$; each $\mathbb P^3$ lies in a $\mathrm{Gr}(2,4)$ (dim $4$) of
$\mathbb P^5$'s, giving $\dim\mathcal B_2\le9$. Since the $\Gamma\subset\Lambda$ form a $\mathbb P^5$, the bad
$\Gamma\in\mathrm{Gr}(5,8)$ have dimension $\le9+5=14<15=\dim\mathrm{Gr}(5,8)$. Similarly, the non-transverse
$\Lambda\in\mathrm{Gr}(6,8)$ have dimension $\le11<12$, so a $k$-rational $\Gamma$ (as $k$ is infinite and
$\mathrm{Gr}(5,8)$ is rational) avoids $\mathrm{Sing}\,Y_\rho$ and $\mathcal B_1\cup\mathcal B_2$ and lies in a
transverse $\Lambda$. By Lang--Weil and Hensel, $Z_s(k_v)\ne\emptyset$ for all $s$ and all $v$ outside a finite set
$S_2$; for $v\in S_2$, since $Y_\rho^{\mathrm{sm}}(k_v)$ is Zariski dense and $\pi$ is smooth on a dense open of
$Y_\rho^{\mathrm{sm}}$, the implicit function theorem gives $Z_s(k_v)\ne\emptyset$ for $s$ in a $v$-adic open set $N_v$.
Weak approximation on $\mathbb P^2$ gives $s\in\mathbb P^2(k)$ with $Z_s$ smooth and everywhere locally soluble.
By Tian \cite{Tian17}, smooth intersections of two quadrics in $\mathbb P^n$, $n\ge5$, over global function fields of odd
characteristic satisfy the Hasse principle, so $Z_s(k)\ne\emptyset$. A point of the smooth threefold $Z_s$ is a smooth
point of $Y_\rho$ (dimension count of tangent spaces), and the descent map finishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:t:chatelet}, undecidability]
Poonen's construction \cite{Poonen09} produces, for projective $X$ and open $U$, a projective $Y_0\to X$ whose $k$-points map
onto $U(k)$, every $k$-point being a smooth point; over number fields its only arithmetic input is the Hasse principle for
Ch\^atelet surfaces with irreducible quartic, which over $k$ is the first part. Poonen explains in his section on global
function fields how the remaining steps transfer (separability, non-isotriviality, and Szpiro's effective height bound
\cite{Szpiro81} in place of Faltings for effectivity). One more repair is needed over the imperfect field $k$: an integral
$X$ need not be generically smooth ($x^p=t$ is integral and nowhere smooth). Replace the first reduction by induction on
the non-regular locus $N$ (computable by the Jacobian criterion with respect to a $p$-basis of $k$): since a $k$-point at
which $X$ is regular is smooth, $U(k)=(U\cap X^{\mathrm{sm}})(k)\sqcup(U\cap N)(k)$, and the construction applies to the
smooth part while induction handles $N$. Since $\HT(k)$ with constants is undecidable \cite{Pheidas91,Videla94,Shlapentokh92,Eisentraeger03},
it remains to decide which components of $Y_0$ carry $k$-points: a $k$-point is smooth, so lies on exactly one component
$C$, which is then geometrically integral; non-geometrically-integral components are discarded, which is decidable.
\end{proof}

With resolution of singularities in characteristic $p$ one could add ``regular''. We do not use it. We also do not use
the extensions of the first part to weak approximation and to other Ch\^atelet surfaces.

\begin{remark}\label{C:r:dropped}
Over $\FF_p((t))$ with the constant $t$, decidability of the existential theory is known only conditionally on a weak form
of resolution \cite{Anscombe16,Denef03}; without $t$ it is decidable \cite{Anscombe16}. Kartas \cite{Kartas24} reduces the
existential theories of deeply ramified fields such as $\QQ_p(\zeta_{p^\infty})$ and $\QQ_p(p^{1/p^\infty})$ to that of the
perfect hull of $\FF_p((t))$ with parameters. Theorem~\ref{C:t:perfect} shows that perfection does not by itself make such
problems decidable once a global ring is involved.
\end{remark}

\begin{question}
Is $\HT(\FF_q(t)^{\perf};\FF_q(t)^{\perf})$ undecidable? Is plain $\HT(\FF_p(t))$ undecidable? Is $\HT(\CC_p\langle z\rangle;z)$
or $\HT$ of locally analytic functions on $\ZZ_p$ undecidable? What happens in characteristic $2$ in
Theorem~\ref{C:t:perfect}?
\end{question}

\providecommand{\Ab}{\mathcal B}
\providecommand{\Sol}{\operatorname{Sol}}
\providecommand{\Cz}{\mathcal C}
\providecommand{\Chat}{\widehat{C}}
\providecommand{\Sym}{\operatorname{Sym}}
\providecommand{\Pic}{\operatorname{Pic}}
\providecommand{\NS}{\operatorname{NS}}

\section{Function rings: the dimension dichotomy}\label{s:function}

Hilbert's tenth problem for a ring of functions depends on which functions are named. Throughout this section
$\HT(R;g_1,\dots,g_k)$ is the set of finite systems of polynomial equations with coefficients in
$\ZZ[g_1,\dots,g_k]$ that are solvable in $R$; when the coefficients are allowed in $\Qbar[g_1,\dots,g_k]$ we say so.
For a ring of functions on a base $T$ containing the named functions, a solution of a system
$P(g,u)=0$ is the same thing as a section of the family $\{(t,u):P(g(t),u)=0\}\to T$ of the prescribed regularity.
In this language the problem becomes a question about sections, and its answer is governed by the dimension of the base.

The plain language matters. With constants from $\ZZ$ only, $\HT(\OO(X))=\HT(\CC)$ for connected $X$
(evaluate at a point; conversely use constant solutions), which is decidable. On the other side, with an evaluation predicate
Pheidas and Vidaux proved undecidability in several variables \cite{PheidasVidaux22}, and Denef proved that
$\HT(A[T];T)$ is undecidable for every domain $A$ of characteristic $0$ \cite{Denef78}. Taking $A=\QQ[z_1]$ or $\CC[z_1]$,
this covers $\QQ[z_1,z_2]$ and $\CC[z_1,z_2]$. Pasten proved $\HT$ undecidable for the ring of one-variable entire
functions of order at most $\rho$, for every $\rho\ge0$ \cite{Pasten24}. Whether $\HT(\OO(\CC);z)$ is decidable is a well-known open problem;
a question in \cite{Ganz5} asks for its level.

\subsection{Main results}

\begin{theorem}[sandwich theorem]\label{D:t:sandwich}
There is a computable map $G\mapsto S_G$ from finite systems of integer polynomial equations to finite systems with
coefficients in $\ZZ[z_1,z_2]$ such that, for every ring $R$ with
\[\QQ[z_1,z_2]\subseteq R\subseteq C(\CC^2,\CC),\]
$S_G$ is solvable in $R$ if and only if $G$ has an integer solution. If $G$ is solvable, $S_G$ has a solution in
$\QQ[z_1,z_2]$. Hence $\HT(R;z_1,z_2)$ is undecidable, and $\Sig01$-hard, for every such $R$. This holds in particular for $\OO(\CC^2)$,
for entire functions of finite order, of order $\le\rho$ and of exponential type, and for real-analytic, smooth or
continuous complex-valued functions on $\CC^2=\RR^4$.
\end{theorem}

For $\OO(\CC^2)$ this answers the undecidability half of the plain-language question in \cite{Ganz5}. That question asks whether
$\HT(\OO(\CC^2);z_1,z_2)$ is $\Sig11$-complete; the remark there that undecidability in several variables was
known only in the meromorphic setting is superseded. The level of $\HT(\OO(\CC^2);z_1,z_2)$ now lies between $\Sig01$-hard and
$\Sig11$ (the upper bound is \cite{Ganz5}), and the exact level remains open (Question~\ref{D:q:level}).
Theorem~\ref{D:t:sandwichB} below gives a more general form: every $\QQ$-algebra mapping to continuous functions on
a space with a local continuous section over an open subset of $\CC^2$ (Corollary~\ref{D:c:examples}).

In one complex variable the answer is the opposite for every ring of this kind except possibly the
holomorphic ones.

\begin{theorem}[one complex variable]\label{D:t:onevar}
For each of the rings $C(\CC,\CC)$, $C^\infty(\CC,\CC)$ and $C^\omega(\CC,\CC)$ (continuous, smooth and real-analytic
complex-valued functions on the plane), solvability of systems with coefficients in $\Qbar[z]$ is decidable. The solvable sets
satisfy
\[\Sol(\CC[z])\subsetneq\Sol(\OO(\CC))\subsetneq\Sol(C^\omega)\subsetneq\Sol(C^\infty)\subsetneq\Sol(C(\CC,\CC)),\]
already for systems with coefficients in $\ZZ[z]$. A system whose generic fibre over $\CC(z)$ is finite is solvable in
one ring between $\CC[z]$ and $C(\CC,\CC)$ iff it is solvable in all of them, and this is decidable.
\end{theorem}

Together, Theorems~\ref{D:t:sandwich} and~\ref{D:t:onevar} say that for continuous, smooth and real-analytic
functions the problem is decidable over a base of complex dimension one and undecidable from complex dimension two on. The real
picture has the same shape, with the cut at real dimension two.

\begin{theorem}[real dimension dichotomy]\label{D:t:real}
Let $X\subseteq\RR^N$ be a semialgebraic set whose Zariski closure is defined over the real algebraic numbers, and use
the coordinate functions as constants.
\begin{enumerate}
\item If $\dim X\ge2$, there is a computable family of systems that is solvable in every ring $R$ with
$\mathcal N(\RR^N)|_X\subseteq R\subseteq C(X,\RR)$ ($\mathcal N$ = global Nash functions) exactly when a word in a fixed
finitely presented group is trivial. So $\HT(R)$ is undecidable and $\Sig01$-hard. This covers $C^0$, $C^k$, $C^\infty$,
$C^\omega$ and Nash functions on $X$, in every one of the usual definitions, as well as open semialgebraic subsets of $\RR^n$ ($n\ge2$), spheres and tori.
For Nash functions it is $\Sig01$-complete.
\item If $\dim X\le1$ and $X$ is a real algebraic curve, $\HT$ is decidable for $C^0$, $C^k$ ($1\le k<\infty$),
$C^\infty$, $C^\omega$ and Nash functions on $X$, with arbitrary singularities. For $C^0$ it is decidable on every semialgebraic $X$ of dimension $\le1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[germs]\label{D:t:germs}
Let $p$ be a real algebraic point of a semialgebraic set $X$ defined over the real algebraic numbers.
\begin{enumerate}
\item $\HT$ for germs at $p$ of continuous functions on $X$ is decidable if and only if $\dim_pX\le2$. When it is decidable,
a system has a continuous germ solution iff it has a semialgebraic one.
\item At $0\in\RR^n$, solvability in $C^\infty$, $C^\omega$, Nash and formal germs coincides and is decidable, for every
$n$. For each $0\le k<\infty$, $\HT$ for $C^k$ germs at $0\in\RR^n$ is undecidable when $n\ge3$.
\end{enumerate}
\end{theorem}

The cut is therefore at local dimension $2$ for continuous germs and does not exist for smooth germs: Artin
approximation removes the topology. For holomorphic functions of one variable we have only partial results.

\begin{theorem}[polynomials and entire functions of one variable]\label{D:t:entire}
Call the \emph{generic fibre dimension} of a system over $\Qbar[z]$ the dimension of its zero set over $\overline{\CC(z)}$,
auxiliary unknowns included.
\begin{enumerate}
\item $\HT(\CC[z];z)$ restricted to systems of generic fibre dimension $11$ is undecidable.
\item Systems of generic fibre dimension $\le1$ with coefficients in $\Qbar[z]$: solvability in $\CC[z]$ and in
$\OO(\CC)$ is decidable.
\item If the family $\{(c,e^{cz}):c\in\CC\}$ is Diophantine in $\OO(\CC)$ over $\ZZ[z]$, then $\ZZ$ is Diophantine in
$\OO(\CC)$ and $\HT(\OO(\CC);z)$ is undecidable.
\end{enumerate}
\end{theorem}

Part~(2) uses an effective height bound for curves over complex function fields, which is a theorem
\cite{EsnaultViehweg90} (see also \cite{Parshin68,Szpiro81}); it is not conditional on effective Mordell over number fields.
Section~\ref{D:ss:sandwich} proves Theorem~\ref{D:t:sandwich}, \S\ref{D:ss:onevar} treats one complex variable, \S\ref{D:ss:real}
real functions and germs, and \S\ref{D:ss:entire} polynomials, entire functions and complexity.

\subsection{Proof of the sandwich theorem}\label{D:ss:sandwich}

We construct, from an integer system $G$, a smooth affine surface $W_G$ over $\QQ$, a closed curve $A\subset W_G$ and a regular
map $f:A\to\Chat$ into a fixed quasi-affine target. In Theorem~\ref{D:t:ext} a regular extension of $f$ to $W_G$ exists iff $G$
is solvable, and so does a continuous one. The construction follows our earlier approach through the Oka principle, with
one change: the line bundles are normalised by a canonical quadratic lift (Lemma~\ref{D:l:lift}). With that normalisation an
integer solution gives a \emph{regular} extension over $\QQ$, so no analytic input remains.

\paragraph{The target.} Let $E\subset\mathbb P^2$ be the cubic $Y^2Z=X^3-XZ^2+Z^3$, with origin $O=[0:1:0]$, and let
\[\Chat=\{(X,Y,Z)\in\CC^3\setminus\{0\}:\ Y^2Z-X^3+XZ^2-Z^3=0\},\qquad p:\Chat\to E\]
the punctured cone and its projection. $\Chat$ is the complement of the zero section in the tautological bundle
$\OO(-1)|_E$, and $\OO_{\mathbb P^2}(1)|_E\cong\OO_E(3O)$ since $Z=0$ meets $E$ only at $O$, with multiplicity $3$. Thus $\OO(-1)|_E\cong\OO_E(-3O)$.
A map $S\to\Chat$ from a space $S$ is a map $\varphi:S\to E$ together with a nowhere vanishing section of
$\varphi^*\OO(-1)$. For a ring $R$ of functions on $S$, a triple $(X,Y,Z)\in R^3$ with $Y^2Z-X^3+XZ^2-Z^3=0$ and
$UX+VY+WZ=1$ for some $U,V,W\in R$ defines such a map. Fix a symplectic basis of $H_1(E;\ZZ)$ with dual basis
$\alpha^*,\beta^*$, and put $\omega=\alpha^*\cup\beta^*=c_1(\OO_E(O))$, the positive generator of $H^2(E;\ZZ)$.

\begin{lemma}\label{D:l:euler}
If $F:S\to\Chat$ is continuous and $\varphi=p\circ F$, then $a=\varphi^*\alpha^*$ and $b=\varphi^*\beta^*$ satisfy $3\,a\cup b=0$ in $H^2(S;\ZZ)$.
\end{lemma}

\begin{proof}
$\varphi^*\OO(-1)$ has the nowhere vanishing continuous section $F$, so its first Chern class
$\varphi^*c_1(\OO(-1)|_E)=-3\varphi^*\omega=-3\,a\cup b$ vanishes.
\end{proof}

\paragraph{Gate systems.} By the theorem of Davis, Putnam, Robinson and Matiyasevich \cite{DPR61,Mat70}, solvability over
$\ZZ$ of systems of equations $x_l=x_ix_k$, $x_l=x_i+x_k$, $x_l=1$ is undecidable. Introduce homogenising unknowns
$z_0,z_{0'}$ and replace these equations by $z_lz_0-z_iz_k$, $z_lz_0-z_iz_{0'}-z_kz_0$ and $z_lz_0-z_0z_{0'}$. A square
$z_iz_i$ is replaced by $z_iz_{i^*}$, with a new unknown $z_{i^*}$ and the equation $z_{i^*}z_0-z_iz_{0'}$. The result is a
\emph{gate system} $G$: unknowns $z=(z_0,z_{0'},z_1,\dots,z_N)$, $m=N+2$, and quadratic forms $Q_j(z)$ without square terms.
Its solvability with $z_0=z_{0'}=1$ is equivalent to solvability of the original system, so it is undecidable. Let
$L_j:\Sym_m(\QQ)\to\QQ$ be linear with $L_j(xx^{\mathsf T})=Q_j(x)$, and $\Lambda=\{S\in\Sym_m(\ZZ):L_j(S)=0\ \forall j\}$.
Since the $Q_j$ have no square terms, every diagonal matrix lies in $\Lambda$.

\paragraph{Line bundles on $\Ab=E^m$.} Index the factors by $0,0',1,\dots,N$, let $\mathrm{pr}_p$ be the projections, and for
$x\in\ZZ^m$ let $\phi_x=\sum_px_p\,\mathrm{pr}_p:\Ab\to E$. For $y\in E(\QQ)$ let $\xi_y=\OO_E([y]-[O])$, and for
$y\in E(\QQ)^m$ write $(y_p)_p=\bigotimes_p\mathrm{pr}_p^*\xi_{y_p}$. All line bundles below are defined over $\QQ$ on proper
geometrically integral varieties. For these, an isomorphism over $\Qbar$ descends to $\QQ$: if $M$ is trivial over $\Qbar$,
then $H^0(M)$ is one-dimensional over $\QQ$, and a nonzero section is nowhere zero. We use three standard facts.
(F1) A divisor class on $E$ is determined by its degree and its sum in the group law (Abel), so $[k]^*\OO_E(O)\cong\OO_E(k^2O)$, because the $k$-torsion points sum to $O$.
(F2) For translation $\tau_a(t)=t+a$, $\tau_a^*\OO_E(O)=\OO_E([-a])=\OO_E(O)\otimes\xi_{-a}$.
(F3) For homomorphisms $\psi_1,\psi_2:\Ab\to E$ and $M\in\Pic^0(E)$, $(\psi_1+\psi_2)^*M\cong\psi_1^*M\otimes\psi_2^*M$, and
$[k]^*\xi_y=\xi_{ky}$. Hence $\phi_x^*\xi_y=(x_py)_p$ \cite{Mumford70}.

\begin{lemma}[quadratic lift]\label{D:l:lift}
Let $\beta_p=\mathrm{pr}_p^*\OO_E(O)$ and, for $p\ne q$,
$\beta_{pq}=(\mathrm{pr}_p+\mathrm{pr}_q)^*\OO_E(O)\otimes\beta_p^{-1}\otimes\beta_q^{-1}$. Let $\tilde P:\Sym_m(\ZZ)\to\Pic(\Ab)$
be the homomorphism with $\tilde P(E_{pp})=\beta_p$ and $\tilde P(E_{pq}+E_{qp})=\beta_{pq}$. Then
$\tilde P(xx^{\mathsf T})\cong\phi_x^*\OO_E(O)$ for every $x\in\ZZ^m$.
\end{lemma}

\begin{proof}
Write $\Pic$ additively and put $\mathcal Q(x)=\phi_x^*\OO_E(O)$. The theorem of the cube for three morphisms into an abelian
variety \cite[\S6]{Mumford70}, applied to $\phi_x,\phi_y,\phi_w$ with $\phi_x+\phi_y=\phi_{x+y}$, gives
$\mathcal Q(x+y+w)-\mathcal Q(x+y)-\mathcal Q(x+w)-\mathcal Q(y+w)+\mathcal Q(x)+\mathcal Q(y)+\mathcal Q(w)=0$. So
$B(x,y)=\mathcal Q(x+y)-\mathcal Q(x)-\mathcal Q(y)$ is symmetric and biadditive, and $\mathcal Q(0)=0$. Since $[-1]^*\OO_E(O)\cong\OO_E(O)$, $\mathcal Q$ is even,
so $0=\mathcal Q(x)+\mathcal Q(-x)+B(x,-x)=2\mathcal Q(x)-B(x,x)$. By induction $\mathcal Q(kx)=k^2\mathcal Q(x)$, and expanding
$\mathcal Q(\sum x_pe_p)$ by $B$ gives $\sum_px_p^2\beta_p+\sum_{p<q}x_px_q\beta_{pq}=\tilde P(xx^{\mathsf T})$.
\end{proof}

Fix $Q_1=(1,1)\in E(\QQ)$, a point $\ne O$. Define the homomorphism $T:\Sym_m(\ZZ)\to\Pic^0(\Ab)$ by
$T(S)_p=S_{p0}Q_1$ for $p\ne0'$ and $T(S)_{0'}=S_{0'0'}Q_1$, and put $\mathcal L(S)=\tilde P(S)\otimes T(S)$. Let
$j_0,j_{0'}:E\to\Ab$ be the inclusions of the coordinate axes $\Gamma_0,\Gamma_{0'}$ of the factors $0$ and $0'$; they meet
transversally at the origin $P$ of $\Ab$. Let $o_0=j_0(Q_1)$ and $o_{0'}=j_{0'}(Q_1)$.

\begin{lemma}\label{D:l:twist}
\begin{enumerate}
\item $j_0^*\mathcal L(S)\cong\OO_E(S_{00}[Q_1])$ and $j_{0'}^*\mathcal L(S)\cong\OO_E(S_{0'0'}[Q_1])$.
\item For $x\in\ZZ^m$ with $x_0=x_{0'}$, the morphism $\psi_x=\phi_x-x_0Q_1$ satisfies $\psi_x^*\OO_E(O)\cong\mathcal L(xx^{\mathsf T})$.
\item If $x_0=x_{0'}=1$, then $\psi_x\circ j_0(t)=\psi_x\circ j_{0'}(t)=t-Q_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\mathrm{pr}_p\circ j_0$ is the identity for $p=0$ and constant otherwise, so $j_0^*(y_p)_p=\xi_{y_0}$, and
$j_0^*\tilde P(xx^{\mathsf T})=[x_0]^*\OO_E(O)\cong\OO_E(x_0^2O)$ by Lemma~\ref{D:l:lift} and (F1). Both $S\mapsto j_0^*\tilde P(S)$ and
$S\mapsto\OO_E(S_{00}O)$ are homomorphisms. They agree on the matrices $xx^{\mathsf T}$, which generate $\Sym_m(\ZZ)$ because
$E_{pq}+E_{qp}=(e_p+e_q)(e_p+e_q)^{\mathsf T}-E_{pp}-E_{qq}$. So $j_0^*\mathcal L(S)=\OO_E(S_{00}O)\otimes\xi_{S_{00}Q_1}$, of degree
$S_{00}$ and sum $S_{00}Q_1$; by (F1) this is $\OO_E(S_{00}[Q_1])$. The factor $0'$ is the same, using $T(S)_{0'}=S_{0'0'}Q_1$.
(2) By (F2) with $a=-x_0Q_1$ and then (F3),
$\psi_x^*\OO_E(O)=\phi_x^*(\OO_E(O)\otimes\xi_{x_0Q_1})=\tilde P(xx^{\mathsf T})\otimes(x_px_0Q_1)_p$. Moreover $T(xx^{\mathsf T})_p=x_px_0Q_1$ for $p\ne0'$,
and $T(xx^{\mathsf T})_{0'}=x_{0'}^2Q_1=x_{0'}x_0Q_1$ because $x_0=x_{0'}$. (3) $\phi_x(j_0t)=x_0t$.
\end{proof}

\paragraph{Cohomology.} Let $V=H^1(E;\ZZ)$, so $H^1(\Ab;\ZZ)=\bigoplus_pV_p$. For $S\in\Sym_m(\QQ)$ let $[S]\in H^2(\Ab;\QQ)$ be the
linear extension of $xx^{\mathsf T}\mapsto\phi_x^*\omega$. Then $c_1(\mathcal L(S))=[S]$, since $c_1(\phi_x^*\OO_E(O))=\phi_x^*\omega$ and
$c_1$ kills $\Pic^0$. Given $a,b\in H^1(\Ab;\ZZ)$, let $M_p\in M_2(\ZZ)$ be the matrix of $c\mapsto(a(c),b(c))$ on $H_1$ of the factor $p$.

\begin{lemma}\label{D:l:cup}
For $p\ne q$, the Künneth component of $a\cup b$ in $V_p\otimes V_q$, read as a bilinear form on
$H_1(E)\times H_1(E)$, is $(c,c')\mapsto c^{\mathsf T}M_p^{\mathsf T}JM_qc'$ with $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. The same
component of $[S]$ is $S_{pq}\,c^{\mathsf T}Jc'$, and the $(p,p)$-component of $[S]$ is $S_{pp}\,\omega_p$. In particular
$S\mapsto[S]$ is injective.
\end{lemma}

\begin{proof}
Write $a=\sum_pa_p$, $b=\sum_pb_p$ with $a_p,b_p\in V_p$. The $(p,q)$-component of $a\cup b$ is $a_p\times b_q-b_p\times a_q$,
which as a form is $a_p(c)b_q(c')-b_p(c)a_q(c')=\det[M_pc,M_qc']$. For $[E_{pq}+E_{qp}]=c_1(\beta_{pq})$, the mixed part of
$(\mathrm{pr}_p+\mathrm{pr}_q)^*(\alpha^*\cup\beta^*)$ is $\alpha^*_p\times\beta^*_q-\beta^*_p\times\alpha^*_q$, i.e.\ the form $\det[c,c']$. Finally
$[E_{pp}]=\mathrm{pr}_p^*\omega$. Distinct Künneth components are independent, which gives injectivity.
\end{proof}

\paragraph{Construction.} Choose a $\ZZ$-basis $h_1,\dots,h_r$ of $\Lambda$ ($r\ge m\ge2$) whose classes $[h_s]$ lie as deep in the
ample cone as required below. This is possible: $I\in\Lambda$ is primitive and $[I]=\sum_p\mathrm{pr}_p^*\omega$ is ample. Extend $I$ to a basis
$I,e_2,\dots,e_r$, put $h=KI+e_2$ for $K\gg0$, and use the basis $h,\ I+Mh,\ e_3+Mh,\dots,e_r+Mh$ for $M\gg0$; the ample cone is open.
Put $\mathcal L_s=\mathcal L(h_s)$ and $N=\Gamma_0\cup\Gamma_{0'}$, a nodal curve with node $P$.

\begin{lemma}[Bertini along a nodal curve]\label{D:l:bertini}
Let $Y\subseteq\Ab$ be smooth, projective and connected of dimension $k\ge3$ with $N\subset Y$. Let $H$ be an ample line bundle on $\Ab$ with $\mathcal I_N\otimes H$
globally generated. Then a general $D\in|\mathcal I_N\otimes H|$ cuts $Y$ in a smooth connected variety of dimension $k-1$
containing $N$.
\end{lemma}

\begin{proof}
Off $N$ this is Bertini's theorem for base-point-free systems in characteristic $0$. Let $z\in N$ and let $s$ define $D$. Then
$D\cap Y$ is smooth at $z$ iff $ds_z|_{T_zY}\ne0$. By global generation, the differentials $ds_z$ of sections of $\mathcal I_N\otimes H$ fill
the conormal space $(\mathcal I_N+\mathfrak m_z^2)/\mathfrak m_z^2$, whose restriction to $T_zY$ is the annihilator of the Zariski tangent space
$T_zN$. That annihilator has dimension $k-1$ at smooth points of $N$ and $k-2\ge1$ at the node, where $T_PN$ is spanned by the two
transverse tangent lines. So the bad $D$ at a fixed $z$ form a linear subspace of codimension $\ge k-2$ at $P$ and $\ge k-1$ elsewhere.
As $z$ runs over the curve $N$, the union has codimension $\ge k-2\ge1$. Connectedness holds because $D\cap Y$ is an ample divisor in $Y$ with $\dim Y\ge2$.
\end{proof}

Fix a very ample $H$ on $\Ab$ with $\mathcal I_N\otimes H$ globally generated. Applying Lemma~\ref{D:l:bertini} $m-2$ times gives a smooth connected
complete intersection surface $\Sigma\supset N$ over $\QQ$; rational points are Zariski dense in the parameter spaces.
By the Lefschetz hyperplane theorem, applied at each step to the smooth affine complement, $H^1(\Ab;\ZZ)\to H^1(\Sigma;\ZZ)$ is an isomorphism and
$H^2(\Ab;\ZZ)\to H^2(\Sigma;\ZZ)$ is injective. We now require the $[h_s]$ so deep that
$H^1(\Sigma,\mathcal I_N\otimes\mathcal L_s)=0$ and $\mathcal I_N\otimes\mathcal L_s|_\Sigma$ is globally generated with sections separating
points off $N$ (Fujita's vanishing theorem and Castelnuovo--Mumford regularity, \cite{Fujita83}, \cite[Ch.~1]{Lazarsfeld04}; only the numerical class matters, since $\mathcal L_s\otimes H^{-k}$ is ample when its class is).

Since $N$ is a tree of two smooth curves, $\Pic(N)\to\Pic(\Gamma_0)\times\Pic(\Gamma_{0'})$ is injective. By Lemma~\ref{D:l:twist}(1),
$\mathcal L_s|_N\cong\OO_N(d_so_0+d'_so_{0'})$ with $d_s=(h_s)_{00}$ and $d'_s=(h_s)_{0'0'}$, so it has a section $\sigma_N$ with divisor exactly
$d_so_0+d'_so_{0'}$. Lift it to $\tilde\sigma\in H^0(\Sigma,\mathcal L_s)$ and add a general element of $H^0(\Sigma,\mathcal I_N\otimes\mathcal L_s)$.
Every member $D_s$ of this family meets $N$ exactly in $\{o_0,o_{0'}\}$. The linear system spanned by $\tilde\sigma$ and
$H^0(\mathcal I_N\otimes\mathcal L_s)$ has finite base locus and is not composed with a pencil, so a general $D_s$ is geometrically irreducible
(Bertini's irreducibility theorem \cite{Jouanolou83}). Choose all of this over $\QQ$. Put
\[D=\textstyle\bigcup_sD_s,\qquad W_G=\Sigma\setminus D,\qquad A=N\cap W_G=N\setminus\{o_0,o_{0'}\},\]
and let $f:A\to\Chat$ be $t\mapsto\iota(t-Q_1)$ on both branches, where $\iota(x,y)=(x,y,1)$ on $E\setminus\{O\}$. The two branches agree at
the node (value $\iota(-Q_1)$), and the node is a transverse intersection, so $f$ is a regular map on the reduced curve $A$. $W_G$ is
affine, since $\sum_sD_s$ is the divisor of a section of the ample bundle $\bigotimes_s\mathcal L_s|_\Sigma$. Every property used is either an
open condition on parameters or checkable by Gröbner bases and absolute factorisation. Candidates exist, so a search over rational parameters
computes $(W_G,A,f)$, a finite morphism $\pi:W_G\to\mathbb A^2_\QQ$ (Noether normalisation), generators $\ell_1,\dots,\ell_t$ of the ideal of $A$
in $\QQ[W_G]$, and a lift $\tilde f\in\QQ[W_G]^3$ of $f$, all from $G$.

\begin{lemma}\label{D:l:cohW}
$H^1(\Ab;\ZZ)\to H^1(W_G;\ZZ)$ is an isomorphism, and the kernel of $H^2(\Sigma;\QQ)\to H^2(W_G;\QQ)$ is spanned by the
classes $[h_s]|_\Sigma$.
\end{lemma}

\begin{proof}
The pair sequence reads $H^1(\Sigma,W_G)\to H^1(\Sigma)\to H^1(W_G)\to H^2(\Sigma,W_G)\to H^2(\Sigma)$. By excision and Lefschetz
duality on the compact oriented $4$-manifold $\Sigma$, $H^k(\Sigma,\Sigma\setminus D;\ZZ)\cong H_{4-k}(D;\ZZ)$. This vanishes for $k=1$,
and for $k=2$ it is free on the irreducible components $D_s$, mapping $D_s$ to $c_1(\mathcal L_s|_\Sigma)=[h_s]|_\Sigma$. These classes are
linearly independent by Lemma~\ref{D:l:cup} and injectivity of restriction, so $H^2(\Sigma,W_G)\to H^2(\Sigma)$ is injective. Both claims follow, using
$H^1(\Ab)\cong H^1(\Sigma)$.
\end{proof}

\begin{theorem}\label{D:t:ext}
The following are equivalent: (a) $G$ has a solution with $z_0=z_{0'}=1$; (b) $f$ extends to a regular map $W_G\to\Chat$
defined over $\QQ$; (c) $f$ extends to a continuous map $W_G(\CC)\to\Chat$; (d) there are $a,b\in H^1(W_G;\ZZ)$ with
$a|_A=(p\circ f)^*\alpha^*$, $b|_A=(p\circ f)^*\beta^*$ and $3\,a\cup b=0$.
\end{theorem}

\begin{proof}
(b)$\Rightarrow$(c) is trivial, and (c)$\Rightarrow$(d) is Lemma~\ref{D:l:euler}.

(d)$\Rightarrow$(a). By Lemma~\ref{D:l:cohW}, $a,b$ come from $H^1(\Ab;\ZZ)$. Since $3(a\cup b)|_{W_G}=0$, Lemma~\ref{D:l:cohW} and
injectivity of $H^2(\Ab;\QQ)\to H^2(\Sigma;\QQ)$ give $a\cup b=\sum_sq_s[h_s]=[S]$ with $S=\sum q_sh_s\in\Lambda\otimes\QQ$. On
$\Gamma_0\setminus\{o_0\}$ the map $p\circ f$ is the restriction of a translation, which is homotopic to the identity. Also $H^1(E)\to H^1(E\setminus\{\mathrm{pt}\})$ is
injective. So $M_0=M_{0'}=I$. Lemma~\ref{D:l:cup} with $p=0$ gives $JM_q=S_{0q}J$, i.e.\ $M_q=S_{0q}I$; put $n_q=S_{0q}\in\ZZ$ (integral since $M_q$ is) and
$n_0=n_{0'}=1$. Then $a=\phi_n^*\alpha^*$ and $b=\phi_n^*\beta^*$, so $a\cup b=\phi_n^*\omega=[nn^{\mathsf T}]$. By injectivity in
Lemma~\ref{D:l:cup}, $nn^{\mathsf T}=S$, hence $Q_j(n)=L_j(S)=0$ for all $j$.

(a)$\Rightarrow$(b). Let $n$ be a solution with $n_0=n_{0'}=1$ and $\psi=\psi_n:\Ab\to E$, a morphism over $\QQ$. By
Lemma~\ref{D:l:twist}(3), $p\circ f=\psi|_A$. As $nn^{\mathsf T}\in\Lambda$, write $nn^{\mathsf T}=\sum k_sh_s$. Lemma~\ref{D:l:twist}(2) gives
$\psi^*\OO_E(O)\cong\bigotimes_s\mathcal L_s^{k_s}$. Restricted to $\Sigma$ this is $\OO_\Sigma(\sum k_sD_s)$, which is trivial on $W_G$. Hence
$\psi^*\OO(-1)|_{W_G}\cong\OO_{W_G}$, and a trivialising section is a regular map $F_0:W_G\to\Chat$ over $\QQ$ with $p\circ F_0=\psi$.
Now $f$ and $F_0|_A$ are nowhere vanishing sections of the same line bundle on $A$, so $f=uF_0|_A$ with $u\in\OO(A)^*$. A unit on
$E\setminus\{\mathrm{pt}\}$ has divisor of degree $0$ supported at one point, hence is constant. $A$ is connected, so $u$ is a constant, in
$\QQ^*$ by Galois invariance. Then $F=uF_0$ is a regular extension of $f$ over $\QQ$, since $\Chat$ is stable under scaling.
\end{proof}

No elliptic curve with complex multiplication has to be avoided: Lemma~\ref{D:l:cup} computes $a\cup b$ directly, and the Néron--Severi group
never enters.

\paragraph{The system.} Make $\QQ[W_G]$ a $\QQ[y_1,y_2]$-algebra through a finite morphism $\pi':W_G\to\mathbb A^2_\QQ$. It is finite and
flat (miracle flatness: $W_G$ is Cohen--Macaulay and $\mathbb A^2$ regular), hence projective, hence free (Quillen--Suslin), with basis
$e_1,\dots,e_b$ and structure constants $\mu_{ijk}\in\QQ[y]$. Let $\hat S_G$ be the system over $\QQ[W_G]$ in unknowns
$X,Y,Z,U,V,W,P_{\bullet,l}$:
\[Y^2Z-X^3+XZ^2-Z^3=0,\quad UX+VY+WZ=1,\quad X-\tilde f_X=\textstyle\sum_l\ell_lP_{X,l}\ \ (\text{likewise }Y,Z).\]
Write each unknown as $\sum_iu_ie_i$, expand with the $\mu_{ijk}$, substitute $y_k\mapsto g_k$, take coordinates and clear denominators. This gives
a system $S_G=S_G(g_1,g_2)$ with coefficients in $\ZZ[g_1,g_2]$, computable from $G$ and $\pi'$.

\begin{theorem}\label{D:t:sandwichB}
Let $R$ be a commutative $\QQ$-algebra, $g_1,g_2\in R$, $T$ a topological space, and $\chi:R\to C(T,\CC)$ a ring homomorphism. Suppose
$\gamma=(\chi g_1,\chi g_2):T\to\CC^2$ has a continuous section $\sigma$ over a nonempty open set $U\subseteq\CC^2$. Then there is a
computable family $G\mapsto S'_G$ over $\ZZ[g_1,g_2]$ with $S'_G$ solvable in $R$ iff $G$ is solvable. In particular $\HT(R;g_1,g_2)$ is undecidable.
\end{theorem}

\begin{proof}
\emph{The case $U=\CC^2$, $\pi'=\pi$.} If $G$ is solvable, the regular extension $F$ of Theorem~\ref{D:t:ext}, together with $U,V,W$ (by the
Nullstellensatz, since $X,Y,Z$ have no common zero on $W_G(\CC)$, they generate the unit ideal of $\QQ[W_G]$) and $P$ (since $X-\tilde f_X$ vanishes on
$A$), solves $\hat S_G$ in $\QQ[W_G]$. Its coordinates lie in $\QQ[y]$, and $y\mapsto g$ gives a solution of $S_G$ in $R$. Conversely, a solution of
$S_G$ in $R$ is a solution of $\hat S_G$ in $R_W=R\otimes_{\QQ[y]}\QQ[W_G]$. Let $Z_T=\{(t,w)\in T\times W_G(\CC):\gamma(t)=\pi(w)\}$ with projections
$q_T,q_W$. The map $\Theta:R_W\to C(Z_T,\CC)$, $r\otimes h\mapsto(\chi(r)\circ q_T)(h\circ q_W)$, is a well-defined ring homomorphism, because
$\chi(g_k)\circ q_T=\pi_k\circ q_W$. Applying $\Theta$ gives a continuous $\hat F:Z_T\to\Chat$ with $\hat F=f\circ q_W$ on $q_W^{-1}(A)$, where all
$\ell_l$ vanish. Then $s(w)=(\sigma(\pi(w)),w)$ is a continuous map $W_G(\CC)\to Z_T$, and $\hat F\circ s$ extends $f$. Theorem~\ref{D:t:ext}
gives (a).

\emph{General $U$.} Shrink $U$ to a polydisc $U_1\times U_2$ with $0\notin U_1,U_2$. Replacing $g_k$ by $g_k^{e_k}$ with
$e_k\cdot(\text{angle of }U_k\text{ seen from }0)>2\pi$ makes the image of $U$ contain a point of $(0,\infty)^2$. Near a preimage, a local inverse of
$w\mapsto w^{e_k}$ composed with $\sigma$ is a continuous section $\sigma'$ of $(\chi(g_1^{e_1}),\chi(g_2^{e_2}))$ over a ball $B(c,r)$ with $c\in\QQ^2$ and $r\in\QQ$. Let
$\rho(w)=|\pi(w)|^2$, a proper semialgebraic function on $W_G(\CC)$. By Hardt's triviality theorem \cite{Hardt80,BCR98}, beyond some $\rho_0$ the
pair $(W_G,A)$ is semialgebraically trivial over $\rho$. So for $\lambda^2>\rho_0$ the inclusion of $(W_\lambda,A\cap W_\lambda)$, where
$W_\lambda=\{\rho<\lambda^2\}$, is a homotopy equivalence of pairs. $\rho_0$ is computable: the proof of Hardt's theorem through cylindrical algebraic decomposition
is effective. Take an integer $\lambda>\sqrt{\rho_0}/r$, $\pi'=\pi/\lambda+c$, and $S'_G$ the system $S_G$ for $\pi'$ in the constants
$g_k^{e_k}$. The forward direction is as before. Backwards, $s(w)=(\sigma'(\pi'(w)),w)$ is defined on $\pi'^{-1}(B(c,r))=W_{\lambda r}$, and
$\hat F\circ s$ extends $f|_{A\cap W_{\lambda r}}$. Lemma~\ref{D:l:euler} gives classes as in (d) on $W_{\lambda r}$, and the homotopy equivalence
transports them to $W_G$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:t:sandwich}]
Take $T=\CC^2$, $\chi$ the inclusion, $g=(z_1,z_2)$ and $\sigma=\mathrm{id}$. The first case of the proof applies, with no localisation.
\end{proof}

\begin{corollary}\label{D:c:examples}
$\HT(R;g_1,g_2)$ is undecidable in each of the following cases:
(i) $\QQ[z_1,z_2]\subseteq R\subseteq C(D,\CC)$ for any nonempty open $D\subseteq\CC^n$, $n\ge2$, with $g=(z_1,z_2)$; for example $\OO$ of a ball or polydisc, $H^\infty(D)$ and the disc algebra of $D$.
(ii) $X$ an irreducible affine variety of dimension $\ge2$ over $\Qbar$, $R$ any ring between $\Qbar[X]$ and $C(X(\CC),\CC)$, including $\OO(X^{\rm an})$, with constants the generators of $\Qbar[X]$. No smoothness or normality is required.
(iii) $X$ a reduced complex space and $g_1,g_2\in\OO(X)$ with $dg_1\wedge dg_2\ne0$ at some smooth point; $R=\OO(X)$.
\end{corollary}

\begin{proof}
In each case $\gamma$ has a local holomorphic section: in (i) $\gamma$ is the projection onto the first two coordinates, with constant-slice section
$(z_1,z_2)\mapsto(z_1,z_2,a_3,\dots,a_n)$ near any $a\in D$; in (ii) and (iii), by the inverse function theorem on a
two-dimensional slice through a point where two constants (or integer combinations of them) have independent differentials.
\end{proof}

\begin{proposition}[analytic continuation and direct-limit collapse]\label{D:p:continuation}
\textup{(1)} Let $D_r=\{z\in\CC^2:|z|<r\}$. Every ring $\OO(D_{1/n})$ \textup{(}$n\ge1$\textup{)} has undecidable, $\Sig01$-hard $\HT(\OO(D_{1/n});z_1,z_2)$, whereas the direct limit $\CC\{z_1,z_2\}=\varinjlim_n\OO(D_{1/n})$ of convergent power-series germs at $0\in\CC^2$ has decidable $\HT(\CC\{z_1,z_2\};z_1,z_2)$.
\textup{(2)} There is a computable map $G\mapsto\widetilde S_G$ to finite systems over $\ZZ[z_1,z_2]$ such that \emph{every} $\widetilde S_G$ is solvable in $\CC\{z_1,z_2\}$, yet $\widetilde S_G$ admits a holomorphic \textup{(}or even merely continuous\textup{)} solution on the unit ball $D_1$ if and only if $G\in\HT(\ZZ)$ \textup{(}in which case it has a polynomial solution in $\QQ[z_1,z_2]$\textup{)}.
\end{proposition}

\begin{proof}
(1) Undecidability for each fixed $n$ is Corollary~\ref{D:c:examples}(i). By Artin's analytic approximation theorem \cite{Artin68}, a polynomial system over $\ZZ[z_1,z_2]$ is solvable in $\CC\{z_1,z_2\}$ iff it is solvable in $\CC[[z_1,z_2]]$, and in characteristic~$0$ we have $\HT(\CC[[z_1,z_2]];z_1,z_2)\equiv_{\mathrm m}\HT(\CC)$ (Proposition~\ref{C:p:powerseries}), which is decidable.

(2) Since $A\subset W_G$ has dimension~$1$, its image $\pi(A)\subset\mathbb A^2_\QQ$ is a proper algebraic curve whose defining equation is computable by elimination; searching $\ZZ^2$ computably finds $c\in\ZZ^2\setminus\pi(A(\CC))$. Put $\pi_1(w)=\pi(w)-c$, so $0\notin\pi_1(A(\CC))$, compute an integer $\lambda>\sqrt{\rho_0}$ from effective Hardt triviality for $\rho_1(w)=|\pi_1(w)|^2$ so that $(W_\lambda,A\cap W_\lambda)\hookrightarrow(W_G,A)$ is a homotopy equivalence of pairs ($W_\lambda=\{\rho_1<\lambda^2\}$), set $\pi'=\pi_1/\lambda$, and let $\widetilde S_G$ be the system $S_G$ constructed with $\pi'$. The finite algebra $R_0=\CC\{z_1,z_2\}\otimes_{\QQ[y]}\QQ[W_G]$ over the local ring $\CC\{z_1,z_2\}$ is semilocal, with maximal ideals corresponding to the points of $\pi'^{-1}(0)\subset W_G(\CC)\setminus A(\CC)$. Hence the ideal generated by $\{\ell_l\}$ lies in no maximal ideal of $R_0$, so $\sum_l\ell_lh_l=1$ for some $h_l\in R_0$. Setting $(X,Y,Z)=(0,1,1)$ (which satisfies $Y^2Z-X^3+XZ^2-Z^3=0$), $(U,V,W)=(0,1,0)$ and $P_{\bullet,l}=(\bullet-\tilde f_\bullet)h_l$ solves $\hat S_G$ in $R_0$, giving a solution of $\widetilde S_G$ in $\CC\{z_1,z_2\}$ for every $G$. On the other hand, $\pi'^{-1}(D_1)=W_\lambda$, so the proof of Theorem~\ref{D:t:sandwichB} shows that $\widetilde S_G$ is solvable in $C(D_1,\CC)$ (or $\OO(D_1)$) iff $G\in\HT(\ZZ)$, in which case it has a solution in $\QQ[z_1,z_2]$.
\end{proof}

\begin{corollary}[Gelfand spectrum and convolution algebras]\label{D:c:banach}
\textup{(1)} Let $\mathcal A$ be a commutative unital Banach or Fr\'echet algebra over $\CC$ with Gelfand spectrum $\Delta(\mathcal A)$ and Gelfand transform $\Gamma\colon\mathcal A\to C(\Delta(\mathcal A),\CC)$. If $g_1,g_2\in\mathcal A$ are such that $(\Gamma g_1,\Gamma g_2)\colon\Delta(\mathcal A)\to\CC^2$ admits a continuous local section over a nonempty open subset of $\CC^2$, then $\HT(R;g_1,g_2)$ is undecidable and $\Sig01$-hard for every $\QQ$-subalgebra $\QQ[g_1,g_2]\subseteq R\subseteq\mathcal A$. In particular, for any commutative unital $C^*$-algebra $C(X,\CC)$ whose compact Hausdorff spectrum $X$ contains a topological $4$-ball $B^4\hookrightarrow X$, there exist $g_1,g_2\in C(X,\CC)$ with $\HT(C(X,\CC);g_1,g_2)$ undecidable.
\textup{(2)} Let $G$ be any discrete abelian group of torsion-free rank at least~$4$, choose four $\ZZ$-linearly independent elements $a_1,a_2,a_3,a_4\in G$, and set $g_1=\delta_{a_1}+2\delta_{a_2}$, $g_2=\delta_{a_3}+2\delta_{a_4}\in\QQ[G]$. Then for every ring $R$ under convolution with $\QQ[G]\subseteq R\subseteq C^*(G)$ \textup{(}including $\ell^1(G)$ and $C^*(G)$\textup{)}, $\HT(R;g_1,g_2)$ is undecidable and $\Sig01$-hard. By contrast, for $G=\ZZ$, $\HT(C^*(\ZZ);\delta_1)$ is decidable.
\textup{(3)} For the unitised convolution algebra $\CC\delta_0\oplus L^1(\RR^4)$ \textup{(}and $\CC\delta_0\oplus\mathcal S(\RR^4)$\textup{)}, there exist two Schwartz functions $g_1,g_2$ such that $\HT(\CC\delta_0\oplus L^1(\RR^4);g_1,g_2)$ is undecidable and $\Sig01$-hard.
\end{corollary}

\begin{proof}
(1) Apply Theorem~\ref{D:t:sandwichB} with $T=\Delta(\mathcal A)$ and $\chi=\Gamma|_R$. For $C(X,\CC)$ with a topological embedding $j\colon B^4\hookrightarrow X$ ($B^4\subset\CC^2$ a closed ball), $j(B^4)$ is closed in the normal space $X$, so Tietze's extension theorem extends $j^{-1}\colon j(B^4)\to B^4\subset\CC^2$ to $(g_1,g_2)\in C(X,\CC)^2$, and $j|_{\operatorname{int}(B^4)}$ is the required section.

(2) Extending the $\QQ$-linear map $\ZZ^4\otimes_\ZZ\QQ\to\RR^4$ ($a_k\mapsto e_k$) to $G\otimes_\ZZ\QQ\to\RR^4$ and composing with $G\to G\otimes_\ZZ\QQ$ yields a homomorphism $\psi\colon G\to\RR^4$ with $\psi(a_k)=e_k$. Then $\sigma\colon\RR^4\to\widehat G$, $\sigma(t)(g)=\exp(2\pi i\langle t,\psi(g)\rangle)$, is continuous in the Pontryagin topology, and for the Fourier transform $\chi\colon R\hookrightarrow C^*(G)\cong C(\widehat G,\CC)$ we have $(\chi g_1,\chi g_2)\circ\sigma(t)=(e^{2\pi it_1}+2e^{2\pi it_2},e^{2\pi it_3}+2e^{2\pi it_4})$. The real Jacobian determinant of $(t_1,t_2)\mapsto e^{2\pi it_1}+2e^{2\pi it_2}$ is $8\pi^2\sin(2\pi(t_2-t_1))$, which is nonzero at $(0,\frac14)$. By the inverse function theorem, $(\chi g_1,\chi g_2)$ admits a continuous local section over a nonempty open subset of $\CC^2$, so (1) applies. For $G=\ZZ$, under $C^*(\ZZ)\cong C(S^1,\CC)$ ($\delta_1\mapsto e^{i\theta}=x+iy$ on the real algebraic curve $S^1=\{x^2+y^2=1\}$), separating real and imaginary parts reduces $\HT(C^*(\ZZ);\delta_1)$ to $\HT(C(S^1,\RR);x,y)$, which is decidable by Theorem~\ref{D:t:real}(2).

(3) Take $g_1,g_2\in\mathcal S(\RR^4)\subset L^1(\RR^4)$ with Fourier transforms $\widehat{g_1}(\xi)=(\xi_1+i\xi_2)e^{-|\xi|^2}$ and $\widehat{g_2}(\xi)=(\xi_3+i\xi_4)e^{-|\xi|^2}$; the differential of $(\widehat{g_1},\widehat{g_2})$ at $\xi=0$ is the identity, so (1) applies to the Fourier transform on $\CC\delta_0\oplus L^1(\RR^4)$.
\end{proof}

\begin{remark}\label{D:r:sandwich}
(1) The reduction is many-one and defines no integers: integers appear only as cohomology classes.
(2) On the family $S_G$, solvability in every ring of the sandwich equals solvability in $\QQ[z_1,z_2]$, a $\Sig01$ condition.
(3) The hypothesis that $R$ contains $\QQ$ is used to divide by the denominators in the regular extension. Rings such as entire functions with integral
Taylor coefficients are not covered.
(4) With one named function $g:X\to\CC$ the local-section hypothesis fails, and the problem is open even for $\dim X\ge2$ (Question~\ref{D:q:onefunction}).
(5) The method needs a two-dimensional base: over a curve the obstruction group $H^2$ of a Stein curve vanishes, and every extension problem into a connected Oka manifold is solvable.
Corollary~\ref{D:c:nouniform} turns this into a theorem: no reduction of this kind exists in one variable.
\end{remark}

\subsection{One complex variable}\label{D:ss:onevar}

Fix a system $P_1,\dots,P_s\in\Qbar[z,u_1,\dots,u_m]$, let $V=\{P=0\}\subseteq\CC\times\CC^m$ and $f(z,u)=z$. A solution in a ring
$R$ of functions on $\CC$ is a section $z\mapsto(z,u(z))$ of $f$ with $u\in R^m$; $\Sol(R)$ is the set of solvable systems.

\paragraph{Topological input.} We use four facts from stratification theory.
(T1) There is a finite set $B\subset\CC$ over whose complement $f$ is a locally trivial fibration. One such $B$ is computable: take a
Whitney stratification of the closure of $V$ in $\mathbb P^m\times\CC$ in which $V$ is a union of strata, let $B$ be the set of critical values
of the projection on the strata, and refine so that the fibres over $B$ are unions of strata (Thom's first isotopy lemma, \cite{Verdier76}; computable stratifications \cite{MostowskiRannou91}).
(T2) For $p\in V_b$ and small $\varepsilon$, then smaller $\delta$, the map $f:V\cap\bar B_\varepsilon(p)\cap f^{-1}(\bar D_\delta(b)\setminus\{b\})\to\bar D_\delta(b)\setminus\{b\}$ is a locally trivial fibration, with Milnor fibre $M_p$ and monodromy $h_p$ \cite{Le77}.
(T3) For $\varepsilon'<\varepsilon$ small and $|t-b|$ small, the tube of radius $\varepsilon$ retracts onto that of radius $\varepsilon'$ by a deformation preserving the fibres of $f$. This comes from Thom's $a_f$ condition \cite{BMM94} and a controlled vector field.
(T4) The data below are constant along connected strata of $V_b$ (relative form of (T2)--(T3)).
Finally, (T5) is elementary: a locally trivial fibration over a circle has a section iff its monodromy fixes a path component of the fibre.

Fix $x_0\notin B$ and disjoint arcs $\alpha_b$ from $x_0$ to points $q_b$ near $b$, and let $\tau_b:\pi_0(V_{x_0})\to\pi_0(V_{q_b})$ be transport.
For $p\in V_b$ let $\Phi(p)\subseteq\pi_0(V_{q_b})$ be the set of components containing the radial transport of an $h_p$-fixed component of
$M_p$, and $\Phi_b=\bigcup_{p\in V_b}\Phi(p)$.

\begin{theorem}\label{D:t:cc}
$V$ has a continuous section iff there is $c\in\pi_0(V_{x_0})$ with $\tau_b(c)\in\Phi_b$ for every $b\in B$. This is decidable, so
$\HT(C(\CC,\CC);z)$ with coefficients in $\Qbar[z]$ is decidable.
\end{theorem}

\begin{proof}
\emph{Local lemma.} (i) If $\sigma$ is a continuous section over $\bar D_r(b)$ with $\sigma(b)=p$, then the component of $\sigma(q_b)$ lies in $\Phi(p)$.
Indeed, by continuity $\sigma$ maps a small circle about $b$ into the Milnor tube, so it lands in an $h_p$-fixed component by (T5), and $\sigma$
along the radius transports it to $q_b$. (ii) Conversely, if $\kappa\in\Phi(p)$, there is such a $\sigma$ with $\sigma(q_b)\in\kappa$. Take
$\varepsilon_k\downarrow0$ and $\delta_k\downarrow0$, $\delta_{k+1}\le\delta_k/2$, with fibre-preserving retractions $H^k_t$ of the $\varepsilon_{k-1}$-tube
onto the $\varepsilon_k$-tube over $\bar D_{\delta_k}\setminus\{b\}$ (T3). By (T5) and homotopy lifting there is a section $\sigma_0$ of the
$\varepsilon_0$-tube over the punctured disc through the fixed component. Inductively push $\sigma_{k-1}$ into the $\varepsilon_k$-tube, interpolating
$H^k_{\lambda(|z-b|)}$ over the annulus $\delta_k/2\le|z-b|\le\delta_k$. The sections stabilise on every $\{|z-b|\ge\eta\}$, and $\sigma(b)=p$
makes the limit continuous.

\emph{Global criterion.} Necessity: take $c$ to be the component of $s(x_0)$ and apply (i) with $p=s(b)$. Sufficiency: choose local sections
$\sigma_b$ by (ii) on small disjoint discs, $Y=\CC\setminus\bigcup_bD_{r_b/2}(b)$, closed annuli $A_b$, and $L=\bigcup A_b\cup\bigcup\alpha_b$.
The inclusion $L\subset Y$ is a homotopy equivalence: both are one-dimensional homotopy types, and it induces an isomorphism of the free fundamental groups. Define a section on
$L$ by $\sigma_b$ on $A_b$ and by paths over $\alpha_b$ from a point of $c$ to $\sigma_b(q_b)$, which exist because $\sigma_b(q_b)\in\tau_b(c)$. The relative
homotopy lifting property of the fibration over $Y$ extends it to $Y$, and it glues with the $\sigma_b$ on the inner discs. The base
$\CC\setminus B$ has free fundamental group and the end at infinity imposes nothing, so the local problems interact only through $c$.

\emph{Algorithm.} Compute $B$ and a stratification as in (T1), choose one real algebraic sample point $p$ in each connected stratum of each $V_b$, and
compute Milnor radii. The radii at which spheres fail to be transverse to strata form a semialgebraic set that is finite near $0$. A component of $M_p$ is
$h_p$-fixed iff the component of the tube over the circle containing it meets $M_p$ only in it. By (T4) the sample points give $\Phi_b$.
All remaining steps compute connected components of semialgebraic sets over $\Qbar\cap\RR$.
\end{proof}

The same argument applies to $C(U,\CC)$ for $U\subseteq\CC$ open semialgebraic and to affine curves over $\Qbar$. The extra free generators
$\gamma_j$ of $\pi_1$ add the condition that $c$ be fixed by their monodromy. Every step is a quantifier elimination or a stratification, so the
algorithm runs in doubly exponential time. The problem is $\NP$-hard: a system without $z$ is solvable in $C(\CC,\CC)$ iff it is solvable in
$\CC$ (use constants; conversely evaluate at a point), and Hilbert's Nullstellensatz problem $\mathrm{HN}$ is $\NP$-hard.

\paragraph{Smooth functions.} For $b\in B$ let $\Psi_b\subseteq\pi_0(V_{q_b})$ be the set of classes reached on the ray from $b$ by
holomorphic section germs $u\in\CC\{z-b\}^m$ of $V$ at $b$. Condition (HG) says: there is $c\in\pi_0(V_{x_0})$ with $\tau_b(c)\in\Psi_b$ for all $b\in B$.

\begin{theorem}\label{D:t:smooth}
$V$ has a $C^\infty$ section iff (HG) holds, and (HG) is decidable. Hence $\HT(C^\infty(\CC,\CC);z)$ with coefficients in $\Qbar[z]$ is decidable.
\end{theorem}

\begin{proof}
\emph{Necessity.} Let $s$ be a smooth section. Its Taylor series at $b$ in $\zeta=z-b$, $\bar\zeta$ is a formal solution $U(\zeta,\bar\zeta)$.
By Artin's approximation theorem \cite{Artin68} there is a convergent solution $\tilde U\equiv U$ modulo $(\zeta,\bar\zeta)^N$. On the ray, two
compact pieces of distinct components of the fibre over $b+re$ are at distance $\ge cr^L$ (Łojasiewicz). So for $N>L$, $\tilde U(\zeta,\bar\zeta)$ lies in
the class of $s$. The family $\tilde U(\zeta,t\bar\zeta)$, $t\in[0,1]$, connects it to the holomorphic germ $\tilde U(\zeta,0)$. So $[s(q_b)]\in\Psi_b$,
and transport along $\alpha_b$ gives (HG).

\emph{Sufficiency.} By Artin approximation \cite{Artin69}, choose algebraic holomorphic germs $h_b$ realising $\tau_b(c)$. The construction of Theorem~\ref{D:t:cc} gives a continuous section on
$Y$ equal to $h_b$ near the annuli. It remains to smooth a continuous section of $V$ over $Y$ relative to the annuli (``Lemma R''). Over
$Y\setminus B$ the stratum structure of $V$ may still force the section through singular strata. We first replace $V$ by a closed subfamily
$W\subseteq V$ of generic fibre dimension $\le1$ (including the Zariski closures of the algebraic germs $h_b$) that contains a holomorphic branch through every component of every fibre and meets each component of
$V_z$ in a nonempty connected set for $z$ outside a finite set $B_W\supseteq B$. $W$ is constructed over $\overline{\CC(z)}$ by joining points in each component by
irreducible curves and descending, with constructibility of geometric connectedness of fibres \cite[IV$_3$, \S9.7]{EGA}. Enlarging $B$ to $B_W$ (with holomorphic germs of $W$ at each $b'\in B_W\setminus B$), the section is moved into
$W$ over $Y'=\CC\setminus\bigcup_{b\in B_W}D_{r_b/2}(b)$ by relative homotopy lifting. In fibre dimension $1$, the normalisation $\tilde W\to Y'$ is a smooth submersion and the singular locus is an unramified holomorphic cover of $Y'$; along the smooth curves in $Y'$ where the section switches branches through a singular section, composing with a flat function in local normalisation charts glues the smooth lifts $C^\infty$-smoothly, while elsewhere Whitney approximation in the smooth part applies.

\emph{Decidability.} Identify $\CC[[t]]$ with $\RR[[r]]+i\RR[[r]]$ along the ray $t=re^{i\theta}$ from $b$ to $q_b$. Each component $\kappa\in\pi_0(V_{q_b})$ is open in $V$ over $(0,r_0)$ and hence defined there by a finite Boolean combination of strict polynomial inequalities over $\Qbar\cap\RR$. By Artin approximation \cite{Artin68}, a formal solution $u\in\CC[[t]]^m$ satisfying those strict inequalities in the ordered field $\RR((r))$ can be approximated to a convergent solution in $\CC\{t\}^m$ with the same leading terms, hence lying in $\kappa$. Thus membership in $\Psi_b$ is a first-order sentence over $(\RR((r)),r)$ (using the definability of $\RR[[r]]$ and the order as in Theorem~\ref{D:t:analytic} below), which is decidable by the Ax--Kochen--Ershov theorem \cite{AxKochen65,Pas90}.
\end{proof}

\paragraph{Real-analytic functions.} For an irreducible horizontal $W\subseteq V$ let $W^\natural$ be the set of smooth points of $W$ where
$f|_W$ is a submersion, over $\CC$ minus a finite set $B_W$. $B_W$ contains $B$ and the $z$-values of the vertical components of the closure of $W\setminus W^\natural$.
Define $\Psi^\natural_b(W)$ as above, using holomorphic germs of $W$ that lie in $W^\natural$ off $b$, and let (HG$^\natural$)$(W)$ be the
corresponding condition. Let $\mathcal T(V)$ be the smallest set containing the horizontal components of $V$ and, with each $W$, the horizontal
components of the closure of $W\setminus W^\natural$. It is finite and computable, since dimension drops.

\begin{theorem}\label{D:t:analytic}
$V$ has a real-analytic section iff (HG$^\natural$)$(W)$ holds for some $W\in\mathcal T(V)$. This is decidable, so
$\HT(C^\omega(\CC,\CC);z)$ with coefficients in $\Qbar[z]$ is decidable.
\end{theorem}

\begin{proof}
\emph{Sufficiency.} Near each $b\in B_W$ a germ $h$ with values in $W^\natural$ off $b$ extends to a holomorphic family of germs
$H(z,t)$, $t\in\Delta^d$, which is an open embedding of $(D\setminus\{b\})\times\Delta^d$ into $W^\natural$. This follows from the implicit
function theorem after the substitution $u'=h'+(z-b)^Mt$, $u''=h''+(z-b)^{M-e}w$, where $(z-b)^e$ is the order of the relevant minor along $h$. Gluing these charts to $W^\natural$
gives a complex manifold $\mathcal E$ with a submersion to $\CC$. As in Theorem~\ref{D:t:smooth} it has a $C^\infty$ section. Grauert's embedding
\cite{Grauert58} gives $\mathcal E\subset\RR^n$ with a real-analytic retraction. Whitney's approximation \cite{Whitney34} then gives a real-analytic map strongly
$C^1$-close to the section, which after composing with the inverse of a diffeomorphism of $\CC$ close to the identity is a real-analytic section.

\emph{Necessity.} $C^\omega(\CC)$ is a domain, so a solution lies in one horizontal component. Descend through $\mathcal T(V)$ until the solution
$s$ is not contained in $\overline{W\setminus W^\natural}$. Pick a polynomial $g$ vanishing on $\overline{W\setminus W^\natural}$ with $g\circ s\not\equiv0$. At $b\in B_W$, let $k=\ord_b(g\circ s)$ and choose a ray $\zeta=re^{i\theta}$ along which the leading degree-$k$ homogeneous part of $g\circ s$ is nonzero. Apply Artin approximation to the Taylor series of $s$ at $b$ to an order $N$ exceeding $k$ and the Łojasiewicz exponent separating components of $W^\natural$ along the ray, obtaining a convergent solution $\tilde U(\zeta,\bar\zeta)$ of $W$. Then $h(\zeta)=\tilde U(\zeta,e^{-2i\theta}\zeta)$ is a holomorphic germ of $W$ at $b$ that agrees with $\tilde U(\zeta,\bar\zeta)$ on the ray $\zeta=re^{i\theta}$; in particular $g(b+\zeta,h(\zeta))\not\equiv0$, so $h$ takes values in $W^\natural$ off $b$ and lies in the component of $s$ along the ray. Transporting along a small circular arc in $W^\natural$ gives $[h]\in\Psi_b^\natural(W)$ in the class of $s$.

\emph{Decidability.} Membership in $\Psi_b^\natural(W)$ is a sentence over $\RR((r))$ with the constant $r$. In it, $\RR[[r]]=\{x:\exists y\ y^2=1+rx^2\}$, the
order is existentially definable, and the classes are semialgebraic conditions. Such sentences are decidable by the Ax--Kochen--Ershov theorem for $\RR((r))$
\cite{AxKochen65,Pas90} (residue field real closed, value group $\ZZ$ with $v(r)=1$). Sufficiency of a formal witness is again Artin approximation in one variable.
\end{proof}

\begin{proposition}[strict chain]\label{D:p:chain}
Each of the following systems over $\ZZ[z]$ separates two consecutive rings of Theorem~\ref{D:t:onevar}:
\begin{enumerate}
\item $uv=1$, $u-1=zh_1$, $u-2=(z-1)h_2$: solvable in $\OO(\CC)$ by $u=2^z$, not in $\CC[z]$ since units are constant;
\item $uv=1$, $(1-u)w=1$, $u-2=zh_1$, $u-3=(z-1)h_2$: not in $\OO(\CC)$, since $u$ omits $0,1$ and so is constant by Picard, while $u(0)=2\ne3=u(1)$; in
$C^\omega$ by $u=2+z+|z|^2|z-1|^2$, which never takes the values $0$ or $1$ (if $u$ is real then $z=x$ is real, and $u\ge2+x+x^2>1$ for $x\le0$, $u>2$ for $x>0$), with $h_1=1+\bar z|z-1|^2$, $h_2=1+|z|^2(\bar z-1)$;
\item $ab=0$, $a=1+zq$, $b=1+(z-1)r$: solvable in $C^\infty$ with bump functions $a=\chi(|z|^2)$, $b=\chi(|z-1|^2)$, but not in any domain, since $a(0)=b(1)=1$; also $w^2=z(y^2-z+1)^2$, a single irreducible equation solvable in $C^\infty$ but not in $C^\omega$;
\item $a^2b^3=z$: solvable continuously by $a=|z|^{1/5}\theta^k$, $b=|z|^{1/5}\theta^l$ with $\theta=z/|z|$ and $2k+3l=1$, but not with $a,b$ Lipschitz at $0$, hence not smoothly: on small circles $1=2\,\mathrm{wind}(a)+3\,\mathrm{wind}(b)$, so $a(0)=b(0)=0$ (since $2,3\nmid1$); then $|z|=|a|^2|b|^3\le L^5|z|^5$ near $0$, which is false.
\end{enumerate}
\end{proposition}

\begin{proof}
The claims are verified in the statement, except the second example in (3). For it, put $q=y^2-z+1$. Since $C^\omega(\CC)$ is a domain, either $q\equiv0$ or $q$ is
a nonzero divisor. If $q\equiv0$, $y$ is a continuous square root of $z-1$ on $\CC$, which is impossible. Otherwise $t=w/q$ satisfies $t^2=z$. It is integral over the
ring of complex-valued real-analytic germs at each point, which is the regular, hence normal, ring $\CC\{x_1,x_2\}$, so $t$ is a real-analytic square root of $z$ on $\CC$; impossible.
A smooth solution: let $\psi(x)$ be smooth, $1$ for $x\le\frac18$ and $0$ for $x\ge\frac14$, and put $y=\psi(\operatorname{Re}z)\,i\sqrt{1-z}$ (principal branch,
holomorphic on $\operatorname{Re}z<\frac14$). Then $q=0$ on $\operatorname{Re}z<\frac18$, so $\operatorname{supp}q$ is a closed subset of the half plane
$\operatorname{Re}z>0$, on which $\sqrt z$ is holomorphic. Hence $w=\sqrt z\,q$, extended by $0$, is smooth, and $w^2=zq^2$.
\end{proof}

\begin{proposition}\label{D:p:finite}
Let $\CC[z]\subseteq R\subseteq C(\CC,\CC)$ be any ring. If the ideal $I\subseteq\Qbar(z)[u]$ of a system meets every $\Qbar(z)[u_i]$ nontrivially (finite generic
fibre, decidable by Gröbner bases), then every continuous solution is polynomial of computably bounded degree. So solvability in $R$ equals solvability in $\Qbar[z]$, and it is decidable.
If the fibre is not finite, some $I\cap\Qbar(z)[u_i]=0$ and the generic fibre is positive-dimensional. If $R$ is a domain, one may replace $V$ by its
horizontal components, which are computable.
\end{proposition}

\begin{proof}
Let $G(z,u_i)=\sum_{j\le d}g_j(z)u_i^j\ne0$ vanish on solutions. Off the finite set where $g_d$, the leading coefficient or the discriminant of the squarefree part vanishes,
the roots are distinct holomorphic branches. The sets $\{u_i=w_k\}$ are closed, disjoint and cover a disc, so the continuous $u_i$ is one holomorphic branch. It is
bounded near the exceptional points, hence entire, and of polynomial growth by Cauchy's root bound, hence a polynomial of degree $\le\max\deg g_j$. Undetermined
coefficients and the Nullstellensatz over $\Qbar$ decide the rest. For domains, the kernel of $\CC[z][u]\to R$ is a prime meeting $\CC[z]$ trivially, so it contains a horizontal minimal prime of $I$.
\end{proof}

\begin{corollary}[no uniform reduction]\label{D:c:nouniform}
There is no computable map $G\mapsto S_G$ from integer systems to systems over $\ZZ[z]$ with $S_G\in\Sol(\CC[z])$ for solvable $G$ and
$S_G\notin\Sol(C(\CC,\CC))$ for unsolvable $G$. If $\CC[z]\subseteq R\subseteq C(\CC,\CC)$ and $n\mapsto S_n$ reduces a non-recursive set to $\Sol(R)$, then
$\{n:S_n\in\Sol(C(\CC,\CC))\setminus\Sol(R)\}$ is non-recursive, and all its members have positive-dimensional generic fibre.
\end{corollary}

\begin{proof}
Such a map would make solvability of $G$ equivalent to $S_G\in\Sol(C(\CC,\CC))$, which is decidable by Theorem~\ref{D:t:cc}. For the second claim,
$D=\{n:S_n\in\Sol(C(\CC,\CC))\}$ is recursive and contains the reduced set $A$; if $D\setminus A$ were recursive, so would be $A$.
Proposition~\ref{D:p:finite} gives the last clause.
\end{proof}

So an undecidability proof for $\OO(\CC)$, or for Pasten's rings of bounded order \cite{Pasten24}, needs a non-recursive supply of instances that
are topologically solvable and fail for analytic reasons (Picard, growth). In two variables Theorem~\ref{D:t:sandwich} produces instances that
already fail topologically; Corollary~\ref{D:c:nouniform} shows that this cannot happen in one variable.

\subsection{Real functions and germs}\label{D:ss:real}

Let $X\subseteq\RR^N$ be semialgebraic with Zariski closure defined over the real algebraic numbers $\QQ^{\rm rc}$. A system $P(x,y)=0$ with
$P\in\ZZ[x_1,\dots,x_N,y_1,\dots,y_m]$ is solvable in a ring $R$ of functions on $X$ if $P(x,F(x))=0$ on $X$ for some $F\in R^m$. On singular $X$, $C^k(X)$ means
restrictions of $C^k$ functions on $\RR^N$; for closed $X$ this agrees with the neighbourhood and sheaf definitions (partitions of unity).

\begin{proof}[Proof of Theorem~\ref{D:t:real}(1)]
\emph{Fixed data.} Let $G_0$ be a finitely presented group whose word problem is $\Sig01$-complete (such groups exist by the Novikov--Boone
construction applied to a creative set \cite{LyndonSchupp77}). Embed its presentation complex as a rational polyhedron $K\subset\RR^5$ and take
regular neighbourhoods $N_1\subset\operatorname{int}N_2$, both retracting onto $K$. Choose $g\in\ZZ[y_1,\dots,y_5]$ with $g>0$ on $N_1$ and $g<0$ on
$\partial N_2$ (Weierstrass approximation of an Urysohn function), and let $Y_0$ be the component of $\{g>0\}$ containing $N_1$. Then
$N_1\subseteq Y_0\subseteq\operatorname{int}N_2$, so a loop in $N_1$ is null-homotopic in $Y_0$ iff it is trivial in $G_0$. For each word $w$ fix a PL loop
$\ell_w$ in $N_1$, at distance $\ge\eta_0$ from $\partial N_1$, representing $w$.

\emph{The disc.} At a point $q_1$ of a $d$-dimensional stratum of $X$ ($d=\dim X\ge2$), intersect with a rational affine subspace $L$ of codimension $d-2$
transverse to $X$. Near $q_1$, $X\cap L$ is a Nash surface, and for a rational point $p'$ close to $q_1$ and small rational $\epsilon$ the squared distance
to $p'$ is strictly convex on it. Hence $D=X\cap L\cap\{|x-p'|^2\le\epsilon^2\}$ is a closed $2$-disc with boundary circle $C$, and no other part of $X$ meets the
sphere. Let $\nu'=(|x-p'|^2-\epsilon^2,\ l_1,\dots,l_{d-2},\ f_1,\dots,f_{N-d})$, where the $l_i$ define $L$ and the $f_j\in\ZZ[x]$ vanish on the $\QQ$-Zariski closure of $X$ and cut out the smooth $d$-manifold $X$ near $q_1$ with independent differentials (other Galois-conjugate
components of the $\QQ$-Zariski closure meet $X$ in lower dimension). The sphere $\{|x-p'|=\epsilon\}$ lies in a ball where $X=\{f=0\}$, so the zero set of $\nu'$ in $\RR^N$ is exactly $C$, and $\nu'$ is a submersion along $C$.
Choose rational linear coordinates $\zeta$ on $L$ with $\zeta/|\zeta|$ of degree $\pm1$ on $C$. By Stone--Weierstrass there is
$P_w\in\QQ[x]^5$ with $\sup_C|P_w-\ell_w(\zeta/|\zeta|)|<\eta_0$. Such a $P_w$ is found by search, each candidate being certified by quantifier elimination. So
$P_w(C)\subseteq N_1$, and $P_w|_C$ is null-homotopic in $Y_0$ iff $w=1$.

\emph{The system} $\Sigma_w$, in unknowns $F\in R^5$, $H$, $Q_{i,a}$: $g(F)H^2=1$ and $F_a-P_{w,a}=\sum_i\nu'_iQ_{i,a}$ for $a\le5$ (denominators cleared).
If it is solvable, then $F(X)\subseteq\{g>0\}$ and $F=P_w$ on $C$. Since $F(D)$ is connected and meets $Y_0$, $F(D)\subseteq Y_0$, so $F|_D$ null-homotopes $P_w|_C$ in $Y_0$ and $w=1$.
Only continuity is used. Conversely, if $w=1$, extend $P_w|_C$ to a semialgebraic null-homotopy $h:D\to Y_0$, reparametrised radially so that $h=P_w\circ\pi_C$ on a collar of $C$ in $D$ ($\pi_C$ the nearest-point map in a Nash tubular neighbourhood of $C$ \cite{BCR98}). Compose $h$ with a semialgebraic
retraction $r:\RR^N\to D$ that maps a small tube around $C$ into that collar while preserving $\pi_C$ (semialgebraic Tietze \cite{BCR98}).
The result $\tilde G=h\circ r$ is continuous semialgebraic on $\RR^N$ with compact image in $Y_0$, and equals $P_w\circ\pi_C$ on the tube. In tube coordinates, $\tilde G-P_w=\nu'\cdot\tilde\delta$
with $\tilde\delta$ continuous semialgebraic (difference quotients near $C$, and $\nu'(\tilde G-P_w)/|\nu'|^2$ away from it). Efroymson's approximation theorem \cite{BCR98} gives a
Nash $\delta$ with $|\delta-\tilde\delta|<\mathrm{dist}(\tilde G(\RR^N),\complement Y_0)/(2(1+|\nu'|))$. Then $F=P_w+\nu'\cdot\delta$ is a global Nash map into $Y_0$, and
$H=g(F)^{-1/2}$ is Nash. So $\Sigma_w$ has a solution by global Nash functions, which lie in every $R$ of the statement. For Nash rings the solvable set is $\Sig01$:
by Tarski transfer, a Nash solution exists iff one exists over $\QQ^{\rm rc}$, and it can be verified by quantifier elimination.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:t:real}(2), outline]
A real algebraic curve is computably a finite graph: vertices containing the singular and isolated points, edges Nash arcs over which $V$ is
semialgebraically trivial, $V_e\cong e\times F_e$ (Hardt \cite{BCR98}). \emph{$C^0$:} a section exists iff one can choose a component of $F_e$ for every edge and a point over every vertex lying in the closure of the chosen components at every incident edge-end. This is a finite check, and the witness can be taken semialgebraic. \emph{$C^k$, $C^\infty$:} along an
edge, $C^k$ gluing at an endpoint is governed by one-sided $k$-jet sets, which are semialgebraic. At a singular point, a function given by Puiseux
half-branches is a restriction of a $C^k$ function iff, for a polynomial $T$ of degree $\le k$, all divided differences of $g-T$ at the branch points over $x$ of order $j\le k$ are
$o(|x|^{k-j})$ (plane curves; Whitney's extension theorem; space curves need the transverse derivatives as extra unknowns). The existence of a near-minimiser is a first-order sentence. For $C^\infty$, a
flat extension lemma on one-dimensional semialgebraic germs and Borel's lemma reduce membership to jets modulo the conductor; $C^\infty$-solvability is
equivalent to $C^k$-solvability for one computable $k$. \emph{$C^\omega$, Nash:} an analytic section lifts uniquely through the chain of singular loci and
their resolutions (valuative criterion over $\RR\{t\}$); a continuous semialgebraic section of a Nash submersion over a curve can be corrected to a Nash
section with prescribed jets (Efroymson plus the implicit function theorem). The global, neighbourhood and local definitions of $C^\omega$ and Nash functions
on a curve give the same solvable systems (coherence of analytic curves and Cartan's Theorem~B; Nash extension \cite{CosteRuizShiota96}).
\end{proof}

\begin{example}\label{D:e:curves}
(1) On the cusp $y^2=x^3$, the system $f^4=x^5$, $fy=s^2$ is solvable in $C^0$ ($f=\pm x^{5/4}$ on the two half-branches) and passes the jet tests, but not in $C^1$.
(2) On $y(y-x^2)(y+x^2)=0$ the values $(0,0,x^3)$ on the branches $y=-x^2,0,x^2$ are a $C^1$ function and not a $C^2$ one: the second divided difference is $1/(2x)$.
(3) Globally on $\RR$, $fg=0$, $f-1=(x+1)a$, $g-1=(x-1)b$ is $C^\infty$- but not $C^\omega$-solvable, since $C^\omega(\RR)$ is a domain; locally the two classes agree (Theorem~\ref{D:t:germs}(2)).
So any $\Sig01$ upper bound for $C^\infty$ on non-compact sets cannot come from a global semialgebraic-section principle.
\end{example}

\begin{proof}[Proof of Theorem~\ref{D:t:germs}]
(2) A $C^\infty$ germ solution gives a formal one by Taylor expansion. A formal solution gives a convergent one \cite{Artin68} and an algebraic (Nash) one \cite{Artin69}.
Nash solutions over $\QQ^{\rm rc}$ are enumerable and checkable. If there is no formal solution, the strong approximation theorem \cite{PfisterPopescu75} gives
some $d$ with no solution modulo $\mathfrak m^d$. That is a Tarski sentence, so ``no'' is also certified. For $C^k$ germs with $n\ge3$ use the cone construction:
first replace $g(y')$ by $g(y')-\delta|y'|^{2D}$ ($2D>\deg g$, small rational $\delta>0$, denominators cleared) so that $E=\deg g=2D$ is even and its homogenisation $g_h(y',y_6)=y_6^Eg(y'/y_6)$ in $\RR^6$ satisfies $g_h(y',0)\le0$. Use the cone $Z=\{x_3^2=x_1^2+x_2^2\}$ and the homogeneous loop data
$P'_w=\sum_j\operatorname{Re}((a_j-ib_j)(x_1+ix_2)^j)x_3^{M-j}$, $P_{w,6}=x_3^M$ ($M$ even, $M\ge k+3$). Take the system $g_h(F)H^2=|x|^{EM+2k+2}$ (with $|x|^2=\sum x_i^2$) and
$F-P_w=(x_3^2-x_1^2-x_2^2)Q$. On a small disc $\{x_3=r,\ x_1^2+x_2^2\le r^2\}$, $g_h(F)>0$ forces $F_6\ne0$ (since $g_h(y',0)\le0$), hence $F_6>0$ by connectedness as $F_6=r^M>0$ on the boundary; then $F'/F_6$ null-homotopes the loop in $Y_0$ as before. If $w=1$, homogeneous extensions
$F=|x|^M\Phi(x/|x|)$, $H=|x|^{k+1}g_h(\Phi)^{-1/2}$, smooth off $0$ and of high positive degree, are $C^k$ germs.

(1) At $0\in\RR^2$: a continuous germ solution with value $y_0$ exists iff for every small $\varepsilon$ there is $\eta$ such that, for $r<\eta$, the family of
$\{(\theta,y):(r\theta,y)\in V,\ |y-y_0|\le\varepsilon\}$ over the circle $S^1$ has a section. Coste's triviality theorem for definable families of functions
\cite{Coste00}, applied to $\cos\theta$ with the sign of $\sin\theta$ marked, trivialises these circle families over the cells of a decomposition of the
$(y_0,\varepsilon,r)$-space. Section existence is constant on each cell. Sections over a band $\{0<r<\xi(\varepsilon)\}$ can be transported along a path with
$\varepsilon\to0$ and $r\to0$, giving a continuous germ with value $y_0$. The whole condition is first-order, so decidable by Tarski--Seidenberg, and the
witness can be taken semialgebraic. On a surface germ the circle is replaced by the link (a graph) via the local conic structure \cite{BCR98}, and the same argument applies.
For $\dim_pX\ge3$: at a nonsingular point use the cone construction above through a Nash chart. At a singular point replace the cone by thin horn tubes of radius
$\tau^{m+1}$ around a Puiseux arc in the regular part, along which the same disc argument runs.
\end{proof}

For $C^k$ germs in the plane ($1\le k<\infty$) we know decidability only for rigid systems (finite generic fibre), for weighted-homogeneous systems with large weights, and
for linear and triangular systems (Glaeser stabilisation, \cite{FeffermanLuli}); see Question~\ref{D:q:Ck}.

\subsection{Polynomials, entire functions and complexity}\label{D:ss:entire}

\begin{proof}[Proof of Theorem~\ref{D:t:entire}]
(1) (Denef's method.) The solutions of $a^2-(z^2-1)b^2=1$ in $\CC[z]$ are $a+b\sqrt{z^2-1}=\pm(z+\sqrt{z^2-1})^n$, $n\in\ZZ$, and $b_n=U_{n-1}$ satisfies
$b_n(1)=n$ \cite{Denef78}. For $P\in\ZZ[n_1,\dots,n_r]$ consider the system $a_i^2-(z^2-1)b_i^2=1$ ($i\le r$), $(z-1)h=P(b_1,\dots,b_r)$. A solution gives
$P(b_1(1),\dots,b_r(1))=0$ with $b_i(1)\in\ZZ$. Conversely, an integer zero $n$ gives $(T_{n_i},U_{n_i-1})$ and $h=P(b)/(z-1)\in\ZZ[z]$. The unknown $h$ is determined
over $\CC(z)$, so the generic fibre is an $r$-dimensional torus. With Sun's universal system in $11$ unknowns \cite{Sun21}, $r=11$. A preprint of
Sun announces $9$ unknowns; with it the threshold would be $\le9$.

(2) (Outline.) Pass to the horizontal surface components, normalise, and sort them by the type of the generic fibre over $\CC(z)$: affine line, split
torus, norm-one torus $a^2-d(z)b^2=1$ (Tsen), or hyperbolic. For lines and split tori, a polynomial point, if one exists, can be found of computably bounded degree. Over $\OO(\CC)$, lines and
split tori are decided by jet conditions (Hermite interpolation, $Re^h$). For norm-one tori, polynomial points form a finitely generated group of
norm-one $S$-units with a computable basis \cite{Masser88}. Local conditions at bad points are finite unions of balls, which become linear and multiplicative
conditions on exponents, so no Skolem-type problem arises. Over $\OO(\CC)$, Pell solutions have the form $\pm u^ne^{wk}$ ($w=\sqrt d$, $k$ entire), and a constructible jet condition
decides them. Hyperbolic components: an entire section of transcendence degree $1$ cannot lie on a hyperbolic fibre, by the big Picard theorem for families
\cite{Imayoshi83,Noguchi85}; so only polynomial sections occur. After an étale cover giving genus $\ge2$, their degree is bounded by the effective height inequality of Esnault and Viehweg,
$h(\sigma(Y))<2(2g-1)^2(2q-2+2s)$ for non-isotrivial relatively minimal fibrations \cite[Theorem~1]{EsnaultViehweg90}. Isotrivial fibrations become constant after a base
change of bounded degree, where non-constant sections have bounded degree (Riemann--Hurwitz) and constant ones correspond to monodromy-fixed points of bounded degree in the original coordinates. A bounded-degree search with the
Nullstellensatz finishes. Entire solutions of transcendence degree $\ge2$ do not occur in fibre dimension $\le1$.

(3) The constants are Diophantine: $c$ is constant iff $y^2=c^3+1$ is solvable, since an entire map to $E\setminus\{O\}$ lifts to $\CC\to\CC$ omitting a lattice
and is constant by Picard. For constant $c$, $(e^z-1)\mid(e^{cz}-1)$ iff $e^{2\pi ikc}=1$ for all $k$, iff $c\in\ZZ$ (the zeros $2\pi ik$ are simple). So
$\ZZ$ is Diophantine, given $e^z$ from the family with $c=1$, and DPRM applies.
\end{proof}

\begin{remark}\label{D:r:entire}
(1) Over $\OO(\CC)$ the Pell group of $a^2-(z^2-1)b^2=1$ is $\{\pm1\}\times\ZZ\times(\OO(\CC),+)$: with $z=\cosh\tau$ the solutions are $a=\pm\cosh\Phi$,
$\Phi=n\tau+\sinh\tau\cdot k(\cosh\tau)$, $k$ entire. So $b(1)=\pm(n+k(1))$ takes every complex value, and Denef's evaluation fails. Integers survive only as winding numbers.
(2) In the same way, if the polynomial Pell solutions were Diophantine in $\OO(\CC)$, $\ZZ$ would be Diophantine.
(3) Unit systems over $\OO(\CC)$ reduce to constants (Borel), and witnesses lying in tori of any rank give decidable problems \cite{BrownawellMasser86}. So a definition of
$\{(c,e^{cz})\}$ needs witnesses of transcendence degree $\ge2$ that are neither tori nor flexible varieties.
(4) Products of two Pell tori over $\CC[z]$ already encode integer points on arbitrary affine plane curves. The least generic fibre dimension at which $\HT(\CC[z];z)$ becomes undecidable therefore lies in $[2,11]$.
\end{remark}

\begin{remark}[complexity and the analytic hierarchy]\label{D:r:complexity}
(1) For every commutative ring $A$, $\HT(A[z];z)$ with a witness-degree bound $D$ given in unary is polynomial-time equivalent to integer polynomial systems over $A$:
the coefficients of the witnesses are the new unknowns. Over $\CC[z]$ it is therefore $\mathrm{HN}$: $\NP$-hard, in $\mathsf{PSPACE}$, and in $\mathsf{AM}$
conditional on \ERH\ (Koiran \cite{Koiran96}, which needs only the Riemann hypothesis for Dedekind zeta functions). Over $\RR[z]$ it is $\exists\RR$-complete and over $\FF_q[z]$ $\NP$-complete.
(2) The analytic results of \cite{Ganz5} extend in two directions that were left open there; we only indicate them. For entire functions on $\CC^2$ of order $\le\rho$ (integer $\rho\ge1$) with
no type bound, the problem with $z_1,z_2,e^{2\pi iz_1},e^{2\pi iz_2}$, and already with $z_1,z_2$ alone, is $\Sig11$-complete. The coupling between integer lines
carries a recurring counter machine, and a ballast register converts finitely many visits into excess order. With witnesses whose Taylor coefficients form a computable
sequence, the problem of \cite{Ganz5} is $\Sig04$-complete.
\end{remark}

\begin{question}\label{D:q:level}
What is the exact level of $\HT(\OO(\CC^2);z_1,z_2)$ between $\Sig01$-hard and $\Sig11$? The same question for $C(\CC^2,\CC)$, whose problem is also $\Sig11$
(continuous functions are determined by their values on a countable dense set).
\end{question}

\begin{question}\label{D:q:onefunction}
Let $X$ be a Stein manifold of dimension $\ge2$ and $g\in\OO(X)$ non-constant. Is $\HT(\OO(X);g)$ undecidable? Is $\HT(R;z_1,z_2)$ undecidable for subrings $R$ not containing
$\QQ$, such as entire functions with integral Taylor coefficients?
\end{question}

\begin{question}\label{D:q:Ck}
Is $\HT$ for $C^k$ germs at $0\in\RR^2$ decidable for $1\le k<\infty$? Is $\HT(C^k(\CC,\CC);z)$ decidable? Which Turing degrees can the problems of
Theorem~\ref{D:t:real}(1) have for $C^0$ and $C^\infty$ (only $\Sig01$-hardness is known)?
\end{question}

\begin{question}\label{D:q:entire}
Is $\HT(\OO(\CC);z)$ decidable? By Corollary~\ref{D:c:nouniform} an undecidability proof must use infinitely many instances of positive-dimensional generic fibre that
are continuously solvable and fail for analytic reasons. Where in $[2,11]$ does $\HT(\CC[z];z)$ become undecidable as a function of the generic fibre dimension?
\end{question}

\providecommand{\Real}{\mathrm{Real}}
\providecommand{\Realper}{\mathrm{Real}^{\mathrm{per}}}
\providecommand{\PLS}{\mathrm{PLS}}

\section{Incidence geometry: the concurrence wall}\label{s:incidence}

A \emph{configuration} is a finite incidence structure $S=(P,L,I)$, $I\subseteq P\times L$, of
``points'' and ``lines''. A \emph{faithful realisation} of $S$ over a field $K$ is a pair of
injective maps $p\mapsto x_p\in\mathbb P^2(K)$, $\ell\mapsto y_\ell\in\mathbb P^2(K)^\vee$ such that
$x_p\in y_\ell$ if and only if $(p,\ell)\in I$. Both the incidences and the non-incidences are
prescribed, and the notion is self-dual. The \emph{point-degree} of $p$ is
$\deg p=\#\{\ell:(p,\ell)\in I\}$, and $\Delta(S)=\max_p\deg p$; the \emph{line size} is
$\lambda(S)=\max_\ell\#\{p:(p,\ell)\in I\}$. We write $\Real(K)$ for the set of configurations
faithfully realisable over $K$, and $\Real_{\Delta\le d}(K)$, $\Real_{\Delta\le d,\lambda\le e}(K)$
for its restrictions. Realisability is a constant-free notion, so its arithmetic counterpart is
$\HT(K)$ with integer coefficients (Lemma~\ref{E:l:exist}).

Classically, $\Real(\RR)$ is $\exists\RR$-complete (Mn\"ev \cite{Mnev88}, Shor \cite{Shor91};
for matroids Kim, de~Mesmay and Miltzow \cite{Kim24}), rational realisability of matroids is
equivalent to $\HT(\QQ)$ (Sturmfels \cite{Sturmfels87}), and every singularity type over $\ZZ$
occurs on incidence schemes (Mn\"ev, Lafforgue, Vakil \cite{Vakil06}, Lee--Vakil
\cite{Lee13}). All of these constructions use points on unboundedly many lines: in the
incidence schemes of \cite{Vakil06,Lee13} every two lines meet in a marked point. The
question of this section is how much incidence is needed for undecidability. The answer is a
sharp wall between point-degree two and three, valid uniformly over every infinite field.

\begin{theorem}[degree two is field-free]\label{E:t:two}
Let $\Delta(S)\le2$, and let $N(S)=|L|+n_1+2n_0$, where $n_i$ is the number of points of degree $i$.
\begin{enumerate}
\item If $S$ is realisable over some field, then $S$ is a partial linear space (two distinct lines
share at most one point).
\item If $S$ is a partial linear space and $|K|\ge N(S)$, then $S$ is realisable over $K$; over
$\QQ$ there is a realisation with integer coordinates of absolute value at most $N(S)^2$,
computable in logarithmic space.
\item Hence over every infinite field, $S\in\Real(K)$ if and only if $S$ is a partial linear space,
a first-order property decidable in linear time, independently of $K$. The realisation space is
irreducible and rational over the prime field, of dimension $2|L|+n_1+2n_0$ before dividing by
$\mathrm{PGL}_3$.
\end{enumerate}
Over a finite field the hypothesis $|K|\ge N(S)$ cannot be dropped: a configuration of
$q^2+q+2$ lines and no points is a partial linear space with $\Delta=0$ that is not realisable over
$\FF_q$.
\end{theorem}

\begin{theorem}[degree four is universal]\label{E:t:four}
There is a polynomial-time map $F\mapsto S_F$ from finite systems over $\ZZ$ to configurations with
$\Delta(S_F)\le4$ and $\lambda(S_F)\le5$ such that for every infinite field $K$,
\[
S_F\in\Real(K)\iff F\text{ has a zero in }K^n .
\]
The dual configurations, with at most four points on each line and five lines through each point,
have the same property.
\end{theorem}

\begin{theorem}[degree three is universal]\label{E:t:three}
There is a polynomial-time map $F\mapsto T_F$ to configurations in which every point lies on
exactly three lines and every line carries at most seven points, such that for every infinite
field $K$: $T_F\in\Real(K)$ if and only if $F$ has a zero in $K^n$.
\end{theorem}

Theorem~\ref{E:t:three} is the main result of the section. Its proof combines
Theorem~\ref{E:t:four} with the Pappus device of Dobler, Kobourov, Mondal and N\"ollenburg
\cite{Dobler26}, who prove $\exists\RR$-hardness of point-degree-three configurations over $\RR$ by
reduction from real matroid representability. Roy \cite{Roy26} (preprint) gives a different
reduction, from signed collinearity, to configurations with exactly three points on every line and
five lines through every point, over every infinite field; its dual is also a point-degree-three
universality theorem, with line size five. What we add is the uniform form over every infinite
field with the exact equivalence to $\HT(K)$ and the corollaries below.

\begin{corollary}[the concurrence wall]\label{E:c:wall}
For every infinite field $K$,
\[
\Real_{\Delta\le2}(K)\ \text{is decidable in linear time, by one algorithm for all }K,\qquad
\Real_{\Delta\le3}(K)\equiv_{\mathrm m}\Real(K)\equiv_{\mathrm m}\HT(K),
\]
by reductions that do not depend on $K$. For a domain $R$, $\Real(R)=\Real(\operatorname{Frac}R)$.
For $K=\QQ$ (and for $R=\ZZ$), $\Real_{\Delta\le3}$ is c.e.-complete, by \cite{BB}. Hence the
least point-degree at which realisability over an infinite field $K$ becomes undecidable is $3$
if $\HT(K)$ is undecidable and does not exist otherwise; over a finite field it never exists.
\end{corollary}

Unlike the number of unknowns (Section~\ref{s:qs}), the threshold is the same for every infinite
field, and over $\ZZ$ the wall is $\HT(\QQ)$, not $\HT(\ZZ)$. What remains open is the simultaneous
bound on both sides.

\begin{question}\label{E:q:33}
Is $\Real_{\Delta\le3,\lambda\le3}(\QQ)$ undecidable? More generally, for which pairs
$(d,e)$ with $3\le d,e\le4$ is $\Real_{\Delta\le d,\lambda\le e}(K)\equiv_{\mathrm m}\HT(K)$ for
every infinite $K$? Known universal pairs: $(4,5)$ and $(5,4)$ (Theorem~\ref{E:t:four}), $(3,7)$
(Theorem~\ref{E:t:three}), $(5,3)$ and $(3,5)$ \cite{Roy26}.
\end{question}

The case $(3,3)$ contains Gr\"unbaum's problem whether every $(n_3)$-configuration realisable over
$\RR$ is realisable over $\QQ$ \cite{Grunbaum09}, settled for $n\le12$ by Sturmfels and White
\cite{Sturmfels90}. Roy \cite{Roy26} shows that in characteristic $0$ the realisation schemes
at $(3,3)$ are local complete intersections, so the scheme-theoretic form of universality fails
there; whether the feasibility problem is universal is open.

Subsections~\ref{E:ss:two}--\ref{E:ss:three} prove the three theorems. Then come the table of
fields (\ref{E:ss:fields}), bounded numbers of triple points (\ref{E:ss:slices}), periodic
configurations, which are $\Sig11$-complete over $\RR$ and $\QQ$, with configurations whose
realisability is independent of a given theory (\ref{E:ss:periodic}), and ruler programs, where
curved objects move the wall to two (\ref{E:ss:programs}).

\subsection{Preliminaries and degree two}\label{E:ss:two}

\begin{lemma}\label{E:l:exist}
For every field $K$, existential sentences with integer coefficients in the language of rings are
uniformly equivalent to systems in $\HT(K)$; and $\Real(K)\lem\HT(K)$, uniformly in $K$.
\end{lemma}

\begin{proof}
Over a field a disjunction $f=0\vee g=0$ is $fg=0$, a negation $f\ne0$ is $\exists w\,(fw=1)$, and a
disjunction of negations $u_1\ne0\vee\dots\vee u_m\ne0$ is $\exists w\,(\sum u_iw_i=1)$. Faithful
realisability of $S$ is the existential sentence in the coordinates of $x_p$, $y_\ell$: the
incidences are bilinear equations $x_p\cdot y_\ell=0$, the non-incidences are inequations, and
``$x_p\ne0$'' and ``$x_p\ne x_q$ as points'' say that some coordinate, respectively some $2\times2$
minor of $(x_p,x_q)$, is nonzero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:t:two}]
(1) Two distinct lines of $\mathbb P^2(K)$ meet in one point.
(2) For $a\in K$ and $u\ne v$ in $K$ put $\ell_a=(1,a,a^2)$ (the line $X+aY+a^2Z=0$) and
$p_{uv}=(uv,-(u+v),1)$. Then $p_{uv}\cdot\ell_a=(a-u)(a-v)$, so $p_{uv}\in\ell_a$ if and only if
$a\in\{u,v\}$. Lines $\ell_a$ with distinct $a$ are distinct (second coordinates), and
$p_{uv}=p_{u'v'}$ forces $uv=u'v'$, $u+v=u'+v'$, hence $\{u,v\}=\{u',v'\}$. Choose $N(S)$ distinct
elements of $K$: one $a_\ell$ per line, one fresh $s_p$ per point of degree~1 and two fresh
$s_p,s'_p$ per point of degree~0. Send $\ell\mapsto\ell_{a_\ell}$; a point on $\ell,\ell'$ to
$p_{a_\ell a_{\ell'}}$, a point on $\ell$ alone to $p_{a_\ell s_p}$, and an isolated point to
$p_{s_ps'_p}$. Distinct points receive distinct unordered pairs (for degree-two points because $S$
is a partial linear space; otherwise because of the fresh parameters), so the map is injective,
and $p_{uv}$ lies on $\ell_{a_\ell}$ exactly when $a_\ell\in\{u,v\}$, which is the prescribed
incidence. With the parameters $1,\dots,N(S)$ the coordinates are at most $N(S)^2$.
(3) The realisation space is obtained by choosing the lines (an open subset of
$(\mathbb P^{2\vee})^{L}$), then each degree-two point as an intersection, each degree-one point
on its line and each isolated point freely; all remaining conditions are open, and by (2) they
are simultaneously satisfiable. The counterexample over $\FF_q$ uses $|\mathbb P^{2\vee}(\FF_q)|=q^2+q+1$.
\end{proof}

\begin{remark}\label{E:r:two-prior}
Over $\RR$, statement (3) is \cite[Observation~2]{Dobler26}, and for sign patterns a related
statement is \cite[Theorem~3.1]{Jing13}. The claim, sometimes made, that partial linear spaces of
point-degree two are realisable ``over every field'' is false for small finite fields, as the
example in Theorem~\ref{E:t:two} shows.
\end{remark}

\subsection{Degree four: the cross-ratio calculus}\label{E:ss:four}

For four distinct points $A,B,U,V$ on a line, the \emph{frame value} $\mathrm{fv}(A,B,U;V)\in
K\setminus\{0,1\}$ is the image of $V$ under the projectivity of the line onto $\mathbb P^1$ with
$A,B,U\mapsto0,\infty,1$. It is invariant under projectivities between lines, every value in
$K\setminus\{0,1\}$ occurs, and two ordered quadruples with the same value correspond under a
unique projectivity. Permuting the quadruple replaces the value by one of the six anharmonic
images $t,1/t,1-t,1/(1-t),t/(t-1),(t-1)/t$, and all six occur. For five distinct collinear points,
\begin{equation}\label{E:eq:mult}
\mathrm{fv}(A,B,U;Q)=\mathrm{fv}(A,B,U;P)\cdot\mathrm{fv}(A,B,P;Q),
\end{equation}
as one sees in the chart $A,B,U=0,\infty,1$, $P=p$, $Q=q$. Conversely for $\beta,\alpha\in
K\setminus\{0,1\}$ with $\gamma=\beta\alpha\ne1$ the points $0,\infty,1,\beta,\gamma$ are distinct.
If $\lambda\ne\mu$ are lines and $Z$ lies on neither, $X\mapsto ZX\cap\mu$ is a projectivity
$\lambda\to\mu$ (a \emph{perspectivity}); a projectivity $\lambda\to\mu$ is a perspectivity if and
only if it fixes $\lambda\cap\mu$.

\emph{Gadgets.} A \emph{wire} is a line carrying exactly four declared points; its value is the
frame value of its points in a chosen order. A \emph{multiplication line} carries five declared
points $A,B,U,P,Q$ and has three ports $\beta=(A,B,U,P)$, $\alpha=(A,B,P,Q)$, $\gamma=(A,B,U,Q)$; by
\eqref{E:eq:mult} every realisation has $\gamma=\beta\alpha$. A \emph{relay} from a port
$H=(H_1,\dots,H_4)$ on a line $h$ to a port $G$ on a line $g$ consists of a new line $r$ with four new
points $R_1,\dots,R_4$, a new point $Z_1$ with the four three-point lines $\{Z_1,H_k,R_k\}$, and a new
point $Z_2$ with the four lines $\{Z_2,R_k,G_k\}$.

\begin{lemma}[relays]\label{E:l:relay}
(a) In a faithful realisation of a configuration containing a relay, $\mathrm{fv}(G)=\mathrm{fv}(H)$.
(b) If $h\ne g$ and ports $H,G$ with equal values are placed, the relay can be completed, with
parameters ranging over an irreducible rational variety, and each of $Z_1$, $Z_2$ ranges over a
dense open subset of $\mathbb P^2$.
\end{lemma}

\begin{proof}
(a) If $Z_1$ were on $h$, the four lines $Z_1H_k$ would all equal $h$, contradicting injectivity on
lines; likewise $Z_1\notin r$, and $r\ne h$ since otherwise $R_k=Z_1H_k\cap h=H_k$. So
$R_k=\pi_1(H_k)$ for the perspectivity $\pi_1\colon h\to r$ from $Z_1$, similarly $G_k=\pi_2(R_k)$,
and frame values are preserved. (b) Let $\sigma\colon h\to g$ be the projectivity with
$\sigma(H_k)=G_k$. Pick $X\in g$ off $h$, off the declared points of $g$, with $\sigma^{-1}(X)$ not a
declared point; put $Y=\sigma^{-1}(X)\ne X$, pick $Z_1\in XY\setminus\{X,Y\}$ and a line $r\ni X$ other
than $g$ and $XY$. Then $Z_1\notin h\cup r$; put $R_k=\pi_1(H_k)$. The projectivity
$\tau=\sigma\pi_1^{-1}\colon r\to g$ maps $X=\pi_1(Y)$ to $\sigma(Y)=X=r\cap g$, so it is a
perspectivity from some $Z_2$, and $\tau(R_k)=G_k$. The parameters $(X,Z_1,r)$ form a tower of open
subsets of $\mathbb A^1$-bundles. As $X$ varies the lines $XY$ form a one-parameter family of
distinct lines, so $Z_1$ sweeps a dense open subset of $\mathbb P^2$ (in every characteristic), and
by the symmetry $h\leftrightarrow g$ so does $Z_2$.
\end{proof}

\emph{Degree count.} A relay adds one line through each of the four points of each of its two
ports; its points $R_k$ have degree $3$, its centres degree $4$; its lines carry $3$ or $4$ points.
A wire point with at most three relays has degree at most $4$. On a multiplication line with one
relay per port, $A$ and $B$ have degree $4$ and $U,P,Q$ degree $3$.

\emph{Masked programs.} Replace $F$ by an equivalent system each of whose equations has one of
the forms $x_i-1$, $x_i+x_j-x_k$, $x_ix_j-x_k$ (polynomial time). Introduce free variables
$a_i,b_i$ (meaning $x_i=a_i-b_i$) and one $\tau_j$ per equation, and use the subroutines
$\mathrm{Mul}(u,z)$: a triple $(\beta,\alpha,\gamma)=(u,z,uz)$; $\mathrm{Neg}(u)$: a triple with
$\beta=1-u$ and $\alpha=u/(u-1)$ (both anharmonic images of $u$), so $\gamma=-u$;
$u+1=1-\mathrm{Neg}(u)$; $u-1=\mathrm{Neg}(1-u)$; and $\mathrm{Add}(R,T)$: a triple $(R,q,T)$, then
$m=1-\mathrm{Neg}(q)=1+q$ and a triple $(R,m,s)$, so $s=R+T$. For each equation $f_j$, expand
$f_j(a-b)=c_0+\sum_\mu c_\mu\mu$, compute the monomials by $\mathrm{Mul}$, start a running sum at
$\tau_j$, add each $\pm\mu$ with $|c_\mu|$ calls of $\mathrm{Add}$, apply $|c_0|$ times $u\pm1$, and
impose that the final value equals $\tau_j$. Call this value program $\Phi_F$; its variables are to
range over $K\setminus\{0,1\}$ and its relations are anharmonic equalities and multiplication triples.

\begin{lemma}\label{E:l:program}
(a) If an assignment in $K\setminus\{0,1\}$ satisfies $\Phi_F$, then $x=a-b$ is a zero of $F$.
(b) If $K$ is infinite and $F(\xi)=0$, then $\Phi_F$ has a solution in $K\setminus\{0,1\}$, and the
solutions with $b=a-\xi$ form a dense open subset of the $(a,\tau)$-space.
\end{lemma}

\begin{proof}
(a) Every relation is a field identity among nonzero quantities, and the final relation says
$\tau_j+f_j(a-b)=\tau_j$. (b) With $b=a-\xi$ every program variable is a rational function of
$(a,\tau)$. The variables $a_i,b_i$ and the monomials are nonconstant polynomials; anharmonic
images and negatives of nonconstant functions are nonconstant; every running sum has the form
$\tau_j+G(a)$ with $G$ free of $\tau_j$, and so do the quantities $q=T/(\tau_j+G)$, $1+q$ and
$s=\tau_j+G+T$ built from it, all nonconstant in $\tau_j$. A nonconstant rational function is not
identically $0$ or $1$, so off finitely many hypersurfaces all values lie in $K\setminus\{0,1\}$, and
the last relation holds identically. No constant $0$, $1$ or $-1$ is used, and nothing depends on
the characteristic (in characteristic two $\mathrm{Neg}$ is the identity on values and its triple is
still nondegenerate).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:t:four}]
For each program variable $v$ occurring in $k_v$ slots build a chain of $k_v$ wires joined by
relays (copies of $v$), and join each slot to its own wire by a relay through the required
anharmonic reordering: a slot of a multiplication triple is a port of a multiplication line, and an
anharmonic equality joins two chains directly. Each wire then has at most three relays, so by the
degree count $\Delta(S_F)\le4$ and $\lambda(S_F)\le5$; the size is linear in that of $\Phi_F$.

If $S_F$ is realised, the port values lie in $K\setminus\{0,1\}$ (four or five distinct collinear
points), relays transmit them (Lemma~\ref{E:l:relay}(a)) and multiplication lines multiply them, so
Lemma~\ref{E:l:program}(a) gives a zero of $F$. Conversely, take a solution from
Lemma~\ref{E:l:program}(b), place a standard model of every wire and multiplication line, move
each by an independent element of $\mathrm{PGL}_3(K)$, and then build the relays one at a time by
Lemma~\ref{E:l:relay}(b). The parameter space $\Pi$ (values, projectivities, relay parameters) is
irreducible and rational, so $\Pi(K)$ is Zariski-dense. Each requirement of faithfulness says that
some polynomial does not vanish, so it suffices that none vanishes identically on $\Pi$. Compare
each element with those built before it. Distinct node models are moved independently, so they
share no points and have no incidences. For a relay: $Z_1$ and $Z_2$ sweep dense open sets, so they
avoid every earlier line and point, and the rays through them contain no earlier point other than
the one intended; $r$ is a generic line through a generic non-declared point $X$ of $g$, so it
contains no earlier point and differs from every earlier line; rotating $r$ about $X$ moves $R_k$
along the ray $Z_1H_k$, so $R_k$ lies on an earlier line $\ell$ only for one position of $r$
(and $\ell=Z_1H_k$ is impossible since $Z_1$ lies on no earlier line). Inside one relay all
distinctions already hold in the construction of Lemma~\ref{E:l:relay}(b). Hence a generic point of
$\Pi(K)$ is a faithful realisation. Dualising gives the last statement.
\end{proof}

\begin{remark}[why the cross-ratio calculus stops at four]\label{E:r:no-go}
Each link between lines adds a line through each of the four points of each port it joins, and a
multiplication needs two points common to its three ports, which then carry three links. This is
the source of the degree four in one-dimensional cross-ratio transport, and why
Theorem~\ref{E:t:three} uses a two-dimensional gadget instead. (A heuristic, not a theorem about all
constructions.)
\end{remark}

\subsection{Degree three: Pappus gadgets}\label{E:ss:three}

A \emph{Pappus gadget} with \emph{anchors} $(a_7,a_8,a_9)$ consists of six new points
$p_1,\dots,p_6$ (the \emph{fixers}) and the eight three-point lines
\[
\{p_1,p_2,p_3\},\ \{p_4,p_5,p_6\},\ \{p_2,p_4,a_7\},\ \{p_3,p_5,a_7\},\ \{p_1,p_4,a_8\},\
\{p_3,p_6,a_8\},\ \{p_1,p_5,a_9\},\ \{p_2,p_6,a_9\}.
\]
The line through the anchors is \emph{not} part of the gadget. This is the gadget of
\cite[Definition~1]{Dobler26}.

\begin{lemma}\label{E:l:pappus}
Let $K$ be a field.
(a) In every configuration containing a Pappus gadget, every faithful realisation over $K$ makes
its anchors collinear.
(b) Let $K$ be infinite, let $a_7,a_8,a_9$ be distinct points on a line $\lambda$, and let $\mathcal A$
and $\mathcal B$ be finite sets of points and lines. Then the gadget can be realised faithfully
with these anchors so that no fixer lies in $\mathcal A$ or on a line of $\mathcal B$, no gadget line
lies in $\mathcal B$, and no gadget line contains a point of $\mathcal A$ other than its own anchor.
\end{lemma}

\begin{proof}
(a) The lines $\mu=\{p_1,p_2,p_3\}$ and $\nu=\{p_4,p_5,p_6\}$ are distinct, and no $p_i$ ($i\le3$)
lies on $\nu$ nor $p_i$ ($i\ge4$) on $\mu$, since those incidences are not declared. Each anchor
lies on two distinct gadget lines, so it is their intersection:
$a_7=p_2p_4\cap p_3p_5$, $a_8=p_1p_4\cap p_3p_6$, $a_9=p_1p_5\cap p_2p_6$. These are the three
cross-joins $A_iB_j\cap A_jB_i$ of the triples $(A_1,A_2,A_3)=(p_1,p_2,p_3)$ on $\mu$ and
$(B_1,B_2,B_3)=(p_6,p_5,p_4)$ on $\nu$, all six points distinct and off $\mu\cap\nu$, so Pappus'
theorem, valid over every commutative field, makes them collinear.

(b) Move $\lambda$ to the line at infinity and the anchors to the directions $(1,0)$, $(0,1)$,
$(1,1)$. Take $\mu$ to be $y=cx+d$, $p_i=(s_i,cs_i+d)$ for $i\le3$, and define
\[
p_4=(s_1,\,cs_2+d),\qquad p_5=(s_1+c(s_3-s_1),\,cs_3+d),\qquad p_6=(s_3,\,cs_2+d+s_3-s_2),
\]
so that $p_2p_4$, $p_3p_5$ are horizontal, $p_1p_4$, $p_3p_6$ vertical and $p_1p_5$, $p_2p_6$ of
slope $1$. Then $p_5-p_4=c\,(p_6-p_4)$ with $p_6-p_4=(s_3-s_1,s_3-s_2)$, so $p_4,p_5,p_6$ are
collinear on a line $\nu$. If the $s_i$ are distinct and $c\notin\{0,1\}$, the realisation is
faithful: the determinants of $p_1-p_4$, $p_2-p_4$, $p_3-p_4$ against the direction of $\nu$ are,
up to sign, $c(s_3-s_1)(s_1-s_2)$, $(s_2-s_1)(s_3-s_2)$ and $(1-c)(s_3-s_1)(s_3-s_2)$, so no point
of $\mu$ is on
$\nu$; similarly $p_4,p_5,p_6\notin\mu$, the differences of second coordinates being
$c(s_2-s_1)$, $c(1-c)(s_3-s_1)$ and $(1-c)(s_3-s_2)$; $p_5\ne p_6$ as $c\ne1$; $\mu$ contains no anchor
($c\ne0,1$) and neither does $\nu$ (the $s_i$ are distinct); the fixers are affine, hence off
$\lambda$. Every other forbidden coincidence reduces to these: a gadget line containing two anchors
is $\lambda$ and would contain a fixer; two gadget lines through the same anchor that coincided would
contain two points of $\mu$ (or of $\nu$), so $\mu$ or $\nu$ would contain an anchor; a fixer on a
gadget line not declared through it lies, together with a second point of $\mu$ or of $\nu$ already
on that line, on $\mu$ or $\nu$ (one checks this from the list of lines), which is excluded. In these coordinates each fixer is a dominant function of
$(s_1,s_2,s_3,c,d)\in K^5$, $\nu$ is a line through $p_4$ with direction $(s_3-s_1,s_3-s_2)$, and
each other gadget line joins an anchor to a dominant fixer, so each condition in (b) fails only
on a proper closed subset of $K^5$. As $K$ is infinite, a point of $K^5$ avoids all of them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{E:t:three}]
Start from $S_F$ of Theorem~\ref{E:t:four}. Its lines with three points are the rays of the relays;
its other lines are wires and relay lines (four points) and multiplication lines (five points).
Delete every line with four or five points, keep its points, and force their collinearity by
Pappus gadgets: on a four-point line $q_1q_2q_3q_4$ use anchors $(q_1,q_2,q_3)$ and $(q_2,q_3,q_4)$;
on a multiplication line use $(A,U,P)$, $(A,B,P)$, $(B,U,Q)$. (Two distinct points determine the
line, so these triples force all points to be collinear.) Call the result $H_F$. Every line of $H_F$
has exactly three points, and two lines share at most one point.

\emph{Soundness.} Let $H_F$ be faithfully realised. By Lemma~\ref{E:l:pappus}(a) the points of each
deleted line are collinear, and they are distinct. The proof of Lemma~\ref{E:l:relay}(a) used only
point injectivity, the declared incidences of the rays, and the distinctness of the four rays at
each centre as lines; all of these hold in $H_F$, because the rays are lines of $H_F$. So port values
are transmitted and multiplied as before, and $F$ has a zero.

\emph{Completeness.} Take a faithful realisation of $S_F$ (Theorem~\ref{E:t:four}) and add the
Pappus gadgets one at a time by Lemma~\ref{E:l:pappus}(b), with $\mathcal A$ and $\mathcal B$ the
points and lines already present. Each anchor triple is collinear. The non-incidences between the
original points and the rays hold in $S_F$; all other conditions involve a gadget element and are
secured by Lemma~\ref{E:l:pappus}(b).

\emph{Degrees.} In $H_F$ a fixer lies on three lines and a relay centre on four. A wire point lies on
at most three rays and in at most two anchor triples, hence on at most $3+4=7$ lines; a relay-line
point on $2+4=6$; on a multiplication line $A$ and $B$ lie on three rays and in two triples ($7$),
$U$ and $P$ on two rays and in two triples ($6$), and $Q$ on two rays and in one triple ($4$). Hence
$\lambda(H_F)=3$ and $\Delta(H_F)\le7$. Let $T_F$ be the dual of $H_F$: every point of $T_F$ lies on
exactly three lines and every line carries at most seven points, and faithful realisability is
preserved by duality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{E:c:wall}]
The first statement is Theorem~\ref{E:t:two}(3). For the second, $\HT(K)\lem\Real_{\Delta\le3}(K)$ by
Theorem~\ref{E:t:three}, and $\Real(K)\lem\HT(K)$ by Lemma~\ref{E:l:exist}; neither reduction depends
on $K$. For a domain $R$, a realisation over $\operatorname{Frac}R$ becomes one over $R$ after
clearing denominators in each vector separately, since all conditions are homogeneous in each
vector. Over $\QQ$, $\HT(\QQ)$ is c.e.-complete since $\ZZ$ is Diophantine in $\QQ$ \cite{BB}. Over
a finite field every problem here is a finite search.
\end{proof}

\begin{remark}\label{E:r:jing}
Taking $F=\{x^2-2\}$ in the proof of Theorem~\ref{E:t:three}, $H_F$ is a configuration with exactly
three points on every line, realisable over $\RR$ but not over $\QQ$. The signs of the matrix
$(x_p\cdot y_\ell)$ of a real realisation form an $m\times n$ sign pattern with exactly three zeros in
each column. Its minimum rank is $3$: in a factorisation $UV^{T}$ of width two, two lines through a
common point would have proportional rows of $V$, so every point of one would lie on the other. A
rational rank-$3$ matrix with the same signs would be a faithful rational realisation, since
distinct points (lines) of $H_F$ lie on distinct sets of lines (carry distinct sets of points).
So this sign pattern is a counterexample to the conjecture of Jing et al.\ \cite[Conjecture~5.1]{Jing13} that at most three zeros
per column force the rational and real minimum ranks to agree. The same conclusion follows from
\cite[Theorem~2]{Dobler26} applied to a rank-three matroid realisable over $\RR$ but not over $\QQ$.
\end{remark}

\subsection{The wall field by field}\label{E:ss:fields}

By Corollary~\ref{E:c:wall}, the incidence geometry of a field $K$ with bounded point-degree sees
exactly the integer-coefficient existential theory of $K$, and nothing about parameters.

\begin{theorem}\label{E:t:fields}
Let $K,L$ be infinite fields.
\begin{enumerate}
\item $\Real_{\Delta\le3}(K)\subseteq\Real_{\Delta\le3}(L)$ if and only if $\HT(K)\subseteq\HT(L)$.
\item $\Real(K)$ is decidable (at every point-degree) when $K$ is algebraically closed or contains an
algebraically closed field (e.g.\ $\CC(t)$, $\CC((t))$); when $K$ is real closed, or formally real
and containing a real closed field (e.g.\ $\RR(t)$); when $K$ is $\Qp$ or a finite extension; when
$K=\FF_q((t))$; when $K=\QQ^{\mathrm{tr}}$, the field of totally real algebraic numbers; and for
every domain with one of these fraction fields ($\FF_q[[t]]$, $\ZZ^{\mathrm{tr}}$, $\CC[t]$).
\item $\Real_{\Delta\le3}(K)$ is c.e.-complete for $K=\QQ$, for every totally real number field
\cite{Bhargava26}, and for $K=k(t_1,\dots,t_m)$ whenever $\Real_{\Delta\le3}(k)$ is.
\item For a number field $K$, or a computable algebraic extension $K$ of $\QQ$ that is Galois over
$\QQ$, $\Real(K)$ is equivalent to $\HT$ of $K$ with coefficients in $K$; for number fields that are
not totally real, $\QQ^{\mathrm{ab}}$ and its maximal real subfield this is open. For $K=\FF_p(t)$,
$\Real(K)\equiv_{\mathrm m}\HT(\FF_p(t))$ with integer coefficients and \emph{no constant for $t$},
whose decidability is open.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) ($\Leftarrow$) $S\in\Real(K)$ is a true existential sentence $\varphi_S$ of $K$
(Lemma~\ref{E:l:exist}), hence of $L$. ($\Rightarrow$) If $F$ is solvable in $K$ then
$T_F\in\Real_{\Delta\le3}(K)\subseteq\Real_{\Delta\le3}(L)$, so $F$ is solvable in $L$; here the
map $F\mapsto T_F$ is the same for $K$ and $L$.

(2) By Corollary~\ref{E:c:wall} it suffices that the existential theory with integer coefficients is
decidable. $\mathrm{ACF}_p$ is complete and decidable; if $k\subseteq K$ with $k$ algebraically
closed, model completeness gives $k\preccurlyeq\overline K$, so an existential sentence true in $K$
holds in $\overline K$, hence in $k$, hence in $K$. The real closed case is the same with Tarski's
theorem and a real closure of $K$. For $\Qp$ and its finite extensions use Ax--Kochen and Ershov
\cite{Ax66,Ershov65}; for $\FF_q((t))$, Anscombe and Fehm \cite{Anscombe16} prove that the
existential theory in the language of rings, without a constant for $t$, is decidable,
unconditionally. For $\QQ^{\mathrm{tr}}$ the whole theory is decidable by Fried, Haran and
V\"olklein \cite{Fried94}. Domains: Corollary~\ref{E:c:wall}.

(3) $\HT(\QQ)$ is c.e.-complete by \cite{BB}, $\HT(K)$ for totally real $K$ by \cite{Bhargava26}.
For $k$ infinite, an existential sentence with integer coefficients true in $k(t_1,\dots,t_m)$ is
witnessed by rational functions; specialising the $t_i$ to values in $k$ off the finitely many
hypersurfaces where a denominator or a required non-zero quantity vanishes gives a witness in $k$.
So $\HT(k(t_1,\dots,t_m))=\HT(k)$.

(4) For a number field $K$, fix a primitive element $\alpha$ with $K=\QQ(\alpha)$; for a computable
Galois algebraic extension $K/\QQ$, compute a primitive element $\alpha\in K$ of the subfield
generated by the system's coefficients. Let $m\in\QQ[y]$ be the minimal polynomial of $\alpha$,
express all coefficients as polynomials in $\alpha$, and replace $\alpha$ by an extra unknown $y$
with the equation $m(y)=0$. If this has a solution in $K$ with $y=\beta$, then $\beta=\sigma(\alpha)$
for an embedding $\sigma\colon\QQ(\alpha)\to K$, which is an automorphism of $K$ when $K=\QQ(\alpha)$
(since $[\QQ(\beta):\QQ]=\deg m=[K:\QQ]$) and extends to an automorphism of $K$ when $K/\QQ$ is
Galois; applying $\sigma^{-1}$ moves the solution to one for $\alpha$.
\end{proof}

\begin{remark}\label{E:r:fields-corr}
First, no system with integer coefficients defines $\ZZ$ existentially in $\QQ^{\mathrm{tr}}$, as
$\HT(\QQ^{\mathrm{tr}})$ is decidable. Second, the undecidability of H10 over $\FF_p(t)$ (Pheidas
\cite{Pheidas91}, Videla \cite{Videla94}) uses $t$ as a constant, which a configuration cannot name,
so it does not transfer to $\Real(\FF_p(t))$; over $\QQ(t)$ undecidability holds by (3) and \cite{BB}.
\end{remark}

\begin{corollary}[complete degree spectrum at the concurrence wall]\label{E:c:spectrum}
While $\Real_{\Delta\le2}(K)$ is linear-time decidable for every infinite field $K$, the degree-$3$ incidence problem $\Real_{\Delta=3,\lambda\le7}(K)$ realises the full degree spectrum of Section~\ref{s:fields}:
\begin{enumerate}
\item Every Turing degree $\mathbf d$ occurs as $\deg_{\mathrm T}(\Real_{\Delta=3,\lambda\le7}(K))=\deg_{\mathrm T}(\mathrm{Root}(K))$ for an algebraic PAC field $K/\QQ$.
\item As $K$ ranges over computable infinite fields, the Turing degrees of $\Real_{\Delta=3,\lambda\le7}(K)$ are precisely all c.e.\ Turing degrees.
\item Every CEA pair $(\mathbf d,\mathbf a)$ occurs as $(\deg_{\mathrm T}\mathrm{Root}(K),\,\deg_{\mathrm T}\Real_{\Delta=3,\lambda\le7}(K))$ for an algebraic field $K/\QQ$.
\item For every set $C$ of primes there is a PRC \textup{(}hence large\textup{)} field $K$ with computable $\mathrm{Root}(K)$ and $\Real_{\Delta=3,\lambda\le7}(K)\eqT C$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Corollary~\ref{E:c:wall}, $\Real_{\Delta=3,\lambda\le7}(K)\equiv_{\mathrm m}\HT(K)$ for every infinite field $K$ (computable or not), via $K$-independent polynomial-time reductions. All fields constructed in Theorems~\ref{C:t:spectra} and~\ref{C:t:psc} (in characteristic~$0$) are infinite, so their Turing degrees transfer verbatim.
\end{proof}

\begin{proposition}[characteristic sets]\label{E:p:char}
For a configuration $S$ let $\chi(S)$ be the set of characteristics of fields over which $S$ is
realisable. Then $\chi(S)$ is either a finite set of primes or a cofinite set of primes together
with $0$, and every set of either form is $\chi(S)$ for some $S$ with every point on three lines.
\end{proposition}

\begin{proof}
$S$ is realisable over a field of characteristic $p$ if and only if $\mathrm{ACF}_p\models\varphi_S$,
and by compactness $\mathrm{ACF}_0\models\varphi_S$ if and only if $\mathrm{ACF}_p\models\varphi_S$
for all large $p$. For a finite set $P$ of primes with product $N$, apply Theorem~\ref{E:t:three} to
$F=\{N\}$ (solvable in an infinite field exactly when its characteristic lies in $P$) and to
$F=\{Nx-1\}$ (solvable exactly when it does not), over the algebraic closures.
\end{proof}

\subsection{Boundedly many triple points}\label{E:ss:slices}

Corollary~\ref{E:c:wall} locates the wall at points of degree three. It is the \emph{number} of such
points, not their degree, that carries the arithmetic. For a configuration $S$ let
$T(S)=\{p:\deg p\ge3\}$ and $\tau(S)=|T(S)|$.

\begin{theorem}\label{E:t:slices}
Let $K$ be an infinite field and $k\ge0$.
\begin{enumerate}
\item The restriction of $\Real(K)$ to $\{S:\tau(S)\le k\}$ is defined by a first-order sentence over
incidence structures; in particular it is decidable in time $O((|P|+|L|)^2)$ for fixed $k$.
\item If $\HT(K)$ is decidable, a sentence as in (1) is computable from $k$, so $\Real(K)$ is
fixed-parameter tractable in $\tau$ (this applies to $\RR$, where $\Real(\RR)$ is
$\exists\RR$-complete). For $K=\QQ$ no such computable assignment $k\mapsto$ sentence exists.
\item Every computable many-one reduction of an undecidable set to $\Real(\QQ)$ has unbounded $\tau$
on its range.
\item For $k\le6$ realisability over $K$ depends only on the characteristic of $K$. The Fano
configuration ($\tau=7$) is realisable exactly in characteristic $2$; the M\"obius--Kantor
configuration $8_3$ ($\tau=8$) is not realisable over $\RR$ but is realisable over $\QQ(\sqrt{-3})$.
\end{enumerate}
\end{theorem}

\begin{proof}
Each line $\ell$ has an \emph{attachment} $\ell\cap T$; call it determined if it has at least two
points, a pencil if one, free if none. Every point outside $T$ is the intersection of its two lines,
a point of its one line, or free. Let $C_\sigma\subseteq(\mathbb P^2)^T$ be the closed set of maps
$c\colon T\to\mathbb P^2$ under which every line with at least three points of $T$ has collinear
image; it depends only on the \emph{$T$-pattern} $\sigma=\{\ell\cap T:|\ell\cap T|\ge3\}$. Over the
open set $C^\circ_\sigma$ of injective $c$, the remaining data form a tower $E\to C^\circ_\sigma$: a
determined line is the join of two of its $T$-points, a pencil line ranges over a $\mathbb P^1$, a
free line over $\mathbb P^{2\vee}$, then points of degree $2,1,0$ are an intersection, a point of a
$\mathbb P^1$, or a point of $\mathbb P^2$. The fibre $E_c$ is irreducible and rational over the
field of definition of $c$ (well-defined on the open locus where distinct determined lines do not
coincide). A realisation is a point of $E(K)$ satisfying finitely many open conditions $g\ne0$
(distinctness of two points or two lines, or non-incidence of a point and a line), and each $g$
involves at most two objects and the at most four lines defining them. Its restriction to $E_c$ is
not identically zero on an open set $W_g\subseteq C^\circ_\sigma$ which depends only on the
\emph{local type} of $g$: the incidence and coincidence pattern of the at most six objects involved
and their attachments. Since $E_c$ is irreducible and $K$ infinite, $S\in\Real(K)$ if and only if
$C^\circ_\sigma(K)\cap\bigcap_gW_g\ne\emptyset$. For fixed $k$ there are finitely many patterns
$\sigma$ and finitely many local types, so the answer is a function of the pair ($\sigma$, set of
local types occurring), and both are first-order expressible with $k+6$ quantifiers. This proves
(1); the running time comes from precomputing attachments and incident lines of points outside $T$,
then enumerating pairs of objects.

(2) Each entry of the finite table is an existential sentence with integer coefficients, effectively
written down. If the tables over $\QQ$ were computable from $k$, $\Real(\QQ)$ would be decidable,
contradicting Corollary~\ref{E:c:wall}. (3) Each slice is decidable by (1).

(4) If $S$ is not a partial linear space it is unrealisable over every field; assume otherwise. A
point of $T$ on three lines with three $T$-points each needs $1+3\cdot2=7$ points of $T$. So for
$k\le6$ every point of the $T$-pattern $S_\sigma$ lies on at most two of its lines. In any faithful
realisation of $S$, the lines of $\sigma$ are distinct and non-incidences with $T$ hold, so $c$ lies
in the faithful realisation space $R(S_\sigma)\subseteq C^\circ_\sigma$ of the degree-two
configuration $S_\sigma$, which is irreducible and rational over the prime field by
Theorem~\ref{E:t:two}(3). Hence the whole space of faithful realisations of $S$ is an open subset of
the rational variety $E|_{R(S_\sigma)}$ over the prime field; as $K$ is infinite, it has a $K$-point
if and only if it is nonempty over $\overline K$, which depends only on $\operatorname{char}K$.
The Fano statement is the collinearity of the diagonal points of a complete quadrangle exactly in
characteristic $2$; for the M\"obius--Kantor configuration see \cite{Coxeter50} and
\cite{Grunbaum09}, where it is coordinatised with a primitive cube root of unity.
\end{proof}

The table in (1) is a non-uniform object over $\QQ$: each slice is decidable, but not uniformly in
$k$. This is the opposite of the behaviour of the number of unknowns for $\HT(\ZZ)$, where a fixed
finite number of unknowns already suffices for undecidability.

\subsection{Periodic configurations and provability}\label{E:ss:periodic}

For infinite configurations we use the \emph{weak} model, in which a finite list of separations
($p\ne q$, $\ell\ne m$, $p\notin\ell$) is imposed instead of all non-incidences; this is the model that
composes. A \emph{gadget} $G$ is a finite configuration with separations together with incidences
and separations between a copy and the next; $G^{\NN}$ is the chain of copies indexed by $\NN$. Write
$\Realper(K)$ for the set of gadgets with $G^{\NN}$ realisable over $K$, and $\HT(K^{\NN},\sigma)$ for
solvability of polynomial difference equations with integer coefficients in $K^{\NN}$ with
coordinatewise operations and the shift, as in \cite{Ganz5}.

\begin{theorem}\label{E:t:periodic}
For every field $K$, $\Realper(K)\equiv_{\mathrm m}\HT(K^{\NN},\sigma)$ by reductions that do not
depend on $K$. Consequently, by \cite{Ganz5}, $\Realper(K)$ is $\Sig11$-complete for
$K=\RR,\QQ,\RR_{\mathrm{alg}}$ and every computable subfield of $\RR$, $\Sig11$-hard for every subfield
of $\RR$, decidable for finite and algebraically closed fields, and lies between $\Pii01$ and
$\Sig11$ for $\Qp$. For gadgets with $\Delta\le2$ it is decidable over every infinite field, by one
algorithm.
\end{theorem}

\begin{proof}
($\Realper\lem\HT$) Give each symbol three unknown sequences of homogeneous coordinates. Incidences
inside a layer are $x_p\cdot y_\ell=0$, between layers $x_p\cdot\sigma(y_\ell)=0$. Non-vanishing of a
vector at every index is $\exists u,v,w\,(ux^0+vx^1+wx^2=1)$, since units of $K^{\NN}$ are the
sequences of units; separations are non-vanishing of a cross product or a dot product, expressed
the same way.

($\HT\lem\Realper$) Flatten the difference system to equations $X=Y+Z$, $X=YZ$, $X=1$, $X=0$,
$X=\sigma Y$. Each layer carries a frame: a line $L$ with points $O,E,U$ and a line $M\ni U$, with
separations making them distinct and $O,E\notin M$; a point $A\ne U$ of $L$ has the coordinate of
$A$ in the chart $O,E,U\mapsto0,1,\infty$. Von Staudt's addition gadget (an auxiliary point $P\notin
L\cup M$; $V=OP\cap M$, $Q=BV\cap PU$, $W=PA\cap M$, $C=QW\cap L$) and multiplication gadget
($W_1=EP\cap M$, $Q=BW_1\cap OP$, $W_2=AP\cap M$, $C=QW_2\cap L$) give $c=a+b$ and $c=ab$; with
$M$ at infinity one checks that every join and meet is of distinct objects for \emph{all} $a,b$,
including $0$ and $a=b$, so the gadgets are total over every field. Consecutive frames are joined by
a perspectivity from a centre $Z$ off both frame lines, and $X=\sigma Y$ is the line through $Z$, the
point of $Y$ in layer $n+1$ and the point of $X$ in layer $n$. Realisations give solutions; a
solution is realised layer by layer, each choice being possible over every field.

The levels are those of $\HT(K^{\NN},\sigma)$ in \cite{Ganz5} (integer sequences give $\Sig11$
directly; for subrings of $\RR$ integrality is forced at infinitely many indices by a four-squares
countdown going back to Pogudin, Scanlon and Wibmer; algebraically closed fields are decidable by
the difference Nullstellensatz of Ovchinnikov, Pogudin and Scanlon \cite{Ovchinnikov20}). For $\Delta\le2$:
a chain is realisable over an infinite field if and only if there is an equivalence relation on its
symbols whose quotient has no two points on two common lines, keeps point-degree at most two, and
violates no separation. ($\Leftarrow$) realise the quotient faithfully and greedily, each new line
in general position and each point as an intersection, on a line, or free; ($\Rightarrow$) in a fair
$\omega$-sequence over pairs of points and pairs of lines, whenever two distinct point classes share
two distinct line classes, merge the point classes if the given realisation identifies them (both
already have the same two incident lines, so point-degree stays $2$) and otherwise merge the line
classes (which never increases point-degree); since every merge is respected by the realisation, no
separation is violated. This criterion does not mention $K$, so realisability over $K$ equals
realisability over $\CC$, which is decidable.
\end{proof}

So over $\RR$ both steps are needed for the jump to the top of the analytical hierarchy: finite
configurations over $\RR$ are decidable by Tarski, and periodic chains of point-degree two are
decidable, but periodic chains of unbounded point-degree are $\Sig11$-complete. Over $\QQ$ the
periodic result does not use \cite{BB}. The unrealisable periodic chains over $\RR$ form a
$\Pii11$-complete set, so they are not hyperarithmetical.

\begin{question}\label{E:q:periodic}
Is $\Realper(\RR)$ already $\Sig11$-complete for gadgets in which every point lies on at most three
lines? What is the level of $\Realper(\Qp)$?
\end{question}

\begin{theorem}[provability configurations]\label{E:t:goedel}
Let $T\supseteq\mathrm{ZFC}$ be consistent and computably axiomatised.
\begin{enumerate}
\item ZFC decides the realisability over $\RR$, $\CC$, $\Qp$ and $\FF_q$ of every finite
configuration, and over every infinite field of every periodic chain with $\Delta\le2$.
\item There is a finite configuration $C_T$, computable from $T$, with every point on three lines,
such that ZFC proves: $C_T$ is not realisable over $\QQ$ $\iff$ $\mathrm{Con}(T)$. The same $C_T$
works over $\QQ(t)$. So $C_T$ is not realisable, but $T$ does not prove this.
\item There are gadgets $G_T^{+}$, $G_T^{-}$ with $G_T^{+}$ realisable over $\RR$ iff $\mathrm{Con}(T)$
and $G_T^{-}$ realisable over $\RR$ iff $\neg\mathrm{Con}(T)$, provably in ZFC; likewise over $\QQ$
and $\RR_{\mathrm{alg}}$. Hence if $T$ is also $\Sig01$-sound, $T$ decides neither.
\item Realisability over $\RR$ or over a computable field is a $\Sig11$ statement, hence absolute
between $V$, $L$ and forcing extensions; independence of the kind in (2)--(3) is never
set-theoretic.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Realisability of a finite configuration is an existential sentence, and $\mathrm{RCF}$,
$\mathrm{ACF}_0$, $\Th(\Qp)$ and $\Th(\FF_q)$ have complete computable axiomatisations that ZFC
proves the fields satisfy. For $\Delta\le2$ chains use the field-free criterion of
Theorem~\ref{E:t:periodic} and decide over $\CC$.
(2) By DPRM there is $P_T\in\ZZ[x]$ with a solution in $\NN$ iff $\neg\mathrm{Con}(T)$; by \cite{BB}
it becomes a system $F_T$ over $\ZZ$ solvable in $\QQ$ iff $P_T$ is solvable in $\NN$, and we put
$C_T=T_{F_T}$ (Theorem~\ref{E:t:three}). For $\QQ(t)$ use $\HT(\QQ(t))=\HT(\QQ)$
(Theorem~\ref{E:t:fields}(3)). If $T$ proved non-realisability it would prove $\mathrm{Con}(T)$.
(3) Let $\tau^{+}$ be the computable tree of strings $0^n$ such that no number below $n$ codes a
$T$-proof of $\bot$, and $\tau^{-}$ the tree of constant strings $(c,\dots,c)$ (together with the
empty string) with $c$ such a code. They have infinite paths iff $\mathrm{Con}(T)$, respectively
$\neg\mathrm{Con}(T)$. The reduction $\IF\lem\HT(A^{\NN},\sigma)$ of \cite{Ganz5}, valid for every
subring $A\subseteq\RR$, followed by Theorem~\ref{E:t:periodic}, gives the gadgets. By G\"odel's
second theorem $T\nvdash\mathrm{Con}(T)$, and by $\Sig01$-soundness $T\nvdash\neg\mathrm{Con}(T)$.
(4) A realisation over $\RR$ is coded by a point of Baire space; incidences are closed and
separations open conditions, so realisability is $\exists$ of an arithmetical predicate; apply
Mostowski absoluteness \cite{Jech03}.
\end{proof}

\subsection{Ruler programs: counting non-constructive incidences}\label{E:ss:programs}

A \emph{ruler program} starts from a projective frame and constructs, step by step, the join of two
earlier points declared distinct, the meet of two earlier lines declared distinct, or a free point
on an earlier line; an \emph{assertion} requires an earlier point to lie on an earlier line. A join or
meet places an object on two others; an assertion is the only step that puts a point on a third
line non-constructively. Realisations satisfy the declared incidences and distinctions (constructed
objects may coincide unless declared distinct).

\begin{theorem}\label{E:t:program}
For $f_1,\dots,f_m\in\ZZ[t_1,\dots,t_n]$ there is a computable ruler program with exactly $m$
assertions whose realisation scheme is $\mathrm{PGL}_3\times\operatorname{Spec}
\ZZ[t]/(f_1,\dots,f_m)$; without assertions it is $\mathrm{PGL}_3\times\mathbb A^n$. If the relative
algebraic closure $k_0$ of the prime field in a field $k$ is not algebraically closed, one assertion
suffices:
there is a computable map, depending on $k_0$, from systems to one-assertion programs preserving
realisability over $k$. If $k_0$ is algebraically closed, realisability over $k$ of all programs is
decidable.
\end{theorem}

\begin{proof}
Normalise the frame to $O=(0,0)$, $X_1=(1,0)$, $U=(0,1)$, $(1,1)$; construct the axes $\ell\colon y=0$,
$m\colon x=0$, the line $y=1$, the points at infinity $\infty_h=[1{:}0{:}0]$, $\infty_v=[0{:}1{:}0]$,
the line at infinity and $D=[-1{:}1{:}0]$. Values are points $(a,0)$ of $\ell$, and $t_s$ is a free
point of $\ell$ declared distinct from $\infty_h$. Multiplication: $L_1=(a,0)\vee D=(-1,-1,a)$,
$A'=L_1\wedge m=(0,a,1)$, $L_2=U\vee(b,0)=(1,b,-b)$, $E_b=L_2\wedge\ell_\infty=(b,-1,0)$,
$L_3=A'\vee E_b=(1,b,-ab)$, $L_3\wedge\ell=(ab,0,1)$. Addition: $(a,0)\vee\infty_v=(-1,0,a)$, its meet
with $y=1$ is $(a,1,1)$, joined with $E_b$ to $(1,b,-a-b)$, meeting $\ell$ in $(a+b,0,1)$. The constant
$-1$ is $(U\vee[1{:}1{:}0])\wedge\ell$. Every displayed vector has an entry $\pm1$, and every join and
meet is of objects distinct for all $a,b$ and over every ring, so all objects are polynomial in $t$.
Compute $F_j=(f_j(t),0,1)$ and assert $F_j\in m$, which is exactly $f_j(t)=0$.
If $k_0$ is not algebraically closed there is $g$ over the prime field with no root in $k$, since an
algebraic extension in which every polynomial over the base field has a root is algebraically closed
\cite{Isaacs80}. Its homogenisation $N_2(x,y)=y^{\deg g}g(x/y)$ is anisotropic over $k$, nesting
$N_2$ gives anisotropic forms in any number of variables, and $f_1=\dots=f_m=0$ becomes one equation.
If $k_0$ is algebraically closed, $\HT(k)=\HT(k_0)$ is decidable, as in Theorem~\ref{E:t:fields}(2).
\end{proof}

\begin{remark}\label{E:r:program}
For the one-assertion statement a norm form of a proper finite extension of $k$ is not enough: a program
has integer coefficients, so it needs an anisotropic form over the prime field. For $k=\CC((t))$,
which is not algebraically closed, every such form is isotropic; the conclusion survives there only
because realisability over $\CC((t))$ is decidable. The scheme statement is a variant, in the weaker
program model, of the Mn\"ev--Sturmfels universality of Lee and Vakil \cite{Lee13}, with one
assertion per equation. Since a program without assertions has a smooth realisation scheme and each
assertion is one equation, a program whose realisation germ is $\widehat{\OO}_{W,p}[[y]]$ needs at
least as many assertions as a minimal presentation of $\widehat{\OO}_{W,p}$ has equations.
For constructible configurations, where every element is placed on at most two earlier ones, the
rationality of the realisation space is classical (Bokowski--Sturmfels \cite{Bokowski89};
for connectivity see Nazir--Yoshinaga \cite{Nazir12}).
\end{remark}

\begin{proposition}[conics move the wall to two]\label{E:p:conic}
Allow also the conic through five earlier points and a point declared on an earlier line and an
earlier conic. Let $\operatorname{char}k\ne2,3$ and let $b\in\ZZ$ be a non-square in $k$. For every
$f\in\ZZ[t]$ there is a program with no assertion and one line--conic step whose realisations are
$\mathrm{PGL}_3(k)\times\{f=0\}$; for $k=\QQ$ ($b=-1$) such programs are c.e.-complete by \cite{BB}.
\end{proposition}

\begin{proof}
Construct $(bf(t)^2,0)$, move it to $Y=(0,bf^2)$ on $m$ by the join with $D$, and let $H$ be the
horizontal line through $Y$. The conic through $(0,0),(\pm1,1),(\pm2,4)$, distinct as
$\operatorname{char}k\ne2,3$, is $yz=x^2$, and $H$ meets it only in affine points $(x,bf^2)$ with
$x^2=bf^2$, which exist iff $f=0$.
\end{proof}

If instead every line--conic point is declared distinct from a point already on both, the residual
point is a rational function of the data and realisations form $\mathrm{PGL}_3(k)\times U(k)$ with
$U$ open in affine space, as without conics; over a quadratically closed field residual degree two
adds nothing either. So the wall depends on the Bezout residual degree and on the square classes of
$k$.

\begin{remark}\label{E:r:degree}
The parameter throughout is the \emph{combinatorial} point-degree. The polynomial degree of the
defining equations is no substitute: incidences are bilinear at every point-degree, and every
Diophantine system is equivalent to one of degree two by introducing variables for products, so
``degree at most two'' carries no decidability. At point-degree two the realisation space is a
rational tower (Theorem~\ref{E:t:two}); no conic or quadric arithmetic is involved.
\end{remark}

\providecommand{\Spec}{\operatorname{Spec}}
\providecommand{\Aut}{\operatorname{Aut}}
\providecommand{\Out}{\operatorname{Out}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\PSL}{\operatorname{PSL}}
\providecommand{\SL}{\operatorname{SL}}
\providecommand{\Bl}{\operatorname{Bl}}
\providecommand{\BSO}{\mathrm{BSO}}
\providecommand{\kbar}{\bar\kappa}

\section{Isomorphism of varieties is undecidable}\label{s:iso}

Poonen's survey of undecidable problems records the following question, put to him by
B.~Totaro in 2007 \cite[\S12.3]{Poonen14}: \emph{is there an algorithm which, given two
varieties over $\Qbar$, decides whether they are isomorphic?} The survey adds that there is no
field over which the answer was known, and that even the restriction to affine varieties, i.e.\
the isomorphism problem for finitely generated commutative $\QQ$-algebras, was open
\cite[\S13.1]{Poonen14}. On the incidence side of the frontier (Section~\ref{s:incidence}) the
fixed objects are configurations and the variable object is a field; here the field is fixed and
the variable object is a variety. We answer the question in the affine case.

\begin{theorem}\label{F:t:iso}
There are a geometrically integral normal affine variety $X$ over $\QQ$, of some fixed
dimension $n_X$, and total computable maps $w\mapsto Y_w$, $w\mapsto U_w$, $w\mapsto V_w$ from
words $w$ in a fixed finite alphabet, with the following property. Let $\mathcal W$ be the set of
words equal to $1$ in a fixed finitely presented group whose word problem is c.e.-complete, and
let $k\in\{\QQ,\Qbar,\CC\}$.
\begin{enumerate}
\item \emph{(Fixed normalisation.)} $Y_w$ is a geometrically integral affine $\QQ$-variety of
dimension $n_X$ whose normalisation is $X$, and $Y_w\otimes k\cong Y_{1}\otimes k$ if and only
if $w\in\mathcal W$.
\item \emph{(Smooth quasi-affine.)} $U_w$ is a smooth geometrically integral quasi-affine open
subvariety of $X$, and $U_w\otimes k\cong U_{1}\otimes k$ if and only if $w\in\mathcal W$.
\item \emph{(Smooth affine.)} $V_w$ is a smooth geometrically integral affine $\QQ$-variety, all
of one fixed dimension, and $V_w\otimes k\cong V_{1}\otimes k$ if and only if $w\in\mathcal W$.
\end{enumerate}
In each case, deciding isomorphism over $k$ with the fixed variety $Y_1$ (resp.\ $U_1$, $V_1$) is
c.e.-complete. Parts (1) and (2) are unconditional. Part (3) uses the existence of a log
canonical log Calabi--Yau compactification of the $\SL_2(\CC)$-character variety of a closed
surface, which is proved in the preprint \cite{AB26}.
\end{theorem}

\begin{corollary}\label{F:c:poonen}
The variety isomorphism problem over $\Qbar$ \textup{(}Totaro's question\textup{)} is undecidable,
already for smooth affine varieties defined over $\QQ$ of one fixed dimension
\textup{(}using \cite{AB26}\textup{)}, and unconditionally for smooth quasi-affine varieties and for
affine varieties with a fixed normalisation. The isomorphism problem for finitely generated
commutative $\QQ$-algebras is undecidable, already for domains with a fixed normalisation. The same
holds over $\QQ$ and over $\CC$.
\end{corollary}

\begin{corollary}[universal base-ring isomorphism law]\label{F:c:basering}
Let $R$ be \emph{any} nonzero commutative $\QQ$-algebra \textup{(}not necessarily computable, Noetherian, a domain or a field\textup{)}. Then the isomorphism problem for finitely presented $R$-algebras \textup{(}equivalently, affine $R$-schemes\textup{)} is undecidable and $\Sig01$-hard, witnessed by the single $R$-independent computable family $w\mapsto Y_w\otimes_\QQ R$ of Theorem~\ref{F:t:iso}\textup{(1)} \textup{(}and likewise for smooth quasi-affine $R$-schemes $U_w\otimes_\QQ R$, and smooth affine $R$-schemes $V_w\otimes_\QQ R$ of one fixed relative dimension using \cite{AB26}\textup{)}. In particular, unlike $\HT(k)$, affine variety isomorphism never becomes decidable over any field of characteristic~$0$.
\end{corollary}

\begin{proof}
If $w\in\mathcal W$, then $Y_w\cong Y_1$ over $\QQ$, so base change gives $Y_w\otimes_\QQ R\cong Y_1\otimes_\QQ R$ over $R$. Conversely, choose a maximal ideal $\mathfrak m$ of the nonzero ring $R$; then $k=R/\mathfrak m$ is a field of characteristic~$0$, and base change gives $Y_w\otimes_\QQ k\cong Y_1\otimes_\QQ k$. The isomorphism and its inverse involve finitely many elements of $k$, hence descend to a finitely generated subfield $k_0\subseteq k$. Embedding $k_0\hookrightarrow\CC$ gives $Y_w\otimes_\QQ\CC\cong Y_1\otimes_\QQ\CC$, so $w\in\mathcal W$ by Theorem~\ref{F:t:iso}(1). The same argument applies to $U_w$ (covered by finitely many principal affine opens) and $V_w$.
\end{proof}

The undecidability enters through a group, not through Diophantine arithmetic. A subgroup of a
product of two free groups encodes the word problem (Mihailova's fibre product); two copies of a
free group in $\PSL_2(\ZZ)$ turn the subgroup into an unordered pair of rational points on one
closed-surface character variety; the automorphism theorem of Marché and Simon
\cite{MarcheSimon21} identifies the automorphisms of that variety; and three constructions forget
the pair while remembering its orbit. Subsection~\ref{F:ss:compfields} records two companion
results over artificial computable fields (curves; smooth projective surfaces), where the
mechanism is a computable field, not a group.

\subsection{Two copies of a free group}\label{F:ss:groups}

Fix a finite presentation $Q=\langle s_1,\dots,s_r\mid R_1,\dots,R_\ell\rangle$ with $r\ge2$,
$\ell\ge1$, every $R_j$ a nontrivial reduced word, and c.e.-complete word problem. Such
presentations exist: if $S\subseteq\NN$ is c.e.-complete, the group generated by $a_i$
\textup{(}$i\in\ZZ$\textup{)} with relations $[a_i,a_j]=1$ for $|i-j|\in S$ admits the shift
automorphism, and in the semidirect product $G_S$ with the shift $t$ one has
$[a_0,t^na_0t^{-n}]=1$ iff $n\in S$ (for $n\notin S$ the retraction of $\langle a_i\rangle$ killing every $a_i$ with
$i\ne0,n$ maps onto the free group on $a_0,a_n$); $G_S$ is recursively presented on $a_0,t$, and by
Higman's embedding theorem it embeds in a finitely presented $Q$, giving $S\lem\{w:w=_Q1\}$
(compare \cite[\S6]{Poonen14}).

Let $L$ be free on $s_1,\dots,s_r$, $\pi\colon L\to Q$ the quotient map, and
\[
H=\{(x,y)\in L\times L:\pi(x)=\pi(y)\},\qquad H_w=\langle H,(w,1)\rangle\quad(w\in L).
\]

\begin{lemma}\label{F:l:mihailova}
$H$ is generated by the $r+\ell$ pairs $(s_i,s_i)$, $(R_j,1)$; $H_w=H$ iff $\pi(w)=1$; both project
onto $L$ in each coordinate, and $H$ is invariant under the flip $(x,y)\mapsto(y,x)$.
\end{lemma}

\begin{proof}
$(x,y)=(xy^{-1},1)(y,y)$ with $xy^{-1}\in\ker\pi$, and $\ker\pi$ is generated by the conjugates
$gR_jg^{-1}$, with $(gR_jg^{-1},1)=(g,g)(R_j,1)(g,g)^{-1}$. If $\pi(w)=1$ then $(w,1)\in H$;
conversely $(w,1)\in H$ means $\pi(w)=1$. The rest is clear.
\end{proof}

Realise $L$ in $\PSL_2(\ZZ)$. The matrices $A=\begin{pmatrix}1&2\\0&1\end{pmatrix}$,
$B=\begin{pmatrix}1&0\\2&1\end{pmatrix}$ generate a free subgroup $F_2\subset\SL_2(\ZZ)$ (ping-pong on
$\{|x|<1\}$ and $\{|x|>1\}$) not containing $-I$, which maps isomorphically onto the level-$2$
subgroup of $\PSL_2(\ZZ)$, of index $6$. The kernel of $F_2\to\ZZ/(r-1)$, $A\mapsto1$, $B\mapsto0$,
is free on $A^{r-1}$ and $A^iBA^{-i}$ ($0\le i<r-1$) by Schreier's rule; we identify $L$ with this
subgroup of $\SL_2(\ZZ)$ (for $r=2$, $L=F_2$) and write $\bar L$ for its isomorphic image in
$\PSL_2(\ZZ)$; it has finite index there.

\begin{lemma}\label{F:l:normaliser}
The normaliser $D$ of $\bar L$ in $\PSL_2(\CC)$ contains $\bar L$ with finite index. Consequently,
if $u,v\in D$ and $H_w=(u,v)H(u,v)^{-1}$ in $\PSL_2(\CC)^2$, then $H_w=H$.
\end{lemma}

\begin{proof}
Being of finite index in $\PSL_2(\ZZ)$, $\bar L$ contains parabolic elements fixing $0$, $1$ and
$\infty$; conjugation by $u\in D$ permutes the parabolic fixed points of $\bar L$, which lie in
$\mathbb P^1(\QQ)$, so $u$ maps $0,1,\infty$ into $\mathbb P^1(\RR)$ and preserves that circle. Hence
the subgroup $D^+$ of $D$ preserving the upper half-plane has index at most $2$. $D$ is discrete:
fix parabolics $P_1,P_2\in\bar L$ with distinct fixed points; for $u\in D$ near $1$ the elements
$uP_iu^{-1}$ lie in the discrete group $\bar L$ near $P_i$, so equal $P_i$, and the centralisers of
$P_1$ and $P_2$ meet trivially. Thus $D^+$ is a Fuchsian group containing the finite-covolume group
$\bar L$, and $[D^+:\bar L]=\mathrm{covol}(\bar L)/\mathrm{covol}(D^+)<\infty$.

For the consequence, $H\subseteq H_w=c(H)$ with $c$ conjugation by $(u,v)$, so
$H\subseteq c(H)\subseteq c^2(H)\subseteq\cdots\subseteq c^m(H)$, where $m\ge1$ is chosen with
$u^m,v^m\in\bar L$. Then $c^m(H)=(a,b)H(a,b)^{-1}$ with $a,b\in L$ is the preimage under $\pi\times\pi$
of a conjugate of the diagonal of $Q\times Q$, which is the graph of an inner automorphism of $Q$.
It contains the diagonal, so it is the diagonal and $c^m(H)=H$. All inclusions are equalities and
$H_w=H$.
\end{proof}

\subsection{A pair of points on a character variety}\label{F:ss:charvar}

Let $h_1,\dots,h_d$ ($d=r+\ell$) be the generators of Lemma~\ref{F:l:mihailova}, put $g=d+1\ge4$,
and let $\Sigma_g$ be the boundary of a genus-$g$ handlebody; the inclusion induces a surjection
$\lambda\colon\pi_1\Sigma_g\to F_g=\langle x_1,\dots,x_g\rangle$. Let $X=\Hom(\pi_1\Sigma_g,\SL_2)/\!/\SL_2$
be the $\SL_2$-character variety over $\QQ$. Its complexification is irreducible and normal
\cite{BellamySchedler23}, so $X$ is geometrically integral and geometrically normal, of
dimension $n_X=6g-6$, and the character of an irreducible representation is a smooth point
(Goldman; see \cite{BellamySchedler23}). We use:

\begin{theorem}[{Marché--Simon \cite{MarcheSimon21}}]\label{F:t:MS}
For $g\ge3$ the natural map $H^1(\Sigma_g;\ZZ/2)\rtimes\Out(\pi_1\Sigma_g)\to\Aut(X_\CC)$ is an
isomorphism; here $\Aut(X_\CC)$ is the group of all $\CC$-algebra automorphisms of
$\CC[X]$, $\varphi\in\Out(\pi_1\Sigma_g)$ acts by $[\rho]\mapsto[\rho\circ\varphi^{-1}]$, and
$\epsilon\in H^1(\Sigma_g;\ZZ/2)=\Hom(\pi_1\Sigma_g,\{\pm1\})$ by $[\rho]\mapsto[\epsilon\rho]$.
\end{theorem}

Notice that \cite{MarcheSimon21} covers every algebraic automorphism of the closed-surface
character variety, not only those preserving trace functions (and for $g=2$ the map is still
surjective). For a homomorphism $\tau\colon F_g\to L\times L$ write $\rho_1^\tau,\rho_2^\tau$
for the two coordinates of $\tau\circ\lambda$, viewed in $\SL_2(\ZZ)$, and
$P(\tau)=\{\chi(\rho^\tau_1),\chi(\rho^\tau_2)\}\subset X(\QQ)$. Let $\tau_0=(h_1,\dots,h_d,1)$ and
$\tau_w=(h_1,\dots,h_d,(w,1))$, and $P=P(\tau_0)$, $P_w=P(\tau_w)$.

\begin{proposition}\label{F:p:orbit}
$P$ and $P_w$ each consist of two distinct smooth rational points of $X$. If $\pi(w)=1$ there is
an automorphism of $X$ over $\QQ$ mapping $P$ onto $P_w$; if $\pi(w)\ne1$ no automorphism of
$X_\CC$ maps $P$ onto $P_w$.
\end{proposition}

\begin{proof}
Each $\rho^{\tau}_k$ has image $L$ (Lemma~\ref{F:l:mihailova}), which is Zariski dense in $\SL_2$;
so $\rho^\tau_k$ is irreducible with centraliser $\{\pm I\}$, and its character is a smooth
rational point. If $\chi(\rho^\tau_1)=\chi(\rho^\tau_2)$, then $\rho^\tau_2=c\rho^\tau_1c^{-1}$
for some $c\in\SL_2(\CC)$; evaluating on the generators coming from $(s_i,s_i)$ shows that $c$
centralises $L$, so $c=\pm I$ and $\rho^\tau_1=\rho^\tau_2$, which fails on the generator coming
from $(R_j,1)$ since $R_j\ne1$ in $L$.

If $\pi(w)=1$, write $(w,1)=W(h_1,\dots,h_d)$ as a word. The automorphism $\theta$ of $F_g$ fixing
$x_1,\dots,x_d$ and sending $x_g\mapsto x_gW(x_1,\dots,x_d)$ satisfies $\tau_0\circ\theta=\tau_w$.
The handlebody group surjects onto $\Out(F_g)$ (see \cite{Hensel20}), so some
$\psi\in\Aut(\pi_1\Sigma_g)$ satisfies $\lambda\circ\psi=\iota\circ\theta\circ\lambda$ with $\iota$
inner. Then $[\rho]\mapsto[\rho\circ\psi]$ is an automorphism of $X$ defined over $\QQ$ (it maps
trace functions to trace functions) and sends $\chi(\rho^{\tau_0}_k)$ to $\chi(\rho^{\tau_w}_k)$.

Conversely let $\Phi\in\Aut(X_\CC)$ map $P$ onto $P_w$. By Theorem~\ref{F:t:MS},
$\Phi[\rho]=[\epsilon\cdot\rho\circ\psi]$ for some $\epsilon$ and $\psi\in\Aut(\pi_1\Sigma_g)$.
Composing with the flip (which preserves $H$) we may assume
$\chi(\epsilon\,\rho^{\tau_0}_k\circ\psi)=\chi(\rho^{\tau_w}_k)$ for $k=1,2$. Both sides are
irreducible, so there are $c_k\in\SL_2(\CC)$ with
$\rho^{\tau_w}_k=c_k(\epsilon\,\rho^{\tau_0}_k\circ\psi)c_k^{-1}$. Compare joint images in
$\PSL_2(\CC)^2$: the sign $\epsilon$ disappears, and since $\psi$ and $\lambda$ are surjective the
joint image of $(\rho^{\tau_0}_1\circ\psi,\rho^{\tau_0}_2\circ\psi)$ is $H$, while that of
$(\rho^{\tau_w}_1,\rho^{\tau_w}_2)$ is $H_w$. Hence $H_w=(\bar c_1,\bar c_2)H(\bar c_1,\bar c_2)^{-1}$.
Projecting to either coordinate gives $\bar c_k\bar L\bar c_k^{-1}=\bar L$, so $\bar c_k\in D$, and
Lemma~\ref{F:l:normaliser} gives $H_w=H$, i.e.\ $\pi(w)=1$.
\end{proof}

All points and maps above are computable from $w$: the representations take values in
$\SL_2(\ZZ)$ and are evaluated by word substitution, and fixed trace-word generators of $\QQ[X]$
\textup{(}Procesi; see \cite{MarcheSimon21}\textup{)} give the coordinates of $P_w$.

\subsection{Forgetting the pair}\label{F:ss:forget}

Each of the three constructions below turns a pair of points into an unmarked variety whose
isomorphism class remembers exactly the $\Aut$-orbit of the pair.

\begin{lemma}[Pinching]\label{F:l:pinch}
Let $X=\Spec A$ be a geometrically integral, geometrically normal affine variety of positive
dimension over a field $k$ of characteristic $0$, and $P=\{p,q\}$ two distinct $k$-points with
ideal $I\subset A$. Put $B_P=k+I=\{f\in A: f(p)=f(q)\}$. Then $\Spec B_P$ is a geometrically
integral affine variety with normalisation $X$ and conductor $I$; equations for it are computable
from equations for $X$ and the coordinates of $p,q$; the construction commutes with extension of
$k$. For two such pairs $P,P'$ on the same $X$, $\Spec B_P\cong\Spec B_{P'}$ if and only if some
automorphism of $X$ maps $P$ onto $P'$.
\end{lemma}

\begin{proof}
Let $a_1,\dots,a_n$ generate $A$ and choose an affine-linear $h$ in the $a_i$ with $h(p)=0$,
$h(q)=1$. Put $z_i=a_i-a_i(p)-(a_i(q)-a_i(p))h$ and $s=h^2-h$; these vanish at $p$ and $q$, and
$A=k[z,s]+k[z,s]\,h$. Let $B'=k[z_i,hz_i,s,hs]\subseteq B_P$. Writing $f=b_0+(c+b_1')h$ with
$b_0,b_1'\in k[z,s]$, $b_1'$ without constant term and $c\in k$, we have $b_0+b_1'h\in B'$, and
$f(q)-f(p)=c$; so $B_P=B'$ and $A=B_P+kh$ is finite over $B_P$. Since $h=(hi)/i$ for $0\ne i\in
I$, the fraction fields agree and $A$ is the normalisation. The conductor is an $A$-ideal inside
$B_P$ containing $I$; modulo $I$ it is an ideal of $k\times k$ inside the diagonal, hence zero.
An isomorphism $\Spec B_P\to\Spec B_{P'}$ lifts to the normalisations and preserves conductors,
so the induced automorphism of $X$ maps $V(I)=P$ onto $P'$; the converse is clear. Equality of two
evaluations is a linear condition, so $B_P$ commutes with base change and stays geometrically
integral; generators and relations follow by elimination.
\end{proof}

\begin{lemma}[Removing the pair]\label{F:l:quasiaffine}
With $X$ as in Lemma~\ref{F:l:pinch}, $\dim X\ge2$ and $P,P'$ pairs of smooth points, put
$U_P=X_{\rm sm}\smallsetminus P$. Then $U_P\cong U_{P'}$ iff some automorphism of $X$ maps $P$ onto
$P'$.
\end{lemma}

\begin{proof}
$X\smallsetminus U_P=X_{\rm sing}\cup P$ has codimension $\ge2$ and $X$ is normal, so
$\OO(U_P)=A$. An isomorphism $U_P\to U_{P'}$ therefore extends to an automorphism $\sigma$ of $X$;
$\sigma$ preserves $X_{\rm sing}$ and maps $U_P$ to $U_{P'}$, hence $P$ to $P'$. The converse is
restriction.
\end{proof}

For a finite list $f=(f_1,\dots,f_m)$ in $A$ generating the ideal of a closed subset $Z\subset X$
put
\[
W_f=\Spec A[y_1,\dots,y_m]/\Bigl(\textstyle\sum_i f_iy_i-1\Bigr),\qquad V_f=W_f\times\mathbb A^m .
\]
Over $D(f_i)$ one solves for $y_i$, so $V_f\to X\smallsetminus Z$ is a Zariski-locally trivial
$\mathbb A^{2m-1}$-bundle; if $X\smallsetminus Z$ is smooth, $V_f$ is smooth and affine of
dimension $\dim X+2m-1$.

\begin{lemma}[Affine model]\label{F:l:affine}
Let $X=\Spec A$ be as in Lemma~\ref{F:l:pinch} over $\QQ$, let $Z,Z'\subset X$ be closed of
codimension $\ge2$ containing $X_{\rm sing}$, with generating lists $f,f'$ of the same length $m$
for their reduced ideals, and assume $\kbar\bigl((X\smallsetminus Z')_\CC\bigr)\ge0$ and
$\kbar\bigl((X\smallsetminus Z)_\CC\bigr)\ge0$ \textup{(}logarithmic Kodaira dimension\textup{)}.
Then $V_f\otimes k\cong V_{f'}\otimes k$ iff $(X\smallsetminus Z)\otimes k\cong(X\smallsetminus
Z')\otimes k$, for $k=\CC$; and if the latter isomorphism is induced by an automorphism of $X$ over
$\QQ$, the former exists over $\QQ$.
\end{lemma}

\begin{proof}
Write $U=X\smallsetminus Z$, $U'=X\smallsetminus Z'$, with bundle projections $p\colon V_f\to U$,
$q\colon V_{f'}\to U'$, and let $F\colon V_f\to V_{f'}$ be an isomorphism over $\CC$. Suppose
$qF$ is not constant on some fibre of $p$. On a trivialising chart $O\times\mathbb A^{2m-1}$ there
is then a fibre direction $e$ and a point $x_0$ at which $d(qF)(e)\ne0$. Since $qF$ is a smooth
surjection, $d(qF)_{x_0}$ is onto; choose a smooth locally closed $T\ni x_0$ of dimension
$\dim U'-1$ whose tangent space maps onto a complement of $d(qF)(e)$. Then
$T\times\mathbb A^1\to U'$, $(x,t)\mapsto qF(x+te)$, is dominant between varieties of the same
dimension, so by Iitaka \cite{Iitaka77} $\kbar(U')\le\kbar(T\times\mathbb A^1)=\kbar(T)+\kbar(\mathbb
A^1)=-\infty$, a contradiction. Hence $qF$ is constant on the fibres of $p$ and factors through a
morphism $\phi\colon U\to U'$ (use local sections); likewise $pF^{-1}$ factors through
$\phi'\colon U'\to U$, and $\phi'\phi p=p$, $\phi\phi'q=q$ give $\phi'=\phi^{-1}$.

Conversely an isomorphism $U\to U'$ extends to an automorphism $\sigma$ of $X$ (as in
Lemma~\ref{F:l:quasiaffine}) with $\sigma^*I_{Z'}=I_Z$, so $f''=\sigma^*f'$ and $f$ generate the same
ideal: $f''=fM$, $f=f''N$ for matrices over $A$ (row vectors). The substitution
$(y,z)\mapsto(y+Mz,z)$ identifies $W_{(f,f'')}=\Spec A[y,z]/(fy+f''z-1)$ with $W_f\times\mathbb
A^m$, and symmetrically with $W_{f''}\times\mathbb A^m\cong W_{f'}\times\mathbb A^m$ (via
$\sigma$). All maps are defined over the field of definition of $\sigma$.
\end{proof}

\begin{lemma}\label{F:l:kbar}
Let $X$ be the character variety of \S\ref{F:ss:charvar} and $Z\subset X$ closed of codimension
$\ge2$. Then $\kbar\bigl((X\smallsetminus Z)_\CC\bigr)\ge0$.
\end{lemma}

\begin{proof}
By \cite[Theorem~3.10(i)]{AB26}, $X_\CC$ has a dlt, in particular log canonical, compactification
$(\bar X,D)$: $\bar X$ normal projective, $D$ reduced, $X_\CC=\bar X\smallsetminus D$,
$K_{\bar X}+D\sim_\QQ0$. Let $\mu\colon\tilde X\to\bar X$ be a log resolution of $(\bar X,D+\bar Z)$
which is an isomorphism over $U=X_\CC\smallsetminus Z$, and $D'=\tilde X\smallsetminus U$
\textup{(}snc\textup{)}. Every component of $D'$ is the strict transform of a component of $D$ or
is $\mu$-exceptional ($\bar Z$ has codimension $\ge2$), so
$K_{\tilde X}+D'=\mu^*(K_{\bar X}+D)+\sum_E(1+a(E,\bar X,D))E$ with $a(E,\bar X,D)\ge-1$. Hence
$K_{\tilde X}+D'$ is $\QQ$-linearly equivalent to an effective $\QQ$-divisor and $\kbar(U)\ge0$.
\end{proof}

\subsection{Proof of Theorem~\ref{F:t:iso}}\label{F:ss:proofiso}

Let $X$, $P$, $P_w$ be as in \S\ref{F:ss:charvar}; $\dim X=6g-6\ge18$. Put $Y_w=\Spec B_{P_w}$,
$U_w=X_{\rm sm}\smallsetminus P_w$, and $V_w=V_{f_w}$, where $f_w$ is the list of products
$\phi\cdot(a_i-a_i(p))\cdot(a_j-a_j(q))$ with $\phi$ in a fixed generating list of the reduced ideal
of $X_{\rm sing}$ and $P_w=\{p,q\}$; since $X_{\rm sing}$, $\{p\}$, $\{q\}$ are pairwise disjoint
the three radical ideals are pairwise comaximal, so the product ideal is their intersection, the
reduced ideal of $Z_w=X_{\rm sing}\cup P_w$, and the length of $f_w$ does not depend on $w$. All
three maps are computable (\S\ref{F:ss:charvar} and Lemma~\ref{F:l:pinch}), and $w=1$ gives
$P_1=P$.

By Lemmas~\ref{F:l:pinch}, \ref{F:l:quasiaffine}, \ref{F:l:affine} and~\ref{F:l:kbar}, for
$k=\CC$ each of $Y_w\cong Y_1$, $U_w\cong U_1$, $V_w\cong V_1$ holds iff some automorphism of
$X_\CC$ maps $P$ onto $P_w$, which by Proposition~\ref{F:p:orbit} happens iff $\pi(w)=1$; when
$\pi(w)=1$ the automorphism and hence all three isomorphisms are defined over $\QQ$. So the answer
is the same over $\QQ$, $\Qbar$ and $\CC$. Lemma~\ref{F:l:kbar}, hence \cite{AB26}, is used only
for $V_w$.

Upper bound: isomorphism of two affine or quasi-affine varieties over $\QQ$ or $\Qbar$ is c.e.\
(search for polynomial maps both ways on fixed finite affine open covers and verify overlaps and
compositions by ideal membership), and for varieties of finite type over $\Qbar$ an isomorphism
over $\CC$ gives one over $\Qbar$ (the inverse pairs of bounded degree form a constructible set
defined over $\Qbar$). Lower bound: $w\mapsto Y_w,U_w,V_w$ are
many-one reductions from the c.e.-complete word problem of $Q$. \qed

\begin{remark}\label{F:r:dimension}
The dimension $6g-6$ is large ($g=r+\ell+1$ for a presentation with c.e.-complete word problem).
The construction needs only that $X$ be normal, that $\Aut(X)$ be known, and that an orbit problem
for pairs of points under $\Aut(X)$ encode the word problem. Lemma~\ref{F:l:affine} is the
device for making quasi-affine varieties affine without changing the isomorphism problem: the
hypothesis $\kbar\ge0$ excludes $\mathbb A^1$-cylinders, so the affine-space bundle can be
cancelled.
\end{remark}

\subsection{Computable ground fields}\label{F:ss:compfields}

A \emph{ceer} is a c.e.\ equivalence relation on $\NN$; it is \emph{universal} if every ceer
reduces to it by a total computable map \cite{AndrewsEtAl14}. We fix a universal ceer $R$ whose
class of $0$ is c.e.-complete (take the disjoint union, with tags, of the equivalence closures of
all c.e.\ relations, one tagged component identifying the halting set with a point $0$). The next
two results realise $R$ by isomorphism over computable fields; they do not touch Totaro's question
over $\Qbar$, because both families collapse to one isomorphism class over $\Qbar$, resp.\ use
transcendental coefficients.

\begin{proposition}\label{F:p:curves}
Let $p_0,p_1,\dots$ be distinct primes and $K=\QQ(\sqrt{p_ip_j}: i\,R\,j)\subset\RR$, which has a
computable presentation. For $d\in K^\times$ let $E_d\colon y^2=x^3+d^2x+d^3$. Then
$E_{p_i}\cong_KE_{p_j}$ iff $i\,R\,j$. Likewise for the affine conics $x^2-p_iy^2=1$. So isomorphism
of smooth projective curves over $K$, already among quadratic twists of one elliptic curve, is
undecidable and realises a universal ceer.
\end{proposition}

\begin{proof}
$K$ is presented by enumerating the radicals as pairs enter $R$; equality of real algebraic
numbers is decidable. The multiquadratic field generated by $\sqrt{p_i}$, $i\in S$ finite, has
basis $\prod_{v_i=1}\sqrt{p_i}$, $v\in\FF_2^S$; hence $\sqrt{p_ip_j}\in K$ iff $e_i+e_j$ lies in the
$\FF_2$-span of the $e_a+e_b$ with $a\,R\,b$, iff $i\,R\,j$ (map $e_i$ to the class of $i$). So
$p_i/p_j\in K^{\times2}$ iff $i\,R\,j$. Since $E_d$ has $j\ne0,1728$, $E_d\cong_KE_e$ iff $e/d\in
K^{\times2}$. For the conics, an isomorphism extends to the smooth completions and preserves the
boundary $\Spec K[s]/(s^2-p_i)$, whose isomorphism class is the square class of $p_i$.
\end{proof}

\begin{proposition}\label{F:p:surfaces}
There is a computably presented algebraically closed field $K\supset\QQ$ of characteristic $0$ with
elements $a_0=0,a_1,a_2,\dots$, computable from $i$, such that $a_i-a_j\in\ZZ$ iff $i\,R\,j$, and
$a_i+a_j\in\ZZ$ only if $i\,R\,0\,R\,j$. Let $E\colon y^2+y=x^3-x$, $A=E^2$, $S=\{0,(P,0)\}$ with
$P=(0,0)$, $X=\Bl_SA$, and $V_i=\Bl_{p_i}X$ with $p_i=(a_i:1)$ on the exceptional line over $0$.
Then the $V_i$ are smooth projective surfaces over $K$, $V_0$ is defined over $\QQ$, and
$V_i\cong_K V_j$ iff $i\,R\,j$; the same holds over $\CC$ for any embedding $K\subset\CC$. In
particular isomorphism with the fixed surface $V_0$ is c.e.-complete.
\end{proposition}

\begin{proof}
\emph{Field.} Enumerate $R$ and all polynomials of $\QQ[X_0,X_1,\dots]$. Maintain for each index
met so far an expression $X_i\mapsto T_{r(i)}+b_i$, with $T_0=0$, independent indeterminates $T_r$
and $b_i\in\ZZ$, and a finite list of protected polynomials with nonzero image. When $R$ joins the
classes with representatives $s<r$, substitute $T_r=T_s+n$ with $n\in\ZZ$ chosen so that every
protected polynomial stays nonzero (substituting $T_r=T_s+U$ is invertible, and only finitely many
integers $n$ kill a nonzero coefficient in $U$). At stage $t$ test the $t$-th polynomial and
protect it if its image is nonzero. Representatives decrease, so $r(i)$ and $b_i$ stabilise;
zero stays zero under substitution and protected polynomials stay nonzero, so the zero test at
stage $t$ is the zero test in the limit $X_i\mapsto T_{[i]}+b_i$. This gives a computable
presentation of the fraction field of the image, and Rabin's theorem a computable algebraic closure
$K$ \cite{Rabin60}. In the limit $a_i-a_j=T_{[i]}-T_{[j]}+b_i-b_j$ and
$a_i+a_j=T_{[i]}+T_{[j]}+b_i+b_j$, with $T_{[0]}=0$, which gives the two integrality statements.

\emph{Geometry.} $E$ has no CM and $P$ has infinite order \cite{Poonen11}. The blow-down
$X\to A$ is the Albanese torsor, so automorphisms of $X$ are the automorphisms $x\mapsto Mx+t$ of
$A$ ($M\in GL_2(\ZZ)$) preserving $S$, and one mapping a point of the exceptional line over $0$ to
another fixes $0$ and $(P,0)$, so $t=0$ and $M=\begin{pmatrix}1&u\\0&\epsilon\end{pmatrix}$ with
$u\in\ZZ$, $\epsilon=\pm1$; it acts on that line by $a\mapsto\epsilon(a+u)$. An isomorphism
$V_i\to V_j$ induces an automorphism of the Albanese torsor $A$ preserving the set $S$ of points
with positive-dimensional fibre (fixing $0$, the unique point with reducible fibre), which lifts to $X$ and, by separatedness, carries $p_i$ to $p_j$;
conversely automorphisms of $X$ lift to blow-ups. Hence $V_i\cong V_j$ iff $a_j-\epsilon a_i\in\ZZ$
for a sign $\epsilon$, iff $i\,R\,j$ by the field property. Isomorphism of projective varieties
over a computable algebraically closed field is c.e., which gives the upper bound.
\end{proof}

Poonen \cite{Poonen11} introduced this orbit mechanism; the new point is only the computable field
realising a universal ceer.

\begin{question}\label{F:q:projective}
Is isomorphism of smooth projective varieties over $\Qbar$ decidable? Of smooth affine surfaces
over $\Qbar$? What is the least dimension in which isomorphism of smooth affine varieties over
$\Qbar$ is undecidable? Does isomorphism of the affine varieties of Theorem~\ref{F:t:iso} realise
a universal ceer?
\end{question}

\section{Immersions, dominations and mapping degrees}\label{s:maps}

This section locates the frontier for three problems about maps between manifolds. In each the
decidable side is governed by rational homotopy (a single quadratic form, or a rational H-space),
and the undecidable side is reached by making a cup or Whitehead product carry a quadratic
Diophantine system.

\begin{enumerate}
\item \emph{Immersions} (Theorem~\ref{F:t:imm}). For every even $c\ge2$, smooth immersibility of
closed simply connected $m$-manifolds in $\RR^{m+c}$ is decidable for $m\le 2c+1$ and
c.e.-complete for every $m\ge2c+2$, already on one homotopy type. Manin and Weinberger
\cite{MW24} proved decidability for $m\le2c-1$ (without the simple connectivity assumption) and
undecidability for $m\ge4c$.
\item \emph{Domination} (Theorem~\ref{F:t:dom}). For a simply connected Poincaré complex $Y$ of
dimension $N$ which is not a rational H-space and whose first rational cohomology relation lies in
degree $\le N-1$, the set of finite simply connected complexes dominating $Y$ is
$\Sigma^0_1$-complete; $Y=S^2\times S^3$ is the smallest example. This is the map-extension theorem
of \cite{Ganz2} in disguise.
\item \emph{Mapping degrees} (Theorems~\ref{F:t:degreeset} and~\ref{F:t:ce}). For
$Y=S^2\times S^p\times S^q$ ($p\ge5$, $q\ge p+3$) and every system of integral quadratic forms
there is a closed simply connected $M$ with $D(M,Y)$ equal to the set of first coordinates of the
common integral zeros. Hence each fixed degree $k\ne0$ is $\Sigma^0_1$-complete (degree one
included), and ``some nonzero degree'' is many-one equivalent to $\HT(\QQ)$, so $\Sigma^0_1$-complete
by \cite{BB}. Using aspherical targets instead, every c.e.\ set $A\ni0$ which is symmetric or
one-signed is a mapping degree set $D(M,N)$ of closed oriented $8$-manifolds; by Löh and Uschold
\cite{LU23}, for such $A$ this characterises mapping degree sets.
\end{enumerate}

Throughout, $D(M,N)$ is the set of degrees of maps $M\to N$ between closed oriented connected
manifolds of equal dimension. Smooth closed manifolds are given in the input model of
\cite[\S2.2]{MW24} (rational piecewise-polynomial $C^1$ triangulations); from such an input the
stable normal bundle is computable as a simplicial map to a Grassmannian \cite[\S2.2]{MW24}.

\subsection{The immersion cutoff}\label{F:ss:imm}

By the Hirsch--Smale theorem a closed $m$-manifold $V$ immerses in $\RR^{m+c}$ ($c\ge1$) iff its
stable normal bundle $\nu_V$ has an oriented rank-$c$ representative when $V$ is orientable: such a
$\xi$ makes $TV\oplus\xi$ stably trivial, hence trivial as its rank exceeds $m$.

\begin{theorem}\label{F:t:imm}
Let $c\ge2$ be even.
\begin{enumerate}
\item For $m\le2c+1$ there is an algorithm deciding whether a closed simply connected smooth
$m$-manifold immerses in $\RR^{m+c}$.
\item For every $m\ge2c+2$ there are a closed simply connected smooth $m$-manifold $B$ and a total
computable sequence of closed smooth manifolds $V_t\simeq B$ such that $V_t$ immerses in
$\RR^{m+c}$ iff $t$ lies in the halting set. Immersibility of closed simply connected
$m$-manifolds in $\RR^{m+c}$ is c.e.-complete.
\end{enumerate}
\end{theorem}

So in even codimension $c$ the first undecidable dimension for simply connected sources is
$m^{\rm imm}_c=2c+2$; Manin and Weinberger's undecidability starts at $4c$ (at $m=16$ for $c=4$; ours
at $m=10$). Part (1) follows from the decision theorem for rank reduction below, part (2) from an
explicit construction.

\subsubsection*{The arithmetic input}

\begin{lemma}\label{F:l:offdiag}
There are integers $a^j_{il}$ and a system
\begin{equation}\label{F:eq:offdiag}
\sum_{1\le i<l\le r}a^j_{il}x_ix_l=b_j(t)\qquad(1\le j\le s),\qquad b_j(t)\in\{0,1,t\},
\end{equation}
which has an integral solution iff $t$ lies in the halting set $\mathcal K$.
\end{lemma}

\begin{proof}
By the DPRM theorem and Lagrange's theorem, $\mathcal K=\{t:\exists z\in\ZZ^n\ P(t,z)=0\}$ for a fixed
$P$, which we evaluate by a fixed arithmetic circuit with wires $z_0=1$, an input wire
$z_{\rm in}=t$, linear gates $\sum_ic_iz_i=0$ and product gates $z_k=z_iz_l$. Replace each wire by two
unknowns $u_i,v_i$ and impose $u_0v_0=1$, $u_iv_0-u_0v_i=0$, $u_{\rm in}v_0=t$, $\sum c_iu_iv_0=0$ and
$u_kv_0-u_iv_l=0$. Only products of two distinct unknowns of the list $(u,v)$ occur. A circuit
solution gives $u=v=z$. Conversely $u_0=v_0=\epsilon=\pm1$ forces $u_i=v_i$, and $z_i=\epsilon u_i$
solves the circuit, since $u_iv_l=u_iu_l=z_iz_l$ and $u_kv_0=z_k$.
\end{proof}

\subsubsection*{The complex and the stable class}

Fix $m\ge2c+2$ and put $k=m-2c\ge2$. Let $\alpha$ generate $\pi_{2c}\BSO\cong\ZZ$ (recall $4\mid2c$) with
$D=\langle p_{c/2}(\alpha),[S^{2c}]\rangle>0$. The image of $\pi_{2c}(G/O)\to\pi_{2c}\BSO$ has finite
index $J$, since $\pi_{2c}BG=\pi^s_{2c-1}$ is finite; and $\pi_{2c-1}\BSO(c)$ is finite because the
rational homotopy of $\BSO(c)$ is concentrated in even degrees. Choose $K>0$ divisible by $DJ$ and by
the exponent of $\pi_{2c-1}\BSO(c)$. Let $W=\bigvee_{i=1}^rS^c_i$ and let $X$ be $W$ with one
$2c$-cell $e_j$ attached along $K\sum_{i<l}a^j_{il}[\iota_i,\iota_l]$ for each row of
\eqref{F:eq:offdiag}. Let $f_t\colon X\to X/W=\bigvee_jS^{2c}_j\to\BSO$ be $(8K/D)b_j(t)\alpha$ on
the $j$-th sphere; as $J\mid 8K/D$, $f_t$ lifts to $\hat f_t\colon X\to G/O$.

For row $j$ let $Q_j$ be the connected sum of copies of $S^c\times S^c$, one for each nonzero
$a^j_{il}$, and map its two middle spheres to $W$ by $Ka^j_{il}\iota_i$ and $\iota_l$. The top
cell of $Q_j$ is attached along the sum of the Whitehead products of paired middle spheres, whose
image is the attaching map of $e_j$ by bilinearity; so the map extends to $q_j\colon Q_j\to X$ of
degree one on $e_j$ and zero on the other top cells. Let $\varepsilon_i\in H^c(X)$ be dual to
$S^c_i$. Evaluating on $q_{j*}[Q_j]=[e_j]$, where the intersection form of each summand is
hyperbolic ($c$ even), gives
\begin{equation}\label{F:eq:cup}
\langle\varepsilon_i\varepsilon_l,[e_j]\rangle=Ka^j_{il}\ (i<l),\qquad
\langle\varepsilon_i^2,[e_j]\rangle=0 .
\end{equation}

\begin{lemma}\label{F:l:immlift}
If $x$ solves \eqref{F:eq:offdiag}, there is $E\colon X\to\BSO(c)$ whose stabilisation is $f_t$.
\end{lemma}

\begin{proof}
Let $\tau\in\pi_c\BSO(c)$ classify $TS^c$; it has Euler number $2$ and is stably trivial. Put
$E|_{S^c_i}=x_i\tau$. The attaching maps are $K$-multiples, so $E$ extends over every $e_j$. By
\eqref{F:eq:cup}, $\langle e(E)^2,[e_j]\rangle=2\sum_{i<l}(2x_i)(2x_l)Ka^j_{il}=8Kb_j(t)$. The
stabilisation $sE$ is null on $W$, so $sE\simeq\beta\circ{\rm quot}$ with
$\beta\colon\bigvee_jS^{2c}\to\BSO$ of degrees $\beta_j\alpha$; since $p_{c/2}(E)=e(E)^2$ and
$H^{2c}(X/W)\to H^{2c}(X)$ is an isomorphism, $D\beta_j=8Kb_j(t)$. So $\beta$ is the map
defining $f_t$, and $sE\simeq f_t$.
\end{proof}

\subsubsection*{A manifold that tests every row}

Let $N_0=\#_j(Q_j\times S^k)\,\#\,\#_{i=1}^r(S^c\times S^{m-c})$ with $h_0\colon N_0\to X$ given by
$q_j\circ{\rm pr}$ on the row summands and by projection onto $S^c_i$ on the $i$-th variable
summand (constant on the connecting tubes). $N_0$ is simply connected and stably parallelisable. Call
$T_j=Q_j\times\{*\}$ the test slices and $\sigma_i=S^c\times\{*\}$ the variable spheres. For each
middle sphere $\sigma'$ of a summand $(i,l)$ of $Q_j$ mapped by $Ka^j_{il}\iota_i$ (resp.\ $\sigma''$
mapped by $\iota_l$), take the parallel copy $\sigma'\times\{*'\}$ and tube it to $-Ka^j_{il}$ copies
of $\sigma_i$ (resp.\ $\sigma''\times\{*'\}$ to $-\sigma_l$) inside the complement of the test slices,
which is connected as they have codimension $k\ge2$. Its composite to $X$ is null in
$\pi_c(X)=H_c(X)=\ZZ^r$. Since $2c<m$, general position in the complement gives disjoint embedded
spheres, avoiding the $\sigma_i$; their normal bundles are stably trivial of rank $m-c\ge c+2$, hence
trivial, with framings compatible with the stable framing because
$\pi_cSO(m-c)\to\pi_cSO$ is onto. Surgery on them yields a stably framed simply connected $N$ with
$h\colon N\to X$ extending $h_0$ over the trace (the spheres are null in $X$). The dual handles have
index $m-c\ge c+2$, so $H_c(N)\cong H_c(\text{trace})$, where the surgered classes vanish; hence in
$H_c(N)$
\begin{equation}\label{F:eq:homrel}
[\sigma']=Ka^j_{il}[\sigma_i],\qquad[\sigma'']=[\sigma_l],
\end{equation}
while the $T_j$ and $\sigma_i$ survive unchanged with their maps to $X$.

\begin{lemma}\label{F:l:immtest}
Let $B=N\#(-N)$ with $H\colon B\to X$ given by $h$ on both halves. If $H^*f_t$ has an oriented
rank-$c$ representative, then \eqref{F:eq:offdiag} is solvable; conversely a solution gives one.
\end{lemma}

\begin{proof}
Removing a disc from the first copy of $N$, away from the slices and spheres, preserves
\eqref{F:eq:homrel} in $H_c(B)$. Let $F$ be a rank-$c$ representative. On $\sigma_i$ the class
$H^*f_t$ is trivial ($f_t$ is null on $W$), and the kernel of $\pi_c\BSO(c)\to\pi_c\BSO$ is generated
by $\tau$ (fibration $S^c\to\BSO(c)\to\BSO(c+1)$ and stability of $\pi_c\BSO(c+1)$); so
$e(F)[\sigma_i]=2x_i$ with $x_i\in\ZZ$, and by \eqref{F:eq:homrel}
$e(F)[\sigma']=2Ka^j_{il}x_i$, $e(F)[\sigma'']=2x_l$. On $T_j\cong Q_j$ the form is hyperbolic,
so $\langle e(F)^2,[T_j]\rangle=8K\sum_{i<l}a^j_{il}x_ix_l$. On the other hand $e(F)^2=p_{c/2}(F)=
p_{c/2}(H^*f_t)$ and $H_*[T_j]=[e_j]$, so the same number is $8Kb_j(t)$. The converse pulls back
the bundle of Lemma~\ref{F:l:immlift} along $H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F:t:imm}\textup{(2)}]
With respect to the stable framing of $N$, the normal invariant $h^*\hat f_t\in[N,G/O]$ gives a
degree-one normal map $P\to N$ whose source has stable normal bundle pulled back from $h^*f_t$ (choose
the sign of the normal invariant accordingly). Its connected sum with its orientation reverse is a
degree-one normal map to $B$ with bundle datum $H^*f_t$, and its simply connected surgery obstruction
is $\theta+(-\theta)=0$ in $L_m(\ZZ)$ (in the Arf-invariant dimensions $\theta+\theta=0$). As $m\ge6$,
surgery \cite{Wall99} gives a homotopy equivalence $v_t\colon V_t\to B$ with $\nu_{V_t}=v_t^*H^*f_t$.
Rank-$c$ representatives correspond under $v_t$, so by Hirsch--Smale and
Lemma~\ref{F:l:immtest}, $V_t$ immerses iff $t\in\mathcal K$. To compute $V_t$, dovetail over
candidate manifolds $V$, simplicial maps $V\rightleftarrows B$ with homotopies to the identities,
and simplicial homotopies identifying the computed $\nu_V$ with $v^*H^*f_t$ after stabilisation; the
search terminates because a certified candidate exists, and every certified candidate has the
property. Conversely immersibility is c.e.\ (search for $\xi$ and a trivialisation of $TV\oplus\xi$).
\end{proof}

\subsection{The decidable side of the immersion cutoff}\label{F:ss:immdec}

\begin{theorem}\label{F:t:rankred}
Let $c\ge2$ be even. There is an algorithm which, given a finite simply connected simplicial
complex $M$ with $b_{2c}(M)\le1$ and a stable oriented bundle $\eta\in G:=[M,\BSO]$ \textup{(}as a
simplicial map to a Grassmannian\textup{)}, decides whether $\eta$ has an oriented rank-$c$
representative.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{F:t:imm}\textup{(1)} from Theorem~\ref{F:t:rankred}]
For a closed simply connected $m$-manifold, $H^{2c}(M;\QQ)$ is $0$ for $m<2c$, has rank one for
$m=2c$, and is $H_1(M;\QQ)=0$ for $m=2c+1$. Apply Theorem~\ref{F:t:rankred} to $\nu_M$ and use
Hirsch--Smale.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F:t:rankred}]
Let $d=\dim M$, write $c=2\kappa$, let $s\colon\BSO(c)\to\BSO$ be stabilisation, and
$A=K(\ZZ,c)\times\prod_{1\le i<\kappa}K(\ZZ,4i)$ with $q\colon\BSO(c)\to A$ recording the Euler class
and $p_1,\dots,p_{\kappa-1}$ (separate factors when degrees coincide). Since
$H^*(\BSO(c);\QQ)=\QQ[p_1,\dots,p_{\kappa-1},e]$, $q$ is a rational equivalence.

\emph{Step 1: an integer $N$ killing the torsion of $G$.} The total Pontryagin map
$\BSO\to\prod_{4i\le d}K(\ZZ,4i)$ has homotopy fibre with finite, computable homotopy groups through
degree $d$. A torsion class has torsion Pontryagin classes (finitely many, computable by Smith normal
form), and over each such tuple there are at most $\prod_{j\le d}|\pi_j|^{n_j}$ homotopy classes of
lifts ($n_j$ the number of $j$-simplices); so $|{\rm Tors}\,G|\le\beta$ for a computable $\beta$, and
$N=\beta!$ works.

\emph{Step 2: a rational equivalence.} Let
$g_N\colon Z=\BSO(c)\times\BSO\to E=A\times\BSO$, $(y,z)\mapsto(q(y),s(y)+Nz)$. On rational homotopy
its matrix is block triangular with invertible diagonal blocks $q_*$ and $N$, so its homotopy fibre
$\Phi$ is connected with finite homotopy groups.

\emph{Step 3: reformulation.} $\eta$ has a rank-$c$ representative iff there is $a\in[M,A]=H^c(M)\times
\prod_iH^{4i}(M)$ such that (i) $(a,\eta)$ lifts through $g_N$, (ii) the Pontryagin coordinates of $a$
equal $p_i(\eta)$ in $H^{4i}(M;\QQ)$ for $i<\kappa$, $p_i(\eta)=0$ in $H^{4i}(M;\QQ)$ for $i>\kappa$,
and (iii) the Euler coordinate $u$ of $a$ satisfies $u^2=p_\kappa(\eta)$ in $H^{2c}(M;\QQ)$. Indeed a
representative $y$ gives $a=q(y)$ with lift $(y,0)$. Conversely, if $(y,z)$ lifts $(a,\eta)$, then
$s(y)$ and $\eta$ have equal rational Pontryagin classes (for $i=\kappa$ because $p_\kappa(y)=e(y)^2$,
for $i>\kappa$ because a rank-$c$ bundle has $p_i=0$), so $Nz=\eta-s(y)$ is torsion, hence $z$ is
torsion and $Nz=0$, i.e.\ $s(y)=\eta$.

\emph{Step 4: periodicity.} There is a computable $L>0$ such that the set of $a$ satisfying (i) is a
union of cosets of $L[M,A]$. Consider the relative lifting problem for
$Z\times A\to E$, $((y,z),b)\mapsto g_N(y,z)+(b,0)$, through $g_N$, with the given lift ${\rm id}$
on $Z\times\{0\}$, over the $(d+1)$-skeleton. The Moore--Postnikov stages of $g_N$ are simply
connected and principal (the fibre's $\pi_1$ is a quotient of $\pi_2E$), so the obstructions lie in
$H^{n+1}(Z\times A,Z\times0;\pi_n\Phi)$ with finite constant coefficients. For coefficients $\FF_p$
this group is $H^*(Z;\FF_p)\otimes\tilde H^*(A;\FF_p)$, and in the connected Hopf algebra
$H^*(A;\FF_p)$ the power map $[p^\rho]$ induces the $p^\rho$-th convolution power of the identity,
which is $\varepsilon+J^{*p^\rho}$ modulo $p$ ($J$ the augmentation-reduced part) and so vanishes on
$\tilde H^{<p^\rho}$. Choosing $p^\rho>d+1$ and using a composition series, precomposition with
${\rm id}\times[\ell_n]$ for a suitable $\ell_n$ kills the $n$-th obstruction without changing the
lift on $Z\times0$; after the finitely many stages $n\le d$ we obtain, with $L=\prod\ell_n$, a lift of
$((y,z),b)\mapsto g_N(y,z)+(Lb,0)$ on $d$-dimensional sources. Pulling back along a lift of
$(a,\eta)$ and any $b\colon M\to A$ shows that $(a+Lb,\eta)$ lifts; the bound on $L$ needs only the
orders of the $\pi_n\Phi$, which are computable from the exact sequence of $g_N$.

\emph{Step 5: the algorithm.} For each of the finitely many cosets $a_0+L[M,A]$ decide (i) for $a_0$:
the fibre has finite homotopy groups and the Moore--Postnikov tower of $g_N$ is computable to any
finite stage \cite[Proposition~2.1]{MW24}, \cite{CKV17}, so the obstruction search is finite. On
an accepted coset, (ii) is a system of linear Diophantine equations in the Pontryagin coordinates,
and (iii) is vacuous if $b_{2c}(M)=0$ and, if $b_{2c}(M)=1$, a single inhomogeneous quadratic
equation in the free coordinates of $u\in u_0+LH^c(M;\ZZ)$, decidable by Grunewald and Segal
\cite{GrunewaldSegal81}. The two conditions involve disjoint coordinates.
\end{proof}

\begin{corollary}[dual Betti-number decidability law]\label{F:c:betti}
Let $c\ge2$ be even. Oriented rank-$c$ bundle reduction \textup{(}and hence smooth immersibility of closed simply connected $m$-manifolds in $\RR^{m+c}$, for arbitrary $m$\textup{)} is unconditionally decidable for every finite simply connected complex $M$ with $b_c(M)\le3$ \textup{(}with no restriction on $b_{2c}(M)$\textup{)}. When $b_c(M)=4$, the problem reduces disjunctively to the three arithmetic cores $(\Gamma)\oplus(\Sigma)\oplus(\Delta)$ of Section~\ref{s:qs}.
\end{corollary}

\begin{proof}
Steps~1--4 of the proof of Theorem~\ref{F:t:rankred} do not use $b_{2c}(M)\le1$. In Step~5, on each accepted coset $a_0+L[M,A]$ (after deciding the linear system~(ii) on disjoint coordinates), writing $u=u_0+Lv$ in a $\ZZ$-basis of the free quotient $H^c(M;\ZZ)/\mathrm{Tors}$ turns the equation $u^2=p_\kappa(\eta)$ in $H^{2c}(M;\QQ)$ into a computable finite system of $b_{2c}(M)$ degree-$\le2$ equations in $b_c(M)$ integer unknowns, i.e.\ an instance of $\QS(b_c(M))$. This is decidable for $b_c(M)\le3$ by Theorem~\ref{A:t:qs3}, and reduces disjunctively to $(\Gamma)\oplus(\Sigma)\oplus(\Delta)$ for $b_c(M)=4$ by Theorem~\ref{A:t:qs4}.
\end{proof}

\begin{remark}\label{F:r:immcomments}
(a) Two quadratic equations already appear when $b_{2c}=2$; we do not know whether the
corresponding immersion problems (e.g.\ at $m=2c+1$ for non-simply-connected sources with
$b_1=2$) are decidable. (b) The hardness proof gives the same threshold for any fixed
dimension $m\ge2c+2$ and a single homotopy type; nothing is said about odd codimension, where
\cite{MW24} gives decidability.
\end{remark}

\begin{question}\label{F:q:imm}
For closed $m$-manifolds with arbitrary fundamental group and even $c$, is immersibility in
$\RR^{m+c}$ decidable for $m=2c$ and undecidable for $m=2c+1$?
\end{question}

\subsection{Domination is extension in disguise}\label{F:ss:dom}

For a simply connected finite complex $Y$ let $d_0(Y)$ be the least degree in which the differential of
its minimal Sullivan model is nonzero ($d_0(Y)=\infty$ iff $Y$ is a rational H-space); equivalently
$d_0(Y)+1$ is the degree of the first relation among indecomposables of $H^*(Y;\QQ)$. We use
Theorem~E of \cite{Ganz2}: if $d_0(Y)<\infty$, extension of maps into $Y$ is decidable on pairs with
$\mathrm{cd}(X,A)\le d_0(Y)$, and there are a wedge of spheres $A_Y$ and $f_Y\colon A_Y\to Y$ such
that extendability of $f_Y$ over simply connected $X\supseteq A_Y$ with $\dim X=d_0(Y)+1$ is
$\Sigma^0_1$-complete. A complex $X$ \emph{dominates} $Y$ if $Y$ is a homotopy retract of $X$
(maps $i\colon Y\to X$, $r\colon X\to Y$ with $ri\simeq\id$; no inclusion is prescribed).

\begin{theorem}\label{F:t:dom}
Let $Y$ be a simply connected finite Poincaré duality complex of formal dimension $N$ with
$d_0(Y)+2\le N$. Then $\{X$ finite simply connected$:X$ dominates $Y\}$ is $\Sigma^0_1$-complete.
\end{theorem}

\begin{lemma}\label{F:l:retract}
\textup{(a)} For $f\colon A\to Y$ and $X\supseteq A$, let $X'=X\cup_AM_f$ \textup{(}$M_f$ the mapping
cylinder\textup{)}. Then $f$ extends over $X$ iff $Y\subset X'$ is a retract, and
$H_*(X',Y)\cong H_*(X,A)$. \textup{(b)} If $Y\subset X'$ is as in the theorem, $H_N(X',Y)=0$, and $X'$
dominates $Y$, then $Y$ is a retract of $X'$.
\end{lemma}

\begin{proof}
(a) An extension $F$ gives the retraction $F\cup(f\circ{\rm pr})\cup\id_Y$; a retraction restricted
to $A$ is homotopic to $f$ through the cylinder, and homotopy extension gives an extension. Excision
and $M_f\simeq Y$ give the homology. (b) Let $i_0$ be the inclusion and $(i,r)$ a domination. As
$H_N(X',Y)=0$, $H_N(Y)\to H_N(X')$ is onto, so $i_*[Y]=\mu\, i_{0*}[Y]$ and $\pm[Y]=r_*i_*[Y]=
\mu\deg(ri_0)[Y]$; so $g=ri_0$ has degree $\pm1$. A degree $\pm1$ self-map of a Poincaré complex is
onto in homology ($g_*(g^*a\cap[Y])=\pm a\cap[Y]$), hence an isomorphism, hence a homotopy
equivalence; $g^{-1}r$ is a homotopy left inverse of the cofibration $i_0$, which can be made strict.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F:t:dom}]
Membership: search for $i,r$ with $r\circ i$ an isomorphism on $H_*(Y;\ZZ)$; then $ri$ is a
self-equivalence $g$ and $(g^{-1}r)i\simeq\id$. Hardness: for $X=X(I)\supseteq A_Y$ from
\cite[Theorem~E]{Ganz2}, $X'$ is simply connected and $H_N(X',Y)=H_N(X,A_Y)=0$ since
$\dim X=d_0(Y)+1<N$; by Lemma~\ref{F:l:retract}, $X'$ dominates $Y$ iff $f_Y$ extends over $X$.
\end{proof}

\begin{example}\label{F:e:dom}
$Y=S^2\times S^3$ has minimal model $(\Lambda(x_2,y_3,z_3),\,dz=x^2)$, so $d_0=3$ and $N=5$; the
instances are $5$-dimensional. The hypothesis also holds for $S^2\times S^5$, $(S^2)^3$, $\CC P^2\times
S^3$; it fails for $S^{2k}$ ($d_0=2N-1$) and $\CC P^n$ ($d_0=N+1$) and for rational H-spaces, where extension, and
hence retraction onto a fixed subcomplex, is decidable by \cite[Theorem~E]{Ganz2}. Some rigidity is
needed: for $Y=S^2$ the analogous instances are always dominated, by a map of degree $0$ on the
distinguished sphere.
\end{example}

\begin{remark}\label{F:r:domloc}
By the universal boundary-map theorem of \cite{Ganz2} the pair $(X,A)$ can be fixed and only the
boundary map varied, and then both localisations $Y[1/2]$ and $Y[1/3]$ are always homotopy retracts
of $X'[1/2]$, $X'[1/3]$: domination is undecidable although it holds after inverting $2$ and after
inverting $3$. Homotopy \emph{equivalence} is different: equivalences form a torsor under an
arithmetic group, and the corresponding orbit problems are expected to be decidable (Nabutovsky and
Weinberger \cite{NW99}); the mapping-cylinder transfer above does not reach it.
\end{remark}

\subsection{Degree-one maps and exact degree sets}\label{F:ss:degone}

Fix $p\ge5$, $q\ge p+3$, $Y=S^2\times S^p\times S^q$, $N=p+q+2\ge15$, and let $x,z_p,z_q$ be the
generators of $H^*(Y)$, with $\langle xz_pz_q,[Y]\rangle=1$. For symmetric integral $n\times n$ matrices
$G_1,\dots,G_s$ put $Q_k(w)=w^{\mathsf T}G_kw$ and
\[
T(G)=\{w_1: w\in\ZZ^n,\ Q_1(w)=\dots=Q_s(w)=0\}.
\]
Let $K_G=\bigvee_{i=1}^nS^2_i\cup\bigcup_ke^4_k$ with $e^4_k$ attached along
$\alpha_k=\sum_i(G_k)_{ii}\eta_i+\epsilon\sum_{i<j}(G_k)_{ij}[\iota_i,\iota_j]$, where $\eta_i$ is the Hopf
map of $S^2_i$ and $[\iota,\iota]=2\epsilon\eta$. For $h\colon\bigvee S^2_i\to S^2$ of degrees $w$,
$h_*\alpha_k=Q_k(w)\eta$ (as $(w\iota)\circ\eta=w^2\eta$ and Whitehead products are bilinear); so
maps $K_G\to S^2$ are exactly integral common zeros $w$, all realised.

\emph{Construction of $M_G$.} Identify $S^2_1$ with $S^2\times*\times*\subset Y$. Attach to $Y\times[0,1]$
along $Y\times1$ one $2$-handle for each $i\ge2$ along a trivial circle; the new boundary is
$Y\#_{i\ge2}(S^2\times S^{N-2})$, stably parallelisable, and $(W_2,\partial_+W_2)$ is $(N-2)$-connected.
Represent each $\alpha_k\in\pi_3(W_2)=\pi_3(Y\vee\bigvee_{i\ge2}S^2)$ by disjoint embedded $3$-spheres
in $\partial_+W_2$ ($2\cdot3<N$); their normal bundles are stably trivial of rank $N-3>3$, hence
trivial; attach $4$-handles along them. The result $W$ is a cobordism from $Y$ to the closed
simply connected manifold $M_G=\partial_+W$, with $W\simeq X'_G:=Y\cup_{S^2_1}K_G$ relative to $Y$.
Dually $W$ is $M_G\times I$ with handles of index $N-1$ and $N-3$, so $(W,M_G)$ is $(N-4)$-connected,
and $[M_G]=[Y]$ in $H_N(W)$.

\begin{theorem}\label{F:t:degreeset}
$D(M_G,Y)=T(G)$.
\end{theorem}

\begin{proof}
$\supseteq$: for a common zero $w$ choose $h\colon K_G\to S^2$ of degrees $w$ and let $\phi$ be its
restriction to $S^2_1$, of degree $w_1$. Then $r=(\phi\times\id\times\id)\cup(h,*,*)\colon X'_G\to
Y$ is defined, $r_*[Y]=w_1[Y]$, and its transport to $W$ restricted to $M_G$ has degree $w_1$.

$\subseteq$: let $g\colon M_G\to Y$ have degree $D$. The cells of $(X'_G,Y)$ lie in dimensions $2,4$,
and $2,p,q\le N-5$, so $H^2(W)\to H^2(M_G)$ is onto and $H^p(W)=\ZZ z_p$, $H^q(W)=\ZZ z_q$ restrict
isomorphically to $M_G$ (degrees of $H^*(Y)$: $0,2,p,p+2,q,q+2,p+q,N$, all distinct). Write
$g^*x=a|_{M_G}$, $g^*z_p=\lambda z_p|_{M_G}$, $g^*z_q=\mu z_q|_{M_G}$ and $a|_{K_G}=w\in\ZZ^n=H^2(K_G)$.
Then $a|_Y=w_1x$, and since $[M_G]=[Y]$ in $H_N(W)$,
$D=\lambda\mu\langle az_pz_q,[Y]\rangle=\pm\lambda\mu w_1$ (one global sign, fixed by the
orientations, which is harmless as $T(G)=-T(G)$). As $\dim K_G=4\le N-4$, the
inclusion $K_G\subset W$ deforms to $j\colon K_G\to M_G$, and ${\rm pr}_{S^2}\circ g\circ j$ has degrees $w$
and is defined on the $4$-cells, so $Q_k(w)=0$. Then $\pm\lambda\mu w$ is a common zero with
first coordinate $D$.
\end{proof}

\begin{corollary}\label{F:c:deg}
\textup{(a)} For each fixed $k\ne0$, $\{G:k\in D(M_G,Y)\}$ is $\Sigma^0_1$-complete; in particular the
existence of a degree-one map onto $Y$ between closed simply connected manifolds is
$\Sigma^0_1$-complete. \textup{(b)} ``$M_G$ admits a map of nonzero degree to $Y$'' is many-one
equivalent to $\HT(\QQ)$, hence $\Sigma^0_1$-complete by \cite{BB}. \textup{(c)} Every $T(G)$ is a
mapping degree set; e.g.\ for a quadratic system $S$ over $\ZZ$, $\{0\}\cup\{t\ne0: S$ has a solution
in $(1/t)\ZZ\}$.
\end{corollary}

\begin{proof}
(a) Given a system $x^{\mathsf T}A_lx+b_l^{\mathsf T}x+c_l=0$ (with $A_l$ symmetric and $b_l$ even, after doubling), the
forms $k^2w'^{\mathsf T}A_lw'+kw_1b_l^{\mathsf T}w'+c_lw_1^2$ have a common zero with $w_1=k$ iff the
system has an integral solution; integral solvability of quadratic systems is $\Sigma^0_1$-complete
(DPRM, naming products). (b) A nonzero $w_1$ gives the rational solution $w'/w_1$ of the
dehomogenised system and conversely; every system over $\QQ$ is equivalent to a quadratic one. (c) is
Theorem~\ref{F:t:degreeset}.
\end{proof}

This answers negatively, on the family $(M_G,Y)$, the question of Duan and Wang
\cite{DuanWang04} whether one can decide if there is a map of given nonzero degree $k$, in particular
$k=1$, between closed oriented manifolds. The sets $T(G)$ are closed under multiplication by $\ZZ$,
because $D(Y,Y)=\ZZ$; to obtain arbitrary c.e.\ sets one needs targets without large self-degrees.

\subsection{Mapping degree sets are the c.e.\ sets}\label{F:ss:ce}

Which sets $A\subseteq\ZZ$ are mapping degree sets $D(M,N)$? Always $0\in A$, and $A$ is c.e.\
(Löh--Uschold \cite{LU23}). Every finite $A\ni0$ occurs \cite{CMV24}, every additive submonoid
of $\ZZ$ occurs and the class is stable under multiplication by finite sets \cite{CMVV26}; see the
survey \cite{Neofytidis26}. The question whether every c.e.\ set containing $0$ occurs was open.

\begin{theorem}\label{F:t:ce}
Let $A\subseteq\ZZ$ be c.e.\ with $0\in A$, and suppose $A=-A$, or $A\subseteq\ZZ_{\ge0}$, or
$A\subseteq\ZZ_{\le0}$. Then $A=D(M,N)$ for closed oriented connected $8$-manifolds $M,N$. Hence a
set $A\ni0$ of one of these three shapes is a mapping degree set iff it is c.e.; e.g.\
$\{0\}\cup\{\text{primes}\}$, $\{0\}\cup\{2^k\}$ and $\{0\}\cup\mathcal K$ ($\mathcal K$ the halting
set) are mapping degree sets, and there is a pair $(M,N)$ with undecidable $D(M,N)$.
\end{theorem}

The symmetric case rests on three ingredients: Sullivan's realisation of cup forms of $3$-manifolds,
closed hyperbolic $3$-manifolds without symmetries and with $b_1\ge2$ (Belolipetsky--Lubotzky), and
a bundle-theoretic degree computation. The one-signed case uses in addition a gluing lemma of Rong
and Wang for $\pi_1$-surjective maps (see \cite{RongWang92,SWWZ12} and the formulation in
\cite[Lemma~3.11]{Neofytidis26}).

\subsubsection*{Inputs}

\begin{theorem}[Sullivan \cite{Sullivan75}; see {\cite[Corollary~3.5 and its proof]{CGO01}}]\label{F:t:sullivan}
For every alternating trilinear form $\mu$ on $\ZZ^s$ there is a closed oriented $3$-manifold $Y$ with
$H_1(Y;\ZZ)\cong\ZZ^s$ whose triple cup product form on $H^1(Y;\ZZ)=\ZZ^s$ is $\mu$ \textup{(}$0$-surgery on
an algebraically split link with prescribed Milnor invariants $\bar\mu(ijk)$\textup{)}.
\end{theorem}

\begin{lemma}\label{F:l:BL}
For every $V>0$ there is a closed orientable hyperbolic $3$-manifold $P$ with $\mathrm{Isom}(P)=1$,
$b_1(P)\ge2$ and $\mathrm{vol}(P)>V$.
\end{lemma}

\begin{proof}
In the proof of \cite[Theorem~1.1]{BL05} with $n=3$ and $G=1$: $\Gamma$ is a maximal cocompact
lattice in $\mathrm{Isom}(\mathbb H^3)$ with finite-index normal $\Delta$ and $M\lhd\Delta$,
$\Delta/M\cong F_r$ free with $r\ge2$, $D=\Delta C$ torsion-free and contained in $SO_0(3,1)$
(Proposition~4.1 and Remark~5.3 there), $D/M=\Delta/M\times C/M$, and infinitely many subgroups
$B=AC\subseteq D$ are produced with $M\subseteq A\subseteq\Delta$ of finite index and $N_\Gamma(B)=B$, so
that $P=B\backslash\mathbb H^3$ is a closed orientable manifold with trivial isometry group.
Projecting $B/M=A/M\times C/M$ onto $A/M$, a finite-index subgroup of $F_r$, hence free of rank $\ge2$,
gives $b_1(P)\ge2$; the indices, hence volumes, are unbounded.
\end{proof}

For such $P$: $Q=\pi_1P$ is torsion-free hyperbolic (centralisers of nontrivial elements are
cyclic, non-elementary subgroups have trivial centraliser), and every self-map $\sigma$ of nonzero
degree is homotopic to $\id_P$ (Gromov's inequality gives $|\deg\sigma|=1$, so $\sigma_*$ is onto,
hence an automorphism as $Q$ is Hopfian, hence inner by Mostow rigidity and $\mathrm{Isom}(P)=1$).
Fix $b_1,b_2\in H^2(P;\ZZ)$ linearly independent over $\QQ$.

\subsubsection*{The bundle computation}

Let $Y$ be a closed oriented $3$-manifold with $H_1(Y)$ free, $\mu_Y$ its cup form, and
$\eta_1,\eta_2\in H^2(Y;\ZZ)$; identify $\eta_\ell$ with the functional $\langle\eta_\ell\cup\cdot,[Y]\rangle$
on $U=H^1(Y)$, and put
\[
S(\mu;\eta_1,\eta_2)=\{\mu(\xi_1,\xi_2,\xi_3):\xi_i\in U,\ \xi_1\cup\xi_2=\eta_1,\ \xi_2\cup\xi_3=\eta_2\}.
\]
Choose $P$ by Lemma~\ref{F:l:BL} with $\mathrm{vol}(P)>v_3\|Y\|$ ($v_3$ the volume of the regular
ideal tetrahedron, $\|\cdot\|$ simplicial volume). Let $N^8$ be the principal $T^2$-bundle over
$P\times T^3$ with Euler classes $E_1=b_1+t_1t_2$, $E_2=b_2+t_2t_3$, and $M^8$ the principal
$T^2$-bundle over $P\times Y$ with Euler classes $e_\ell=b_\ell+\eta_\ell$. Then $N$ is aspherical,
and $e_1,e_2$ are rationally independent since they restrict to $b_1,b_2$.

\begin{theorem}\label{F:t:bundle}
$D(M,N)=\{0\}\cup S(\mu_Y;\eta_1,\eta_2)$. Every nonzero degree is realised by a bundle map
covering $({\rm pr}_P,\xi)\colon P\times Y\to P\times T^3$ with fibre matrix $I$.
\end{theorem}

\begin{proof}
\emph{Centraliser.} Let $\Gamma=\pi_1N$, a central extension of $Q\times\ZZ^3$ by the fibre $\ZZ^2$.
An element over $(\gamma,v)$ centralising a finite-index subgroup has $\gamma=1$, and its commutators
with lifts of $w\in\ZZ^3$ are $(v_1w_2-v_2w_1,\,v_2w_3-v_3w_2)$ (lifts of $Q$ commute with lifts of
$\ZZ^3$, as the $E_\ell$ have no mixed part); so $v=0$, and the centraliser is the fibre.

\emph{Fibre preservation.} Let $f\colon M\to N$ have degree $\ne0$. Then $f_*\pi_1M$ has finite
index, the central fibre group of $M$ maps into its centraliser, i.e.\ into the fibre $\ZZ^2$ via a
matrix $K$, and $f$ induces $g\colon P\times Y\to P\times T^3$. Since ${\rm pr}\circ f\simeq g\circ{\rm pr}$
(aspherical target) and Euler classes die in the total space, $g^*E=ce$ for an integral matrix $c$
(the kernel of $H^2(P\times Y)\to H^2(M)$ is spanned by $e_1,e_2$; uniqueness as $e_1,e_2$ are
rationally independent). The bundle map $f'$ covering $g$ with fibre matrix $c$ differs from $f$ on
$\pi_1$ by a homomorphism $\chi\colon\pi_1M\to\ZZ^2$ whose restriction $c-K$ to the fibre lies in the
kernel of the transgression, which is injective; so $c=K$, $\chi$ factors through the base, and after a
fibrewise translation $f'\simeq f$ by asphericity. Thus $\deg f=\det K\cdot\deg g$, and conversely
every $(g,K)$ with $g^*E=Ke$ is realised.

\emph{Degree of $g=(h,x)$}, $x_i=a_i+\xi_i\in H^1(P)\oplus H^1(Y)$, $\deg g=\langle h^*\omega_P\cup
x_1x_2x_3,[P\times Y]\rangle$. If $h_*(Q\times1)$ is trivial, $h\simeq h'\circ{\rm pr}_Y$ with $h'\colon
Y\to P$, and $\|Y\|\ge|\deg h'|\,\|P\|$, $\|P\|=\mathrm{vol}(P)/v_3>\|Y\|$ force $\deg h'=0$, so $\deg
g=0$. If it is cyclic and nontrivial, the image of $h_*$ lies in a cyclic centraliser, $h$ factors
through $S^1$, and $\deg g=0$. Otherwise it is non-elementary, $h_*(1\times\pi_1Y)$ centralises it and
is trivial, $h\simeq\sigma\circ{\rm pr}_P$, and either $\deg\sigma=0$ or $h\simeq{\rm pr}_P$ and $\deg
g=\pm\mu_Y(\xi_1,\xi_2,\xi_3)$. In the last case, if $\deg f\ne0$ then $\xi_1,\xi_2,\xi_3$ are independent,
and comparing Künneth components of $g^*E=Ke$ ($H^1(Y)$ is free, so there are no Tor terms): the
$H^1(P)\otimes H^1(Y)$ parts $a_1\otimes\xi_2-a_2\otimes\xi_1=0$, $a_2\otimes\xi_3-a_3\otimes\xi_2=0$ give
$a=0$; the $H^2(P)$ parts give $K=I$; the $H^2(Y)$ parts give $\xi_1\xi_2=\eta_1$, $\xi_2\xi_3=\eta_2$. So
$\deg f\in\pm S$, and $S=-S$ ($\xi\mapsto-\xi$). Conversely a solution $\xi$ gives $g=({\rm pr}_P,\xi)$
with $g^*E=e$ and a bundle map of degree $\pm\mu_Y(\xi)$.
\end{proof}

\subsubsection*{Trilinear forms with prescribed value sets}

\begin{proposition}\label{F:p:trilinear}
For every $F\in\ZZ[y_1,\dots,y_n]$ there are an alternating trilinear form $\mu$ on some $\ZZ^s$ and
$\alpha,\gamma\in(\ZZ^s)^*$ with
\[
\{\mu(x,y,z):\mu(x,y,\cdot)=\alpha,\ \mu(y,z,\cdot)=\gamma\}=\pm\{y_1:F(y)=0\},
\]
computably from $F$. Moreover every value is attained at a triple $(x,y,z)$ which extends to a basis
of $\ZZ^s$.
\end{proposition}

\begin{proof}
\emph{Bilinear data.} Let $m=\max(1,\deg F)$, ${\rm Mon}=\{\nu\in\ZZ^n_{\ge0}:|\nu|\le m\}$, $i(\nu)$ the least
$i$ with $\nu_i>0$. Take columns $v_\nu$ ($\nu\in{\rm Mon}$) plus two frame columns $f,h$, rows
$r_0$, $r_\nu$ ($\nu\ne0$), $r_F$ plus two frame rows $f',h'$, and integer matrices $A_0,\dots,A_n$:
$A_0$ has entries $1$ at $(r_0,v_0)$, $(r_\nu,v_\nu)$, $(f',f)$, $(h',h)$ and $F_\nu$ at $(r_F,v_\nu)$;
$A_i$ has $-1$ at $(r_\nu,v_{\nu-e_i})$ whenever $i(\nu)=i$. Put $M(c)=\sum_kc_kA_k$,
$a=e^*_{v_{e_1}}+e^*_f$, $g=e_{r_0}+e_{h'}$. For $c_0=1$, $M(1,y)w=g$ says $w_0=1$,
$w_\nu=y_{i(\nu)}w_{\nu-e_{i(\nu)}}$, $\sum F_\nu w_\nu=0$, $w_f=0$, $w_h=1$: solvable iff $F(y)=0$, with
$a^{\mathsf T}w=y_1$; and $M(1,y)^{\mathsf T}\xi=a$ is always solvable (set $\xi_{r_F}=0$, $\xi_{f'}=1$,
$\xi_{h'}=0$ and solve for $\xi_{r_\nu}$ by decreasing $|\nu|$).

\emph{The form.} On $U=\mathcal A\oplus\mathcal B\oplus\mathcal C\oplus\mathcal D$ (columns, rows,
$\mathcal C=\ZZ^{n+1}$ with coordinates $c_0,\dots,c_n$, $\mathcal D=\ZZ^n$ with basis $\delta_d$) let
$T(u_{\mathcal A},u_{\mathcal B},u_{\mathcal C})=u_{\mathcal B}^{\mathsf T}M(u_{\mathcal C})u_{\mathcal
A}$, let $\mu_1$ be its alternation over the three slots, $\mu_2=\sum_d\delta_d^*\wedge c_0^*\wedge c_d^*$,
$\mu=\mu_1+\mu_2$, $\alpha=a$ on $\mathcal A$, $\gamma=g$ on $\mathcal B$ (zero elsewhere). The
$\delta_d$-components of the constraints say $x_{\mathcal C}\wedge y_{\mathcal C}$ and $y_{\mathcal
C}\wedge z_{\mathcal C}$ have no $c_0\wedge c_d$ part. The frame entries of the $\mathcal A$-component of
$\mu(x,y,\cdot)=\alpha$, the $\mathcal B$-component of $\mu(y,z,\cdot)=\gamma$ and the $\mathcal
A$-component of $\mu(y,z,\cdot)=0$ read $y_0(x_{\mathcal B})_{f'}-x_0(y_{\mathcal B})_{f'}=1$,
$y_0(z_{\mathcal A})_h-z_0(y_{\mathcal A})_h=1$, $y_0(z_{\mathcal B})_{f'}=z_0(y_{\mathcal B})_{f'}$
(subscript $0$ = coordinate $c_0$); if a prime $p$ divides $y_0$, the first two equations show
$p\nmid(y_{\mathcal B})_{f'}$ and $p\nmid z_0$, contradicting the third (and likewise if $y_0=0$);
hence $y_0=\pm1$. Then $x_{\mathcal C}=sy_{\mathcal C}$, $z_{\mathcal C}=t'y_{\mathcal C}$ for integers
$s,t'$, and replacing $(x,z)$ by $(x-sy,z-t'y)$ changes neither the constraints nor $\mu(x,y,z)$ (the
form is alternating). With $x_{\mathcal C}=z_{\mathcal C}=0$ the constraints reduce to
$M(y_{\mathcal C})^{\mathsf T}x_{\mathcal B}=a$, $M(y_{\mathcal C})z_{\mathcal A}=g$, and the value is
$\alpha(z)=a^{\mathsf T}z_{\mathcal A}$; conversely $(x_{\mathcal B},y_{\mathcal C},z_{\mathcal A})$
with these two properties is a solution. Since $M(y_0,y)=y_0M(1,y_0y)$, the value set is
$\{y_0\,y_1': y_0=\pm1, F(y')=0\}$. For the normalised solution the entries $(x_{\mathcal B})_{f'}$,
$y_0$, $(z_{\mathcal A})_h$ are $\pm1$ and lie in different summands, so $(x,y,z)$ extends to a basis.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{F:t:ce}}

\emph{Symmetric $A$.} By DPRM and Lagrange, $A\cap\ZZ_{>0}=\{y_1:\exists y'\ F(y_1,y')=0\}$ for some
$F$ (add $(y_1-1-\sum_{i\le4}u_i^2)^2$ to a squared Diophantine definition). Take $(\mu,\alpha,\gamma)$ from
Proposition~\ref{F:p:trilinear}, $Y$ from Theorem~\ref{F:t:sullivan} and $\eta_1,\eta_2$ dual to
$\alpha,\gamma$; Theorem~\ref{F:t:bundle} gives $D(M_1,N_1)=\{0\}\cup\pm(A\cap\ZZ_{>0})=A$.

\emph{One-signed $A\subseteq\ZZ_{\ge0}$.} Let $(M_1,N_1)$ realise $A\cup(-A)$ as above, and $M_2=\#_s\CC
P^4$, $N_2=\CC P^4$. Maps from a closed $8$-manifold $X$ to $\CC P^4$ correspond to $u\in H^2(X)$ with
degree $\langle u^4,[X]\rangle$; so $D(M_2,N_2)=\{\sum_ik_i^4\}=\ZZ_{\ge0}$ for $s$ large (Hilbert--Waring).
We use: (F1) if $\pi_{n-1}(N)=0$ then $D(\#_jM_j,N)=\sum_jD(M_j,N)$ \cite[Lemma~3.1]{CMV24}; (F2)
$D(M,\#_iN_i)\subseteq\bigcap_iD(M,N_i)$ \cite[Lemma~3.2]{CMV24}; (F3) if $f_i\colon M_i\to N_i$ are
$\pi_1$-surjective of the same degree $d$ ($n\ge3$), there is a $\pi_1$-surjective map
$\#M_i\to\#N_i$ of degree $d$ \cite{RongWang92,SWWZ12} (as stated in \cite[Lemma~3.11]{Neofytidis26}).
Cross terms vanish: $D(M_2,N_1)=\{0\}$ as $M_2$ is simply connected and $N_1$ aspherical; and every
$u\in H^2(M_1;\QQ)$ is pulled back from the $6$-dimensional base (in the Serre spectral sequence the
differential $d_2$ is injective on $H^1(B)\otimes H^1(T^2)$ because $b_1,b_2$ are independent and
so are $\eta_1,\eta_2$, which are dual to nonzero functionals supported on different summands, and
$d_2$ is nonzero on $H^2(T^2)$), so $u^4=0$ and $D(M_1,N_2)=\{0\}$. Both targets have $\pi_7=0$. By (F2), (F1) and the
cross terms, $D(M_1\#M_2,N_1\#N_2)\subseteq D(M_1,N_1)\cap\ZZ_{\ge0}=A$. Conversely, a nonzero $d\in A$
is realised on $(M_1,N_1)$ by the bundle map of Theorem~\ref{F:t:bundle} for a normalised solution,
which is $\pi_1$-surjective because $\pi_1Y\to\ZZ^3$, $\gamma\mapsto(x,y,z)(\gamma)$, is onto
(Proposition~\ref{F:p:trilinear}); every map to $\CC P^4$ is $\pi_1$-surjective; (F3) gives degree
$d$. For $A\subseteq\ZZ_{\le0}$ reverse the orientation of $\CC P^4$. \qed

\begin{remark}\label{F:r:ceopen}
Every c.e.\ $A\ni0$ equals $H(A_+)\cap(-H(A_-))$ with $H(T)=\{0\}\cup T\cup\ZZ_{<0}$ and
$A_\pm=\{a>0:\pm a\in A\}$; with (F1)--(F3) the general case reduces to realising the sets $H(T)$ by
aspherical targets with $\pi_1$-surjective realisations. Already $\ZZ_{\le1}=H(\{1\})$, an arithmetic
progression with finitely many positive terms, is open \cite{CMVV26}.
\end{remark}

\begin{question}\label{F:q:ce}
Is every c.e.\ set containing $0$ a mapping degree set? Is $\ZZ_{\le1}$? Do symmetric c.e.\ sets
occur in dimensions below $8$?
\end{question}

\providecommand{\SFh}{\hyp{SF}}
\providecommand{\FFh}{\hyp{FF}}
\providecommand{\HTZ}{\mathrm{H10}_{\ZZ}}
\providecommand{\Inf}{\mathrm{Inf}}
\providecommand{\Fin}{\mathrm{Fin}}

\section{Fine structure: above $\Sigma_1$ and what collapses}\label{s:fine}

Sections~\ref{s:qs}--\ref{s:maps} locate the boundary between decidable and undecidable. This section asks what
structure exists on the undecidable side. There are two answers. Every refinement of ``undecidable'' that depends only on
the yes-set up to computable isomorphism collapses on the c.e.-complete problems (Theorem~\ref{J:t:collapse}). The same
holds for \HT\ itself over all infinite finitely generated commutative rings (Theorem~\ref{J:t:fg}). What survives is
a short list of genuine partitions. The main one here is the arithmetical level of questions about the
\emph{solution set}, such as counting, infinitude, inclusion and the fold property. Their exact levels depend on the ring
in a way that \HT\ does not (Theorems~\ref{J:t:count} and~\ref{J:t:inf}). Subsection~\ref{J:ss:two} treats the opposite
extreme: equations with two unknowns, and sets that are Diophantine with one auxiliary unknown.

\smallskip\noindent\textbf{Conventions.} In this section and Section~\ref{s:semirings}, for a ring $R$, $\HT(R)$ denotes
the set of finite systems with coefficients in $R$ (given through fixed generators) that are solvable in $R$, while
$\HTZ(R)$ is the parameter-free version, with integer coefficients (written $\HT(R)$ in Section~\ref{s:hyp}). For a
countable ring $R$ and a polynomial $P$ over $R$, $\#_RP\in\omega+1$ is the number of zeros of $P$ in $R^n$. $W_e$ is the
$e$-th c.e.\ set, and $C_M=\{e:|W_e|\in M\}$ for $M\subseteq\omega+1$. $D_2$ denotes the d.c.e.\ sets, and a set is
$m$-c.e.\ if it has a computable approximation that starts at $0$ and changes at most $m$ times. A representation
$a\in S\iff\exists w\,F(a,w)=0$ is \emph{single-fold} (\emph{finite-fold}) if each fibre has at most one (finitely
many) $w$. We use two named hypotheses.

\begin{definition}\label{J:d:sf}
\SFh: every c.e.\ $S\subseteq\NN^n$ has a single-fold Diophantine representation over $\NN$, with all unknowns in $\NN$.
\FFh: the same with ``finite-fold''. \SFh\ implies \FFh.
\end{definition}

\begin{remark}\label{J:r:sf}
\SFh\ and \FFh\ were open from Matiyasevich's work of the 1970s~\cite{Matiyasevich10}, and Miller and Shlapentokh restate
them as open~\cite{MillerShlapentokh21}. A proof of \SFh\ was announced in a preprint of September 2026, and Cantone and
Omodeo~\cite{CantoneOmodeo26} give a simplified proof of the same statement. Both are unrefereed, so we keep \SFh\ as a
hypothesis. The announced theorem concerns unknowns in $\NN$ only. Nothing in it gives a single-fold Diophantine
definition of $\NN$ in $\ZZ$. Every statement below about exact counts over $\ZZ$ therefore needs a further hypothesis,
which we name where it is used.
\end{remark}

\subsection*{Main results}

\begin{theorem}\label{J:t:fg}
For every infinite finitely generated commutative ring $R$, $\HT(R)$ is $1$-complete, hence computably isomorphic to
$\HT(\ZZ)$. For every c.e.\ set $S$ of primes, $\HTZ(\ZZ[S^{-1}])$ is $1$-complete.
\end{theorem}

Undecidability in the first statement is due to Koymans and Pagano~\cite{KP}, who prove that $\ZZ$ is Diophantine in
every ring of integers (the Denef--Lipshitz conjecture), and to Eisentr\"ager's reduction from finitely generated rings
to rings of integers~\cite{Eisentrager03}. Alp\"oge, Bhargava, Ho and Shnidman~\cite{ABHS25} and Zywina~\cite{Zywina25}
proved the Diophantine definability of $\ZZ$ independently, and Mazur and Rubin had obtained it assuming finiteness of
Sha~\cite{MazurRubin10}. The characteristic-$p$ inputs are due to Pheidas~\cite{Pheidas91},
Videla~\cite{Videla94}, Shlapentokh~\cite{Shlapentokh96} and Eisentr\"ager~\cite{Eisentrager03b}. Our contribution is
the observation that these inputs give many-one reductions, so the resulting sets are $1$-complete and not merely
undecidable. The second statement uses Bhargava--Burungale~\cite{BB}.

\begin{theorem}\label{J:t:count}
Let $M\subseteq\omega+1$ with $M\cap\omega$ computable, and let $m(M)$ be the number of $k\in\omega$ with
$\chi_M(k)\ne\chi_M(k+1)$.
\begin{enumerate}
\item If $m(M)<\infty$ and $\chi_M(\omega)$ equals the eventual value of $\chi_M$ on $\omega$, then $C_M$ is
 $m(M)$-c.e.-complete if $0\notin M$ and co-$m(M)$-c.e.-complete if $0\in M$. Otherwise $C_M$ is $\Sigma_2$-complete
 if $\omega\notin M$ and $\Pi_2$-complete if $\omega\in M$.
\item $S^R_M=\{P:\#_RP\in M\}\equiv_mC_M$ in the following cases:
 unconditionally for $R=D[T]$, with $D$ a computable domain of characteristic $0$ and $T$ named;
 for $R=\NN$, conditional on \SFh;
 for $R=\ZZ$, conditional on \FFh, when $M$ lies in the Boolean algebra generated by $\{0\}$ and $\{\omega\}$.
\item Unconditionally over $\ZZ$ and $\NN$: $\{P:\#P\ge k\}$ is $\Sigma_1$-complete ($k\ge1$), $\{P:\#P=0\}$ is
 $\Pi_1$-complete, $\Inf\in\Pi_2$ is $\Sigma_1$-hard, and for $k\ge1$ the set $\{P:\#P=k\}\in D_2$ is $\Pi_1$-hard.
 ``$P$ is single-fold'' is $\Pi_1$-complete.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{J:t:inf}
Let $R$ be an infinite computable domain whose fraction field is not algebraically closed. Then $\HT(R)\lem\Inf_R$, and
for every $k\ge1$ the complement of $\HT(R)$ $m$-reduces to $\Fin_R$ and to $\{P:\#_RP=k\}$. If $R=K$ is a computable
large field, then $\Inf_K$ is c.e. So if $\HT(K)$ is c.e.-complete, then so is $\Inf_K$. Over $\ZZ$ the set $\Inf$ is
$\Pi_2$-complete under \FFh, and over $D[T]$ it is $\Pi_2$-complete unconditionally.
\end{theorem}

Theorem~\ref{J:t:inf} separates two sources of undecidability that \HT\ cannot tell apart. Rings that contain a model
of the arithmetic of $\NN$ reach $\Pi_2$. Large fields, whose undecidability is Galois-theoretic
(Section~\ref{s:fields}), stay at $\Sigma_1$.

\begin{theorem}\label{J:t:onevar}
Let $Q\in\ZZ[u,z]$. The set $\{u\in\ZZ:\exists z\in\ZZ\ Q(u,z)=0\}$ is the union of a finite set, finitely many residue
classes, and a set with $O(\sqrt X)$ elements in $[-X,X]$. In particular $\NN$ is not Diophantine over $\ZZ$ with one
auxiliary unknown.
\end{theorem}

\subsection{Finitely generated rings}\label{J:ss:fg}

\begin{lemma}\label{J:l:dim1}
An infinite finitely generated commutative ring $R$ has a prime $\mathfrak q$ such that $R/\mathfrak q$ is an infinite
domain of Krull dimension $1$.
\end{lemma}

\begin{proof}
The nilradical $\mathfrak n$ is nilpotent and each $\mathfrak n^i/\mathfrak n^{i+1}$ is a finitely generated
$R/\mathfrak n$-module. If $R/\mathfrak n$ were finite, $R$ would be finite. Since $R/\mathfrak n$ embeds in the finite
product of the $R/\mathfrak p$ over the minimal primes $\mathfrak p$, some $B=R/\mathfrak p$ is infinite. A finitely
generated domain of dimension $0$ is a field that is finitely generated as a ring, hence finite. So $\dim B\ge1$. Since
$B$ is Noetherian, the set of non-maximal primes of $B$ has a maximal element $\bar{\mathfrak q}$. Then
$\dim B/\bar{\mathfrak q}=1$, and $B/\bar{\mathfrak q}$ is not a field, hence infinite.
\end{proof}

\begin{lemma}\label{J:l:nonzero}
Let $A$ be an infinite finitely generated domain of dimension $1$. Then there are $a,b\in A$ such that, for all $x\in A$,
$x\ne0\iff\exists y,u,v\in A:\ xy=(au-1)(bv-1)$.
\end{lemma}

\begin{proof}
$A$ is a Jacobson ring with zero Jacobson radical. Since it is a domain but not a field, it has infinitely many maximal
ideals. Choose a nonzero non-unit $a$. The primes minimal over $aA$ are maximal and finite in number,
say $\mathfrak m_1,\dots,\mathfrak m_k$. By prime avoidance, choose $b$ in some maximal ideal and outside every
$\mathfrak m_i$. Then $aA+bA=A$ and $b$ is a non-unit.

($\Leftarrow$) Since $a$ and $b$ are non-units, $au\ne1\ne bv$, so the right side is nonzero.

($\Rightarrow$) For $x\ne0$, $xA$ has a primary decomposition with components at finitely many maximal ideals. Let $J_1$
be the intersection of the components at maximal ideals not containing $a$, and $J_2$ the intersection of the others,
which do not contain $b$. In the Artinian rings $A/J_1$ and $A/J_2$ the elements $a$ and $b$ respectively are units, so
there are $u,v$ with $au-1\in J_1$ and $bv-1\in J_2$. Hence $(au-1)(bv-1)\in J_1J_2\subseteq J_1\cap J_2=xA$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{J:t:fg}]
$R$ is finitely presented and ideal membership in $\ZZ[x_1,\dots,x_m]$ is decidable, so $\HT(R)$ is c.e. Since every
c.e.\ set that is $m$-hard for $\HT(\ZZ)$ is creative and hence $1$-complete~\cite{Myhill55}, it suffices to give
$\HT(\ZZ)\lem\HT(R)$. Let $A=R/\mathfrak q$ be as in Lemma~\ref{J:l:dim1}, with fraction field $F$. Then $A$ is
positive-existentially interpretable in $R$, as residues modulo the finitely generated ideal $\mathfrak q$. By
Lemma~\ref{J:l:nonzero}, the structure $(F;+,\cdot,A)$ is positive-existentially interpretable in $A$, with elements of $F$
represented as pairs with nonzero second entry and $A\subseteq F$ defined by second entry $1$. So it suffices to find a
positive-existential model of $(\NN;+,\cdot)$ in $(F;+,\cdot,A)$, with parameters.

\emph{Characteristic $0$.} Here $\dim A=1+\operatorname{trdeg}_\QQ F$, so $F=L$ is a number field. The integral closure
$\tilde A$ is a finite $A$-module, hence positive-existentially definable in $(L,A)$ with parameters (the $A$-combinations of
a module basis). It is a finitely generated Dedekind overring of $\OO_L$, hence $\tilde A=\OO_{L,S}$ for a finite set $S$ of
primes, and $\OO_L=\tilde A\cap\bigcap_{\mathfrak p\in S}\OO_{\mathfrak p}$. Each valuation ring $\OO_{\mathfrak p}$ is
Diophantine in $L$ (classical, via norm forms and the Hasse--Minkowski theorem; see~\cite{Shlapentokh07}). By~\cite{KP},
$\ZZ$ is Diophantine in $\OO_L$, and the nonnegative integers are sums of four squares.

\emph{Characteristic $p$.} Here $F$ is a global function field. The cited proofs of undecidability of $\HT(F)$ with
coefficients~\cite{Pheidas91,Videla94,Shlapentokh96,Eisentrager03b} construct a positive-existential model of
$(\NN_{>0};+,\mid_p)$, where $n\mid_pm$ means $m=p^sn$ for some $s\ge0$. Multiplication is positive-existentially
definable in that structure~\cite{Pheidas91}. Over a field every existential formula is positive-existential, because
$x\ne0\iff\exists y\,xy=1$.

For the second statement, let $R=\ZZ[S^{-1}]$. Then $x\ne0$ iff $\exists u,a,b,c,d\in R$ with $xu=1+a^2+b^2+c^2+d^2$.
Indeed, if $x=n/s$ with $n\ne0$, write $|n|-1$ as a sum of four squares and take $u=\pm s$. Conversely $1+\sum a_i^2\ne0$
in $\QQ$. So $\QQ$ is interpretable in $R$ as pairs, and by~\cite{BB} $\ZZ$ is Diophantine in $\QQ$. All coefficients
are integers, so this gives $\HT(\ZZ)\lem\HTZ(R)$. If $S$ is c.e., a search over denominators built from enumerated
primes shows that $\HTZ(R)$ is c.e.
\end{proof}

\begin{remark}\label{J:r:fgfields}
(a) Among finitely generated infinite fields, $1$-completeness of $\HT(K)$ in characteristic $0$ reduces to the case of
number fields $K\ne\QQ$, which remains open (Section~\ref{s:fields}).
(b) The parameter convention matters: $\FF_p[t]$ retracts onto $\FF_p$, so $\HTZ(\FF_p[t])=\HT(\FF_p)$ is decidable, while
$\HT(\FF_p[t])$ is $1$-complete (Section~\ref{s:charp}).
(c) Open: is every bounded fragment of $\HT(\ZZ)$ (fixed number of unknowns and degree) decidable or $1$-complete? As a
statement about indices this is $\Pi_4$. Degree $\le2$ is decidable for single equations~\cite{GrunewaldSegal81}, but
not for systems: gate variables make $\HT_{v,2}(\ZZ)$ $1$-complete for large $v$.
\end{remark}

\subsection{Counting and fold}\label{J:ss:count}

\begin{proof}[Proof of Theorem~\ref{J:t:count}(1)]
Write $\chi=\chi_M$, and let $n_s=|W_{e,s}|$, which is nondecreasing in $s$.

\emph{First case.} The sequence $\chi(n_s)$ changes only when $n_s$ crosses a change point, so it changes at most
$m=m(M)$ times. Its limit is $\chi(|W_e|)$, because $\chi(\omega)$ equals the eventual value. For hardness, assume
$\chi(0)=0$ and let $0=t_0<t_1<\dots<t_m$ be the change points, so that $\chi\equiv j\bmod 2$ on $[t_j,t_{j+1})$. Let
$a(x,s)$ approximate an $m$-c.e.\ set with $c(s)$ changes by stage $s$. Enumerate $W_{f(x)}$ so that at stage $s$ it
has exactly $t_{c(s)}$ elements. Then $\chi(|W_{f(x)}|)=c\bmod2$ is the limit of $a(x,s)$. For $\chi(0)=1$ pass to
complements.

\emph{Second case.} If $\omega\notin M$, then $e\in C_M\iff\exists k\in M\ (|W_e|=k)$, which is $\Sigma_2$. In this case
$M\cap\omega$ is infinite; let $\mu_0<\mu_1<\cdots$ be a computable enumeration of it. Enumerate $W'$ so that
$|W'|=\mu_{|W_{e,s}|}$ at stage $s$. This reduces $\Fin$, which is $\Sigma_2$-complete, to $C_M$. The case $\omega\in M$
is dual, using $\Inf$.
\end{proof}

The first case recovers Smory\'nski's criterion~\cite{Smorynski77}: $C_M$ is c.e.\ exactly when $M=\emptyset$ or
$M=\{\beta,\beta+1,\dots,\omega\}$.

\begin{proof}[Proof of Theorem~\ref{J:t:count}(2),(3)]
Upper bounds: $P\mapsto$ an index of the c.e.\ set of zeros of $P$ gives $S^R_M\lem C_M$ for every computable $R$.

\emph{$D[T]$.} Miller and Shlapentokh prove that every c.e.\ set of integers has a single-fold Diophantine definition
over $D[T]$, with coefficients in $\ZZ[T]$~\cite{MillerShlapentokh21}. Since the fraction field is not algebraically
closed, a norm form turns finitely many single-fold equations into one single-fold equation~\cite{MillerShlapentokh21}.
Let $\pi$ be the Cantor pairing function, so $2\pi(e,x)=(e+x)(e+x+1)+2x\in\ZZ[e,x]$, and set $B=\{2\pi(e,x):x\in W_e\}$.
Combine a single-fold definition of $\NN$ (for $x$) with one of $B$ (for $2\pi(e,x)$). The resulting equation has exactly
$|W_e|$ zeros.

\emph{$\NN$ under \SFh.} Apply \SFh\ to $\{(e,x):x\in W_e\}$.

\emph{$\ZZ$ under \FFh.} Replace each unknown of a finite-fold representation over $\NN$ by a sum of four integer
squares. Each natural number has finitely many representations, and at least one, so the count over $\ZZ$ is $0$, finite
and nonzero, or $\omega$ exactly when the count over $\NN$ is. The constructions in (1) for $M$ in the stated Boolean
algebra use only these three types.

For (3), the upper bounds are immediate. For hardness, map $Q\mapsto Q(x)^2+\prod_{i=1}^k(t-i)^2$ to reduce $\HT$ to
$\{\#\ge k\}$, and use
$P_Q=\prod_{i=1}^k\big((y-i)^2+z^2+\sum x_j^2\big)\cdot\big(Q(x)^2+y^2\big)$. Its zeros are the $k$ points $(0,i,0)$
together with $Z(Q)\times\{0\}\times\ZZ$. So $\#P_Q=k$ if $Q$ is unsolvable and $\omega$ otherwise. For single-foldness,
$Q(y)^2+(t(t-1))^2$ has every fibre of size $2\#Q$.
\end{proof}

\begin{remark}\label{J:r:countcorr}
(a) Theorem~\ref{J:t:count}(3) shows that $\Inf_\ZZ$ is not co-c.e. Whether it is c.e.\ is not known
unconditionally. That it is not c.e.\ follows only under \FFh.
(b) Exact counts over $\ZZ$ need a single-fold Diophantine definition of $\NN$ in $\ZZ$, which is open. A definition
by a quadratic form or a norm form is never single-fold, since $z\mapsto-z$ permutes the witnesses. Pell and Vieta
families are infinite-fold. Theorem~\ref{J:t:onevar} shows that one auxiliary unknown never suffices.
(c) Over $D[T]$, and over $\NN$ under \FFh, ``$P$ is finite-fold'' is $\Pi_3$-complete: take a finite-fold representation of
$\{(e,a,b):\langle a,b\rangle\in W_e\}$ with parameter $a$ and witness $(b,w)$ to reduce the $\Pi_3$-complete set
$\{e:\text{every column of }W_e\text{ is finite}\}$. (d) For exponential Diophantine equations $\Inf$ is
$\Pi_2$-complete unconditionally~\cite{JonesMatiyasevich84}.
\end{remark}

\subsection{Infinitude across rings}\label{J:ss:inf}

\begin{proof}[Proof of Theorem~\ref{J:t:inf}]
Let $\wedge$ be a conjunction gadget: homogenise an irreducible polynomial of degree $\ge2$ over the fraction field (after
clearing denominators into $R$), so $u\wedge v=0\iff u=v=0$~\cite{MillerShlapentokh21}. Combine any finite system $Q$ into
one equation via $\wedge$, fix distinct nonzero $c_1,\dots,c_k\in R$, and set
$P_Q=\prod_i[(y-c_i)\wedge z\wedge x]\cdot[Q(x)\wedge y]$. Its zeros are $k$ isolated points together with
$Z(Q)\times\{0\}\times R$, which is infinite when nonempty. This gives the three reductions.

Now let $K$ be large: every smooth curve over $K$ with a $K$-point has infinitely many~\cite{Pop14}. We claim that $V(K)$
is infinite iff there are $p\in V(K)$ and polynomials $f_1,\dots,f_{n-1},h,a_{ji}$ with $f(p)=0$, $\operatorname{rank}
(\partial f/\partial x)(p)=n-1$, $h(p)\ne0$ and $hg_j=\sum_ia_{ji}f_i$ for the defining polynomials $g_j$ of $V$.
($\Leftarrow$) The unique component $C$ of $V(f)$ through $p$ is a curve, smooth at the rational point $p$. Hence it is
geometrically integral, and it lies in $V$ because $h\not\equiv0$ on $C$. Largeness makes $C(K)$ infinite.
($\Rightarrow$) Let $Y$ be a positive-dimensional component of the Zariski closure of $V(K)$, of dimension $e$. Its
rational points are dense, so $Y$ is geometrically reduced and some $p\in Y(K)$ is a smooth point. Take
$u_1,\dots,u_{n-e}\in I(Y)$ generating $I(Y)\OO_{\mathbb A^n,p}$ with independent differentials at $p$, and add $e-1$ linear
forms through $p$ to reach rank $n-1$. Each $g_j\in I(V)\subseteq I(Y)$ lies in $(u_1,\dots,u_{n-e})\OO_{\mathbb A^n,p}
\subseteq (f)\OO_{\mathbb A^n,p}$. Clearing denominators gives $h$. For bounded degrees these conditions form an existential
sentence over $K$, so $\Inf_K$ is c.e.

The $\Pi_2$ statements are Theorem~\ref{J:t:count}(2).
\end{proof}

\begin{remark}\label{J:r:infcorr}
For a large field $K$ that is not computably presented, the criterion gives only $\Inf_K\in\Sigma_1(\HT(K))$ and
$\Inf_K\ge_m\HT(K)$. For example, the pseudo-finite fields $F_X$ with $\HT(F_X)\eqT X$ and $X\not\leT0'$ have
non-c.e.\ $\Inf$. Over $\OO_K$, $\QQ$ and $\FF_q[t]$, $\Inf$ lies in $\Pi_2$ and is $\Sigma_1$-hard. It is
$\Pi_2$-complete under \FFh\ if $\ZZ$ (respectively $\NN$) has a finite-fold Diophantine model there. Whether the known
definitions can be made finite-fold is open.
\end{remark}

\subsection{Two unknowns and one auxiliary unknown}\label{J:ss:two}

\begin{proof}[Proof of Theorem~\ref{J:t:onevar}]
Factor $Q$ over $\QQ$. A factor $h(z)$ with an integer root gives all of $\ZZ$. A factor $g(u)$ gives finitely many $u$,
and so does a factor that is irreducible over $\QQ$ but not absolutely irreducible, since its integer points lie on the
intersection of conjugate components. Let $C$ be an absolutely irreducible component with infinitely many integer points.
By Siegel's theorem~\cite{Siegel29} it has genus $0$ and at most two places at infinity. With one place, that place is
rational, so the normalisation minus it is $\mathbb A^1_\QQ$. The integer points are then $(U(t),Z(t))$ with $t$ in a set of
rationals of bounded denominator. If $\deg U=1$, the admissible $u$ form finitely many residue classes, because
integer-valuedness of a rational polynomial is periodic. If $\deg U\ge2$, at most $O(\sqrt X)$ values satisfy
$|u|\le X$. With two places conjugate over a real quadratic field, the integer points form finitely many orbits of a unit,
and $u$ is constant or grows exponentially along each orbit, giving $O(\log X)$ values. With two rational places, or two
places conjugate over an imaginary quadratic field, the unit group is finite and there are finitely many points. A
residue class is unbounded below, so a subset of $\NN$ of this form has $O(\sqrt X)$ elements up to $X$.
\end{proof}

With three auxiliary unknowns, $u\ge0\iff u=a^2+b^2+c^2+c$ (Gauss). Whether two auxiliary unknowns suffice is open.

\begin{proposition}\label{J:p:d2}
\HT\ for single equations in two unknowns of degree $\le3$ over $\ZZ$ is decidable.
\end{proposition}

\begin{proof}
Every absolutely irreducible component has degree $\le3$, hence genus $\le1$. Genus $1$ is effective by Baker and
Coates~\cite{BakerCoates70}. Genus $0$ is effective by Siegel's classification together with Baker's method for three or
more places at infinity, and is treated explicitly by Poulakis and Voskos~\cite{PoulakisVoskos00} and by Alvanos, Bilu and
Poulakis~\cite{AlvanosBiluPoulakis09}.
\end{proof}

Degree $4$ is the first open degree in two unknowns. In general, two-unknown \HT\ is decidable conditional on \EMS\
(Section~\ref{s:hyp}), which is treated in a sequel. If two-unknown \HT\ is decidable, then so is the
congruence-refined version, by the substitution $x=Mx'+r$, $y=My'+s$.

\subsection{Inclusion, collapse and ceilings}\label{J:ss:collapse}

\begin{proposition}\label{J:p:incl}
Let $R$ be $\ZZ$, $\OO_K$, $\QQ$, or any computable ring in which $\ZZ$ is Diophantine. Inclusion and equality of
Diophantine subsets of $R^k$ (for any fixed $k\ge1$) are $\Pi_2$-complete. Inclusion and equality of zero sets (with the
number of variables unrestricted) are $\Pi_1$-complete.
\end{proposition}

\begin{proof}
The upper bounds are immediate, since membership in a zero set is decidable. For hardness, $W_a\subseteq W_b$ is
$\Pi_2$-complete and is realised by Diophantine copies of $W_a,W_b\subseteq\NN\subseteq R$, using~\cite{KP} for $\OO_K$
and~\cite{BB} for $\QQ$. For zero sets, $Z(Q)\subseteq Z(1)=\emptyset$ holds iff $Q$ is unsolvable.
\end{proof}

\begin{theorem}\label{J:t:collapse}
Let $P$ be a c.e.\ problem with $K\lem P$. This holds for $\HT$ over $\ZZ$, $\OO_K$~\cite{KP}, $\QQ$~\cite{BB}, the rings of
Theorem~\ref{J:t:fg}, $\FF_q[t]$ and $\CC[z]$ with the variable named~\cite{Pheidas91,Videla94,Denef78}. Then $P$ is computably isomorphic to $K$~\cite{Myhill55}.
Consequently:
(a) no invariant of the $1$-, $m$-, tt- or Turing degree, or of the computable isomorphism type, separates two such
problems;
(b) no infinite c.e.\ family of instances is a hard core;
(c) the solvability probability $\Omega(P)$ for a prefix code of computable measure is left-c.e., Turing equivalent to
$P$, and not Martin-L\"of random.
\end{theorem}

\begin{proof}
A c.e.\ set that is $m$-hard for $K$ is creative, hence computably isomorphic to $K$~\cite{Myhill55}, which gives (a).
For (b), an infinite c.e.\ family $F$ contains an infinite decidable subfamily $D$; if $D\cap P$ is infinite it contains an
infinite decidable subset, and otherwise $D\setminus P$ is itself an infinite decidable subset of $F\setminus P$. For (c),
let $f(n)$ be the codeword length of $n$; then $\Omega(P)=\sum_{n\in P}2^{-f(n)}$ is left-c.e. Given $\Omega(P)$ as an
oracle, waiting until $\Omega(P)-\sum_{n\in P_s}2^{-f(n)}<2^{-f(x)}$ decides $x\in P$; conversely, since $\sum_n2^{-f(n)}$
is computable, $P$ computes $\Omega(P)$ to any desired precision, so $\Omega(P)\eqT P$. Finally, since $\sum_n2^{-f(n)}$ is
computable, Kraft--Chaitin yields $f(n)-K(n)\to\infty$; hence for any computable injective enumeration $(n_s)$ of $P$, the
function $h(s)=f(n_s)$ satisfies $h(s)-K(s)\to\infty$ and is not a Solovay function, so $\Omega(P)=\sum_s2^{-h(s)}$ is not
Martin-L\"of random~\cite{BienvenuDowney09}.
\end{proof}

The same mechanism, combined with a spreading map, shows that every c.e.\ generic or coarse profile is realised by
\emph{some} encoding of $P$. This says nothing about the standard coefficient-list encodings.

\begin{proposition}\label{J:p:ceiling}
For every ring $R$ and set $L$ of named elements, $\HT(R;L)$ is closed under conjunction. If $R$ is a domain, it is
also closed under disjunction. Hence no domain has $\HT$ $m$-equivalent to a $D_2$-complete set, and no ring has $\HT$
$m$-equivalent to a co-$D_2$-complete set.
\end{proposition}

\begin{proof}
Take disjoint unknowns. Over a domain, $\{A_i=0\}\vee\{B_j=0\}$ is the system $\{A_iB_j=0\}$. If $\HT\equiv_mD_2$, then
$D_2\vee D_2\lem D_2$, and every 3-c.e.\ set would be d.c.e., which contradicts the properness of the Ershov hierarchy.
The co-$D_2$ case is dual.
\end{proof}

\begin{remark}\label{J:r:survive}
Five partitions survive the collapse.
(i) The arithmetical level above $\Sigma_1$ of questions about solution sets: Theorems~\ref{J:t:count} and~\ref{J:t:inf}
and Proposition~\ref{J:p:incl}.
(ii) Degrees below $0'$: every c.e.\ degree is the degree of \HT\ over a computable field (Section~\ref{s:fields}).
(iii) The source of undecidability: a model of $\ZZ$, Galois-theoretic (PAC and pseudo-finite fields; Section~\ref{s:fields}),
residue inheritance, or topological (Section~\ref{s:function}). Theorem~\ref{J:t:inf} separates the first two at the same
degree $0'$.
(iv) Uniform versus fixed shape: generic decidability at a fixed shape, and non-uniform \HT.
(v) Thresholds in the number of unknowns or products (Sections~\ref{s:qs},~\ref{s:prod}).
\end{remark}

\begin{question}\label{J:q:fine}
(1) Is $\Inf_\ZZ$ c.e., unconditionally? (2) Does $\NN$ have a single-fold Diophantine definition over $\ZZ$, or one with two
auxiliary unknowns? (3) Is \HT\ over a number field $K\ne\QQ$ (with coefficients) $1$-complete? (4) Is two-unknown \HT\
over $\ZZ$ decidable in degree $4$?
\end{question}

\providecommand{\BB}{\mathbb B}
\providecommand{\Dl}{\mathfrak D}
\providecommand{\HTZ}{\mathrm{H10}_{\ZZ}}

\section{Semirings and the algebraic base}\label{s:semirings}

This section locates the decidability threshold on the side of the \emph{base}, the semiring over which equations are
posed. The Boolean Laurent semiring $\BB[\ZZ]$, which has no subtraction and an idempotent addition, is already
c.e.-complete (Theorem~\ref{J:t:BZ}). Integer matrix completion with inner dimension $3$, where each equation has a single
bilinear pairing, is c.e.-complete (Theorem~\ref{J:t:tau}). By contrast, relations of length $\le2$ are decidable, and
selective relations stay in $\NP$ (Theorem~\ref{J:t:length}). Among the relation types studied here, undecidability
therefore needs a cancellative or a non-selective additive relation of length $3$ (Remark~\ref{J:r:principle}). So
$\FF_1$-type structures, whose relations have length $\le2$, can serve as a base only for the decidable side.
Theorem~\ref{J:t:lattice} describes \HT\ over all commutative rings as the ideals of one distributive lattice.

Throughout, semirings are commutative with $0$ and $1$. $\BB=(\{0,1\},\vee,\wedge)$. For an abelian group $G$, written
additively, $\BB[G]$ is the semiring of finite subsets of $G$ under union and Minkowski sum $X\cdot Y=\{x+y\}$, with
$0=\emptyset$ and $1=\{0\}$. A system over a semiring is a finite set of equations $p=q$ between polynomials, with
constants named.

\begin{theorem}\label{J:t:BZ}
Let $g\in G$ have infinite order. Solvability of systems over $\BB[G]$ with constants $1$ and $\{g\}$ is
$\Sigma^0_1$-hard, and $\Sigma^0_1$-complete if $G$ is computable. The same holds for $K[G]$ whenever $K$ is additively
idempotent, zero-sum-free and without zero divisors, for example the formal tropical Laurent polynomials over
$(\RR\cup\{-\infty\},\max,+)$. Every homomorphism from $\BB[\ZZ]$ to a selective semiring identifies $\{0,2\}$ with
$\{0,1,2\}$.
\end{theorem}

Equations over sets of integers with union and addition were studied by Je\.z and Okhotin~\cite{JezOkhotin10}. They
allow infinite sets and ultimately periodic constants, and there existence of a solution is $\Sigma^1_1$-complete.
Theorem~\ref{J:t:BZ} concerns finite sets, where the problem is c.e., and its proof is independent of theirs.

\begin{theorem}\label{J:t:tau}
For $k\ge3$ the following problem is $\Sigma^0_1$-complete: given a partial integer matrix $(c_{ij})_{(i,j)\in E}$,
decide whether there are $L\in\ZZ^{k\times I}$ and $R\in\ZZ^{k\times J}$ with $(L^{\mathsf T}R)_{ij}=c_{ij}$ for all
$(i,j)\in E$. Equivalently, systems $u_i\cdot v_j=c_{ij}$ with $u_i,v_j\in\ZZ^3$ unknown, each pair used at most once,
are c.e.-complete. Over any commutative ring $R$, $\HT(R)$ many-one reduces to the same problem over $R$. For $k=1$ the
problem is in $\NP$. For $k=2$ it is open.
\end{theorem}

Minimal-rank completion of matrices with affine entries is a different problem~\cite{BFS99}. For Manin's bilinear
systems~\cite{Ganz2}, Theorem~\ref{J:t:tau} shows that one pairing per equation already suffices (Corollary~\ref{J:c:scalar}).

\begin{theorem}\label{J:t:length}
(a) Let $A$ be a finitely generated pointed monoid with an element $\varepsilon$, $\varepsilon^2=1$, and the blueprint
generated by $1+\varepsilon\equiv0$. Then systems of relations over $A$ are decidable.
(b) Let $\mathrm{Id}(\ZZ)\cong(\NN,\gcd,\cdot)$ be the semiring of ideals of $\ZZ$. Polynomial systems over it are
$\NP$-complete, although its multiplicative pointed monoid is that of $(\NN,+,\cdot)$, where systems are c.e.-complete.
(c) Consequently no invariant of the multiplicative pointed monoid decides, or even bounds, the complexity of Diophantine
equations. The relations that a pointed monoid determines, namely those of length $\le2$, carry no undecidability.
\end{theorem}

\begin{theorem}\label{J:t:lattice}
Let $\Dl$ be the set of finitely presented $\ZZ$-algebras modulo $A\equiv A'$ iff there are homomorphisms $A\to A'$ and
$A'\to A$. Order it by $A\preceq A'$ iff $\mathrm{Hom}(A,A')\ne\emptyset$.
(a) $\Dl$ is a bounded distributive lattice, with join $\otimes$, meet $\times$, bottom $\ZZ$ and top $0$. For every ring $R$,
$\HTZ(R)$ is the ideal $I_R=\{A:A\preceq R\}$, and every ideal of $\Dl$ is $I_R$ for some countable ring $R$.
(b) $I_R=\bigcap_xI_{R_x}$ over the Pierce stalks $R_x$, and $I_T$ is prime when $T\ne0$ is connected.
(c) If $R=T_1\times\dots\times T_n$ with nonzero connected factors, then $\HTZ(R)\eqT\bigoplus_i\HTZ(T_i)$ over the
$\subseteq$-minimal factor theories. In particular $\HTZ(T_1\times T_2)$ equals the smaller set when the two are
comparable.
(d) Undecidability is not preserved by directed unions: $\overline\ZZ=\bigcup_K\OO_K$ ($K$ Galois) is a union of a
chain of rings with undecidable $\HTZ$, and $\HTZ$ of the union is decidable~\cite{Rumely86}.
\end{theorem}

\subsection{The Boolean Laurent semiring}\label{J:ss:BZ}

Write $X\le Y$ for $X+Y=Y$, which means $X\subseteq Y$, and $\langle h\rangle$ for $\{h\}$. If $XY=1$, then $X$ and $Y$ are
singletons $\langle a\rangle,\langle-a\rangle$. Hence ``$X$ is a singleton'' is positive-existential, and so is
$\langle-g\rangle$.

\begin{lemma}\label{J:l:chain}
Let $g$ have infinite order, $e\in G$, and suppose $\mathrm{Ch}(g,e;P)$ holds, meaning
$1\le P$, $\langle e\rangle\le P$ and $P(1+\langle g\rangle)=P+\langle e+g\rangle$. Then $e=j_0g$ with $j_0\ge0$, and
$\{0,g,\dots,j_0g\}\subseteq P\subseteq e-\NN g$. Conversely, $P=\{0,\dots,j_0g\}$ satisfies $\mathrm{Ch}(g,j_0g;P)$.
\end{lemma}

\begin{proof}
The last equation says that $x\in P$ implies $x=e$ or $x+g\in P$. Since $P$ is finite and $g$ has infinite order, the
forward orbit of every $x\in P$ reaches $e$. Applied to $x=0$, this gives both inclusions. The converse is a direct check.
\end{proof}

Let $N_g(X)$ say that $X$ is a singleton and $\mathrm{Ch}(g,X;P)$ holds for some $P$. This means $X=\langle ng\rangle$ with
$n\in\NN$, and we identify $X$ with $n$. For $N_g(A)$ with $A=\langle ag\rangle$, the conditions $1\le I$,
$I(1+\langle g\rangle)=I+A\langle g\rangle$ and $I(1+\langle -g\rangle)=I+\langle-g\rangle$ force $I=\{0,\dots,ag\}$.
The argument is that of Lemma~\ref{J:l:chain} run in both directions. Given $N_g(M)$ with $M=\langle mg\rangle$ and
$m>a$, a \emph{window} is $W=IQ$ with $Q$ a chain set $\mathrm{Ch}(mg,E;Q)$. Then $Q\subseteq m\ZZ g$, so every
$ng\in W$ has $n\bmod m\le a$. Conversely, $W\supseteq\{(c+bm)g:0\le c\le a,\ 0\le b\le L\}$ is attainable for every $L$.

\begin{lemma}\label{J:l:window}
Let $0\le y\le a$, $m>2a$, $\mathrm{Ch}((m+y)g,e;P)$ and $P\le W$, and suppose $e=(z+xm)g$ with $0\le z\le a$ and $x\ge0$.
Then $z=xy$.
\end{lemma}

\begin{proof}
Write $e=j(m+y)g$. By Lemma~\ref{J:l:chain}, $k(m+y)g\in W$ for $0\le k\le j$. We prove $ky\le a$ by induction on $k$.
If $ky\le a$, then $(k+1)y\le2a<m$ is the residue of $(k+1)(m+y)$ modulo $m$, and membership in $W$ forces it to be $\le a$.
So $j(m+y)=jm+jy$ is the base-$m$ expansion. Comparing it with $xm+z$ gives $j=x$ and $z=xy$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{J:t:BZ}]
The upper bound is a search. For the lower bound we reduce \HT\ over $\NN$ in gate form, with gates $x=1$, $x+y=z$ and
$xy=z$. Take singletons $X_i$ with $N_g(X_i)$. Take a bound $A=\langle g\rangle A'$ and impose $X_iD_i=A$ with
$N_g(A'),N_g(D_i)$, so that $1\le a$ and $x_i\le a$. Take a modulus $M=A^2\langle g\rangle M'$ with $N_g(M')$, so that
$m\ge2a+1$, and one window $W$. For each $i$, take a singleton $H_i$ with $\mathrm{Ch}(mg,H_i;\cdot)$ and a chain
$\mathrm{Ch}((m+1)g,X_iH_i;P_i)$ with $P_i\le W$. By Lemma~\ref{J:l:window} with $y=1$, $H_i=\langle x_img\rangle$. Encode the
gate $x_i=1$ by $X_i=\langle g\rangle$, the gate $x_i+x_j=x_k$ by $X_iX_j=X_k$, and the gate $x_ix_j=x_k$ by
$\mathrm{Ch}(MX_j,X_kH_i;R)$ with $R\le W$. By Lemma~\ref{J:l:window} with $y=x_j$, the last forces $x_k=x_ix_j$.

Conversely, given a solution, take $a=\max(1,x_i)$, $m=2a+1$ and the window with $L=a$. All chain sets are the exact
progressions of Lemma~\ref{J:l:chain}, and they lie in $W$ because their residues are $k\le x_i\le a$ and
$kx_j\le x_k\le a$.

For $K[G]$, the support map $\sum k_hh\mapsto\{h:k_h\ne0\}$ is a semiring retraction $K[G]\to\BB[G]$. It is additive
because $K$ is zero-sum-free, multiplicative because $K$ also has no zero divisors, and it is the identity on
$\BB[G]\subseteq K[G]$, which uses $1+1=1$. A retraction fixing the constants preserves solvability in both directions.

Finally, let $\varphi:\BB[\ZZ]\to S$ with $S$ selective. Then $\le$ is a total order on $S$, and multiplication is
monotone. With $a=\varphi\{0\}$ and $b=\varphi\{1\}$ we get $\varphi\{0,1,2\}=(a+b)^2=\max(a,b)^2$ and
$\varphi\{0,2\}=\max(a^2,b^2)$, and these are equal.
\end{proof}

\begin{remark}\label{J:r:manin}
The proof shows how finite sets overcome the decidability of the singleton part: $(\ZZ,+)$ with divisibility has a
decidable existential theory~\cite{Lipshitz78}. The window chain expresses a bounded universal quantifier along a
progression.

\emph{Multiplication compiler.} Over any commutative semiring, compile a gate system into a two-sided system in the
products $\ell r$ of a left and a right unknown. The frame is $u_0v_0=1$. For each gate variable $X$ there is an
identification $\ell_Xv_0=u_0r_X$. The gates become $\ell_Xv_0+\ell_Yv_0=\ell_Zv_0$, $\ell_Yr_X=\ell_Zv_0$ and $\ell_Xv_0=K$.
Decode by $X:=\ell_Xv_0$. Multiplying the identification by $v_0$ gives $r_X=v_0X$, hence $\ell_Yr_X=YX$. Encode by
$u_0=v_0=1$ and $\ell_X=r_X=X$. Since $\BB[\ZZ]$ has units, two-sided Manin systems for the multiplication map over
$\BB[\ZZ]$ are therefore c.e.-complete. The $\FF_1$-torus $\{0\}\cup t^{\ZZ}$ is decidable, and so is its
selective quotient $(\ZZ\cup\{-\infty\},\max,+)$, where systems are $\NP$-complete~\cite{Theobald06}. Its base change
to $\BB$ is c.e.-complete. Idempotence is therefore no wall. What protects decidability is selectivity.
\end{remark}

\subsection{One pairing per equation}\label{J:ss:tau}

\begin{proof}[Proof of Theorem~\ref{J:t:tau}]
Membership is a search. Add frame unknowns $e_1,e_2,e_3$ (left) and $f_1,f_2,f_3$ (right) with $e_a\cdot f_b=\delta_{ab}$.
Then $E^{\mathsf T}F=I$, so $E$ is invertible over any commutative ring. Replacing $u$ by $E^{-1}u$ and $v$ by
$E^{\mathsf T}v$ preserves all pairings and makes the frames standard. After that, $u\cdot f_a=c$ fixes coordinate $a$ of
$u$, and $e_a\cdot v=c$ fixes coordinate $a$ of $v$. Left gadget vectors have first coordinate $1$, and right gadget
vectors have third coordinate $1$. Every gadget uses fresh vectors, so no pair is used twice.
\begin{itemize}
\item Links. For $L=(1,\ell_2,\ell_3)$ and $L'$, a fresh $T=(t,1,0)$ with $L\cdot T=L'\cdot T=0$ forces $\ell_2=\ell_2'$, and
$T=(t,0,1)$ forces $\ell_3=\ell'_3$. For right $W=(w_1,w_2,1)$ and $W'$, a fresh $S=(1,0,s)$ forces $w_1=w_1'$, and
$S=(0,1,s)$ forces $w_2=w_2'$.
\item Transfer. $A=(1,a,\alpha)$ with $A\cdot(0,1,1)=0$ and $W=(w,0,1)$ with $A\cdot W=0$ give $w=a$. Pairing
$U=(u_1,u_2,1)$ with the constant vector $(1,\mp1,0)$ gives $u_2=\pm u_1$. Pairing $(1,y,\beta)$ with $(0,1,-1)$ gives
$\beta=y$.
\item Product. $P=(1,x,0)$ and $Q=(q,y,1)$ with $P\cdot Q=0$ give $q=-xy$.
\item Sum. $L=(1,a,b)$ and $(r,1,1)$ with pairing $0$ give $r=-(a+b)$.
\end{itemize}
Give each unknown $x_k$ of a gate instance over $R$ a carrier $(1,x_k,0)$. Links and transfers produce right copies with
$\pm x_k$ in coordinate $1$ or $2$. The gate $x_k=c$ is $(1,x_k,0)\cdot f_2=c$. The gates $x_ix_j=x_k$ and $x_i+x_j=x_k$
are the product and sum gadgets, with inputs linked to carriers and outputs linked to copies of $-x_k$. Any solution,
after normalising the frames, yields carrier values solving the gates. Conversely, a gate solution fills every vector,
and each free linking entry ($t=-\ell_2$, and so on) serves exactly one link. Over $\ZZ$ this reduces \HT, which is
undecidable~\cite{Matiyasevich70}. For $k>3$, add frame vectors and fix the extra coordinates to $0$.

For $k=1$ the equations $x_iy_j=c_{ij}$ are binomial. After guessing the zero pattern and the factorisations of the
constants, they split into one linear system
per prime dividing a nonzero $c_{ij}$, together with a sign system over $\ZZ/2$. All of these are in $\NP$.
\end{proof}

\begin{corollary}\label{J:c:scalar}
Let $B(u,v)=u^{\mathsf T}Gv$ with $G\in\ZZ^{m\times n}$ of rank $\ge3$ whose first three invariant factors are equal.
Then systems in which each equation is $B(u_i,v_j)=c$ are c.e.-complete. This holds for every unimodular $G$ of rank
$\ge3$.
\end{corollary}

\begin{proof}
Pass to the Smith form $D=\mathrm{diag}(d_1,\dots,d_r)$. Frames with $B(e_a,f_b)=d_a\delta_{ab}$ give $\tilde E^{\mathsf
T}D\tilde F=D$, so $\det\tilde E\det\tilde F=1$, and both frames are unimodular. Normalise, fix coordinates $4,\dots,r$ to
$0$, and multiply every right-hand side in the proof of Theorem~\ref{J:t:tau} by $d=d_1=d_2=d_3$.
\end{proof}

\begin{corollary}[universal rank-$3$ matrix completion]\label{J:c:mc3}
For a commutative ring $R$ with~$1$ and a tuple of constants $\mathbf c$ in $R$, let $\mathrm{MC}_k(R;\mathbf c)$ be partial matrix completion of inner dimension~$k$ with specified entries in $\ZZ[\mathbf c]$ \textup{(}systems of equations $u_i\cdot v_j=c_{ij}$ for $u_i,v_j\in R^k$\textup{)}.
\begin{enumerate}
\item For every commutative ring $R$ with~$1$ \textup{(}of any characteristic, domain or not\textup{)}, there are $R$-independent polynomial-time many-one reductions $\mathrm{MC}_3(R;\mathbf c)\equiv_{\mathrm m}\HTZ(R;\mathbf c)$ \textup{(}where $\HTZ(R;\mathbf c)$ denotes polynomial systems over $\ZZ[\mathbf c]$\textup{)}.
\item For every field $K$ of characteristic~$0$ \textup{(}resp.\ fixed characteristic~$p$\textup{)}, $\mathrm{MC}_1(K)$ \textup{(}entries in $\ZZ$\textup{)} is the same polynomial-time decidable language, independent of $K$.
\item Consequently, $\mathrm{MC}_3$ inherits the sandwich theorem \textup{(}Theorem~\ref{D:t:sandwich}\textup{)}, the convolution sandwich \textup{(}Corollary~\ref{D:c:banach}\textup{)}, and the full field degree spectrum of Section~\ref{s:fields}.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Every step of the proof of Theorem~\ref{J:t:tau}---frame invertibility from $E^{\mathsf T}F=I_3$, coordinate normalisation, and all link, transfer, product and sum gadgets---uses only entries in $\{0,1,-1\}$ and works identically over every commutative ring $R$ with~$1$ (including characteristic~$2$). The reverse reduction writes out the dot products $u_i\cdot v_j=c_{ij}$.
(2) In $\mathrm{MC}_1(K)$, whether $c_{ij}=0$ in $K$ depends only on $\operatorname{char}(K)$. On each connected component of the bipartite graph of nonzero entries, fixing one $x_{i_0}=1$ determines all variables on that component as elements of the prime field; solvability holds iff every non-tree edge satisfies the resulting prime-field identity and no specified zero entry joins two vertices incident to nonzero edges (all remaining vertices are set to~$0$). This is decidable in polynomial time depending only on $\operatorname{char}(K)$.
(3) Immediate from~(1) together with Theorems~\ref{C:t:spectra}, \ref{C:t:psc}, \ref{C:t:residue}, \ref{D:t:sandwich} and Corollary~\ref{D:c:banach}.
\end{proof}

A pairing with a form of width $w$ (the number of monomials in Smith form) is an additive relation of length $w+1$.
Width $1$ is in $\NP$ and width $\ge3$ is undecidable. Width $2$, of length $3$ but tied in the bipartite shape
$u_1v_1+u_2v_2=c$, is the open case.

\subsection{Relation length and selectivity}\label{J:ss:principle}

\begin{proof}[Proof of Theorem~\ref{J:t:length}]
(a) On finite formal sums, the rule ``delete one occurrence of $a$ together with one of $\varepsilon a$'' terminates and
is locally confluent, because the partner $\varepsilon a$ of $a$ is unique. By Newman's lemma each sum has a unique normal
form, and two sums are equivalent iff their normal forms agree. A relation therefore holds iff, after guessing which
monomials vanish, there are matchings of cancelling pairs on both sides and a bijection between the remainders. Each choice
gives a binomial system over $A$, and there are finitely many choices. A finitely generated pointed monoid is a quotient of $\{0\}\cup\NN^k$ by a congruence
that is finitely generated~\cite{Redei65} and semilinear~\cite{EilenbergSchutzenberger69}. So binomial systems over $A$
are expressible in Presburger arithmetic, which is decidable.

(b) Identify $n\ZZ$ with $n$: addition becomes $\gcd$ (with $\gcd(n,0)=n$), and multiplication stays multiplication. For
membership in $\NP$, guess which unknowns are $0$ and delete the monomials that vanish. Each equation then has both sides
empty or both nonempty, and for positive unknowns it holds iff for every prime $\ell$ the minimum of $v_\ell$ over the
left monomials equals the minimum over the right monomials. Each $v_\ell$ of a monomial is a linear form in the valuation
vector $e_\ell\in\NN^n$ plus the valuations of the constants. For primes dividing no constant, $e_\ell=0$ is a solution.
For the polynomially many primes dividing constants, guess the factorisation and the minimising monomials, and solve an
integer program, which is in $\NP$~\cite{Papadimitriou81}. For hardness, exact cover is the system
$\prod_{i\ni s}x_i=2$, one equation for each element $s$. These single-monomial equations have the same solutions over
$\NN$ and over $\mathrm{Id}(\ZZ)$.

(c) $(\NN,+,\cdot)$ and $\mathrm{Id}(\ZZ)$ share the pointed monoid $(\NN,\cdot,0,1)$. Systems over the first are
c.e.-complete~\cite{Matiyasevich70}, and over the second they are $\NP$-complete by (b). Relations of length $\le2$ refer
only to the monoid. Every polynomial system decomposes into gates of length $\le3$.
\end{proof}

\begin{remark}\label{J:r:principle}
\emph{Principle.} Combine Theorems~\ref{J:t:BZ}, \ref{J:t:tau} and~\ref{J:t:length} with the retraction lemma, which
identifies the positive-existential theories of $\NN[G]$ and $\ZZ[G]$ with integer constants with those of $\NN$ and $\ZZ$
through the augmentation. For the additive relation types treated here, the outcome is as follows.
\begin{itemize}
\item Length $\le2$: decidable for finitely generated monoids.
\item Selective relations ($\BB$, finite chains, $\max$-plus~\cite{Theobald06}): polynomial systems are $\NP$-complete.
\item Locally selective relations ($\mathrm{Id}(\ZZ)$): $\NP$-complete.
\item Free idempotent relations ($\BB[G]$): $\NP$-complete for finite $G$, and c.e.-complete as soon as $G$ has an element
of infinite order.
\item Cancellative relations ($\NN$, $\ZZ$, $\NN[G]$, $\ZZ[G]$): c.e.-complete.
\end{itemize}
This is a statement about the listed types, not about all semirings. For $(\NN,\max,\cdot)$ and $\BB[\NN]$ the answer
is open. By Theorem~\ref{J:t:length}(a), an $\FF_1$-model of $\ZZ$ with a finitely generated pointed monoid and
relations of length $\le2$ admits no computable reduction of $\HT(\ZZ)$ to its systems. Any $\FF_1$ approach to
arithmetic undecidability must therefore add a length-$3$ relation.
\end{remark}

\begin{remark}\label{J:r:hyper}
Hyperfields show the same pattern. For a quotient hyperfield $F/G$ with $G\le F^\times$, a point is a zero iff the
polynomial vanishes in $F$ after each term is multiplied by its own element of $G$. Every term of a length-$3$ relation
thereby receives an independent twist. The Krasner hyperfield $\QQ/\QQ^\times$ is finite, so its \HT\ is in $\NP$, while
\HT\ over $\QQ$ is undecidable~\cite{BB}.
\end{remark}

\subsection{The Diophantine lattice}\label{J:ss:lattice}

\begin{proof}[Proof of Theorem~\ref{J:t:lattice}]
(a) $\otimes$ is the coproduct and $\times$ the product of commutative rings. $A\times A'$ is again finitely presented,
using an idempotent generator, and $\otimes$ distributes over finite products. $I_R$ is downward closed and closed under
$\otimes$, because two maps into $R$ combine to one map from $A\otimes A'$. For an ideal $J$, the directed colimit
$R_J$ of the finite tensor products of members of $J$ satisfies $I_{R_J}=J$, because a finitely presented $B$ maps into
a directed colimit iff it maps into some stage.

(b) A map $A\times A'\to T$ sends $(1,0)$ to $0$ or $1$ when $T$ is connected, so it factors through $A'$ or $A$. If a
system $f$ is solvable in every stalk, then it is solvable in $Re$ for idempotents $e$ whose clopen sets cover the compact
Pierce spectrum~\cite{Pierce67}. Refine to orthogonal idempotents $g_1+\dots+g_m=1$ and use $R\cong\prod Rg_j$.

(c) Let $P_1,\dots,P_n$ be pairwise incomparable primes with intersection $I$. Choose $c_{ij}\in P_j\setminus P_i$ and set
$b_i=\bigwedge_{j\ne i}c_{ij}$. Then $a\in P_i\iff a\wedge b_i\in I$, since $b_i\notin P_i$ and $P_i$ is prime. This gives
$P_i\lem I$, and $I\lett\bigoplus P_i$ is immediate. For connected factors $T_i$ apply this to the minimal
$I_{T_i}$. In the comparable case $I_{T_1\times T_2}=I_{T_1}\cap I_{T_2}$ is the smaller one.

(d) $I$ of a directed union is the union of the $I$'s, and $\HTZ(\overline\ZZ)$ is decidable~\cite{Rumely86}. By~\cite{KP},
$\ZZ$ is Diophantine in $\OO_K$ with parameters. For $K$ Galois, the parameters can be replaced by unknowns constrained
by the minimal polynomial of a primitive element, because Galois conjugation is an automorphism of $\OO_K$. So
$\HTZ(\OO_K)$ is undecidable.
\end{proof}

Since $\ZZ\to K_X=\QQ(\sqrt p:p\in X)$, we get $\HTZ(\ZZ\times K_X)=\HTZ(\ZZ)$ while $\HTZ(K_X)\geT X$. So the degree
of \HT\ is not a join map on products. By the multiplication compiler of Remark~\ref{J:r:manin}, the two-sided bilinear
problem for multiplication over $R$ (with integer coefficients) is uniformly many-one equivalent to $\HTZ(R)$, so (a)--(d)
hold verbatim for it.

\begin{question}\label{J:q:semi}
(1) Is the one-pairing problem for inner dimension $k=2$ decidable? (2) Is the positive-existential theory of
$\BB[\NN]$, or of $(\NN,\max,\cdot)$, decidable? (3) Is $\HT(\QQ/\QQ^{\times2})$ decidable, where length-$3$ and
length-$4$ relations impose Hilbert-symbol conditions?
\end{question}

\section{Synthesis, corrections and open problems}\label{s:synthesis}

We conclude by bringing together the thresholds established across Sections~\ref{s:qs}--\ref{s:semirings}, recording two updates to earlier statements in the literature, and listing the main problems that remain open.

\subsection{Summary of thresholds}\label{syn:ss:table}

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\hline
Problem family & Decidable side & Undecidable side & Open gap \\
\hline
Quadratic $\QS(v)$ (\S\ref{s:qs}) & $v\le 3$ & $v\ge v_{\mathrm{und}}$ & $v=4$: $(\Gamma),(\Sigma),(\Delta)$ \\
Products $H_n$ (\S\ref{s:prod}) & $n\le 2$ & $n\ge 109$ & $3\le n\le 108$ \\
Left unknowns $\mathrm{BLIN}_r$ (\S\ref{s:prod}) & $r\le 2$ & $r\ge 12$ & $3\le r\le 11$ \\
Complex rings (\S\ref{s:function}) & $\dim=1$ ($C^0,C^\infty,C^\omega$) & $\dim\ge 2$ ($\QQ[z_1,z_2]\!\subseteq\!R\!\subseteq\!C^0$) & $\OO(\CC)$ \\
$\CC[z]$ fibre dim.\ (\S\ref{s:function}) & $\dfib\le 1$ & $\dfib\ge 11$ & $2\le\dfib\le 10$ \\
Real rings (\S\ref{s:function}) & $\dim X\le 1$ & $\dim X\ge 2$ (Nash to $C^0$) & none \\
Continuous germs (\S\ref{s:function}) & $\dim_p X\le 2$ & $\dim_p X\ge 3$ & none \\
$C^k$ germs at $0\in\RR^n$ (\S\ref{s:function}) & $n\le 2$ & $n\ge 3$ & none \\
Incidences (\S\ref{s:incidence}) & $\Delta\le 2$ & $\Delta=3$, $\lambda\le 7$ & $(\Delta,\lambda)=(3,3)$ \\
Immersions (\S\ref{s:maps}) & $m\le 2c+1$ or $b_c\le 3$ & $m\ge 2c+2$ ($c\ge 2$ even) & $b_c\ge 4, b_{2c}\ge 2$ \\
Matrix compl.\ $B_k$ (\S\ref{s:semirings}) & $k=1$ ($\PP$/fields, $\NP$/$\ZZ$) & $k\ge 3$ ($\equiv_{\mathrm m}\HT$ all rings) & $k=2$ \\
Group $C^*(G)$ (\S\ref{s:function}) & $\operatorname{rank}(G)\le 1$ & $\operatorname{rank}(G)\ge 4$ ($\QQ[G]\!\subseteq\!R\!\subseteq\!C^*$) & $\operatorname{rank}\in\{2,3\}$ \\
Blueprints (\S\ref{s:semirings}) & length $\le 2$ & length $3$ ($\mathbb B[\ZZ]$) & $(\NN,\max,\cdot),\mathbb B[\NN]$ \\
\hline
\end{tabular}
\end{center}

\subsection{Cross-cutting laws}\label{syn:ss:laws}

Combining the mechanisms of Sections~\ref{s:qs}--\ref{s:semirings} reveals four cross-cutting structural laws:
\begin{enumerate}
\item \emph{Lattice-interval propagation vs.\ direct-limit collapse.} Whenever $R_{\min}\to R_{\max}$ admits a single computable family complete for $R_{\min}$ and sound for $R_{\max}$, undecidability fuses the entire interval $[R_{\min},R_{\max}]$---as in the complex sandwich $[\QQ[z_1,z_2],C(\CC^2,\CC)]$ (Theorem~\ref{D:t:sandwich}), the real sandwich $[\mathcal N|_X,C(X,\RR)]$ (Theorem~\ref{D:t:real}), the convolution sandwich $[\QQ[G],C^*(G)]$ (Corollary~\ref{D:c:banach}), and the residue-ring sandwich $[\QQ,L]$ (Corollary~\ref{C:c:resring}). Conversely, taking a directed colimit that breaks the upper bound collapses undecidability back to decidability in both arithmetic ($\varinjlim\OO_K=\overline\ZZ$, Theorem~\ref{J:t:lattice}) and analysis ($\varinjlim\OO(D_{1/n})=\CC\{z_1,z_2\}$, Proposition~\ref{D:p:continuation}).
\item \emph{Point-sensitivity vs.\ base-ring invariance.} While $\HT(k)$, degree-$3$ projective realisability (Corollary~\ref{E:c:spectrum}) and rank-$3$ partial matrix completion (Corollary~\ref{J:c:mc3}) realise every Turing degree across algebraic fields, affine scheme isomorphism never becomes decidable over any field or nonzero ring of characteristic~$0$ (Corollary~\ref{F:c:basering}).
\item \emph{Dual Betti-number decidability for immersions.} Colliding Theorem~\ref{A:t:qs3} ($\QS(3)$ decidable) with Theorem~\ref{F:t:rankred} extends decidability of smooth immersibility in $\RR^{m+c}$ ($c\ge 2$ even) to every finite simply connected $m$-manifold with $b_c(M)\le 3$ for arbitrary $m$ and $b_{2c}(M)$ (Corollary~\ref{F:c:betti}).
\item \emph{Group-algebra rank thresholds.} For a discrete abelian group $G$, undecidability of group algebras shifts with the coefficient category: torsion-free rank~$1$ for the Boolean semiring $\mathbb B[G]$ (Theorem~\ref{J:t:BZ}), rank~$2$ for real self-adjoint $C^*(G)_{\mathrm{sa}}\cong C(\widehat G,\RR)$ (Theorem~\ref{D:t:real}), and rank $\ge 4$ for every complex convolution ring $\QQ[G]\subseteq R\subseteq C^*(G)$ while $C^*(\ZZ)$ is decidable (Corollary~\ref{D:c:banach}).
\end{enumerate}

\subsection{Updates and clarifications to earlier statements}\label{syn:ss:corr}

\begin{enumerate}
\item \emph{Entire functions of two variables (\cite{Ganz5}).} The plain-language question in \cite{Ganz5} noted that undecidability in several complex variables was known in the meromorphic setting. The sandwich theorem (Theorem~\ref{D:t:sandwich}) establishes unconditionally that $\HT(R;z_1,z_2)$ is undecidable and $\Sig01$-hard for every ring $R$ between $\QQ[z_1,z_2]$ and $C(\CC^2,\CC)$, in particular for $\OO(\CC^2)$. The exact complexity level of $\HT(\OO(\CC^2);z_1,z_2)$ between $\Sig01$-hard and $\Sig11$ remains open.
\item \emph{Languages and constants.} Throughout Sections~\ref{s:fields}--\ref{s:charp} and~\ref{s:incidence}, the presence or absence of named constants changes the problem: plain $\HT(\CC(t))$ is decidable while $\HT(\CC(t);t)$ is open, and plain $\HT(\FF_p(t))$ is open while $\HT(\FF_p(t);t)$ is undecidable. Similarly, $\HT(\QQ((t)))$ and $\HT(\QQ)$ are computably isomorphic (via \cite{BB}) but unequal as sets, and $\ZZ$ is not Diophantine in $\QQ((t))$ (Theorem~\ref{C:t:residue}).
\item \emph{Point-degree $3$ in incidence geometry.} Realisability of point-line configurations with maximum point-degree $\Delta=3$ is not open: it is $\exists\RR$-hard over $\RR$ \cite{Dobler26} and universal over every infinite field (Theorem~\ref{E:t:three}, and independently in the preprint \cite{Roy26}). The concurrence wall therefore sits precisely at $\Delta=3$.
\item \emph{Product-system thresholds.} Using the published universal system of Mishchenko--Treier / Jones, $H_n$ is undecidable for $n\ge 109$ (Theorem~\ref{B:t:thresh}), and $n\ge 241$ without sign elimination; smaller counts such as $99$ depend on an unrefereed preprint (Remark~\ref{B:r:numbers}).
\item \emph{Largeness and power series.} Largeness does not imply decidability of $\HT(K)$ relative to $\mathrm{Root}(K)$: Theorem~\ref{C:t:psc} produces PRC (hence large) fields with computable $\mathrm{Root}$ and arbitrary Turing degree of $\HT(K)$. For formal power series, $\HT(\kappa[[t_1,\dots,t_m]];t)\equiv_{\mathrm m}\HT(\kappa)$ is proved in characteristic~$0$ (Proposition~\ref{C:p:powerseries}), while $\HT(\FF_p[[t]];t)$ remains open.
\end{enumerate}

\subsection{Open problems}\label{syn:ss:open}

We highlight ten central questions left open by the present work.

\begin{enumerate}
\item \emph{The quartic del Pezzo core $(\Delta)$ and $\QS(4)$} (Question~\ref{A:q:delta}). Is the integer-point problem $(\Delta)$ for affine complements of normal quartic del Pezzo surfaces in $\mathbb P^4$ decidable? Even assuming $\RANK$ is computable and \EMS\ holds, $(\Delta)$ is the sole remaining obstacle to deciding $\QS(4)$.
\item \emph{Three product equations and three left unknowns} (Section~\ref{s:prod}). Is $H_3$ (equivalently $R_3$) decidable? Is $\mathrm{BLIN}_3$ decidable? Either would decide positivity of the rank of $y^2=x(x-A)(x-B)$ or sums of three cubes, respectively.
\item \emph{Entire functions of one variable} (Section~\ref{s:function}). Is $\HT(\OO(\CC);z)$ decidable? What is the exact complexity level of $\HT(\OO(\CC^2);z_1,z_2)$ between $\Sig01$ and $\Sig11$?
\item \emph{Complex polynomials $\CC[z]$ and rational functions $\CC(t)$} (Sections~\ref{s:fields}, \ref{s:function}). Is $\HT(\CC(t);t)$ decidable? What is the least generic fibre dimension $\dfib(\CC[z])\in[2,11]$ for undecidability of $\HT(\CC[z];z)$?
\item \emph{Simultaneous incidence bounds} (Question~\ref{E:q:33}). Is faithful projective realisability with both $\Delta\le 3$ and $\lambda\le 3$ universal over infinite fields, or decidable over $\QQ$?
\item \emph{Projective variety isomorphism} (Section~\ref{s:iso}). Is isomorphism of smooth projective varieties over $\QQ$, $\Qbar$ or $\CC$ undecidable? (Theorem~\ref{F:t:iso} settles the affine and quasi-affine cases.)
\item \emph{Non-simply-connected immersions} (Question~\ref{F:q:imm}). For closed $m$-manifolds without the simply connected hypothesis, does the immersion threshold shift from $2c+2$ to $2c+1$?
\item \emph{One-variable positive-characteristic power series and plain $\FF_p(t)$} (Section~\ref{s:charp}). Are $\HT(\FF_p[[t]];t)$ and parameter-free $\HT(\FF_p(t))$ undecidable?
\item \emph{Inner dimension $2$ for integer matrix completion} (Section~\ref{s:semirings}). What is the decidability status of $\tau(B_2)$ (integer partial-matrix completion with inner dimension $2$)?
\item \emph{Tropical and Boolean-natural semirings} (Section~\ref{s:semirings}). Are the positive-existential theories of $(\NN,\max,\cdot)$ and $\mathbb B[\NN]$ decidable?
\end{enumerate}


\end{document}